\documentclass[11pt,a4paper,twoside]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs}
\usepackage[margin=26mm,top=26mm,bottom=27mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{microtype}
\usepackage{enumitem,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{cite}
\definecolor{inkblue}{RGB}{20,62,92}
\usepackage[bookmarksnumbered,bookmarksdepth=3,colorlinks=true,
  linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Smooth solutions with unbounded Sobolev norms for the defocusing cubic nonlinear Schrödinger equation on the square torus},
  pdfauthor={Xi Chen},
  pdfsubject={Long-time dynamics of the defocusing cubic NLS},
  pdfkeywords={Sobolev growth, weak turbulence, nonlinear Schrödinger equation, energy transfer, Hamiltonian PDE}}
\setlist{topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/theorem/before}{\Needspace{4\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{4\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{4\baselineskip}}
\AddToHook{env/remark/before}{\Needspace{4\baselineskip}}
\newcommand{\A}{\mathcal A}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\title{\vspace{-1.7em}\bfseries\Large
Smooth solutions with unbounded Sobolev norms for the\\
defocusing cubic nonlinear Schr\"odinger equation\\
on the square torus}
\author{Xi Chen\thanks{Department of Mathematics and Computer Science,
  University of Basel. Email \texttt{xi01.chen@unibas.ch}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We construct a smooth solution of the defocusing cubic nonlinear
Schr\"odinger equation on the square torus for which
$\|u(t)\|_{H^s}\to\infty$ as $t\to+\infty$ for every $s>1$.
Its forward orbit has compact closure in $H^1$. In fact, the
solution approaches a single almost periodic solution of the
one-dimensional equation in the norm of absolute Fourier convergence
with one derivative. We prove the bound $\|u(t)\|_{H^s}=O(t^{s-1})$
for all smooth solutions. For the solution we construct,
$\log\|u(t)\|_{H^s}/\log t$ tends to $s-1$ along the same sequence
of times for every $s>1$.

The proof uses two families of resonant interactions. One carries
kinetic energy to successively higher frequencies. The other moves
the energy left at each scale onto the horizontal axis, where the
one-dimensional flow preserves the resulting actions. A weighted
inverse for the linearization along this flow allows us to retain
earlier transfers as we pass to one smooth initial datum.
\end{abstract}

\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

On the square torus $\T^2$, where $\T=\R/(2\pi\Z)$, consider the
defocusing cubic nonlinear Schr\"odinger equation (NLS)
\begin{equation}\label{eq:fullnls}
 i\partial_t u+\Delta u=|u|^2u,\qquad
 u(0,x,y)=u_0(x,y),\qquad (t,x,y)\in\R\times\T^2.
\end{equation}
We use normalized Haar measure and the Fourier basis
$e^{i(k_1x+k_2y)}$, $k=(k_1,k_2)\in\Z^2$. The mass and the energy,
in our normalization, are
\[
 M(u)=\int_{\T^2}|u|^2,\qquad
 \HH(u)=\int_{\T^2}\bigl(|\nabla u|^2+\tfrac12|u|^4\bigr).
\]
Their conservation bounds the $H^1$ norm for all time. The contribution
of a frequency $k\ne0$ to the kinetic energy is
$|k|^2|\widehat u(k)|^2$. A small amount of this energy placed at distance
$\rho$ from the origin contributes about $\rho^{2(s-1)}$ times as much
to the square of the $H^s$ norm. To see the relevant scale, suppose the energy
in every dyadic annulus $\rho\le |k|<2\rho$ were bounded by
$C\rho^{-\gamma}$, uniformly in time, for some $\gamma>0$.
Summing over these annuli would give a uniform $H^s$ bound
whenever $1<s<1+\gamma/2$. Thus growth at every order above
one requires annuli on which the kinetic energy escapes every
such power bound.

Our first result gives a solution on which this happens. We use the norms
\[
 \|v\|_{H^s}^2=\sum_k\langle k\rangle^{2s}|\widehat v(k)|^2,\qquad
 \|v\|_{\A^p}=\sum_k(1+|k|)^p|\widehat v(k)|,\qquad
 \langle k\rangle=(1+|k|^2)^{1/2}.
\]
Here $p\ge0$, $\A=\A^0$, and we use the same notation in one dimension.
A state independent of $y$ will be called \emph{axial}. Its Fourier
support lies on the horizontal axis $k_2=0$.

\begin{theorem}[Simultaneous divergence]\label{thm:main}
There is a datum $u_0\in C^\infty(\T^2)$ whose global solution of
\eqref{eq:fullnls} satisfies
\begin{equation}\label{eq:diverge}
          \lim_{t\to+\infty}\|u(t)\|_{H^s}=+\infty
                    \qquad\text{for every real }s>1 .
\end{equation}
There is an absolute $\delta>0$ such that one can find such a datum
in every $C^\infty$ neighborhood of every smooth axial state $v$
with $\|v\|_{\A^1}<\delta$.
\end{theorem}

Thus one may prescribe smallness to any finite order at the initial
time. More significantly, a single orbit eventually leaves every
bounded set in each of the spaces $H^{1+\varepsilon}$,
$\varepsilon>0$. The behavior in the energy topology is quite
different. The construction identifies the motion that this orbit
approaches and gives its rate of growth in every higher norm.

\begin{theorem}[Asymptotic motion and growth rates]\label{thm:rates}
The solution in Theorem~\ref{thm:main} can be chosen with the following
properties, simultaneously with the neighborhood assertion.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an axial solution $A_\infty$ of \eqref{eq:fullnls},
almost periodic in time with values in $\A^1$, such that
\begin{equation}\label{eq:asympintro}
 \lim_{t\to+\infty}\|u(t)-A_\infty(t)\|_{\A^1}=0 .
\end{equation}
The $\A^1$ closure of the orbit of $A_\infty$ is disjoint from
$\bigcup_{s>1}H^s$.
\item There are times $b_q>1$ tending to infinity such that for
every $s>1$,
\begin{equation}\label{eq:introspeed}
 \|u(t)\|_{H^s}=o(t^{s-1}),\qquad
 \lim_{q\to\infty}\ \sup_{1\le\alpha\le q}
 \left|\frac{\log\|u(b_q^\alpha)\|_{H^s}}{\log b_q}-(s-1)\right|=0 .
\end{equation}
In particular,
\begin{equation}\label{eq:introexps}
 \liminf_{t\to+\infty}\frac{\log\|u(t)\|_{H^s}}{\log t}=0,\qquad
 \limsup_{t\to+\infty}\frac{\log\|u(t)\|_{H^s}}{\log t}=s-1 .
\end{equation}
\end{enumerate}
\end{theorem}

Here almost periodicity means uniform approximation on the time axis
by finite sums of exponentials with coefficients in $\A^1$.
Since $\A^1$ embeds continuously in $H^1$, the positive orbit of $u$
has compact closure in the energy space. In fact the high frequency
tails of the kinetic energy tend to zero uniformly for $t\ge0$. Both
the small size of these tails and their effect on the higher
norms are illustrated by a sequence of individual Fourier modes. For suitable horizontal frequencies $k_q$ and numbers
$\varepsilon_q\downarrow0$, we shall have
\begin{equation}\label{eq:lasting}
 |k_q|\longrightarrow\infty,\qquad
 |k_q|\,|\widehat u(t,k_q)|\ge |k_q|^{-\varepsilon_q}
                       \qquad (t\ge 2b_q).
\end{equation}
These lower bounds can tend to zero very rapidly as functions of $q$.

The same times in \eqref{eq:introspeed} work for every exponent.
For example, along $b_q^{1/\lambda}$, $0<\lambda\le1$, the
logarithmic growth exponent is $\lambda(s-1)$ for all $s>1$.
The endpoint zero is attained along $b_q^q$. An estimate valid
for arbitrary smooth data puts this range of exponents in perspective.

\begin{theorem}[Upper bound]\label{thm:upper}
For every smooth solution of \eqref{eq:fullnls} and every $s>1$,
\begin{equation}\label{eq:univupper}
              \|u(t)\|_{H^s}\le C(1+|t|)^{s-1}.
\end{equation}
If the positive orbit has compact closure in $H^1$, then
$\|u(t)\|_{H^s}=o(t^{s-1})$ as $t\to+\infty$.
\end{theorem}

It follows that $s-1$ is the smallest power that can replace
the exponent in \eqref{eq:univupper}, even if the constant is
allowed to depend on the full initial datum and one restricts
attention to solutions with compact positive orbit closure in $H^1$.
In particular \eqref{eq:fullnls} admits polynomial growth along
a sequence of times on a single smooth orbit. The distinction
between an estimate for one orbit and estimates uniform on sets
of initial data is important in this problem.

\subsection{Background and related results}\label{sec:background}

In his discussion of Hamiltonian partial differential equations,
Bourgain \cite[pp.~43--44]{B00} singled out the growth of high
Sobolev norms of a single solution of periodic NLS and the
possible rates of that growth. On the square torus these two aspects of the problem
are closely connected. To bound a Sobolev norm from above, one
exploits oscillation in the nonlinearity and counts the interactions
for which there is little or no oscillation. To produce growth one
has to arrange that a few of these interactions reinforce one
another over long time intervals. Both arguments in this paper
begin with the same simple observation about the lattice.

\paragraph{Transfer on the torus.}
For the cubic equation a resonance involves four frequencies with
\[
 k_1-k_2+k_3-k_4=0,\qquad
 |k_1|^2-|k_2|^2+|k_3|^2-|k_4|^2=0 .
\]
In this display each $k_j$ is a vector in $\Z^2$. Eliminating $k_4$
gives $(k_1-k_2)\cdot(k_3-k_2)=0$. Thus a nondegenerate resonance
is a rectangle. Colliander, Keel, Staffilani, Takaoka and Tao
\cite{CKSTT10} arranged such rectangles in generations and constructed
solutions of \eqref{eq:fullnls} with arbitrarily small initial $H^s$
norm and arbitrarily large $H^s$ norm at a later time, for $s>1$.
An important point of their construction is that modes receiving
energy in one generation can supply the next. Guardia and Kaloshin
\cite{GK15,GK17} obtained a polynomial time estimate for
\emph{relative} amplification. For each $s>1$ and every large
$K$ they obtain a solution for which $\|u(T)\|_{H^s}\ge
K\|u(0)\|_{H^s}$ at some $0<T\le K^{c(s)}$.

The geometry of the resonant set is sensitive to the dispersion
relation and to the degree of the nonlinearity. Guardia \cite{G14}
treated the cubic equation with a convolution potential. Haus and
Procesi \cite{HP15} constructed growth for the quintic equation,
and Guardia, Haus and Procesi \cite{GHP16} considered analytic
gauge-invariant nonlinearities. On irrational tori Giuliani and
Guardia \cite{GG22} used families of nearly resonant interactions
obtained by rational approximation. Giuliani \cite{Giuliani25}
also proved Sobolev instability in the presence of a convolution
potential on irrational tori and weakened the regularity
assumption on the potential in the square case.

A different measure of transfer
is the creation of new modes from a very small initial support.
Carles and Faou \cite{CF12} exhibited successive generations of
such modes starting from five frequencies. The dynamics of small
resonant clusters can already be quite rich. Examples include the
two-mode exchange for a cubic equation with a spatially varying
coefficient in Gr\'ebert and Villegas-Blas \cite{GV11}, the
four-mode resonances of the quintic equation on the circle in
Gr\'ebert and Thomann \cite{GT12}, and the transfers for the
wave, beam and Hartree equations in Giuliani, Guardia, Mart\'in
and Pasquali \cite{GGMP21}.

\paragraph{One orbit.}
Passing from a prescribed finite gain to an unbounded orbit requires
a way of keeping earlier transfers when the datum is changed.
Hani \cite{H14} related this issue to long-time instability by a
Baire category argument. His applications include the resonant
cubic system on the torus and equations retaining interactions
with bounded kinetic mismatch. On $\R\times\T^d$, $1\le d\le4$,
modified scattering
provides a way to realize resonant dynamics for all large times.
Hani, Pausader, Tzvetkov and Visciglia \cite{HPTV15} used this
mechanism to obtain unbounded Sobolev orbits at high regularity
for $2\le d\le4$. Hani and Thomann \cite{HT16} identified the asymptotic
dynamics for a related problem with harmonic confinement.

A particularly instructive example of simultaneous growth is the
cubic Szeg\H{o} equation. G\'erard and Grellier developed its integrable
structure \cite{GG10} and an explicit solution formula \cite{GG15}.
They proved in \cite{GG17} that, for a dense $G_\delta$ set of smooth
data with nonnegative Fourier support, all norms of order $s>1/2$
grow faster than any polynomial
along a sequence of times, with return to the initial state along
another sequence. For small, sufficiently regular data with
nonnegative Fourier support, the Szeg\H{o} equation also describes
the dynamics of the periodic cubic half-wave equation on long
intervals in a moving frame \cite{GG12}. For the defocusing half-wave equation the
author constructed solutions with exponential growth throughout
$1/2<s<3/2$ in \cite{ChenHW}.

For \eqref{eq:fullnls} itself, the author proved in
\cite[Theorems~1.1--1.3]{Chen26} that for each fixed $1<s<\infty$
one can choose $u_0\in H^s$ so that $\|u(t)\|_{H^s}\to\infty$.
The growth can be arbitrarily slow. Given any nondecreasing
$G(t)\to\infty$, one can arrange that $\|u(t)\|_{H^s}=o(G(t))$.
For $s>2$ another choice in that work gives
$\log\|u(t)\|_{H^s}\asymp\sqrt{\log t/\log\log t}$ for all large $t$.

A useful idea of \cite{Chen26} is to leave behind a horizontal
Fourier coefficient after a transverse interaction. For smooth
data the size of this coefficient presents a difficulty. At
step $q$ we would like the perturbation of the initial data to
be small in $H^q$, yet a single new Fourier coefficient to
be large after weighting it by just $1+1/q$ derivatives.
The independence of these two orders, made possible here by
passing through many intermediate scales in each step, is
what leads to \eqref{eq:diverge}.

There is also a consequence for the rate of growth. For the
periodic cubic equation Bourgain conjectured in
\cite[(5.7) and (5.10)]{B00} a bound by $t^\varepsilon$ for every
$\varepsilon>0$, up to a constant. The distinction between one
solution and an entire family of solutions is essential here,
as emphasized in \cite{GK15}. On the orbit in Theorem~\ref{thm:rates},
for every $s>1$ and every $0<\varepsilon<s-1$ we have
\[
          \lim_{q\to\infty} b_q^{-\varepsilon}
                  \|u(b_q)\|_{H^s}=+\infty .
\]
Thus even allowing the constant to depend on the smooth datum,
the conjectured estimate fails on the square torus.

\paragraph{Axial tori and their transverse dynamics.}
The defocusing cubic equation on the circle admits global Birkhoff
coordinates. We refer to Gr\'ebert and Kappeler \cite{GK14} for
the nonlinear Fourier transform and to \cite{GK02} for the action
of symmetries in these coordinates. Molnar \cite{Mol15} obtained
quantitative bounds for the transform. Kappeler, Schaad and Topalov
\cite{KST16} showed that its nonlinear part gains one derivative
on the Sobolev scale considered there. Maspero \cite{Ma18} proved
tame majorant analyticity near the origin. The coefficient estimates
in Section~\ref{sec:axial} keep track of the spacings between the
individual Fourier indices. In particular they distinguish between
the frequency shift of an unoccupied axial mode and that of a mode
off the axis with the same first coordinate.

The embedding of the circle equation into \eqref{eq:fullnls}
gives many invariant tori for the two-dimensional flow. Faou,
Gauckler and Lubich \cite{FGL13} proved long-time Sobolev stability
results for plane waves. Maspero and Procesi \cite{MP18} obtained
stability on long finite time intervals for a large class of small
finite-gap solutions. Guardia, Hani, Haus, Maspero and Procesi
\cite{GHHMP23} constructed orbits near suitable finite-gap tori
exhibiting transverse instability. Their backward transfers start
close to a torus in $H^s$, $0<s<1$. In the forward direction they
obtain large relative amplification above the energy index starting
close in $L^2$. The neighborhood assertion of
Theorem~\ref{thm:main} concerns the smooth topology and applies to
the entire small axial family.

A common problem in the study of such tori is to control all the
normal directions, including those with nearly equal linear
frequencies. For Birkhoff normal forms in Hamiltonian PDE we
refer to Bambusi \cite{Bam03} and to the work of Bambusi and
Gr\'ebert \cite{BG06} on nonlinearities with tame modulus.
Two approaches to the construction of invariant tori for NLS
by Kolmogorov--Arnold--Moser (KAM) theory are the use of
convolution potentials by Eliasson and Kuksin \cite{EK10} and
the analysis of completely resonant normal forms by Procesi
and Procesi \cite{PP12,PP15}. In our construction
the normal directions must allow transfer into the torus. This
leads to a boundary problem with a finite number of conditions
at the initial end and decay conditions at infinity.

\paragraph{Upper bounds.}
Bourgain's Fourier restriction method \cite{B93,B99} gave
a local theory for periodic NLS below the energy space. For smooth data in two
dimensions the logarithmic inequality of Br\'ezis and Gallou\"et
\cite{BrezisGallouet1980} gives a short route from energy
conservation to global regularity. We recall the Fourier series
proof in Section~\ref{sec:history}. Burq, G\'erard and Tzvetkov
\cite{BGT2004} established Strichartz estimates and global results
on compact surfaces. Below the energy space, De Silva,
Pavlovi\'c, Staffilani and Tzirakis \cite{DSPST} proved global
well-posedness for $s>2/3$ in the two-dimensional periodic cubic
problem. The decoupling theorem of Bourgain and Demeter
\cite{BourgainDemeter2015} and the scale-invariant estimates of
Killip and Vi\c{s}an \cite{KV16} give sharp bounds in the
supercritical range of Strichartz exponents on tori. At the
$L^4$ endpoint on the square torus, Herr and Kwak \cite{HK24}
proved a sharp logarithmic estimate. Their subsequent work
\cite{HK26} gives global well-posedness for arbitrary defocusing
data in $H^s$, $s>0$. For estimates on frequency-dependent short
intervals and long intervals on irrational tori see Schippa
\cite{Sch25} and Deng, Germain and Guth \cite{DGG17}, respectively.

The behavior of high Sobolev norms was one of the long-time
questions studied by Bourgain in \cite{B95}. Early polynomial
bounds for Hamiltonian evolution equations were obtained by
Bourgain \cite{B96} and Staffilani \cite{St97}. Bourgain also
studied the linear problem with quasiperiodic and smooth
time-dependent potentials \cite{BL99,BT99}. In the linear equation on the
square torus, Chabert \cite{Chabert25} constructed a smooth
real potential decaying to zero with all its time derivatives
and a smooth solution whose $H^s$ norm has a logarithmic lower
bound for every $s>0$.
For nonlinear problems, frequency
decompositions, normal forms and modified energies have led to
bounds for NLS on the circle and for two-dimensional Hartree
equations \cite{Soh11,CKO12,Soh12}, for NLS on general flat tori
\cite{CW10}, and for small-energy solutions of the energy-critical
problem on generic irrational tori \cite{D19}. Particularly close to our upper bound is the modified
energy estimate of Planchon, Tzvetkov and Visciglia
\cite[Theorem~1.1]{PTV17}. For integer orders $m\ge2$ their
exponent in dimension two is $(m-1)/(1-2s_0)+\varepsilon$,
where $s_0$ is the derivative loss in the $L^4$ Strichartz
estimate. On the square torus both $s_0$ and $\varepsilon$
can be taken arbitrarily small and positive. In Appendix~\ref{app:upper}
we retain a ratio of two frequency sizes in a quartic sum.
This ratio permits summation at the exponent $s-1$.

\paragraph{Energy distribution.}
The growth of higher norms is one way to detect the transfer of
energy to short wavelengths in wave turbulence
\cite{ZLF92,Naz11}. Kuksin \cite{Kuk99} studied spatial scales
of solutions in a small-dispersion regime. Statistical approaches
to periodic NLS include Bourgain's work on invariant measures
\cite{B94,BGibbs}. Another setting is the simultaneous weakly
nonlinear and large-box limit. Faou, Germain and Hani \cite{FGH16}
derived the continuous resonant equation from the two-dimensional
cubic problem. Its deterministic and statistical dynamics were
studied by Germain, Hani and Thomann \cite{GHT16,GHT15}. For
random initial phases, Buckmaster, Germain, Hani and Shatah
\cite{BGHS21} and Deng and Hani \cite{DH21} studied the onset of
kinetic dynamics. In dimension at least three, Deng and Hani
\cite{DH23} obtained a full derivation of the wave kinetic
equation on the kinetic time scale for a suitable relation
between the nonlinearity strength and the size of the torus.
Here the torus is fixed. We can follow the kinetic energy through
a sequence of frequency thresholds along a particular solution,
and even see a change of sign in the net transfer across a
threshold during one stage of the construction.

\subsection{Strategy of the proof}\label{sec:strategy}

The invariant subspace of axial solutions plays two roles. There we
can store an amount of kinetic energy at high frequency indefinitely,
by prescribing the modulus of a coordinate in the nonlinear Fourier
transform on the circle. We can also use the angles of other axial
coordinates to generate the time dependence of a resonant interaction.
The difficulty is to do both along an orbit of the autonomous equation
\eqref{eq:fullnls}. In particular the modes generating an interaction
feel the effect of the energy transfer.

\paragraph{An extension of an axial motion.}
Consider a small axial solution $A$ with finitely many nonzero
nonlinear Fourier coordinates. Let $\mathscr T_A$ be the torus obtained
by varying their phases. For a prescribed large integer $m$ and an exponent
$1<s\le2$ we seek a solution $U$ with $U(0)$ close to $A(0)$ in $H^m$.
It is to stay close to $\mathscr T_A$ in a norm controlling one
derivative and to approach, as $t\to+\infty$, an axial solution $A'$
on a larger torus. On this new torus the $H^s$ norm must be large
at \emph{every} choice of the phases. We call this construction
a finite extension. Its precise statement is
Proposition~\ref{prop:finite}. Finiteness refers to the number of
scales and the number of axial actions at the two ends of the
construction. The solution itself has infinitely many equations to
satisfy on an infinite time interval.

To see why this formulation helps, suppose for the moment that we
can extend $A'$ again. If the new solution is $B$, the difference
$U-A'$ already tends to zero and is small at a sufficiently late
fixed time. On the half-line starting there we solve for a new
difference $v$ such that $B+v$ is an exact solution, keeping a finite
number of components of the old difference at that time. The
linearized operator has to be invertible with this condition. Its
inverse is one of the conclusions of the extension, and the bound
holds on the whole terminal torus. This uniformity allows $B$ to
follow quite different phases at very large times.

After finitely many extensions we can repeat the argument for all
earlier differences, starting with the most recent one. The new
initial datum is then close to the old one in any prescribed finite
number of smooth norms. At a later step the norm in which we want
to see growth can be closer to $H^1$ than at any earlier step.
The estimates for restoring the differences in
Section~\ref{sec:history} use compactness at low regularity and an
arbitrarily small part of an exponential decay rate for each
differentiation. This permits us to take $s=1+1/q$ at step $q$
and still have convergence of the initial data in $C^\infty$.

\paragraph{The cost of moving energy.}
A simple calculation determines much of the geometry. In the plane,
adding a vector to its rotation by $\pi/2$ doubles its squared
length. At level $n$ we use four vectors of the same length, obtained
from one another by these rotations. The sum of each neighboring
pair is a vector at level $n+1$. Denote the depth by $J$ and the
common leading length at level zero by $\mathfrak L_0$. Our
normalizations of length and amplitude are
\[
 \mathfrak L_n=2^{n/2}\mathfrak L_0,\qquad
 A_n=r\,2^{-n/2}\tau^n,\qquad
 r=e^{-\theta J},\qquad 0<\tau<1 .
\]
The amplitude here is the square root of a sum of squared moduli
over copies of a position. Thus the fraction of energy sent to the
next level is $\tau^2$. The contribution to the $H^s$ norm at
the last level has size
\begin{equation}\label{eq:gainintro}
 \mathfrak L_J^s A_J
    =\mathfrak L_0^s
      \exp\!\left\{\left(\tfrac{s-1}{2}\log2-\theta+\log\tau\right)J\right\}.
\end{equation}
The factor $\mathfrak L_0$ is $e^{aJ}$ up to polynomial factors in
$J$. We can make $r\mathfrak L_0^m$ small by taking $ma<\theta$.
To obtain growth for $s$ arbitrarily close to one, we must be free
to make both $\theta$ and $-\log\tau$ arbitrarily small.

Two features of the finite system in Section~\ref{sec:transfer}
give this freedom. Each receiving mode has its own small adjustment
of the interaction coefficient. This allows us to cancel errors in
its incoming amplitude before it takes part in the next interaction.
The norm of a right inverse then grows only polynomially with the
depth. In addition, each mode has a separate family of interactions
that transfers the amplitude left over at that level to the horizontal
axis. At the last level this family transfers the entire incoming
amplitude. It gives a terminal motion to which the preceding
argument applies.

\paragraph{Realizing the interactions in NLS.}
For intuition, the three high amplitudes of one interaction, say
$u_a,u_b,u_c$, have leading equations
\[
 \dot u_a=-\overline{k(t)}u_c\bar u_b,\qquad
 \dot u_b=-\overline{k(t)}u_c\bar u_a,\qquad
 \dot u_c=k(t)u_a u_b .
\]
The factor $k(t)$ must be generated by the solution itself. We
approximate the desired profile by a trigonometric polynomial in
the time variable appropriate to that level. For each Fourier term
we choose a separate set of horizontal modes, called a packet.
Its signed momentum and kinetic energy compensate those of the
three high modes. Its nonlinear frequency is adjusted by varying
an axial action. A different coordinate, which enters linearly
up to complex conjugation, fixes the complex coefficient. This
requires a nonvanishing assertion for a Taylor coefficient of
the actual Hamiltonian and a gap estimate for the nonlinear
frequencies. They are proved in Sections~\ref{sec:axial},
\ref{sec:packets} and~\ref{sec:frequencies}.

The time for a transfer at level $n$ is comparable to
\[
                T_n=\frac{2^{n/2}}{gr},\qquad
                g=r e^{dJ},\qquad 0<d\le 6a/5 .
\]
The phases have to be fitted with respect to the actions at
infinity. Those actions depend on the entire transfer. We therefore
solve jointly for the path and the actions, retaining in the
equations for the packets the terms produced by the high modes.
A small change of frequency need only give a small change of phase
on compact time intervals in this argument.

\paragraph{Modes outside the finite system.}
The heights $k_2$ in an extension lie in $N\Z$ for an integer
$N$ of order $e^{aJ}$. The choice of this subgroup is exact,
since $k_2^{(1)}-k_2^{(2)}+k_2^{(3)}$ belongs to it whenever the
three heights do. Within $\Z\times N\Z$ we keep an unknown at
\emph{every} mode outside the selected set. A normal form reduces
the forcing of these exterior modes to any prescribed exponential
accuracy in $J$. This is where it matters that the geometric
construction excludes unwanted interactions through any fixed
degree, however large, with only polynomially many selected modes.

Small forcing alone would say little on the time scale $T_J$.
In the exterior linearization the self-adjoint part preserves the
square norm, whereas the couplings to the conjugate variable can
change it. The crucial distinction is between interactions in which
two modes exchange their vertical frequencies and interactions
meeting a small horizontal frequency. We estimate the former on
whole invariant blocks of a truncated matrix. For the latter we
need a bound for a transverse spectral problem whose period and
dimension both increase. In Section~\ref{sec:glance} we vary a
fixed number of additional axial actions to move an entire spectral
subspace in one direction. The exponent in the resulting inverse
bound is independent of the dimension.

The estimates in Section~\ref{sec:outside} use different time
weights at different heights. Their compatibility with convolution
comes from the elementary fact that a sum of multiples of $2^l$
is a multiple of $2^l$. The same weights reappear in the inverse
at the terminal torus. Section~\ref{sec:construction} solves the full
boundary problem, with all discarded terms of the intermediate
normal forms restored, and completes the proof of
Theorem~\ref{thm:main}.

\paragraph{The time scale of growth.}
When $\theta,a,d$ tend to zero in the sequence of extensions, the
logarithms of $T_J$ and $\mathfrak L_J$ are both asymptotic to
$J(\log2)/2$. The time exponent in Theorem~\ref{thm:rates}
comes from comparing these two quantities with \eqref{eq:gainintro}.
Section~\ref{sec:growth} makes the comparison on one orbit. It
also gives a profile for the norms during a transfer and computes
the change of kinetic energy above a fixed frequency threshold.
Appendix~\ref{app:shift} gives a further expansion of the frequency
gap near the horizontal axis. The proof of Theorem~\ref{thm:upper}
in Appendix~\ref{app:upper} is independent of the construction.
It combines a quartic energy correction with a lattice count
at fixed kinetic difference, followed by averaging in time.

\subsection{Conventions and notation}\label{sec:conventions}
We write $k=(k_x,k_y)=(k_1,k_2)$ and use \emph{height} for $k_y$.
When the two coordinates play different roles we also refer to
$k_x$ as the horizontal frequency. We write $u_k$ or $\widehat u(k)$
for a Fourier coefficient. The mass gauge is
$v(t)=e^{2iM(u)t}u(t)$, so that
$i\partial_t v+\Delta v=(|v|^2-2M(u))v$.
All conclusions about the physical field refer to $u$. Hamilton's
equation in complex coordinates $z_k$ is $i\dot z_k=\partial_{\bar z_k}\HH$,
where $z_k,\bar z_k$ are differentiated independently.

In a monomial a positive sign denotes a variable and a negative
sign its conjugate. A signed list records the factors with their
multiplicities. Its length counts all factors, its charge is the
sum of the signs, and its momentum is the signed sum of the
spatial frequencies. Its kinetic difference is the signed sum
of their squared lengths. A character of the angles is an
exponential $e^{-i h\cdot\varphi}$ with integer vector $h$, also
called its index. The index records net multiplicities and can
vanish for a list of positive length.

We use $\N=\{1,2,\ldots\}$ and $\N_0=\N\cup\{0\}$.
All logarithms are natural. The relations $\lesssim$ and $\asymp$
denote an inequality up to a constant and the pair of opposite
inequalities, respectively. In a finite extension $J^C$ denotes
a polynomial bound, with constants and exponents allowed to
change from line to line. These constants may depend on the
input, earlier extensions and any fixed orders of approximation.
They are independent of $J$ once those choices are made.
Section~\ref{sec:order} gives explicit compatible choices of
the parameters and the order in which they can be fixed.

Three indices enter the growth argument. The integer $q$ numbers
successive extensions of one solution. Within a single extension
the level $n$ runs from $0$ to $J$. The estimates for the errors use a
third index. For $j\ne0$ let $v_2(j)$ be the largest integer $l$
such that $2^l$ divides $j$. A selected nonhorizontal site $v$ at
level $n_v=n$ has frequency $k_v=(NX_v+d_v,NY_v)$, where
$X_v,Y_v,d_v$ are integers. By \eqref{eq:heightval} and \eqref{eq:levelunits},
\[
 \lfloor n/2\rfloor\le v_2(Y_v)\le\lfloor n/2\rfloor+2,
       \qquad T_n\asymp\frac{2^{v_2(Y_v)}}{gr}.
\]
Thus the grade $v_2(Y_v)$ determines the duration of the transfer
up to bounded factors. The same rule for assigning a time weight
by height, with a cap on the grade, extends to the entire lattice
$\Z\times N\Z$.

\begin{center}
\begin{minipage}{\linewidth}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Notation & Meaning in a finite extension & Definition\\
\midrule
$\A^p,\ X$ & Absolute Fourier moment and $\ell^1_{k_y}H^1_x$
    & \S\S\ref{sec:intro}, \ref{sec:cauchy}\\
$\ell(k_y),P_l$ & Capped valuation of $k_y/N$ and projection to grade $l$
    & \S\ref{sec:cauchy}\\
$\Psi,\ I_a$ & Axial chart and actions $|z_a|^2$ & Prop.~\ref{prop:axial}\\
$\Omega_a,\chi_a$ & Gauged axial frequency $a^2+\chi_a$ and its shift
    & Prop.~\ref{prop:axial}\\
$F,\ \rho,\ Q$ & Old support, common frequency shift and period $2\pi Q$
    & \eqref{eq:oldmesh}\\
\addlinespace[3pt]
$R,\ P,\ N$ & Probe scale, packet scale and spacing of heights
    & \eqref{eq:largescales}\\
$k_v,\ j_v$ & Site frequency and index $\lfloor n_v/2\rfloor$
    & \eqref{eq:individualsite}\\
$m_s,\pi_e$ & Number of copies at position $s$ and weight of a row $e$
    & \eqref{eq:marginal}\\
$p_e,\ g_e$ & Signed momentum on the axis and kinetic difference of a row
    & \eqref{eq:rowmoments}\\
$A_n,T_n,K_n$ & Amplitude, duration and coefficient scale $(A_nT_n)^{-1}$
    & \eqref{eq:levelunits}\\
$W_l,\ G_n$ & Late and early weights on selected coordinates
    & \eqref{eq:tailweight}\\
$W'_l,\ h_l$ & Exterior time weight and its eventual exponential rate
    & \S\ref{sec:exterior}\\
\addlinespace[3pt]
$I^\circ$ & Actions on the old support and the probes
    & \S\ref{sec:packets}\\
$F_+,\ I^+$ & Addition of strong packet sites and reference actions
    & \S\S\ref{sec:symbol}, \ref{sec:calibration}\\
$I^*,\ I^{\rm a}$ & Terminal actions and trial actions for the rotations
    & \eqref{eq:allowed}, \eqref{eq:auxactions}\\
$\widehat d_v,\ d_v^*$ & Reference and final shifts of a high frequency
    & Prop.~\ref{prop:fit}\\
$L_e,\ G$ & Scale of a weak amplitude and a common upper bound for $L_e$
    & \eqref{eq:weakradius}, \eqref{eq:weakscale}\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

In particular $d_v$ in a frequency vector is a spatial offset,
whereas $\widehat d_v$ and $d_v^*$ are corrections to temporal
frequencies. The superscript in $I^*$ refers to the terminal
motion of one extension. The actions of the limiting motion after
infinitely many extensions will be denoted by $I^\infty$.

\section{From finite transfers to a single solution}\label{sec:history}

The main issue in iterating a transfer is its effect on the past.
Suppose two solutions $A$ and $A+v$ satisfy $v(t)\to0$ exponentially
as $t\to+\infty$. We want to replace $A$ by a solution $B$ which
starts close to $A$, performs a new transfer, and may eventually
be far from $A$ in high Sobolev norms. Can we change $v$ by a
small amount so that $B+v_{\rm new}$ is again a solution?
The answer we need is given in Proposition~\ref{prop:recovery}.
The argument uses the decay of $v$ twice, first to solve a nonlinear
problem near infinity and then to recover smooth dependence at
finite times. We give the estimates in the original variables,
so the choices of coordinates used to construct $A$ and $B$ may
be quite different.

\subsection{The Cauchy problem and the spaces for the differences}
\label{sec:cauchy}
We recall the elementary facts about \eqref{eq:fullnls} that we
will use. A mild solution satisfies
\begin{equation}\label{eq:duhamel}
 u(t)=e^{i(t-t_0)\Delta}u(t_0)
       +\int_{t_0}^t e^{i(t-r)\Delta}F(u(r))\,dr,\qquad
 F(u)=-i|u|^2u .
\end{equation}
For any $p\ge0$, the weighted convolution estimate gives
\begin{equation}\label{eq:tameh}
          \|F(u)\|_{H^p}\le C_p\|u\|_{\A}^2\|u\|_{H^p}.
\end{equation}
Indeed the bracket of the output frequency is at most the sum
of the three input brackets. One can assign all $p$ derivatives
to one input at a time and use $\ell^2*\ell^1*\ell^1\subset\ell^2$.
The corresponding estimate for a difference follows by expanding
the cubic difference. Since $H^2$ embeds in $\A$, \eqref{eq:duhamel}
is a contraction on a ball of $C([t_0-h,t_0+h],H^2)$ with radius
twice the initial norm and $h$ sufficiently small in terms of
that norm. The zero datum gives the zero solution.

For smooth solutions, taking the real parts of
$\int\bar u\,u_t$ and $\int(-\Delta\bar u+|u|^2\bar u)u_t$
proves conservation of mass and energy. They give a bound on
$H^1$. To propagate $H^2$, split the sum defining $\|u\|_\A$
at radius $K\ge2$. Cauchy--Schwarz and summation over dyadic
annuli give
\[
 \|u\|_\A\le C\sqrt{\log(2K)}\|u\|_{H^1}+CK^{-1}\|u\|_{H^2}.
\]
Taking $K=2+\lceil\|u\|_{H^2}\rceil$ in \eqref{eq:tameh},
we obtain an integral inequality for $v=\|u\|_{H^2}$ with
integrand $C(1+v)\log(2+v)$. The integral of the reciprocal of
this function diverges at infinity. The bound on $v$ thus stays
finite on compact time intervals in both directions. Higher
regularity follows from \eqref{eq:tameh} and Gronwall's inequality,
first on the local interval and then on every compact interval.
For instance, for each fixed $p>2$ the same contraction
gives a local $H^p$ solution, which agrees with the $H^2$
solution by uniqueness. The estimate with the two $\A$ factors
bounded by $H^2$ continues this solution across every compact
subinterval of $H^2$ existence. Thus smooth data give smooth
solutions throughout that interval, as used in the conservation
argument.
The difference estimates on a finite covering by local intervals
also prove continuous dependence in each $H^p$, $p\ge2$.
We use \emph{smooth convergence} to mean convergence in every
such norm, uniformly on compact time intervals for trajectories.
This is equivalent to convergence of all spatial derivatives
in the supremum norm, and for solutions the equation then gives
convergence of time derivatives as well.

For the iteration we use the weaker Banach space
\[
 X=\ell^1_{k_2}H^1_x,\qquad
 \|u\|_X=\sum_{k_2\in\Z}
   \left(\sum_{k_1\in\Z}(1+k_1^2)|u_{k_1,k_2}|^2\right)^{1/2}.
\]
The one-dimensional algebra estimate in $H^1_x$ followed by
convolution in $k_2$ proves the algebra estimate in $X$.
Cauchy--Schwarz in $k_1$ gives
$\A^1\subset X\subset\A$ continuously. The free group is
isometric in all three spaces, so local existence and uniqueness
in each follow directly from \eqref{eq:duhamel}. We shall use,
in particular, uniqueness in $X$ to identify an initially rough
solution with a smooth one constructed from a later time.
For a set $E$ of states we write
$\dist_X(w,E)=\inf_{z\in E}\|w-z\|_X$, and likewise in other norms.

Fix positive integers $N,L$ and restrict the heights to $N\Z$.
For $y\in N\Z$ let
\[
 \ell(y)=\min\{v_2(y/N),L\},\qquad v_2(0)=+\infty,
\]
where $v_2(j)$ is the largest $l$ such that $2^l$ divides the
nonzero integer $j$. We call $\ell(y)$ the grade of the height.
Let $P_l$ project onto all frequencies of grade $l$. No symmetry
between $y$ and $-y$ is required. For given rates
$\lambda_0\ge\cdots\ge\lambda_L>0$, a starting time $b$ and
a factor $c>0$, set
\begin{equation}\label{eq:weightedX}
 \|w\|_{c,b}=\sum_{l=0}^L\sup_{t\ge b}
         e^{c\lambda_l(t-b)}\|P_lw(t)\|_X .
\end{equation}
A subscript naming a different spatial space will indicate the
same time weights with that norm. We refer to $b$ as a cut, since
we will solve on $[b,\infty)$ and continue the solution backwards
on $[0,b]$.

The grade of a signed sum is at least the minimum of the input
grades. Its rate is therefore at most the largest input rate.
Expanding the inputs by grade and applying the algebra estimate
gives
\[
        \|w_1w_2\|_{c,b}\le C_L\|w_1\|_{c,b}\|w_2\|_{c,b}.
\]
There is a useful stronger estimate. If $B$ is supported at
heights in $2^L N\Z$, then multiplication by $B$ preserves
every grade, since addition of a multiple of $2^L$ leaves all
lower valuations unchanged. Hence
\begin{equation}\label{eq:finelatticeprod}
 \|Bw\|_{c,b}\le C \sup_{t\ge b}\|B(t)\|_X\,\|w\|_{c,b}.
\end{equation}
Both assertions allow complex conjugates. We will place each
later transfer on just such a finer lattice relative to every
earlier one. This is the reason for allowing the integer $N$
to be subject to a prescribed divisibility condition.

\subsection{A growth estimate under compactness}\label{sec:lowgrowth}
When differentiating the equation for a decaying difference we
will encounter derivatives of the background solution. Compactness
in $X$ gives us no bound on these derivatives. It does give a
subexponential bound by the following modified energy argument.
We include the stronger estimate with one absolute moment, which
will also give the upper bound along the orbit we construct.

\begin{proposition}\label{prop:compactupper}
Suppose a family of smooth solutions of \eqref{eq:fullnls} has
initial data uniformly bounded in each $H^m$. For $s>1$ the
following estimates hold uniformly in this family.
\begin{enumerate}
\item If the union of the positive orbits has compact closure
in $\A$, then
$\|u(t)\|_{H^s}\le C_{s,\varepsilon}e^{\varepsilon t}$
for every $\varepsilon>0$ and $t\ge0$.
\item If the orbits are uniformly bounded in $\A^1$, then
$\|u(t)\|_{H^s}\le C_s(1+t)^{s-1}$. If their union has
compact closure in $\A^1$, then
\begin{equation}\label{eq:compactupper}
            \|u(t)\|_{H^s}=o(t^{s-1})\qquad(t\to+\infty).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
The conserved quantities give a common bound $H_*$ in $H^1$.
By interpolation it suffices to consider $s\ge2$. The main
point is to remove the contribution of the two largest
frequencies from a quartic multiplier, even when the kinetic
difference is small.

Write $\HH=\HH_0+P$, where $\HH_0=\int|\nabla u|^2$ and
$P=\frac12\int|u|^4$. On each monomial in $P$ let
$R_i=\langle k_i\rangle$ be the four brackets in decreasing
order, with corresponding signs $\sigma_i$. First fix any
ordering of tied positions. For $E_s=\|u\|_{H^s}^2$ define
\[
 \Delta_s=\sum_{i=1}^4\sigma_iR_i^{2s},\qquad
 L_s=\frac{\sigma_1R_1^{2s}+\sigma_2R_2^{2s}}
          {\sigma_1R_1^2+\sigma_2R_2^2}.
\]
At a zero denominator the divided difference is $sR_1^{2s-2}$.
For opposite signs the mean value theorem bounds $|L_s|$ by
$sR_1^{2s-2}$, and for equal signs the same bound follows by
taking a weighted average. By construction,
\[
 \Delta_s-L_s\Delta_1=\sum_{i=3,4}\sigma_i
                 (R_i^{2s}-L_sR_i^2),\qquad
 |\Delta_s-L_s\Delta_1|\le C_s R_1^{2s-2}R_3^2 .
\]

In case of ties we now average $L_s$ over the possible orderings.
The estimate survives the average since $\Delta_s$, $\Delta_1$,
$R_1$ and $R_3$ are independent of that choice. The resulting
multiplier is invariant under simultaneous conjugation.
Let $F_s$ be the real quartic form obtained by multiplying
each coefficient of $P$ by this $L_s$. With the convention
\[
 \{F,G\}=i\sum_k\big(\partial_{\bar u_k}F\,\partial_{u_k}G
                       -\partial_{u_k}F\,\partial_{\bar u_k}G\big),
 \qquad \dot F=\{F,\HH\},
\]
the quartic terms in $\partial_t(E_s+F_s)$ are
$\{E_s,P\}+\{F_s,\HH_0\}$. Their multiplier on $P$ is
$i(\Delta_s-L_s\Delta_1)$, since charge zero gives
$\sum\sigma_i|k_i|^2=\Delta_1$. The remaining term is
$\{F_s,P\}$, of degree six.

Let $M_0$ bound the $\A$ norms. In any product of degree $d$
and momentum zero the two largest brackets satisfy
$R_1\le(d-1)R_2$. Fixing the other indices, we can sum these
two by Cauchy--Schwarz because momentum determines either
from the other. For the sextic term there is one contracted
index. It is the signed sum of three of the remaining
frequencies, so its bracket is at most $3R_1$, where $R_1$
now denotes the largest of the six external brackets.
Assigning $s-1$ derivatives to each of the largest two
frequencies thus gives
\begin{equation}\label{eq:sexticbound}
 |F_s|+|\{F_s,P\}|\le C_s(M_0^2+M_0^4)\|u\|_{H^{s-1}}^2 .
\end{equation}
All of these computations on smooth solutions are justified
by absolute convergence on compact time intervals.

It remains to use the factor $R_3^2$. For $K\ge2$ and
$\gamma=0$ or $1$ let
\[
 \epsilon_K=\sup_{u}\sup_{t\ge0}
    \sum_{\langle k\rangle\ge K}\langle k\rangle^\gamma
                                    |\widehat u(t,k)| ,
\]
where $u$ runs through the family. Use $R_3^2\le K^2$ on
$R_3<K$. On the remaining terms,
$R_3^2\le R_1^{2-\gamma}R_3^\gamma$. The third factor now
contributes $\epsilon_K$ and we distribute the remaining
power $2s-\gamma$ over the first two. This yields
\begin{equation}\label{eq:energyderivative}
 |\partial_t(E_s+F_s)|\le C_{s,M_0}
 \left((1+K^2)\|u\|_{H^{s-1}}^2+
                      \epsilon_K\|u\|_{H^{s-\gamma/2}}^2\right).
\end{equation}

Set $\beta=1/(2(s-1))$. Interpolation with $H^1$ bounds the
right hand side of \eqref{eq:sexticbound} by a constant times
$(1+E_s)^{1-2\beta}$. By adding a sufficiently large constant
to $E_s+F_s$ we obtain $G\ge1$ comparable to $1+E_s$.
In \eqref{eq:energyderivative} the two squared norms are then
bounded by $CG^{1-2\beta}$ and $CG^{1-\gamma\beta}$, respectively.
For $\gamma=0$ this gives
\[
     |\partial_t\log G|\le C\big(\epsilon_K+(1+K^2)G^{-2\beta}\big).
\]
Compactness in $\A$ implies $\epsilon_K\to0$ by approximation
with finite Fourier projections, uniformly on a compact set.
Choose $K$ so that $C\epsilon_K\le\varepsilon$ and then a
threshold for $G$ above which the second term is at most
$\varepsilon$. Integrating from zero or from the last crossing
of that threshold gives the first assertion.

For $\gamma=1$ we instead have
\[
 |\partial_t G^\beta|\le C\big(\epsilon_K+(1+K^2)G^{-\beta}\big).
\]
A fixed $K$ proves the polynomial bound since
$G^\beta\asymp (1+\|u\|_{H^s})^{1/(s-1)}$.
Under compactness in $\A^1$ the tails $\epsilon_K$ again
tend to zero. For each $\delta>0$ we can make the right hand
side smaller than $\delta$ wherever $G^\beta\ge B$, by choosing
$K$ first and $B$ second. Hence
$G^\beta(t)\le\max\{G^\beta(0),B\}+\delta t$.
This proves \eqref{eq:compactupper}.
\end{proof}

\subsection{An inverse on a half-line}\label{sec:tube}
For a solution $B$ put
\[
 \mathcal L_B=i\Delta+DF(B),\qquad
              DF(B)w=-i\big(2|B|^2w+B^2\bar w\big).
\]
This is a real linear operator. If $B$ is axial, the last term
couples opposite heights, so the natural blocks of the operator
are the pairs of heights $\pm y$, $y>0$, and the single height
zero. We specify precisely the hypothesis that will be proved
at the end of a transfer.

\paragraph{Linear hypothesis.}\label{par:linear}
Let $\mathscr T$ be a compact invariant family of smooth axial
states, uniformly bounded in every smooth norm. Write $A$ for a
trajectory in this family. On each absolute height $y\in N\Z$,
$y\ge0$, and for each $b\in\R$, consider
\begin{equation}\label{eq:cut}
 (\partial_t-\mathcal L_A)w=f\quad(t\ge b),\qquad
                               \Pi_b w(b)=e .
\end{equation}
An observation $\Pi_b$ is a finite list of real linear functionals
on the block, represented by real parts of $L^2_x$
inner products with uniformly
smooth vectors. The list, which may depend on $A$ and $b$, is empty
off a fixed finite set of blocks. We assume a uniform bound on
the total number of functionals and use the Euclidean norm on
their values. On a pair of heights the spatial norm is the direct
sum of the two $L^2_x$ norms. We require existence and uniqueness
in the space of continuous functions with finite left hand side
below, with the estimate
\begin{equation}\label{eq:linhyp}
 \sup_{t\ge b}e^{\lambda_l(t-b)}\|w(t)\|_2
 \le C\left(|e|+\sup_{t\ge b}e^{\lambda_l(t-b)}\|f(t)\|_2\right),
 \qquad l=\ell(y).
\end{equation}
We require the same for the equation on the whole line, with
both suprema taken over $\R$ and no observation. Equations are
understood in the mild sense, for continuous data with finite
right hand side. The constant is uniform in $A,b,y$, with
$\mathscr T,N,L$ and the rates fixed. Later we also use $\Pi_b$
for the combined list of all the block observations.

Two changes are needed for the iteration. We must sum over the
heights with the supremum in time \emph{outside} this sum, and
we must replace $A$ by a solution close to the family, possibly
with a different nearby member at each time. The next lemma gives
both changes as well as some freedom in the decay rates.

\begin{lemma}[Stability of the inverse]\label{lem:tube}
Under the linear hypothesis there are $\nu\in(0,1/4)$ and
$\epsilon>0$ with the following property. Suppose $B$ is a
smooth solution on the finer lattice $\Z\times 2^L N\Z$ and
\[
          \sup_{t\ge b}\dist_X(B(t),\mathscr T)<\epsilon .
\]
Use at $b$ the observation of any trajectory $A$ in
$\mathscr T$ with
$\|A(b)-B(b)\|_X<\epsilon$. Then \eqref{eq:cut} with $B$ in
place of $A$ has a unique solution on $\Z\times N\Z$ in
the corresponding weighted space of continuous paths, and
\begin{equation}\label{eq:cutestimate}
 \|w\|_{c,b}\le C\big(\|f\|_{c,b}+|e|\big),
                  \qquad 1-4\nu\le c\le 1+4\nu .
\end{equation}
The same statement holds with $\A^1$ in place of $X$ in both
the hypothesis on $B$ and the conclusion.
\end{lemma}

\begin{proof}
We start on the axial family. Conjugating a block equation by
$e^{\lambda_l(t-b)}$ adds the bounded term $\lambda_l$ to the
generator. Changing the rate by $(c-1)\lambda_l$ now amounts to
a small bounded perturbation in the unweighted supremum norm.
A Neumann series gives the inverse for $|c-1|\le4\nu$, with a
common $\nu>0$ because the original bound is uniform and
$\lambda_l\le\lambda_0$. This works on both time domains.

\paragraph{Horizontal derivatives.}
To pass to $H^1_x$ conjugate further by $T=1+\partial_x/Z$,
with $Z$ fixed and large. This operator commutes with complex
conjugation and the free evolution. The change of the potential is
\[
 [T,DF(A)]T^{-1}=Z^{-1}[\partial_x,DF(A)]T^{-1}.
\]
Only coefficients of the potential are differentiated. Since
$\|T^{-1}\|_{2\to2}\le1$, the change has norm $O(Z^{-1})$
on $L^2_x$. At the cut the observation becomes $\Pi_bT^{-1}$,
which differs from $\Pi_b$ by $O(Z^{-1})$ as well. Indeed one
can put $(T^{-1}-1)^*$ on each smooth representing vector and
use its $H^1_x$ bound. The same perturbation argument applies
to the equation and the observation together. Since
$\|Tw\|_2^2=\|w\|_2^2+Z^{-2}\|\partial_x w\|_2^2$, this proves
the block estimate in $H^1_x$. The conjugation is justified
first on the distributional equation. Integration of each
Fourier coefficient then gives the mild equation.

\paragraph{Localization in time.}
Let $w_c,f_c$ denote the unknown and source multiplied by the
time weight with rate $c\lambda_l$. For a source supported in
$[t_0,t_0+1]$ and zero observation we claim
\begin{equation}\label{eq:timekernel}
 \|w_c(t)\|_{H^1_x}\le C e^{-\epsilon_0|t-t_0|}
                      \int_{t_0}^{t_0+1}\|f_c(r)\|_{H^1_x}\,dr
\end{equation}
for some uniform $\epsilon_0>0$. In the half-line case we take
$t_0\ge b$. Solve the initial value equation for the weighted
unknown on $[t_0,t_0+2]$ from zero at $t_0$. Duhamel's formula
and the uniform bound on the potential give a supremum bound by
a constant times the integral in \eqref{eq:timekernel}, since
even the height part of the free evolution is isometric. Extend
by zero to the left and multiply by a smooth cutoff equal to one
up to $t_0+1$ and zero from $t_0+2$ on. The error consists of
the derivative of the cutoff times this local solution. It is
supported on the second unit interval and satisfies the same
supremum estimate. The observation of the local solution is
zero, including when $t_0=b$.

To correct the error, apply the block inverse with zero observation.
For its output $v$ consider the multiplier
$D_R(t)=\exp(\epsilon_0\min\{|t-t_0|,R\})$. The equation for
$D_Rv$ has the additional term $(D_R'/D_R)D_Rv$. The original
estimate bounds the contribution of this term by
$C\epsilon_0\|D_Rv\|_\infty$ in the weighted unknown. Here
one can first use smooth approximations to the capped distance
with derivative bounded by one. The multiplier is bounded by
$e^{2\epsilon_0}$ on the support of the error. Taking
$C\epsilon_0<1/2$ and letting $R$ increase proves
\eqref{eq:timekernel}. The same proof with $t_0=b$ bounds a
solution with zero source and prescribed observation by
$Ce^{-\epsilon_0(t-b)}|e|$.

Now decompose the source in time by a continuous partition of
unity on intervals of length one and bounded overlap. For a
single interval, sum \eqref{eq:timekernel} over the heights of
one grade, interchanging the integral and the nonnegative sum.
The result involves $\|P_l f(r)\|_X$ inside the integral. The
exponential factors sum to a uniform constant over the intervals.
The finitely many nonzero observations can be added separately.
This gives \eqref{eq:cutestimate} for $A$ and also the whole-line
estimate. The series of solutions converges on compact intervals
by the same argument, using the uniform smallness of the height
tails of a continuous $X$-valued source on each compact interval.
Uniqueness holds block by block.

\paragraph{Absolute summation with a moment.}
For the $\A^1$ estimate we return to the $L^2_x$ inverse. Fix
an input horizontal frequency $n_0$ and use, on both signs of the
height, the multiplier
\[
              T(n)=\big(1+\big||n|-|n_0|\big|/Z\big)^2 .
\]
Temporarily replace it by $\min(T,R)$ with $R\ge1$. A potential
coefficient at spatial frequency $p$ sends $m$ to $n=m+p$ or
$n=-m+p$. Thus $\big||n|-|m|\big|\le |p|$ and for either the
full or the capped multiplier,
\[
              |T(n)/T(m)-1|\le 2|p|/Z+|p|^2/Z^2 .
\]
By convolution the change in the potential has norm $O(Z^{-1})$
on $L^2_x$, uniformly in $n_0$ and the cap. The transformed
observation, with datum $T(0)e$, is $T(0)\Pi_bT^{-1}$. Its
difference from $\Pi_b$ is $O(Z^{-1})$ by the preceding ratio
bound with output zero and the smoothness of the representing
vectors. For large fixed $Z$ the preceding localized estimate
therefore holds for the transformed equation in $L^2_x$.
The initial value estimate used in that proof only needs a
uniform operator bound on the potential. For the unique
untransformed solution we can pass to the uncapped multiplier
by monotone convergence.

For a source at $n_0$ the input multiplier is one. To convert
the output estimate observe that
\[
 \sum_n(1+|(n,y)|)|v_n|
    \le C_Z(1+|(n_0,y)|)\|Tv\|_{\ell^2}.
\]
In fact the ratio of the two first-moment weights is at most
$1+\big||n|-|n_0|\big|$. After division by $T(n)$ this bound
has uniformly summable square. For a nonzero observation use
$n_0=0$ on the finitely many observed blocks. Summing the
localized integral estimates first over the input frequencies
and then over the time intervals proves \eqref{eq:cutestimate}
in $\A^1$ along $A$.

\paragraph{Following a family of solutions.}
It remains to pass from the axial family to $B$. We work in
either spatial norm and remove the weights of all grades at
once. By \eqref{eq:finelatticeprod} the potential of $B$
preserves the grades, so this conjugation adds the same bounded
operator $\sum_l c\lambda_l P_l$ at $B$ and at every $A$.
Cover the half-line by intervals of radius $T$ centered at
$t_j=b+jT$, $j\ge0$. Choose smooth functions $\psi_j$ supported
in these intervals, with $\sum\psi_j^2=1$, overlap at most three,
$|\psi_j'|\le C/T$ and $\psi_0(b)=1$. Such a partition is obtained
by normalizing translates of a bump positive on the middle
three quarters of an interval by the square root of their sum
of squares.

Choose $A_j(t_j)$ on the axial family within $\epsilon$ of
$B(t_j)$, taking the specified member for $j=0$. On the whole
interval the distance of the two trajectories is at most
$C\epsilon e^{CT}$ by \eqref{eq:duhamel} in both time directions.
In the weighted variables solve at $A_j$ with source $\psi_j f_c$,
using the half-line problem with observation $e$ for $j=0$ and
the whole-line problem otherwise. For $j\ge1$ the source
is extended by zero before $b$, since $\psi_j(b)=0$.
Denote the answers by $v_j$.
The function $\sum_j\psi_j v_j$ has the required observation.
Its equation error at $B$ is
\[
       \sum_j\{\psi_j'v_j+\psi_j(\mathcal L_{A_j}
                                         -\mathcal L_B)v_j\}.
\]
Its norm is at most $C'(T^{-1}+\epsilon e^{CT})$ times the data
norm. The constant includes the fixed number of grades and the
overlap. Choose $T$ large, then $\epsilon$ small. Inverting
identity plus this error on the data space by a series gives a
right inverse.

For uniqueness, apply the same local inverses to $\psi_j w_c$
for a homogeneous solution with zero observation. The sources
now consist of $\psi_j'w_c$ and
$\psi_j(\mathcal L_B-\mathcal L_{A_j})w_c$. By
$\sum\psi_j^2=1$ the uniform bound on the localized solutions
bounds the global norm up to a fixed constant. Thus the solution
norm is at most a constant times
$(T^{-1}+\epsilon e^{CT})$ times itself. The preceding choices
can make this constant factor less than one. This completes
both estimates. On the common domain the two solutions agree
by uniqueness in $X$ and the embedding $\A^1\subset X$.
\end{proof}

\subsection{Recovering an earlier part of the solution}\label{sec:recovery}
We now apply the inverse to a nonlinear problem. The functions
$B_j$ below will be successive candidates for a new transfer.
They may differ substantially from $B_0$ as $t\to+\infty$.
The key to continuity is that in comparing the two equations
every difference of backgrounds is multiplied by a decaying
factor.

\begin{proposition}[Recovery of a single difference]\label{prop:recovery}
Let $B_j$, $j\ge0$, be smooth solutions on
$\Z\times 2^L N\Z$, with $B_j(0)\to B_0(0)$ smoothly and
with relatively compact union of their forward orbits in $X$.
Suppose that for each sufficiently large $b$ the inverses
in Lemma~\ref{lem:tube} are available in $X$ along $B_0$
and all $B_j$ with $j\ge j(b)$, with a common observation
at $b$. Assume uniform inverse bounds, rate interval and
smooth bounds on the observation vectors.

Let $B_0+v_0$ be a mild solution on $\Z\times N\Z$, continuous
in $X$ on $[0,\infty)$, such that $\|v_0\|_{1,b}\to0$ as
$b\to\infty$. There are smooth solutions $B_j+v_j$ on
$\Z\times N\Z$ such that
\[
         (B_j+v_j)(0)\longrightarrow(B_0+v_0)(0)
                                           \quad\text{smoothly}.
\]
On some fixed late half-line, for every $p\ge0$,
\begin{equation}\label{eq:recoverconvergence}
 \sup_{j\ge0}\|v_j\|_{1+\nu,b;H^p}<\infty,\qquad
           \|v_j-v_0\|_{1,b;H^p}\longrightarrow0 ,
\end{equation}
where $\nu$ is as in Lemma~\ref{lem:tube}.
\end{proposition}

\begin{proof}
The equation for a difference from $B$ is
\begin{equation}\label{eq:difference}
 (\partial_t-\mathcal L_B)v
       =G(B,v):=F(B+v)-F(B)-DF(B)v
       =-i\big(2B|v|^2+\bar Bv^2+|v|^2v\big).
\end{equation}
By the algebra estimates, including \eqref{eq:finelatticeprod},
the right hand side is Lipschitz in $v$ with constant
$C\epsilon$ on the ball $\|v\|_{c,b}\le\epsilon\le1$.
Here $C$ depends on the common $X$ bound of the backgrounds
and on the fixed lattice parameters. Choose $\epsilon$ so that
this constant times the inverse bound is less than $1/2$.
At a sufficiently late cut the given difference has
$\|v_0\|_{1,b}<\epsilon$, and $e=\Pi_b v_0(b)$ is small enough
that the linear solution with this observation and zero source
has norm at most $\epsilon/2$. We keep this $b$ fixed. A finite
prefix $0<j<j(b)$ can be assigned $v_j=0$. All comparisons
below involving the common observation are for $j=0$ and
$j\ge j(b)$. The discarded terms do not affect either assertion
in \eqref{eq:recoverconvergence}.

The inverse applied to \eqref{eq:difference} with observation $e$
is a contraction at $c=1$ and $c=1+3\nu$. The second solution
belongs to the first ball and hence agrees with the first one.
At $j=0$ this uniqueness identifies the solution with the
given $v_0$. Consequently
\[
              \|v_j\|_{1+3\nu,b}\le C|e|.
\]
Moreover $\mathcal L_{B_j+v_j}-\mathcal L_{B_j}$ is a
multiplication operator with at least one factor $v_j$ or
$\bar v_j$ in each coefficient. Its norm is $O(\epsilon)$
at all weights $1\le c\le1+3\nu$ by the grade inequality.
The inverse with the new linearization therefore exists
with a uniform bound, decreasing $\epsilon$ at the outset
if necessary.

\paragraph{Regularity from an excess of decay.}
The embedding $X\subset\A$ gives compactness of the backgrounds
in $\A$. Proposition~\ref{prop:compactupper} implies, for every
spatial multi-index $\alpha$ and $\varepsilon>0$,
\begin{equation}\label{eq:subexpB}
         \sup_j\|\partial^\alpha B_j(t)\|_X
                         \le C_{\alpha,\varepsilon}e^{\varepsilon t}.
\end{equation}
Here $H^{|\alpha|+2}$ suffices on the right before applying that
proposition, by Cauchy--Schwarz in the height. Thus a derivative
of the background can be absorbed by any positive decrease in
the rate of a decaying factor. More precisely, expand the
factors coming from $v_j$ in a product into grades
$l_1,\ldots,l_r$, $r\ge1$. The factors from $B_j$ remain in
grade $L$. For an output of grade $l$ and $c'>c$ we have
\begin{equation}\label{eq:excess}
 e^{c\lambda_l(t-b)}\prod_{a=1}^r e^{-c'\lambda_{l_a}(t-b)}
               \le e^{-(c'-c)\lambda_L(t-b)} .
\end{equation}
This follows from $l\ge\min_a l_a$ and holds also for
translations, derivatives and complex conjugates. At fixed
$b$ a product of any fixed number of factors in
\eqref{eq:subexpB} can thus be included by choosing their
total exponent smaller than $(c'-c)\lambda_L$.

We prove the derivative estimates at
$c_k=1+2\nu+\nu 2^{-k}$ for derivatives of order $k$.
The estimate at $k=0$ was just proved. Let $\mathrm{tr}_h$
denote translation by $h$ in one spatial direction and
$D_h=(\mathrm{tr}_h-1)/h$. The first derivative deserves
some care because the regularity of $v_0$ is part of the
conclusion. For $0\le\xi\le1$ write
\[
 B_{j,\xi}=(1-\xi)B_j+\xi\,\mathrm{tr}_h B_j,\qquad
 v_{j,\xi}=(1-\xi)v_j+\xi\,\mathrm{tr}_h v_j .
\]
The equation for $D_h v_j$ has linear potential
$\int_0^1DF(B_{j,\xi}+v_{j,\xi})\,d\xi$ and source
\[
  \int_0^1\big(DF(B_{j,\xi}+v_{j,\xi})-DF(B_{j,\xi})\big)
                                     D_h B_j\,d\xi .
\]
This follows by applying the fundamental theorem of calculus
to $F(B_j+v_j)-F(B_j)$ along the two line segments. In the
potential the change due to $v_{j,\xi}$ is $O(\epsilon)$.
The remaining change from $DF(B_j)$ tends to zero with $h$
uniformly in $j,t$, since spatial translations are strongly
continuous and the backgrounds have compact closure in $X$.
It preserves all grades. Thus the perturbed inverse applies.

In the source there is at least one translated or untranslated
factor from $v_j$. We use \eqref{eq:excess} with $c'=c_0$ and
$c=c_1$, and bound $D_hB_j$ by the corresponding first derivative
in \eqref{eq:subexpB}. The observation of $D_hv_j(b)$ is uniformly
bounded by putting the difference quotient on the smooth
representing vectors. For each fixed $h\ne0$ the quotient
already belongs to the weighted space by translation invariance.
The inverse estimate now bounds it independently of small $h$.

For the inductive step $k\ge2$, the equation differentiated
$k-1$ times has leading operator $\partial_t-\mathcal L_{B_j+v_j}$
acting on the differentiated difference. In the other terms
every derivative of $v_j$ has order at most $k-2$. This includes
the term
\[
     \big(DF(B_j+v_j)-DF(B_j)\big)\partial^\alpha B_j,
                           \qquad |\alpha|=k-1 .
\]
Write $w=\partial^\alpha v_j$, $Y=B_j+v_j$, and denote by
$R_\alpha$ the entire right hand side of
$(\partial_t-\mathcal L_Y)w=R_\alpha$. The product rule
$D_h(fg)=(\mathrm{tr}_h f)D_hg+(D_hf)g$ gives
\[
 (\partial_t-\mathcal L_{\mathrm{tr}_hY})D_h w
     =\frac{DF(\mathrm{tr}_hY)-DF(Y)}{h}\,w+D_hR_\alpha .
\]
The left hand side admits the same perturbation argument as
at order one, with the observation unchanged. In the first
term on the right the quotient costs at most one derivative
of $Y$ and multiplies the already controlled $w$. In
$D_hR_\alpha$ each derivative of $v_j$ has order at most $k-1$
after estimating the quotient by a derivative. Every such
product still contains a factor from $v_j$, so
\eqref{eq:subexpB} and \eqref{eq:excess} with $c'=c_{k-1}$
bound the source at $c_k$. The observation is treated as for
the first derivative. This gives the uniform quotient estimate
at order $k$.

At each order the bound passes to the distributional derivative
by Fatou's lemma on Fourier coefficients. The resulting
$X$-valued function is strongly measurable by Fourier truncation.
Its equation holds distributionally and the trace of each mode
is fixed by the previous derivative. Integration in each mode
gives the mild equation with a locally integrable $X$-valued
source, hence continuity into $X$. This justifies the induction.
In particular all spatial derivatives have bounds at $1+2\nu$.
Time derivatives can also be recovered from the equation with
any strictly smaller rate factor, using \eqref{eq:excess}.

\paragraph{Dependence on the value of the background at a cut.}
There is a direct quantitative comparison, even when
the backgrounds later acquire unrelated phases. With
the cut fixed, put
\[
 \delta_j=\|B_j(b)-B_0(b)\|_X,\qquad w_j=v_j-v_0.
\]
Then for some $\beta>0$ depending on this completed
step one has
\begin{equation}\label{eq:holdercut}
 \|w_j\|_{1+\nu,b}\le C\delta_j^\beta .
\end{equation}
Indeed the equation with linear part $\mathcal L_{B_j}$ for $w_j$ has zero
observation and right side
\[
\begin{aligned}
 &G(B_j,v_j)-G(B_j,v_0)\\
 &\quad + F(B_j+v_0)-F(B_j)-F(B_0+v_0)+F(B_0).
\end{aligned}
\]
The Lipschitz estimate on $G$ absorbs the first line.
After expansion each term in the second line has a factor
$v_0$ and a
factor $B_j-B_0$, allowing conjugation. The latter
lies in grade $L$. The algebra estimate with
the stronger $1+3\nu$ weight on $v_0$ therefore leaves
a bound by a constant times
\[
 \sup_{t\ge b}e^{-2\nu\lambda_L(t-b)}
                \min\{2M_1,e^{C_1(t-b)}\delta_j\},
\]
where $M_1$ is the common $X$ bound on the backgrounds.
For the second entry of the minimum use the Duhamel
equation and Gronwall in $X$. Taking any $0<\beta<1$
with $\beta C_1<2\nu\lambda_L$ proves \eqref{eq:holdercut}
by the weighted geometric mean. In particular the
perturbation of the velocities need only give convergence
at the fixed cut, which follows from smooth convergence
at the entrance.

For each $p\ge0$ we have uniform $H^{2p}$ bounds on each
grade at $1+2\nu$, while \eqref{eq:holdercut} gives convergence
in $L^2$ at $1+\nu$. Interpolation gives the convergence in
\eqref{eq:recoverconvergence} on the entire half-line.
In particular $v_j(b)\to v_0(b)$ smoothly. By
Section~\ref{sec:cauchy} the solutions can now be continued
backwards across $[0,b]$, with smooth convergence. At $j=0$
the smooth continuation agrees with the given mild solution
by uniqueness in $X$.
\end{proof}

\subsection{The extension principle}\label{sec:iter}
We can now state the properties of a finite transfer that suffice
for the infinite construction. An axial list $z=(z_a)_{a\in\Z}$
will mean the nonlinear Fourier coordinates of the initial state,
as constructed in Proposition~\ref{prop:axial}. In these coordinates
each mode rotates with a constant angular velocity determined by
the actions $|z_a|^2$. A \emph{finite axial solution} has a list
of finite support. Its physical Fourier series need not be finite.
For such a solution $A$ let $\mathscr T_A$ denote the image under
the coordinate map of all lists of radii $|z_a|$, with phases
chosen independently. We use $H^p$ and $\A^p$ also for the
corresponding norms of lists, using the list itself as the
Fourier coefficients.

\paragraph{Extension hypothesis.}\label{par:extension}
Consider a nonempty family of finite axial solutions containing
the full phase torus of each of its members. The lists belong
to a common sufficiently small $\A$ ball for the chart and its
inverse, with uniformly bounded $\A^1$ norm. Given $A$ in the
family, $1<s\le2$ and an integer $M_{\rm div}\ge1$, suppose there
exist smooth solutions $U_j$ on $\Z\times N_j\Z$ with
$M_{\rm div}\mid N_j$ and terminal axial solutions $A'_j$ in the
family such that the following hold.
\begin{enumerate}
\item $U_j(0)\to A(0)$ smoothly and
$\sup_{t\ge0}\dist_X(U_j(t),\mathscr T_A)\to0$.
\item For the lists $z$ of $A$ and $z'_j$ of $A'_j$,
$\|\,|z'_j|-|z|\,\|_{\A^1}\to0$.
\item For each $j$ the linear hypothesis of
Section~\ref{sec:tube} holds on $\mathscr T_{A'_j}$ for
the lattice with step $N_j$ and some cap and rates. With
these choices $\|U_j-A'_j\|_{1,b}\to0$ as $b\to\infty$,
and the difference tends to zero in every smooth norm.
\item There are numbers $K_j\to\infty$ such that
$\|U_j(t)\|_{H^s}>K_j$ at arbitrarily late times for each $j$.
\end{enumerate}
In item 3 the limit in time is taken with $j$ fixed. The rates
and the inverse bounds can depend on the entire extension.
Item 1 requires uniform smallness on the whole half-line
as $j\to\infty$.

We describe explicitly the finite set of solutions retained
during the iteration. A \emph{history of length $p$} consists
of smooth solutions $U_1,\ldots,U_{p+1}$ with $U_{p+1}=A_p$
axial, together with the terminal tori $\mathscr T_i$ chosen at
steps $1\le i\le p$ and their lattice steps $N_i$, caps $L_i$
and rates $\lambda^{(i)}$. Each $\mathscr T_i$ is a full
phase torus of a member of the family and satisfies the
linear hypothesis with these parameters, and we fix an admissible
radius $\epsilon_i$ from Lemma~\ref{lem:tube} when the torus
is chosen. We require
\begin{enumerate}
\item $U_i$ has heights in $N_i\Z$ for $i\le p$, and
$2^{L_i}N_i\mid N_{i+1}$ for $i<p$. Each difference
$v_i=U_i-U_{i+1}$ tends to zero smoothly, with
$\|v_i\|_{1,b}^{(i)}\to0$ as $b\to\infty$, the superscript
referring to the parameters of step $i$.
\item $A_p$ lies on $\mathscr T_p$, belongs to the family, and
\begin{equation}\label{eq:tubemargin}
 \max_{A\in\mathscr T_p}\dist_X(A,\mathscr T_i)<\epsilon_i/4
                                     \qquad(1\le i\le p).
\end{equation}
\end{enumerate}
For $p=0$ we keep only the starting axial solution $A_0$.
In the limit it is always the \emph{first} solution in the
history that will determine the smooth datum.

The following consequence of Proposition~\ref{prop:recovery}
is useful whenever we impose extra finite conditions during the
construction. Its proof explains why the radii of the previously
chosen neighborhoods can remain fixed.

\begin{lemma}[Extension of a finite history]\label{lem:append}
Assume the extension hypothesis. Extend $A_p$ by a sequence
$B_{p+1,j}$ as in that hypothesis, with $M_{\rm div}=2^{L_p}N_p$
if $p>0$. Write $A_{p+1,j}$ for the new terminal axial solution.
For all large $j$ there are histories
\[
       B_{1,j},\ldots,B_{p+1,j}, A_{p+1,j}
\]
of length $p+1$, with the previous $p$ tori and their parameters
unchanged. For $1\le i\le p+1$, $B_{i,j}(0)\to U_i(0)$ smoothly.
For $1\le i\le p$ the differences $v_{i,j}=B_{i,j}-B_{i+1,j}$
converge to $v_i$ uniformly on $[0,\infty)$ in each $H^m$.
They decay exponentially in these norms, uniformly along the
tail of the sequence, at rates which may depend on the history.
\end{lemma}

\begin{proof}
At $p=0$ these are the properties of the extension itself.
For $p>0$ we have $\mathscr T_p=\mathscr T_{A_p}$,
since the radii of the coordinates are determined by any
one point of the torus. Each trajectory $B_{p+1,j}$ has relatively
compact range in $X$ since it approaches a compact torus.
Their union with the range of $A_p$ is still relatively
compact. Indeed, given an accuracy, all sufficiently late
members of the sequence lie in a neighborhood of that accuracy
of the same compact set $\mathscr T_p$, by item 1. The remaining
finitely many ranges are totally bounded separately.

The new terminal tori approach $\mathscr T_p$ in the one-sided
distance in \eqref{eq:tubemargin}, an observation that also holds
at $p=0$ with $\mathscr T_0=\mathscr T_{A_0}$. To see this, choose the
same phases at matching labels, with arbitrary choices at zero
radii. The coefficient bound of Proposition~\ref{prop:axial}
with one moment gives
\[
    \|\Psi(z')-\Psi(z)\|_{\A^1}\le C\|z'-z\|_{\A^1}
\]
for the two lists so obtained. Here $\Psi$ is the axial
coordinate map. In a difference of monomials one factor carries
the difference, and one, possibly different, factor carries the
moment by momentum conservation. The bounded first moments and
the small absolute norms of the lists give the estimate after
summation. Item 2 now proves the assertion. The strict margins
in \eqref{eq:tubemargin} persist at all the old steps for large
$j$, and the new one is automatic.

We restore the differences in decreasing order of $i$.
Suppose $v_{a,j}$ has already been obtained for $i<a\le p$.
The two backgrounds for the next application of
Proposition~\ref{prop:recovery} are
\begin{equation}\label{eq:restoreformula}
 B_{i+1,j}=B_{p+1,j}+\sum_{a=i+1}^{p}v_{a,j},\qquad
 U_{i+1}=A_p+\sum_{a=i+1}^{p}v_a .
\end{equation}
They are solutions on the finer lattice of step $i$. By induction
they converge to one another smoothly on compact time intervals.
The range of each sequence of restored differences has relatively
compact union in $X$ by its uniform decay and convergence.
Consequently the backgrounds in \eqref{eq:restoreformula} have
relatively compact union as well.

For large times the sums on the right are uniformly small.
The first terms are close to $\mathscr T_i$ by item 1 and
\eqref{eq:tubemargin}. We can therefore take the two backgrounds
within $\epsilon_i/2$ of $\mathscr T_i$ on a common late half-line,
for all large $j$. At any fixed cut there, choose $A$ in
$\mathscr T_i$ within $\epsilon_i/2$ of $U_{i+1}$ at that time.
By compact-time convergence it is within $\epsilon_i$ of
$B_{i+1,j}$ at the cut for all sufficiently large $j$.
Lemma~\ref{lem:tube} gives the common observation, with inverse
bounds independent of the cut. Proposition~\ref{prop:recovery}
applied to $U_i=U_{i+1}+v_i$ now gives the solution
$B_{i,j}=B_{i+1,j}+v_{i,j}$. Estimate
\eqref{eq:recoverconvergence} and convergence up to the fixed cut
give precisely the assertions for this difference. The rate
factor $1+\nu$ also implies $\|v_{i,j}\|^{(i)}_{1,b}\to0$
as $b\to\infty$ for every fixed $j$.

This proves the induction. The new difference
$B_{p+1,j}-A_{p+1,j}$ has the required decay by item 3.
Only finitely many initial portions of the sequence have been
removed, so all assertions hold along a common tail.
\end{proof}

For a first application it suffices to retain one observation
time at each step. We give the argument because the same choice
of initial data, with a few extra requirements at each finite
step, will be used for the stronger statements.

\begin{corollary}\label{cor:diag}
Under the extension hypothesis there is one smooth datum for
\eqref{eq:fullnls} with unbounded forward Sobolev norms for
every $s>1$.
\end{corollary}

\begin{proof}
At step $q\ge1$ set $s_q=1+1/q$ and apply
Lemma~\ref{lem:append}. Denote the first solution of the chosen
history by $V_q$, with $V_0=A_0$. By taking the sequence index
large we may require
\[
 \|V_q(0)-V_{q-1}(0)\|_{H^{q+2}}<2^{-q},\qquad K_j>3q .
\]
At the same time require a change of less than $2^{-q}$ in
each previously observed norm at its fixed time. These finitely
many inequalities follow by smooth convergence. The new extension
attains norm greater than $3q$ in $H^{s_q}$ at arbitrarily late
times, and the finitely many restored differences tend to zero
in that norm. Hence there exists $t_q>\max\{q,t_{q-1}+1\}$,
with $t_0=0$, for which $\|V_q(t_q)\|_{H^{s_q}}>2q$.

The data converge in every $H^m$. By Section~\ref{sec:cauchy}
their limit generates a smooth global solution $u$, and
$\|u(t_q)\|_{H^{s_q}}\ge 2q-\sum_{p>q}2^{-p}\ge q$.
For any fixed $s>1$, eventually $s_q\le s$. Monotonicity of
the inhomogeneous Sobolev norms then gives the conclusion with
the very same sequence of times.
\end{proof}

\subsection{Lower bounds on entire half-lines}
\label{sec:permanent}
The observation times in Corollary~\ref{cor:diag} may be far
apart. For divergence as $t\to+\infty$ we need to retain a
lower bound throughout the intervening times. A change of angular
velocity can destroy a bound involving the relative phases of
two modes. This is why we impose the lower bound on every point
of a terminal torus.

\begin{proposition}[Persistence of the lower bounds]\label{prop:permanent}
Assume the extension hypothesis of Section~\ref{sec:iter}.
Suppose that for each input, each $1<s\le2$ and each
prescribed divisor the extensions can be chosen so that
\[
            \min_{B\in\mathscr T_{A'_j}}\|B\|_{H^s}
                            \longrightarrow\infty .
\]
Then one can choose a single smooth datum for which
\eqref{eq:diverge} holds.
\end{proposition}

\begin{proof}
Let $V$ be the first trajectory of a restored history and
$\mathscr T$ its last axial torus. A sequence of one-step
extensions as in Lemma~\ref{lem:append}
gives first trajectories $V_j$ and terminal tori $\mathscr T_j$.
For any fixed finite Fourier projection $P$, exponent $s$,
and finite $b$ put
\[
 d(V,\mathscr T)=
 \min\left\{\inf_{t\ge b}\|PV(t)\|_{H^s},\
                    \min_{A\in\mathscr T}\|PA\|_{H^s}\right\}.
\]
Then
\begin{equation}\label{eq:keepobs}
 \liminf_{j\to\infty}d(V_j,\mathscr T_j)\ge d(V,\mathscr T).
\end{equation}
To prove this, note that $z\mapsto\|Pz\|_{H^s}$ is
Lipschitz in $X$ with a constant depending on $P,s$. The
minimum on $\mathscr T_j$ is bounded from below by the minimum
on $\mathscr T$ minus $o(1)$, by the one-sided distance
estimate in Lemma~\ref{lem:append}. For the infimum in time,
pass to a subsequence realizing its lower limit and choose
times $t_j\ge b$ within $1/j$ of the infimum in value. Along
a further subsequence either $t_j$ stays bounded or
$t_j\to\infty$. In the former case we use compact-time
convergence to $V$. In the latter, \eqref{eq:restoreformula}
and item 1 of the extension hypothesis give
\[
 \dist_X(V_j(t_j),\mathscr T)
 \le \sup_{t\ge0}\dist_X(B_{p+1,j}(t),\mathscr T)
                 +\sum_{a=1}^p\|v_{a,j}(t_j)\|_X=o(1).
\]
The sum tends to zero by uniform decay. Thus the two parts of
the minimum in the definition of $d$ account for all possible
limits. This proves \eqref{eq:keepobs}.

At step $q$ use $s_q=1+1/q$ and choose the extension
so that the full new terminal torus has norm $>4q$ in
$H^{s_q}$. Use \eqref{eq:keepobs} to lose at most $2^{-q}$
in the finitely many earlier tests, at the same time as
the required convergence at time zero and tube margins.
By compactness of this one terminal torus and monotone
Fourier truncations, a single finite projection $P^{(q)}$
gives norm $>3q$ on the whole torus. Indeed the open sets
where the respective truncations exceed $3q$ are increasing
and cover the torus. Since all the differences of this
completed history tend to zero in $X$, we can take a
threshold $a_q$ arbitrarily late, increasing to infinity,
such that $d(V,\mathscr T)>2q$ with $b=a_q$ and
$P=P^{(q)}$. For convergence of the data use the same
$H^{q+2}$ bound as in Corollary~\ref{cor:diag}. In the
smooth limit of the initial data, at every fixed
$t\ge a_q$ we have
\[
 \|P^{(q)} u(t)\|_{H^{s_q}}\ge 2q-\sum_{p>q}2^{-p}\ge q .
\]
Each inequality is for an entire half-line. Monotonicity
in the exponent proves the assertion.
\end{proof}

\paragraph{Frequency bands.}
In \eqref{eq:keepobs} one can use any continuous seminorm
depending on finitely many Fourier coefficients. In particular
for $\rho>0$ and a fixed $C_*>1$ let
\begin{equation}\label{eq:bands}
 D_\rho(w)=\left(\sum_{\rho\le |k|\le C_*\rho}
                  |k|^2 |\widehat w(k)|^2\right)^{1/2}.
\end{equation}
Suppose the terminal bound at step $q$ is
$D_{\rho_q}\ge4\rho_q^{-1/(2q)}$, with $\rho_q$ arbitrarily large.
Take $\rho_0=0$ and $\rho_q>\max(C_*\rho_{q-1},e^{q^2})$.
When this step is chosen, the
first trajectory has $D_{\rho_q}\ge3\rho_q^{-1/(2q)}$
from some time $b_q$ on, by convergence to the terminal
motion in $X$. This threshold can be chosen independently
of $a_q$ in the preceding proof.
At each later extension $p>q$ require loss at most
$2^{-p}\rho_q^{-1/(2q)}$ in this test. Only finitely
many inequalities are imposed at any one step.
The same limiting argument gives
\begin{equation}\label{eq:keepband}
 D_{\rho_q}(u(t))^2\ \ge\ \rho_q^{-1/q}
       \qquad(t\ge b_q)
\end{equation}
for the \emph{same} trajectory for all $q$. This implies
the conclusion of Proposition~\ref{prop:permanent} directly,
since $\|u(t)\|_{H^s}\ge \rho_q^{s-1-1/(2q)}$ there.

\subsection{Asymptotic motion on a single axial torus}
\label{sec:asymptotic}
We can also keep track of the motion which the solution
approaches. The useful comparison is between a transfer
and its own terminal solution. Errors measured in this way
can be summed uniformly on the positive half-line even
when the successive terminal solutions converge only on
compact time intervals. Write $C_0^+(\A^1)$ for the Banach
space of continuous functions $[0,\infty)\to\A^1$ tending
to zero at infinity, with the supremum norm.

\begin{proposition}[The limiting axial motion]\label{prop:asymptotic}
Assume that for each input, exponent and divisor in the
extension hypothesis we can choose extensions satisfying
that hypothesis and
\begin{equation}\label{eq:oneorbit}
 \sup_{t\ge0}\|U_j(t)-A_j'(t)\|_{\A^1}\longrightarrow0 .
\end{equation}
Suppose also that $\|z'_j\|_{H^s}\to\infty$ for the terminal
coordinate lists at the tested index $s$. Then the solution of
Corollary~\ref{cor:diag} can be chosen so that
$u-A_\infty\in C_0^+(\A^1)$ for an almost periodic axial
solution $A_\infty$. Its orbit closure in $\A^1$ is compact
and disjoint from $\bigcup_{s>1}H^s$. In particular
\eqref{eq:diverge} follows.
\end{proposition}

\begin{proof}
In the iteration of Section~\ref{sec:iter}, at length $p$
write $V_p$ for the first trajectory and $A_p$ for the last,
with initial axial list $z^{(p)}$. Put $d_p=V_p-A_p$.
It belongs to $C_0^+(\mathcal A^1)$ since each restored
difference tends to zero smoothly. When choosing the
next step we have the identity
\[
 d_{p+1}-d_p
  =\sum_{a=1}^p(v_{a,j}-v_a)+(B_{p+1,j}-A_{p+1,j}),
\]
where $j$ denotes the chosen index in Lemma~\ref{lem:append}.
The first term is the sum of the changes of the $p$ previously
restored differences. By Proposition~\ref{prop:recovery}
each of these is small in the supremum norm of
$\mathcal A^1$, using sufficiently many derivatives at
the fixed late cut and compact-time convergence before it.
The last term is the difference of the new extension from
\emph{its own} terminal motion, small by \eqref{eq:oneorbit}.
Choose the step so that
\[
 \|d_{p+1}-d_p\|_{C_0^+(\mathcal A^1)}
       +\|V_{p+1}(0)-V_p(0)\|_{H^{p+4}}<2^{-p}.
\]
The two requirements concern only finitely many estimates
at this stage. In particular $A_p(0)=V_p(0)-d_p(0)$ converges in $\mathcal A^1$,
using $H^4\subset\A^1$. So does $z^{(p)}$ by the inverse
chart with a first moment. The small common ball in the
extension hypothesis may be taken with its closure in
the domain of the chart and with its image in the domain
of the inverse. Call the limit $z^\infty$.

At step $q$ also require the norm of $z^{(q)}$ in
$H^{1+1/q}$ to exceed $3q$, and fix a finite projection
giving the same strict inequality. Impose loss at most
$2^{-p}$ in every earlier projected norm at step $p>q$.
These extra conditions are possible by convergence of
the terminal list to the preceding one in $\A^1$ during
the choice at each step. Indeed $A_{p+1,j}(0)$ converges to
$A_p(0)$ by item 1 and \eqref{eq:oneorbit}, so the inverse
chart gives convergence of the lists, including their phases.
The limit $z^\infty$ therefore has $H^{1+1/q}$ norm at least
$3q-1$ for each $q$, and belongs to no $H^s$ with $s>1$.

For clarity, let $I_a^\infty=|z^\infty_a|^2$,
$M_\infty=\sum_a I_a^\infty$, and use the axial shifts
$\chi_a$ of Proposition~\ref{prop:axial}. In the physical
variables the candidate limiting solution is
\begin{equation}\label{eq:limitmotion}
 A_\infty(t)=\Psi\big((z^\infty_a e^{-i\omega_a t})_{a\in\Z}\big),
 \qquad
 \omega_a=a^2+\chi_a(I^\infty)+2M_\infty .
\end{equation}
The common phase rotation passes through $\Psi$ by charge
conservation. Convergence of lists in $\A^1$ gives convergence
of the actions in $\ell^1$. The derivative bound
\eqref{eq:twistlocal} then gives uniform convergence of the
nonlinear parts of the velocities, and the kinetic rotations
are isometries. Hence $A_p\to A_\infty$ in $\A^1$ on compact
time intervals. Passing to \eqref{eq:duhamel} in this algebra
proves that $A_\infty$ is a mild solution. At every fixed time
$V_p(t)\to u(t)$ smoothly, so the limit of $d_p$ in
$C_0^+(\A^1)$ equals $u-A_\infty$.

To verify almost periodicity, truncate the list in
\eqref{eq:limitmotion} while keeping the \emph{limiting}
frequencies $\omega_a$ on the retained coordinates. The
error in the list is bounded by its absolute first-moment
tail uniformly on $\R$. On each finite list truncate the
convergent power series of $\Psi$. The resulting functions
are finite sums of exponentials in time and the approximation
is uniform in $\A^1$ by the one-moment coefficient bounds.
This proves the assertion.

The entire torus of lists of radii $|z^\infty|$ is compact in
$\A^1$ by its uniform summable tails. Its image under $\Psi$ is
compact as well. If one point of this image belonged to $H^s$
for $s>1$, the inverse chart would put the corresponding list
in $H^s$. Indeed each homogeneous term of degree $d$ can be
estimated by placing the $s$ derivatives and the square sum
on a largest input and summing all others absolutely. The
cost $d^{s+1}$ from momentum and the choice of this input
is absorbed by the geometric series on the small ball.
This contradicts the divergence of the weighted square sum
of $|z^\infty|$.

If $u(t_j)$ were bounded in some $H^s$ at times
$t_j\to\infty$, a subsequence would converge in $\mathcal A^1$
to a member of this image. Fatou's lemma on Fourier
coefficients would put that member in $H^s$, a contradiction.
\end{proof}

\paragraph{Freedom to change the old velocities.}
Here is a consequence of the hypotheses that explains
why a new rational approximation on the old support is
permitted. Let a fixed history end at a finite list $z$
on the torus $\mathscr T_p$. On that support replace the
positive actions by \emph{any} sequence converging to them
and keep the phases at zero time. Write $\widetilde z$
for such a list, $\widetilde A$ for its axial motion
and $\widetilde V$ for its first trajectory after
restoring the differences. For sufficiently small changes
the restoration is possible, and
\[
 \|\widetilde V(0)-V(0)\|_{H^m}\longrightarrow0
       \quad\text{for every fixed }m,\qquad
 \|(\widetilde V-\widetilde A)-(V-A_p)\|_{C_0^+(\mathcal A^1)}
                  \longrightarrow0 .
\]
Indeed, by phase matching the entire new torus stays
within $C\|\,|\widetilde z|-|z|\,\|_{\mathcal A^1}$ of
$\mathscr T_p$ in $\mathcal A^1$. The same reasoning
used for the reference sequences therefore applies,
starting now with the new axial motion itself and
restoring the $p$ differences. The norm convergence
of the differences follows from
Proposition~\ref{prop:recovery} in, for example, $H^4$
and compact-time continuity. In particular the old
motions are compared at a fixed cut, where the change
of phase due to the new velocities tends to zero.
On the subsequent half-line we use the tube
estimate at each of the old steps. The constants can
depend on the history. Even if two axial frequencies
that were exactly locked now have a nonzero beat, the
comparison at the cut and the distance to the \emph{set}
of old phases still have the required bounds.

We have used the uniform inverse on the full phase torus. In Section~\ref{sec:terminal} it follows
from the three independent edge phase sums on each
triangle, together with the bounds on all other entries
at the terminal actions. There is no requirement to keep
the angle relations of earlier steps in a new velocity
fit. The approximation in Section~\ref{sec:packets}
can thus be made afresh, breaking all short nonzero old
harmonics of charge zero. Within that \emph{one} extension
the resulting old velocities and the probe velocities
are fixed in Section~\ref{sec:calibration}. By the argument just given,
the initial phases for the next extension can be matched at a
single time. The entire change of the earlier orbit is then
determined by the new path and the finitely many conditions at
the cuts.

\section{Axial solutions and the transverse linearization}
\label{sec:axial}
Our use of the integrable equation on the horizontal axis requires
quantitative information about its nonlinear Fourier transform.
For example, we will vary a few actions with very large indices
and compute their influence on modes with quite different indices.
The distance between two indices can be as important as their
absolute sizes. We construct the coordinates directly from a
generating function of the commuting Hamiltonians. This gives
a common normalization for the physical field and its frequencies
and a formula for the coefficients in terms of differences of
integer indices.

\subsection{The axial chart}\label{sec:chart}
Let $D=-i\partial_x$ and use signs $\sigma\in\{+1,-1\}$,
also written $+,-$. Set $W_+=W$, $W_-=\bar W$ on the real
locus, treating the two functions as independent after complexification.
At frequency $a$ the two variables $z_a,\bar z_a$ correspond to
$e^{iax},e^{-iax}$. A monomial with multiplicity vector $\beta$
has $N(\beta)=d!/\prod_i\beta_i!$ distinct orderings at degree
$d=|\beta|_1$, counting the two signs as separate variables.
By its \emph{ordered coefficient} we mean its usual coefficient
divided by $N(\beta)$. This is the entry of the associated symmetric
$d$-linear form. One may also symmetrize separately within each
sign, since the ratio of the two ordering counts is at most $2^d$.

Here and below a canonical map preserves the symplectic form
$d\alpha$ for
\[
 \alpha=\frac i2\int(\bar W\,dW-W\,d\bar W)\,dx
\]
and its Fourier counterpart on the sequence space. Our
Poisson bracket convention is that $\{F,G\}$ is the derivative
of $F$ along the flow of $G$. Thus in the field variables
\[
 \{F,G\}=i\int
 \left(\frac{\delta F}{\delta\bar W}\frac{\delta G}{\delta W}
       -\frac{\delta F}{\delta W}\frac{\delta G}{\delta\bar W}\right)dx .
\]
Here $\delta/\delta W$ and $\delta/\delta\bar W$ denote the
gradients for the bilinear integral pairing. Spatial integrals
on the circle are normalized. We will keep track of
individual factors $(a-b)^{-1}$, since a large separation between
two labels will eventually provide a small parameter.

\begin{proposition}[Axial coordinates]\label{prop:axial}
On a fixed small ball of $\ell^1(\Z)$ there is a canonical
real analytic map $z\mapsto W=\Psi(z)$ tangent to the
Fourier series map, with real Fourier coefficients of its
Taylor tensors. It preserves charge and momentum in each
term. It preserves the mass, and on $H^{1/2}$ it preserves
the momentum $\sum_a a|z_a|^2$.
In these coordinates the mass-gauged axial flow is
\[
 i\dot z_a=\Omega_a z_a,\qquad
 \Omega_a=a^2+\chi_a(I),\quad I_a=|z_a|^2,\qquad
 \chi_a=-I_a+O(\|I\|_1^2).
\]
The map, its inverse and the shifts have ordered coefficients
bounded by $C^d$ at positive degree $d$, uniformly in the
output. At degree $2h+1$ the coefficients of the
forward field $\Psi$ admit sums of products of $2h$
factors $(a-b)^{-1}$ with $a,b$ input labels and $a\ne b$.
Pairs may repeat. The total absolute numerical coefficient
after normalization is at most $C^{2h+1}$. At action degree
$h$ the shifts have the same assertion with $2h-2$ factors,
including the queried label in the list. In particular
on a smaller fixed ball and for every $p\ge0$,
\begin{equation}\label{eq:axmoment}
 \|\Psi(z)\|_{\A^p}\le C_p\|z\|_{\A^p},\qquad
 \|\Psi(z)\|_{H^p}\le C_p\|z\|_{H^p},
\end{equation}
and likewise for $\Psi^{-1}$.

For small complex actions one also has, with
$w(a)=(1+|a|)^{-2}$ and $\epsilon=\sup |I_a|$,
\begin{equation}\label{eq:twistlocal}
 |\partial_{I_b}\chi_a+\mathbf1_{a=b}|
       \le C\epsilon w(a-b).
\end{equation}
The estimate holds for the inverse of any principal
restriction of the derivative in place of the derivative
itself. All finite restrictions and their implicit maps
are understood on the same small ball in the absolute sum of
the actions, with positive coordinates restricted to smaller
neighborhoods if phases are used.
\end{proposition}

\begin{proof}
The construction has two parts. Commuting Hamiltonians determine
a formal change of variables. To estimate it we express the
coefficients as residues at integer points of a spectral parameter.
The divisors that occur in formal normalization will then be
replaced by differences of integers whose total number can be
counted.

\subsubsection{Formal conjugacy}
For a parameter $\zeta$ introduce two formal series at infinity
by
\begin{equation}\label{eq:axriccati}
 (\zeta-\sigma D)R_\sigma=W_\sigma+
                    \tfrac12 W_{-\sigma}R_\sigma^2,\qquad
 R_\sigma=\zeta^{-1}W_\sigma+O(\zeta^{-2}).
\end{equation}
Successive coefficients are determined by the preceding ones.
In this proof $C$ denotes the generating Hamiltonian
\[
 C(\zeta)=\int W R_-,\qquad
 p_\sigma=\frac{R_\sigma}{1-R_+R_-/2}.
\]
To verify that $\partial_{W_{-\sigma}}C=p_\sigma$ in the
variational sense, write
\[
             R=R_-,\qquad S=WR,\qquad A=\zeta+D-S .
\]
The variation of the negative equation in \eqref{eq:axriccati}
is $A\,\delta R=\delta\bar W+\frac12R^2\delta W$.
The transpose here is bilinear, so $D^t=-D$. The reason
for the denominator in $p_\sigma$ can be seen by putting
$G=1-R_+R_-/2$. The two equations in \eqref{eq:axriccati}
give
\[
 DG=\tfrac12(WR_- -\bar W R_+)G,\qquad
 D(R_+/G)=\zeta R_+/G-W-WR_- R_+/G .
\]
Thus $(\zeta-D-S)p_+=W$. Hence
\[
 \delta C=\int R\,\delta W+\int p_+\big(\delta\bar W+
                    \tfrac12R^2\delta W\big)
         =\int(p_-\,\delta W+p_+\,\delta\bar W),
\]
where $R+p_+R^2/2=p_-$. The expression $\int\bar W R_+$
has the same variation by symmetry and both vanish at the
origin. They are conjugate for real $\zeta$ on the real locus.
In particular the Hamiltonians $H_r=[\zeta^{-r-1}]C$, $r\ge0$,
are real. Brackets of the form $[x^j]$ denote coefficient
extraction.

\paragraph{Commutation.}
Let $B=\sqrt{1+2p_+p_-}=1+p_+R$, with the branch equal to
one at the origin. The identities above and their analogues
with signs interchanged give
\[
 Dp_\sigma=\sigma(\zeta p_\sigma-BW_\sigma),\qquad
 DB=p_+\bar W-p_-W .
\]
For a second parameter $\xi$, use superscripts to indicate
the parameter in a function. The potential terms cancel in
the derivative
\[
 \begin{aligned}
 D\big(p_+^\zeta p_-^\xi+p_-^\zeta p_+^\xi-B^\zeta B^\xi\big)
   &=(\zeta-\xi)\big(p_+^\zeta p_-^\xi-p_-^\zeta p_+^\xi\big).
 \end{aligned}
\]
The integral of the last parenthesis is the Poisson bracket
of the two Hamiltonians divided by $i$. The space integral of
a derivative vanishes and multiplication by $\zeta-\xi$ is
injective on Laurent series with powers bounded above in each
parameter. Comparing coefficients proves
$\{H_r,H_s\}=0$ for all $r,s$. The linear term in $R_-$ is
$(\zeta+D)^{-1}\bar W$, so the quadratic parts of the
Hamiltonians in Fourier variables are $Q_r=\sum_a a^r I_a$,
with $a^0=1$. The first three full Hamiltonians are the mass,
the momentum $\int\bar W DW$, and
$\int(\bar W D^2 W+|W|^4/2)$.

\paragraph{Simultaneous normalization.}
Identify the variables initially by the ordinary Fourier
series. Assume the terms of degrees below $2h$, $h\ge2$,
in all $H_r$ have been made functions of the actions.
At degree $2h$ fix a monomial $z^\alpha\bar z^\beta$,
with finitely supported nonnegative multi-indices. Let
$l=\alpha-\beta$, $d_r=\sum_a a^r l_a$ and let $A_r$ denote
its current coefficient in $H_r$. The bracket with $Q_r$
multiplies the monomial by $i d_r$. Since two action
polynomials have zero bracket, the degree $2h$ part of
commutation is exactly
\[
                         d_r A_s=d_s A_r .
\]
If $l\ne0$, the Vandermonde matrix of the distinct labels in
its support gives some $r$ with $d_r\ne0$. Give the generating
Hamiltonian for this degree the coefficient $iA_r/d_r$.
Its bracket with $Q_s$, in the order $\{Q_s,\cdot\}$, has
coefficient $-A_s$ for every $s$. For $l=0$ take zero.
Pullback by the time-one flow thus normalizes all the
Hamiltonians through this degree.

All the original terms have charge and momentum zero, by
\eqref{eq:axriccati}. These properties persist in the
generators and their brackets. The generators are real on
the real locus, with imaginary coefficients opposite on
conjugate monomials. Their vector fields, and hence the
Taylor tensors of the change of coordinates, have real
Fourier coefficients. Here reality of the coefficients before
the first change follows directly from the integer multipliers
of $D$ in \eqref{eq:axriccati}. It persists after each substitution
since the factor $i$ in the vector field cancels the factor $i$
in the generator. The generators commute with mass
and momentum, so these remain $Q_0$ and $Q_1$. The
calculation is well defined on the full lattice as a formal
calculation. For a specified coefficient of a bracket, each
partition of the uncontracted variables fixes the contracted
label by momentum, leaving only finitely many possibilities.
The same argument by induction applies to every fixed degree
of the time-one pullbacks. The resulting identities can be
evaluated on any finite input list.

\paragraph{Angular coefficients.}
Write $W=\Psi(z)$ for the formal field thus obtained and
continue to denote the transformed generating Hamiltonian
by $C$. It is a function of $I=(I_a)_a$. Put
$\Theta_a=\partial_{I_a}C$, and for $z_a=\sqrt{I_a}e^{-i\phi_a}$
let $E_a=i\partial_{\phi_a}$. The latter operator multiplies
a monomial by its net count $l_a$, which also defines it at
zero radii. Denote by $W_{+,l}$ the coefficient of $e^{-il\cdot\phi}$
in $W$, including its radial factors and its spatial dependence.
We have the identities
\begin{equation}\label{eq:axprimitive}
 p_\sigma=\sigma\sum_a\Theta_a E_a W_\sigma,\qquad
                 \sum_l l_a\int |W_{+,l}|^2=I_a .
\end{equation}
The first is the chain rule for the Hamiltonian flow of $C$.
For the second, the pullback of $\alpha$ differs from
$\sum_a I_a\,d\phi_a$ by an exact differential. Indeed their
difference is closed by canonicity, and integrating its
contraction with the radial vector field along rays gives a
primitive at each homogeneous degree. Evaluate on
$\partial_{\phi_a}$ and average in all the angles. The exact
term averages to zero and orthogonality gives the sum in
\eqref{eq:axprimitive}.

These identities imply that in the new coordinates each
coefficient of $C,p_\sigma,R$ is a proper rational function
of $\zeta$ with poles at the input labels. To see this,
write $q_a=(\zeta-a)^{-1}$ and consider a monomial of degree
$2h+1$ in $W_\sigma$, with net $l$ and spatial frequency
$k=\sum a l_a$. Let $U$ denote its ordinary scalar coefficient,
with the spatial exponential removed. The corresponding
coefficient of $p_\sigma$ is
\[
       \sigma U\sum_a l_a q_a+F_{\rm rem}.
\]
Here $\Theta_a(0)=q_a$, and $F_{\rm rem}$ contains the
positive action degrees of $\Theta$. Comparing coefficients
in $(\zeta-\sigma D)p_\sigma=BW_\sigma$ gives
\begin{equation}\label{eq:axres}
 \sigma U\sum_a l_a(a-\sigma k)q_a
      =[(B-1)W_\sigma]_{\rm mon}-(\zeta-\sigma k)F_{\rm rem}.
\end{equation}
We used $\sum l_a=\sigma$ to cancel the constant term.
The subscript on the right specifies the same monomial.

For a net consisting of the single signed unit vector
$\sigma e_a$ the left hand side vanishes. In this case
the degree $h$ part of $\Theta$ enters $F_{\rm rem}$ just
through the desired coefficient of $\Theta_a$, multiplied
by the linear field coefficient one. All other terms use
lower action degrees, since $B-1$ is at least quadratic.
Thus division by $\zeta-a$ determines the new coefficient
of $\Theta_a$ as a proper rational function. This proves
the assertion inductively for $\Theta$ and $p_\sigma$.
It follows for $C$ by integration in the actions and for
$R$ by $R=2p_-/(1+B)$. The field coefficients appearing in
this argument have already been constructed formally. Their
bounds will be obtained from \eqref{eq:axres} once the
coefficients of $C$ are known.

\subsubsection{The local expansion at an integer frequency}
A proper rational function is determined by its principal parts.
The following two facts will determine every principal part of
$C$ inductively in the action degree,
\begin{equation}\label{eq:axlocal}
 \operatorname{Res}_{\zeta=a} C=I_a,\qquad
             (\zeta-a-C)^2\ \text{is regular at }\zeta=a .
\end{equation}
Both statements are understood coefficient by coefficient.
Their roles are complementary. The square determines the poles
of order two and higher in terms of lower degrees, since one
power of $\zeta-a$ multiplies $C$ in its cross term. The
residue must be found separately. We shall obtain it by writing
each nonlinear degree of $C$ as a spectral derivative.

One can anticipate both identities by taking a single physical
Fourier mode $W=w_0 e^{iax}$. In that case $R_-$ has the
opposite frequency and $W R_-$ is constant in $x$. Multiplying
the negative equation in \eqref{eq:axriccati} by $W$ gives
\[
       (\zeta-a)C=|w_0|^2+\tfrac12 C^2,\qquad
       (\zeta-a-C)^2=(\zeta-a)^2-2|w_0|^2 .
\]
Expanding the branch $C\to0$ as $\zeta\to\infty$ gives
$C=|w_0|^2/(\zeta-a)+|w_0|^4/(2(\zeta-a)^3)+\cdots$.
Only the first term contributes to the residue.
For a general field, multiplication by $W$ produces terms
involving its derivatives. We shall use the axial flow to
handle these terms in the residue calculation and the spatial
linear system underlying \eqref{eq:axriccati} to prove regularity
of the square.

\paragraph{The residue.}
In this paragraph write $\langle\cdot\rangle$ for the normalized
space and full angle average on a finite input list,
$\mathcal E=\sum I_a\partial_{I_a}$ for the Euler operator, and
$T$ for the derivative along the mass-gauged axial flow. In angular
coordinates $T=\sum_a\Omega_a\partial_{\phi_a}$ with
$\Omega_a=\partial_{I_a}(H_2-M^2)$, formally at this point.
Let $u=W\bar W$ and $M=\int u$. Differentiating
\eqref{eq:axriccati} in $\zeta$ and $A^t p_+=W$ in $x$ gives
\begin{equation}\label{eq:axderivatives}
 AR_\zeta=-R,\qquad A^t Dp_+=DW+(DS)p_+ .
\end{equation}
In particular
\[
 C_\zeta=\langle W R_\zeta\rangle=-\langle p_+ R\rangle,\qquad
 \mathcal E C=\langle W p_-\rangle .
\]
For the second identity, insert $p_-=-\sum\Theta_a E_a\bar W$
and use $-\langle W E_a\bar W\rangle=I_a$ from
\eqref{eq:axprimitive}.

The time derivatives needed for the calculation are
\begin{equation}\label{eq:axTR}
 \begin{aligned}
 iTR&=-D^2R+(DS-u+2M)R,\\
 iTp_+&=D^2p_++(2u-2M)p_+-W^2p_- .
 \end{aligned}
\end{equation}
The second equation follows on applying $\sum\Theta_a E_a$
to $iTW=D^2W+(u-2M)W$, since the angular derivatives
annihilate the actions. For the first equation observe that
\[
 A(iTR)=iT\bar W+\tfrac12(iTW)R^2,\quad
 A DR=D\bar W+\tfrac12(DW)R^2,\quad
 A D^2R=D(A DR)+(DS)DR .
\]
Applying $A$ to the expression in \eqref{eq:axTR} for $iTR$ and
subtracting $iT\bar W+(iTW)R^2/2$, the field equations cancel
the terms with $D^2W,D^2\bar W$ and the mass terms. Expanding
$D^2(WR)$ in the remaining expression gives
\[
 -W(DR)^2+WR D^2R-(Du)R+(DS)(\bar W-WR^2/2).
\]
Replacing $D^2R$ by $D\bar W+(DW)R^2/2+(S-\zeta)DR$
reduces this difference to
\[
             W(DR)(-DR+\bar W+WR^2/2-\zeta R)=0
\]
by \eqref{eq:axriccati}. As $A$ is invertible in the formal
expansion at infinity, this proves \eqref{eq:axTR}.

The advantage of the product $p_+R_\zeta$ is that the second
derivatives cancel in the average of its time derivative.
Using \eqref{eq:axTR}, differentiating the first equation
also in $\zeta$, gives
\[
 \begin{aligned}
 0=\langle iT(p_+R_\zeta)\rangle
  &=\langle (DS)p_+ R_\zeta\rangle
     +\langle(up_+-W^2p_-)R_\zeta\rangle\\
  &\hspace{12mm}+\langle p_+R\,D(W R_\zeta)\rangle .
 \end{aligned}
\]
But $D(p_+R)=\bar Wp_+-Wp_-$ by the equation for $B$.
Integration by parts thus cancels the last two terms, leaving
$\langle(DS)p_+R_\zeta\rangle=0$. In view of
\eqref{eq:axderivatives} this gives
\[
 \begin{aligned}
 \langle R_\zeta DW\rangle
 &=\langle AR_\zeta\,Dp_+\rangle=-\langle R Dp_+\rangle\\
 &=-\zeta\langle R p_+\rangle+\langle S(1+p_+R)\rangle
   =\zeta C_\zeta+2\mathcal E C-C .
 \end{aligned}
\]
The last equality uses $p_+R^2=2(p_--R)$.
Multiplying \eqref{eq:axriccati} for $R$ by $W$ and averaging
yields $\langle S^2/2\rangle=\zeta C-\langle R DW\rangle-M$.
Taking a spectral derivative therefore gives
\[
                -\partial_\zeta\langle S^2/2\rangle=2(\mathcal E-1)C.
\]
A derivative of a rational function has zero residue. In
action degree $h\ge2$ the factor on the right is $2(h-1)$,
so only the linear part $\sum_a I_a q_a$ can contribute a
residue. This proves the first assertion of \eqref{eq:axlocal}.

\paragraph{Regularity of the square.}
Consider the spatial system
\[
          DY=\begin{pmatrix}\zeta/2&-W/2\\
                        \bar W&-\zeta/2\end{pmatrix}Y .
\]
The matrix taking initial values to values at $2\pi$ has
determinant one because the generator has trace zero. At each
degree in the field variables its entries are entire in
$\zeta$, as follows by iteration of the integral equation with
the free diagonal evolution. Away from the poles the vector
\[
       \binom{1}{R(x)}\exp\!\left(\frac i2
              \int_0^x(\zeta-S(x'))\,dx'\right)
\]
solves the system by \eqref{eq:axriccati}. The integral in this
exponential is the ordinary unnormalized integral along the
interval. Periodicity of $R$ gives a multiplier
$e^{i\pi(\zeta-C)}$, since the spatial mean of $S$ is $C$.
The other diagonal entry in a basis containing this solution
at zero is its reciprocal. This argument makes sense modulo
terms above any finite degree, since the first component at
zero is one. Hence the half-trace of the period matrix is
$\cos(\pi(\zeta-C))$.

Near $a\in\Z$ multiply the half-trace by $(-1)^a$. It equals
the analytic function $v\mapsto\cos(\pi\sqrt v)$ evaluated at
$v=(\zeta-a-C)^2$. The derivative of this function at zero
is $-\pi^2/2$. Its local analytic inverse, applied coefficientwise
to the regular half-trace near $a$, proves the second assertion
of \eqref{eq:axlocal}.

\paragraph{Two recursions for the principal parts.}
Let $\operatorname{PP}_a$ extract the strictly negative powers
of $\zeta-a$ and let $C_a=\operatorname{PP}_a C$. The second
identity in \eqref{eq:axlocal} gives the principal part of
$(\zeta-a)C$, and the first supplies the missing simple pole.
Thus
\begin{equation}\label{eq:axC}
 C=\sum_a C_a,\qquad C_a=q_a\big(I_a+\operatorname{PP}_a(C^2/2)\big).
\end{equation}
A second recursion will give localization for the derivative
of the frequency map. Invert $\xi=\zeta-C(\zeta)$ by action
degree, writing $\zeta=\xi+F(\xi)$. The series $F$ is proper
at each degree and its only possible poles are at the same
labels, by substitution in $F=C(\xi+F)$. It has residue
$I_a$ at $a$ because
\[
 \operatorname{Res}_{\xi=a} F(\xi)\,d\xi
   =\operatorname{Res}_{\zeta=a}C(\zeta)(1-C_\zeta)\,d\zeta=I_a .
\]
The formal substitution rule follows by testing each Laurent
power. All powers except $-1$ give exact differentials, and
the logarithmic differential changes by the exact differential
of $\log(1-C/(\zeta-a))$, expanded in the actions.

For any polynomial $\varphi$ and integer $m\ge1$,
\[
 \operatorname{Res}_{\xi=a}(\xi-a)^{2m-1}\varphi(\zeta(\xi))\,d\xi
 =\frac{1}{2m}\operatorname{Res}_{\zeta=a}
              \varphi(\zeta)\,d(\zeta-a-C)^{2m}=0
\]
by regularity of the square. Taking $\varphi(\zeta)=\zeta,\zeta^2$
shows that neither $\zeta(\xi)$ nor its square has a negative
even Laurent power. Let $P_a$ now retain precisely such powers
at $\xi=a$, set $q_a=(\xi-a)^{-1}$ in the formulas for $F$,
and write $F_a$ for the principal part of $F$. Since
$P_a(\xi F)=P_a((\xi-a)F)$, the identity
$P_a(2\xi F+F^2)=0$ gives
\begin{equation}\label{eq:axF}
 F=\sum_a F_a,\qquad F_a=q_a\big(I_a-P_a(F^2/2)\big),\qquad
 \chi_b=\partial_{I_b}\sum_a[q_a^3]F_a .
\end{equation}
To verify the last formula, substitution at infinity gives
\[
 F(\xi)=\frac{M}{\xi}+\frac{H_1}{\xi^2}
                  +\frac{H_2-M^2}{\xi^3}+O(\xi^{-4}).
\]
The simple poles contribute $\sum a^2 I_a$ at order $\xi^{-3}$.
The remaining contribution comes exactly from the third-order
poles, since there are no double poles. Thus it is the nonlinear
part of the mass-gauged axial Hamiltonian. In particular the
degree two term in actions is $-\sum I_a^2/2$, coming from
$-I_a^2 q_a^3/2$ in $F_a$. A product $q_a q_b$ at distinct
labels has only simple poles and disappears under $P_a$.
This accounts for the leading shift $-I_a$.

\subsubsection{Convergence and localization of the coefficients}
We first estimate the two rational series and then return to
the field. In the estimates we leave every inverse difference
$(a-b)^{-1}$, $a\ne b$, as a symbol of weight one. We sum the
absolute values of the numerical coefficients in these expressions,
giving a pole $q_a^p$ the additional weight $4^p$. This convention
bounds the actual coefficients at integer labels and also records
the effect of moving some of the labels far apart.

\paragraph{Partial fractions.}
A product of two proper fractions costs at most twice the product
of the two weighted sums. Indeed for $a\ne b$ the principal
part of $q_a^u q_b^v$ at $a$ is
\[
   \sum_{j=0}^{u-1}(-1)^j\binom{v+j-1}{j}
                     (a-b)^{-v-j}q_a^{u-j} .
\]
The sum of its weights is at most
$4^u\sum_{j\ge0}\binom{v+j-1}{j}4^{-j}=4^u(4/3)^v$.
The pole at $b$ gives the symmetric bound. At coincident
labels the powers simply add. The combined number of inverse
differences and pole powers is additive in every term.

In \eqref{eq:axC} and \eqref{eq:axF} each multiplication is
followed by a projection to principal parts and multiplication
by one more $q_a$. Expanding the recursions in action degree
$h$ therefore gives a sum indexed by ordered binary trees with
$h$ leaves. Each leaf supplies one pole and each of the $h-1$
internal vertices adds one pole power. Thus every term has
$2h-1$ factors in the combined count. There are at most $4^h$
tree shapes, and at fixed shape each multiplication costs an
absolute constant including the sum over the possible poles.
By averaging over the order of the input actions we obtain a
bound $C_1^h$ for the normalized coefficient. For the shift
of action degree $h$ the last formula of \eqref{eq:axF} uses
degree $h+1$ and removes three pole powers. There are thus
$2(h+1)-1-3=2h-2$ inverse differences. Differentiating a
normalized coefficient costs at most $h+1$. We also record
that \emph{every} pole in the positive action degrees of
$\Theta_a$ has order at least two, since in \eqref{eq:axC}
the projection retains at least one pole power before the
last multiplication.

\paragraph{The derivative of the frequencies.}
For \eqref{eq:twistlocal} we need summability in the labels.
The advantage of \eqref{eq:axF} is that only odd pole powers
survive at each vertex. When two powers $q_a^u$ and $q_b^v$
with $u,v$ odd and $a\ne b$ are multiplied, a term retained
at $a$ by $P_a$ must have $u-j$ positive and even. Hence $j$
is odd and $v+j\ge2$. Since $|a-b|\ge1$, we have
\[
 |a-b|^{-v-j}\le |a-b|^{-2}\le 4w(a-b).
\]
We estimate the product of the binomial coefficients
separately below.

For each term draw a graph on the $h$ occurrences of actions
at the leaves. A subtree has one distinguished leaf carrying
the surviving pole. At a multiplication join the distinguished
leaves of the two subtrees and keep as distinguished leaf the
one carrying the new pole. If their labels coincide we can
always retain the first and put an equality constraint on
the joining edge. This constraint also has bound $4w(a-b)$.
By induction the graph is a tree, since a joining edge
connects two disjoint trees.

The number and the numerical coefficients of these descriptions
are bounded exponentially in $h$ before any summation in the
labels. Indeed in addition to the tree shape one records a
choice of side or equality at each vertex and the exponents of
the inverse differences. The sum of these nonnegative exponents
is at most $2h-1$, so the number of lists of exponents is at
most $2^{3h}$. The pole orders and the Taylor order $j$ at
each vertex can be recovered from these data starting at the
leaves. The product of the binomial factors is at most $2^{2h}$,
by $\binom{v+j-1}{j}\le 2^{v+j}$ and the same total exponent
bound.

Let $\mathcal H^{[h]}$ denote the part of the mass-gauged
axial Hamiltonian $H_2-M^2$ that is homogeneous of
degree $h$ in the actions. In
$\partial_{I_a}\partial_{I_b}\mathcal H^{[h]}$ mark the two differentiated
leaves, allowing equal labels at distinct occurrences.
Estimate each remaining action by $\epsilon=\sup |I_a|$.
Sum over labels on the branches off the path between the two
marked leaves, at cost $\|w\|_1$ per edge besides the numerical
constants. On the path use
\[
                (w*w)(a-b)\le 8\|w\|_1w(a-b).
\]
Indeed at least one of the two distances in the convolution
is at least $|a-b|/2$. The resulting estimate is
\begin{equation}\label{eq:treehessian}
 |\partial_{I_a}\partial_{I_b}\mathcal H^{[h]}|
                  \le h^2 C_2^h\epsilon^{h-2}w(a-b),\qquad h\ge2 .
\end{equation}
The degree two term was computed above. Summing from degree
three proves \eqref{eq:twistlocal}. If the derivative
matrix is $-\mathrm{Id}+E$, then the bound on the convolution
of $w$ also bounds $E^j$ by $C^j\epsilon^j w(a-b)$ entrywise.
A restriction to any subset only shortens the sums of
nonnegative majorants. This proves the claimed inverse
estimate by a Neumann series. The same bounds control the
$\ell^1$ and $\ell^\infty$ operator norms.
For later use, suppose a finite group of actions $I'$ is to be
determined by prescribing the corresponding shifts, all other
actions being parameters. Write these shifts as $-I'+R(I)$.
For sufficiently small $\|I\|_1$, the partial derivative of $R$
has norm at most $1/2$ in either sequence norm. Solving
$I'=R(I)-\chi_{\rm prescribed}$ by contraction on a small
$\ell^1$ ball about a given solution therefore works for
small changes of the parameters and the target, uniformly
in the group. Analyticity follows from uniform convergence
of the iterates on smaller complex neighborhoods.

A label is called \emph{vacant} if its action is zero. If all
nonzero actions are at distance at least $d$ from a vacant
label $a$, the error in $\partial_{I_a}\chi_a=-1+O((1+d)^{-2})$
has a bound uniform for small total absolute action. Indeed
every nonzero higher tree with both marked leaves at $a$
must have at least one edge from that label to an occupied
label. Retain the decay on this edge and sum the unmarked
leaves using $\sum_b|I_b|$.

\paragraph{The field away from a single net frequency.}
To bound the coefficients of $W_\sigma$ it is important to
control angular differentiation at the same time. At degree
$2h+1$ let $X_h$ be a common bound on the ordered coefficient
sums multiplied by $L=\sum_a|l_a|$, where $l$ is the net
index of the monomial. Take $X_0=1$ and use the formal
majorant $X(s)=\sum_{h\ge0}X_hs^h$. At fixed degrees the
normalized coefficient of a product is a convex average
over partitions of the ordered input list. The bounds on
action coefficients also apply after expanding them into
$z,\bar z$, since $h!/\prod m_i!$ for the actions of powers
$m_i$ does not exceed the number of orders of the associated
$2h$ signed variables. By \eqref{eq:axprimitive} the pole
norm of $p_\sigma$ is majorized by
$P(s)=C_3 X(s)/(1-C_3s)$, with the same degree convention
as for $W_\sigma$. In fact $E_a$ costs $|l_a|$, and their
sum is already included in $X_h$.

Suppose $l\ne\sigma e_a$ for every $a$. Since $\sum l_a=\sigma$,
there are both positive and negative entries. Denote the
right hand side of \eqref{eq:axres} by $R_{\rm mon}$ and
its residue at $a$ by $r_a$. For $l_a>0$ and $l_b<0$ the
two residues on the left yield
\begin{equation}\label{eq:axrecover}
             U=\frac{1}{\sigma(a-b)}
                    \left(\frac{r_a}{l_a}-\frac{r_b}{l_b}\right).
\end{equation}
We average this identity over such pairs with probabilities
proportional to $|l_a l_b|$. Each sign has total multiplicity
at least $L/3$. Indeed the two totals $L_+,L_-$ differ
by one and the smaller one is positive. With the indicated
probabilities, the estimate for $L$ times the absolute
coefficient sum of $U$ is
\[
       \frac{L}{L_+}\sum_{l_a>0}|r_a|_{\rm num}
      +\frac{L}{L_-}\sum_{l_b<0}|r_b|_{\rm num}
               \le 3\sum_a |r_a|_{\rm num},
\]
where $|\cdot|_{\rm num}$ sums the absolute numerical
coefficients with inverse differences of weight one.
In particular there is no loss from angular differentiation.

There is also no loss in the spatial frequency $k$. In
$(\zeta-\sigma k)F_{\rm rem}$ only the coefficient of
$q_a^2$ in $F_{\rm rem}$ contributes to the residue at
$a$, because all its poles have order at least two. The
net of the lower degree field multiplied by a coefficient
of $\Theta$ is unchanged by the paired variables from
the actions. Thus the factor $L$ in its bound accounts
for the angular derivative in this term too. The expansion
$B=(1+2p_+p_-)^{1/2}$ now gives the coefficient majorant
\begin{equation}\label{eq:axbound}
 C_3\frac{C_3s}{1-C_3s}X
          + C_3 X\sum_{v\ge1}(C_3s)^v P^{2v},
\end{equation}
after increasing $C_3$. The first term comes from the positive
degrees of $\Theta$ in $F_{\rm rem}$, and the factor $s^v$
in the second accounts for the $2v$ extra fields in
$(p_+p_-)^v$.

We can also count the denominators. Inductively a field of
degree $2j+1$ has $2j$ inverse differences. A coefficient of
$\Theta$ of action degree $k'$ has $2k'+1$ factors, including
pole powers. Hence $F_{\rm rem}$ at degree $2h+1$ has
$2h+1$ such factors. Taking the double-pole coefficient
removes two, and \eqref{eq:axrecover} adds one. In
$(B-1)W_\sigma$ the $2v$ factors from the leading poles of
the $p$'s bring the count to $2h$ before taking a simple
residue, which removes one factor. Formula
\eqref{eq:axrecover} restores it. Thus both parts give
exactly $2h$ inverse differences.

\paragraph{A single net frequency.}
When $l=e_a$ the two-residue formula is unavailable.
We use the second identity of \eqref{eq:axprimitive} instead.
For the unknown coefficient of $z_a I^m$ at $|m|_1=h\ge1$
extract the coefficient of $I_a I^m$ in that identity.
The two products with a linear field give twice the unknown
real coefficient and the right hand side is zero at this
degree. The remaining products involve degrees $2j+1$ and
$2k+1$ with $j,k\ge1$ and $j+k=h$.

We explain how the factor $|l_a|$ in this identity can be
estimated independently of the number of labels. For each
such product choose the shorter factor, of degree
$d'=2\min(j,k)+1$. The two factors have opposite net
indices. By simultaneous reversal of their signs we may
assume the net at $a$ in the shorter one is negative, since
a zero net there contributes nothing. This reversal preserves
the combined signed multiplicity and separating the two
possibilities costs at most a factor two. Write $\beta$ for
the multiplicity of the shorter factor and $\alpha$ for the
combined one. Then $|l_a|\le\beta_{a,-}$. Deleting a negative
letter at $a$ from the shorter factor gives
\[
           N(\beta)=\frac{d'}{\beta_{a,-}}N(\beta-e_{a,-}).
\]
Thus $|l_a|N(\beta)\le d'N(\beta-e_{a,-})$. With
$\alpha'=\alpha-e_{a,-}$, the sum over shortened lists
satisfies the identity
\[
 \sum_{\substack{\nu\le\alpha'\\|\nu|_1=d'-1}}
            N(\nu)N(\alpha'-\nu)=N(\alpha').
\]
It follows by splitting an ordering of $\alpha'$ after its
first $d'-1$ letters. Since $N(\alpha')$ is exactly the
normalization for the unknown coefficient, the contribution
at $j,k$ is at most
$C_3(1+\min(j,k))X_jX_k$. The removed label still occurs
in the other factor, so all inverse differences use labels
of the desired monomial. Their counts add to $2h$. Reversing
signs treats $l=-e_a$.

\paragraph{Summing the majorants.}
For a scalar series with zero constant term use the norm
$\sup_{h\ge1}(1+h)^3 t^h|a_h|$ at small $t>0$.
The bilinear convolution with the extra factor $1+\min(j,k)$
is bounded for this norm. On $j\le h/2$ one uses
\[
 (1+h)^3\frac{1+j}{(1+j)^3(1+h-j)^3}
                   \le\frac{8}{(1+j)^2},
\]
and the other half is symmetric. Adding the absolute constant
term and rescaling the positive part by a fixed factor gives
a Banach algebra norm for the ordinary product. On the ball
$\|X-1\|\le\delta$, the expression in \eqref{eq:axbound}
is $O(t)$ in this norm for small $t$, by convergence of
the geometric series. The single-frequency bound is
$O(\delta^2)$. Choose $\delta$ small and then $t$ small so
that their sum is at most $\delta$. Each positive degree
uses only lower degrees. Induction over the truncations of
$X$ therefore gives the geometric bound at all degrees.

The formal field is now an analytic map on a fixed absolute
ball. An ordered tensor of prescribed momentum acts by an
absolutely majorized convolution. Assigning $p$ derivatives
to a largest input costs at most $C_p d^{p+1}$ in degree
$d$, including the choice of the input. Young's inequality
allows that input to be summed in $\ell^2$ or $\ell^1$.
This proves \eqref{eq:axmoment} on a smaller fixed ball.
The inverse power series is majorized after removal of
the linear Fourier transform by the scalar series solving
$Y=s+\sum_{d\ge3}C_4^dY^d$ at the origin. The scalar
implicit function theorem makes this series convergent,
and the same distribution of moments applies.

The formal identities of canonicity and conjugacy hold on
smooth inputs by absolute convergence, allowing two extra
moments for the kinetic terms. Density extends canonicity
to the derivatives on the absolute space. Conservation of
momentum extends to $H^{1/2}\cap\A$ by continuity of its
quadratic form there and \eqref{eq:axmoment}. For a general
absolutely summable input list, approximate by finite lists.
Their diagonal rotations converge uniformly on compact time
intervals in the absolute norm, by continuity of the shifts
into bounded sequences and the isometry of the kinetic
rotations. We can pass through the chart and the integral
equation in the absolute norm. This proves the stated
conjugacy for mild solutions and completes the proof.
\end{proof}

\subsection{Coefficients at widely separated frequencies}
\label{sec:moving}

The next calculation explains the use of the inverse differences
in Proposition~\ref{prop:axial}. Suppose we add several new
coordinates of size $P$ in frequency to a fixed axial list.
We want to know how a particular product of these coordinates
enters the physical field. Comparing the kinetic frequencies
directly gives a recursion at generic positions. We will need
the answer precisely at some positions where this recursion
has a zero divisor. The rational formulas above permit us to
evaluate the coefficients there as well.

Call the fixed labels \emph{old} and assume their absolute
values are at most $K_o-2$, $K_o\ge2$. Write $U_o$ for the
field with only those coordinates present, and $M$ for its
mass. Let $n_i=P c_i$ be the new labels, where
\[
 \eta=\min\{1,\min_i|c_i|,\min_{i\ne j}|c_i-c_j|\}>0.
\]
An empty minimum is ignored. In this subsection $t=1/P$ is
an expansion parameter. For a monomial in $W_\sigma$ let
$l_i$ count the occurrences of $z_{n_i}$ minus those of
$\bar z_{n_i}$. The monomial has no matched new pair if for
each $i$ at most one of these two variables occurs. Set
\[
 q=\sum_i l_i,\qquad b_\sigma(l)=|l|_1+|q-\sigma|-1 .
\]
By momentum its spatial exponential contains $e^{i(l\cdot n)x}$.
We remove this factor, called the carrier, and refer to the
remaining coefficient as its envelope. An absolute series norm
here sums the absolute values of monomials evaluated at the
given radii, including absolute sums over spatial and angular
frequencies. For an extracted coefficient the factors whose
coefficient is taken are omitted from this norm.

\begin{proposition}[Expansion in the large frequency]\label{prop:labels}
The envelopes and the nonlinear frequency shifts have holomorphic
extensions in $t$ to $|t|\le\eta/(2K_o)$. At order $j$ their
dependence on the ratios $c_i$ is in the span of products of
$j$ factors of the form $c_i^{-1}$ or $(c_i-c_k)^{-1}$,
$i\ne k$. On the half-disc the error on retaining orders
$0,\ldots,j-1$ is bounded by $C_j(K_o|t|/\eta)^j$ in the
absolute series norm. These estimates hold on a sufficiently
small absolute ball, also after extracting a fixed number of
new variables. They persist at each fixed order if we vary
the old actions to keep the old gauged velocities $\Omega_a$ fixed
near a list of positive old actions, with constants allowed
to depend on the old list.

For the field with new net index $l$, the vanishing order
is at least $b_\sigma(l)$, including in the presence of matched
new pairs. For the monomial with no such pairs the coefficient
of $t^{b_\sigma(l)}$ is
\begin{equation}\label{eq:string}
 \begin{aligned}
 &W_\sigma(l;c)\,U_o^{(\sigma-q)_+}\,
                        \bar U_o^{(q-\sigma)_+},\\
 &W_\sigma(l;c)=(-1/2)^h
   \sum_{\rm orders}\prod_{a=1}^h
       \frac{1}{(p_a-v_a)(p_{a+1}-v_a)},\qquad 2h=b_\sigma(l).
 \end{aligned}
\end{equation}
Here $x_+=\max(x,0)$. To form the two multisets in the sum,
take $|l_i|$ copies of $c_i$ with sign $\operatorname{sgn}(l_i)$
and append $|\sigma-q|$ zeros with sign $\operatorname{sgn}(\sigma-q)$.
Use all distinct orderings $p_1,\ldots,p_{h+1}$ of the entries
of sign $\sigma$ and $v_1,\ldots,v_h$ of the entries of opposite
sign. Formula \eqref{eq:string} uses ordinary monomial coefficients.

At a single vacant label $n$, $|n|\ge4K_o$, define
\[
 (f_n,h_n)=e^{-inx}\left.\partial_{z_n}(W,\bar W)\right|_{z_n=\bar z_n=0}.
\]
With $V=2(|U_o|^2-M)$ and $D^{-1}$ the inverse of $D$ on
mean-zero functions, extended by zero on constants, we have
\begin{equation}\label{eq:vactrue}
\begin{aligned}
 f_n&=1-\tfrac{1}{2n}D^{-1}V+O((K_o/|n|)^2),\\
 h_n&=-\bar U_o^2/(2n^2)+O((K_o/|n|)^3),\\
 \chi_n&=(A-B)/n^2+O((K_o/|n|)^3),\\
 A&=\langle(|U_o|^2-M)^2\rangle,\qquad
 B=\langle |U_o|^4\rangle/2 .
\end{aligned}
\end{equation}
The averages are over space and all old angles.
\end{proposition}

\begin{proof}
Every inverse difference involving a new label is, up to sign,
$t/(c_i-tk)$ for an old label $k$, or $t/(c_i-c_j)$.
Both have modulus at most one on the stated disc. The numerical
coefficient bounds of Proposition~\ref{prop:axial} give
holomorphy by absolute summation. Expanding
\[
      \frac{t}{c_i-tk}=\sum_{j\ge1}k^{j-1}c_i^{-j}t^j
\]
proves the assertion on ratios. Cauchy's estimate on the disc
gives the remainder on the half-disc. Extracting $b$ variables
from a tensor of degree $d$ costs at most $C_b(1+d)^b$, which
is absorbed by a smaller absolute radius. One may also include
an absolute exponential weight on the angular indices if the
weighted input list is still small. For the shifts the queried
frequency is included in the list of labels, reusing its index
if it already occurs.

The assertion with prescribed velocities concerns the equations
$\chi_a(I)=\chi_a(I^o)$ on the old support, with $I^o$ the
initial old actions. By \eqref{eq:twistlocal} they determine
the old actions analytically for small new actions. More
explicitly the partial fraction estimates on the disc bound
all action derivatives of fixed order on a smaller ball,
and the derivative restricted to the old variables is a
small perturbation of $-\mathrm{Id}$. The new radii can be
chosen small enough to keep the old actions in a complex
neighborhood of the given positive list throughout the disc.
The square roots for the old field are then taken on the
branch positive at the original list. At $t=0$ every mixed
term of \eqref{eq:axF} vanishes because its tree contains an
edge joining the two sets of labels. Thus the derivative in
each successive implicit equation is the same old inverse
problem, independent of the ratios. Products contributing to
order $j$ have total order $j$ and lie in the stated span.
This adjustment depends on the new variables through their
actions, so it cannot alter a coefficient without matched
new pairs.

\paragraph{The order of vanishing.}
Work first at generic rational ratios and let $P$ run through
integer multiples of their common denominator. At a fixed
monomial write $l_o$ for the old signed counts and
$k_o=\sum_a a(l_o)_a$. In the equation for $W_\sigma$ the
kinetic multiplier is the signed sum of the input squares
minus $\sigma$ times the square of the spatial output.
After multiplication by $t^2$ it becomes
\[
 d_\sigma(l)-2t\sigma(l\cdot c)k_o+
 t^2\Big(\sum_a a^2(l_o)_a-\sigma k_o^2\Big),\qquad
 d_\sigma(l)=\sum_i l_i c_i^2-\sigma(l\cdot c)^2 .
\]
More explicitly the field equation is
\[
 \left(\sum_i l_i\Omega_{n_i}+\sum_a(l_o)_a\Omega_a
      -\sigma(l\cdot n+k_o)^2\right) W_{\sigma;l,l_o}
 =\sigma[W_\sigma^2W_{-\sigma}-2M_{\rm tot} W_\sigma]_{l,l_o},
\]
where the subscripts select angular indices with their radial
series and $M_{\rm tot}$ is the mass including the new actions.
After multiplication by $t^2$ and removal of the spatial
exponential this is an identity of Taylor series since it
holds along a sequence tending to $t=0$. The polynomial $d_\sigma(l)$
vanishes identically only for $l=0$ or $l=\sigma e_i$.
Indeed all mixed coefficients can vanish only when at most
one $l_i$ is nonzero, and the remaining coefficient is then
$l_i-\sigma l_i^2$. These exceptional indices are exactly
those with $b_\sigma(l)=0$.

All the linear terms other than $d_\sigma(l)$ carry a positive
power of $t$ and preserve the net. This includes multiplication
by action shifts and by the mass, both accompanied by $t^2$.
For a cubic product with signs
$(\sigma_1,\sigma_2,\sigma_3)=(\sigma,-\sigma,\sigma)$
and $l^{(1)}+l^{(2)}+l^{(3)}=l$ we have
\[
 \begin{aligned}
 2+\sum_{a=1}^3 b_{\sigma_a}(l^{(a)})
  &=\sum_a |l^{(a)}|_1+\sum_a|q_a-\sigma_a|-1\\
  &\ge |l|_1+|q-\sigma|-1=b_\sigma(l),
 \end{aligned}
\]
where $q_a=\sum_i l_i^{(a)}$. Induction on the Taylor order
therefore proves the vanishing, since the cubic coefficient
at a given order uses three fields at strictly lower orders.
For any fixed bound on the degree only finitely many nonzero
polynomials $d_\sigma$ have to be avoided in this argument.
The coefficients have poles only at $c_i=0$ and $c_i=c_j$,
so rationality extends the vanishing to exact kinetic
resonances as well. Applying the maximum principle to each
normalized tensor divided by $t^{b_\sigma(l)}$ gives the
factor $(2K_o|t|/\eta)^{b_\sigma(l)}$ in its bound.

\paragraph{The derivative at a vacant label.}
The case $l=\sigma e_i$ supplies the initial coefficient in
the recursion for \eqref{eq:string}. At a single vacancy let
$T$ denote the old angular transport. Differentiating the
gauged equation in $z_n$ and removing the carrier gives
\begin{equation}\label{eq:vaccol}
 \begin{aligned}
 (iT-2nD-D^2+\chi_n) f_n&= V f_n+U_o^2 h_n,\\
 (iT+2n^2+2nD+D^2+\chi_n) h_n&=-V h_n-\bar U_o^2 f_n .
 \end{aligned}
\end{equation}
The derivative of the mass vanishes at $z_n=0$. The different
kinetic signs account for the term $2n^2$ in the second line.
We write $f_n=\sum_{j\ge0}n^{-j} f^{(j)}$ and use the same
superscript convention for $h_n$ and $\chi_n$.

The lower component starts at order two by the vanishing
estimate. The coefficient of $n$ in the upper equation gives
$Df^{(0)}=0$. Since the spatial mean of $V$ vanishes at every
phase, the spatial average at order zero yields
\[
                (iT+\chi^{(0)})f^{(0)}=0.
\]
The angle mean of $f^{(0)}$ is close to one, so averaging in
the angles gives $\chi^{(0)}=0$. Thus $T f^{(0)}=0$.
This identity holds before fixing any velocities, on an open
neighborhood of old actions. For a nonzero angular index
$l_o$, the function $l_o\cdot\Omega$ is not identically zero
there by \eqref{eq:twistlocal}. Its product with that harmonic
of $f^{(0)}$ vanishes identically, hence the harmonic vanishes
by analyticity. This proves angle independence even at resonant
values of the old velocities.

The coefficient of $I_n$ in the primitive identity
\eqref{eq:axprimitive} is
\[
                  \langle |f_n|^2-|h_n|^2\rangle=1 .
\]
In fact the two harmonics linear in the vacant variables
have opposite counts at $n$, and the harmonics independent
of its phase have count zero. Reality of the constant
coefficient and nearness to one give $f^{(0)}=1$.
The nonconstant spatial part of $f^{(1)}$ is now
$-D^{-1}V/2$. Since $\int V D^{-1}V=0$ by integration
by parts, the spatial average at order $n^{-1}$ gives
$iT\int f^{(1)}+\chi^{(1)}=0$. Thus $\chi^{(1)}=0$
and $\int f^{(1)}$ is angle independent by the same
argument. Its real part vanishes by the primitive identity
and it is real by the coefficient normalization. The lower
equation gives $h^{(2)}=-\bar U_o^2/2$.

To read off the shift, divide the upper equation by $f_n$,
which is close to one, and average. The means of the angular
and spatial derivatives of $\log f_n$ vanish. Since
$D^2 f_n/f_n=D^2\log f_n+(D\log f_n)^2$, this gives
\[
 \chi_n=\langle (D\log f_n)^2+U_o^2 h_n/f_n\rangle .
\]
At order $n^{-2}$ the two terms are $\langle V^2\rangle/4$
and $-\langle |U_o|^4\rangle/2$. The holomorphic bounds
give the stated errors in \eqref{eq:vactrue}. Conjugation
gives the other unit coefficient.

\paragraph{The alternating sum.}
For the coefficient with no matched pairs, a contribution at
order $b_\sigma(l)>0$ must be an equality case of both triangle
inequalities above. There are therefore no cancellations at
any new index, and the old charge $\sigma-q$ splits into
three charges of the same weak sign. Equivalently the augmented
list with the appended zeros is partitioned into three smaller
lists of respective charges $\sigma,-\sigma,\sigma$. A single
appended zero contributes $U_o$ or $\bar U_o$, and a single
new variable contributes one by the preceding calculation.
This proves the field factors in \eqref{eq:string}.

For the numerical factor, take one ordering
$p_1,v_1,p_2,v_2,\ldots,v_h,p_{h+1}$ and write
$K'=\sum p_a-\sum v_a$. Direct expansion gives
\begin{equation}\label{eq:twoedges}
 \sigma d_\sigma(l)=\sum p_a^2-\sum v_a^2-(K')^2
   =-2\sum_{1\le i\le j\le h}(p_i-v_i)(p_{j+1}-v_j).
\end{equation}
One way to see the last identity is to add $-v_h+p_{h+1}$
to the alternating sum of length $2h-1$. The change of the
quadratic expression is
$-2(p_{h+1}-v_h)\sum_{i\le h}(p_i-v_i)$, exactly the part
with $j=h$.

In the field equation, after multiplication by $\sigma$,
the leading multiplier is $\sigma d_\sigma(l)$ and the
cubic coefficient has sign $+1$. Multiplying a term of
\eqref{eq:string} by \eqref{eq:twoedges} cancels two
denominators. In the alternating list this cuts the edges
between $p_i,v_i$ and between $v_j,p_{j+1}$. The three
remaining sublists start and end with signs
$\sigma,-\sigma,\sigma$, respectively. Reading the middle
one with the opposite sign convention reverses an even
number of edge signs. The numerical factor becomes
$(-1/2)^{h-1}$, exactly the product required for these
three sublists. Conversely any ordered triple of terms
in the cubic convolution concatenates to one ordering
with two specified cuts. This remains a bijection for
repeated entries of like sign, since the cuts are specified
by their positions and the orders within a sublist are
distinct multiset orders. For example, with two distinct
positive ratios $p_1,p_2$ and one negative ratio $v_1$
the coefficient for sign $+$ is
$-1/((p_1-v_1)(p_2-v_1))$. When the positive entries
coincide there is a single ordering and the numerator is
$-1/2$.

This verifies the recursion by induction at generic ratios.
The only denominators in the resulting formula are differences
of opposite-sign entries, which cannot vanish for the permitted
unpaired lists. Rationality extends the identity to every
allowed tuple, including those for which $d_\sigma(l)=0$.
\end{proof}

\paragraph{The sign of the shift at a vacant label.}
For later use the coefficient $\kappa=A-B$ in
\eqref{eq:vactrue} is strictly negative on every
nonzero sufficiently small axial input. More precisely,
on the absolute chart for real nonnegative actions,
\begin{equation}\label{eq:vackappa}
 \kappa=B-M^2
       =-\tfrac12\sum_a I_a^2+
             O\left(\|I\|_\infty\sum_a I_a^2\right).
\end{equation}
Here the space mean of $|U_o|^2$ equals $M$ for
every phase, so $A=2B-M^2$. Write the gauged axial
Hamiltonian as $h=\sum_{j\ge1}h_j$ by action degree.
Averaging the canonical one-form on the gauged flow
gives
\[
 \sum_a I_a\Omega_a
 =\av{|\partial_x U_o|^2+|U_o|^4}-2M^2 .
\]
Indeed this is the second formula in
\eqref{eq:axprimitive} multiplied by the velocities and
summed. Subtract the Hamiltonian, averaged in the same
way. Thus $\kappa=(\mathcal E-1)h$. At degree two
$h_2=-\sum_a I_a^2/2$. For $j\ge3$ use the bound \eqref{eq:treehessian} on two marked
leaves of $h_j$. Euler's identity twice gives
\[
 (j-1)|h_j|
 \le j C^j\|I\|_\infty^{j-2}
         \sum_{a,b} I_a I_b w(a-b)
 \le j C^j\|I\|_\infty^{j-2}\|w\|_1\sum_a I_a^2 .
\]
The calculation first uses a finite list in the chart.
Its bound on $(\mathcal E-1)h$ uses only small total
action and extends by continuity to the corresponding
$\ell^1$ action ball. The identity with the field average
in \eqref{eq:vackappa} extends by truncation on the
original absolute ball of the radii. In particular a lower
bound on the magnitude at a fixed nonzero input persists
on a sufficiently small neighborhood, independently of
any increase of the support by small extra radii.

\subsection{A transverse equation with increasing period}\label{sec:glance}
We turn to the transverse equation after removal of a vertical
kinetic oscillation. It will be important to control the inverse
on a finite Fourier section as both the period of the axial field
and the dimension of the section tend to infinity. We obtain a
direction of variation of several axial actions for which the
derivative is definite on the entire subspace of small eigenvalues.
The mechanism is a pole in one coefficient with an angle index of
length three. The coefficient identities of
Propositions~\ref{prop:axial} and~\ref{prop:labels} allow us to
compute its residue. The resulting exponent in the inverse bound
is independent of the dimension.

We begin with a finite axial motion $U_o$ on a fixed nonempty
support $F$ in the coordinates of Proposition~\ref{prop:axial}.
The old actions vary in a compact subset of the positive part
of the chart, and the phases are arbitrary. For a large integer
$J$ suppose that
\begin{equation}\label{eq:oldmesh}
 \Omega_a\in\rho+Q^{-1}\Z\quad(a\in F),\qquad
 Q\in\N,\quad Q\le J^{C_0},\quad
 |\rho|\le1,\quad\dist(\rho,Q^{-1}\Z)\ge J^{-C_0}
\end{equation}
with $C_0$ fixed. By phase equivariance $W=e^{i\rho t}U_o$
is periodic in time with period $2\pi Q$. Use probability
measures on the space and time circles, the operators
$D_x=-i\partial_x$, $D_t=i\partial_t$, and the basis
$e^{ipx-ijt/Q}$. Write $P_x$ for spatial averaging. On this
cylinder
\begin{equation}\label{eq:nodrop}
 M=P_x|W|^2\ge c_0>0,\qquad
 \sum_{p,j}e^{c(|p|+|j|/Q)}|\widehat W(p,j)|\le C .
\end{equation}
The first bound follows from conservation of mass in the
chart. For the second, each old factor contributes a bounded
amount to $|p|+|j|/Q$ since $F$ is fixed, and the Taylor series
converges absolutely with a margin. Both constants are uniform
in the period.

To vary the transverse equation we add a finite number of
axial coordinates, called probes, at sites
\[
 n_i=R x_i,\quad 0\le i\le d,\qquad x_0=1,\quad
 2<x_i<3\quad(i>0),\qquad R=\exp(c_*J+o(J)),\quad c_*>0 .
\]
The $n_i$ are integers. The ratios stay a fixed distance from
one another and the free ratios stay in a compact subinterval
of $(2,3)$. Denote the radii by $u_i$ and their squares by
$y_i$. We keep all old $\Omega_a$ fixed, using
\eqref{eq:twistlocal} to adjust the old actions.

Let $U$ be the field in the frame of $W$, with the probes
included. Thus $U$ is obtained by applying $\Psi$ to the
adjusted old coordinates rotating at $\Omega_a-\rho$, and
to $u_i e^{-i\varphi_i}$ at the probes. The new angles
$\varphi_i$ are independent variables, with velocity
$\Omega_{n_i}-\rho$. Let $M_U$ be the new mass. The upper
diagonal entry of the transverse equation after removal of
the vertical kinetic frequency, in the same frame, is
\[
 i\left(\partial_t+\sum_i(\Omega_{n_i}-\rho)
                           \partial_{\varphi_i}\right)
             +\rho-D_x^2-2(|U|^2-M_U).
\]
The other entries of the linearization will be treated in
Section~\ref{sec:oldblock}. It is convenient to use the basis
\[
       e^{i(p+h\cdot n)x-ijt/Q-i h\cdot\varphi},
       \qquad p,j\in\Z,\quad h\in\Z^{d+1}.
\]
In particular $p$ measures the horizontal frequency relative
to the carrier of the angle index $h$. With $\Omega_n$ the
vector of probe velocities and $\mathbf1$ the vector of ones,
the Hermitian matrix in this basis is
\begin{equation}\label{eq:probeoperator}
 \mathcal L=\diag\{j/Q+\rho+h\cdot(\Omega_n-\rho\mathbf1)-
                   (p+h\cdot n)^2\}-2(|U|^2-M_U).
\end{equation}
The second term acts by convolution in these indices. Projection
onto the rectangle
\[
           |p|\le J^D,\qquad |j|/Q\le J^{3D}
\]
is denoted by $\Pi_o$. Write $\Pi$ for the additional restriction
$|h|_1\le H$, including the two old restrictions. A fraction of
the old rectangle means the concentric rectangle with both
bounds multiplied by that fraction. We take $D>4C_0+20$ fixed.
The integer $H$ can be as large as required in the later
approximation.

\begin{proposition}[A spectral gap on the time circle]\label{prop:probe}
Fix an integer $B_r\ge100$. There are a fixed number $d$, and
finite integers $B'>B_r$ and $q$ depending only on $B_r$, with
the following property. At each fixed $H\ge6$, for all large
$J$, one can choose ratios as above and positive radii
\[
 u_0=R^{-B_r},\qquad R^{-B'}\le u_i\le2R^{-B'}
                         \quad (i>0),
\]
so that $\|(\Pi\mathcal L\Pi)^{-1}\|\le R^q$ in the Euclidean
operator norm on the section.
The choice of the probe actions may depend on the
initial phases of the old motion.
Given a positive integer
$\ell=o(R)$ dividing $R$, the $n_i$ may all be taken in
$\ell\Z$. One may in addition avoid any fixed finite collection
of proper algebraic conditions on the free ratios, with positive
margins independent of $J$. For data supported in
$|p|\le J^D/4$, $|j|/Q\le J^{3D}/4$, the solution on the section
has norm on the outer half of either old interval bounded by
$R^q e^{-cJ^2}$ times the data norm, for some $c>0$.
The same conclusions hold in the Hilbert norm with any additional
diagonal weight $R^{b|h|_1}$, $0\le b\le3$.
\end{proposition}

\begin{proof}
The block $h=0$ contains the old transverse problem. We first
eliminate its complement, keeping this block intact even if it
is singular. The resulting Schur complement $K$ is a function
of the new actions. We will combine its first derivatives to
isolate a negative square. The last part of the proof shows
that this square controls the norm of every approximate null
vector of $K$.

Set $z=1/R$ for this proof. Norms without subscripts are
$L^2$ norms for functions, or their induced operator norms.
The notation $\av{f}$ denotes the space--time average and
$\langle f,g\rangle=\av{\bar f g}$. All polynomial bounds
$J^C$ below are $o(z^{-\eps})$ for every fixed $\eps>0$.
For a matrix indexed by $(p,j,h)$ we also use the maximum of
the absolute row and column sums after multiplying each
entry, from $(p',j',h')$ to $(p,j,h)$, by
\begin{equation}\label{eq:distweights}
     \exp\big\{\lambda(|p-p'|+|j-j'|/Q)\big\}
                        R^{b|h-h'|_1}.
\end{equation}
Here $\lambda>0$ is a sufficiently small fixed number and
$0\le b\le3$. The triangle inequality gives submultiplicativity.
By Cauchy--Schwarz in each row followed by summation in the
columns, this bound controls the operator norm after conjugation
by the diagonal weight $R^{b|h|_1}$. We can decrease $\lambda$
a finite number of times.

\subsubsection{The blocks with nonzero angle index}

At $u_i=0$ the matrix is diagonal in $h$. Let $\mathbf e_i$
denote a coordinate vector. We always choose the ratios with
\[
 d_h=\sum_i h_i x_i^2-\left(\sum_i h_i x_i\right)^2\ne0,
       \qquad 0<|h|_1\le H,\quad h\ne\mathbf e_i .
\]
These are proper conditions even with $x_0=1$, by homogeneity
and the coefficients of the mixed terms. We will include them
when making the final choice of ratios. For such $h$ the
leading scalar $R^2 d_h$ dominates the rest of the block, of
size $O(J^C R)$. Expansion about this scalar gives an inverse
of size $O(z^2)$ in the sums \eqref{eq:distweights} and a
power series in $z$ to any fixed order, with polynomially
bounded coefficients.

For $h=\mathbf e_i$, the leading scalar vanishes. With
$n=n_i$, the block at zero probe actions is the compression of
\begin{equation}\label{eq:singleop}
    H_n=D_t-2nD_x-D_x^2-V+\chi_n,\qquad V=2(|W|^2-M).
\end{equation}
Here and below $\chi_n$ in this block is evaluated at the
vacant label. We use $P_{00}$ for the projection onto the
joint constant. On $1-P_x$ we can invert first by $(-2n D_x)^{-1}$,
with a geometric series of ratio $O(J^C z)$, since $D_x^2$
and $D_t$ have polynomial norm on the section. On $P_x-P_{00}$
the unperturbed inverse $D_t^{-1}$ costs at most $Q$.
The Schur complement on this space differs from $D_t$ by
$O(J^C z)$, since $P_x V P_x=0$, the correction from the
first elimination is $O(J^C z)$, and $\chi_n=O(z^2)$ by
\eqref{eq:vactrue}. This gives a polynomial bound for the
inverse of the compression off the joint constant. Denote it
by $C_n$, extended by zero on the constant. Both geometric
series, including their Taylor coefficients to fixed order
in $1/n$, have polynomial bounds in \eqref{eq:distweights}.

There is just one scalar left to determine. Put
\begin{equation}\label{eq:sgdef}
    g_n=1-C_n\Pi_o H_n1,\qquad s_n=\av{H_n g_n}.
\end{equation}
Then $\Pi_o H_n g_n=s_n\,1$ and $\av{g_n}=1$. In particular
$s_n$ is real. If it is nonzero, block inversion gives
\begin{equation}\label{eq:singleinverse}
   (\Pi_o H_n\Pi_o)^{-1}
       =C_n+s_n^{-1}g_n\langle g_n,\,\cdot\,\rangle .
\end{equation}
We will prove
\begin{equation}\label{eq:singleleading}
 \begin{aligned}
 g_n&=1-\frac{D_x^{-1}V}{2n}
                       +O(J^C z^2+e^{-cJ^2}),\\
 s_n&=\frac{-B+O(e^{-cJ^2})}{n^2}+O(J^C z^3),\qquad
               B=\tfrac12\av{|W|^4}\ge M^2/2 .
 \end{aligned}
\end{equation}
The first formula compares a vector in the section with a
function on the full cylinder by extension by zero. The
inverse $D_x^{-1}$ kills the spatial mean.

\paragraph{Averages of the quartic Hamiltonian.}
The coefficient of $\chi_n$ in \eqref{eq:vactrue} involves an
average over all old phases. The average in
\eqref{eq:singleleading} is taken on the particular periodic
motion. To relate the two, let $\mathcal S$ be the radial
primitive in the proof of \eqref{eq:axprimitive}, with
$d\mathcal S=\Psi^*\alpha-\alpha$ and $\mathcal S(0)=0$.
It is invariant under common phase rotations, by invariance
of the one-forms and uniqueness of the normalized primitive.
The chart estimates bound it uniformly on the old family.
Evaluation of the forms along $U_o=e^{-i\rho t}W$ gives
\[
 P_x\big(|\partial_x U_o|^2+|U_o|^4\big)-2M^2
             =\sum_{a\in F}\Omega_a I_a+\dot{\mathcal S}.
\]
Subtract the gauged Hamiltonian
$P_x(|\partial_x U_o|^2+|U_o|^4/2)-M^2$, which is a function
of the actions. The result is
\begin{equation}\label{eq:quarticperiod}
             B(t)=\tfrac12 P_x|W|^4=B+\dot{\mathcal S}.
\end{equation}
Indeed the derivative averages to zero over the full angle
torus. It also averages to zero in one period, since the
initial and final coordinates differ only by a common phase.
This gives the equality of the two averages even for rationally
related angular velocities.

\paragraph{Calculation of the scalar.}
Consider first the formal equation $H_n g=s$ on the full
cylinder, with $g=1+\sum_{r\ge1} n^{-r}g_r$, $\av{g_r}=0$,
and $s=\sum_{r\ge0} n^{-r}s_r$ scalar. At order zero
\[
                      -2D_x g_1-V=s_0.
\]
It follows that $s_0=0$ and $(1-P_x)g_1=-D_x^{-1}V/2$.
The next spatial mean equation gives
$D_t P_xg_1=s_1+P_x(Vg_1)$. The product on the right has
zero spatial mean since $P_x V=0$ and
$P_x(V D_x^{-1}V)=0$ by integration by parts. Thus $s_1=0$,
$P_xg_1=0$. More generally the spatial mean equation at order
$r$ determines $s_r$ by averaging in time and then $P_x g_r$
by $D_t^{-1}$ on mean-zero functions. The nonconstant part
of $g_r$ is already known and $P_x V P_x=0$. The remaining
equation determines $(1-P_x)g_{r+1}$. All fixed coefficients
have polynomial bounds on a slightly smaller analytic width
by \eqref{eq:nodrop} and $Q\le J^{C_0}$.

As in the calculation of the vacant column, division by $g$
and integration of derivatives of $\log g$ give
\[
          s\,\av{1/g}=\chi_n-\av{(D_x\log g)^2}.
\]
Here $D_x g_1=-V/2$. Since
$\av{V^2}/4=2B-M^2$ by \eqref{eq:quarticperiod}, the term
$A$ of \eqref{eq:vactrue} cancels exactly, leaving $s_2=-B$.

The compression requires some care at the first two orders.
Write $g_r^\Pi,s_r^\Pi$ for the Taylor coefficients of
\eqref{eq:sgdef} in $1/n$, with the section fixed. Its
order-zero vector is exactly $1$, and $s_0^\Pi=0$. The
spatially nonconstant part of the first correction is
$-\Pi_o D_x^{-1}\Pi_o V/2$. Thus $s_1^\Pi=0$ as well, since
\[
                     \av{V\Pi_o D_x^{-1}\Pi_o V}=0
\]
by bilinear antisymmetry and symmetry of the rectangle.
The corresponding spatial integral at a \emph{given time}
can have a small nonzero value. We will keep its effect.

In fact at every fixed order
\begin{equation}\label{eq:columnclip}
       \|g_r^\Pi-g_r\|+|s_r^\Pi-s_r|\le C_r e^{-c_rJ^2}
                  \qquad (r\ge1).
\end{equation}
To see this, insert the projected formal series into the
finite equation off the joint constant. All multipliers
commute with the projection, so the error at each known
order is $\Pi_o V(1-\Pi_o)g_r$, up to sign and removal of the
constant. Its absolute sum is exponentially small by the
analytic bound on $g_r$. Taking one extra order in the trial
series accounts for the factor $nD_x$. Applying the Taylor
coefficients of $C_n$ loses only powers of $J$. This proves
the vector comparison, and the constant equation gives the
scalar one. The same proof works in absolute sums with a
smaller exponential weight centered at $(0,0)$.

This proves \eqref{eq:singleleading}. In particular the
reciprocal of $s_n$ starts at order $n^2$ on the actual
section. Its expansion is in $1/n$ with coefficients
independent of the ratio in $n=R x_i$. The rank-one term
of \eqref{eq:singleinverse} has the bound $J^C z^{-2}$ in
\eqref{eq:distweights}, since both its row and its column
are exponentially localized at $(0,0)$. To see directly that
division gives remainders of the asserted size, the two
geometric series defining $C_n$ converge with polynomial bounds
on $|1/n|\le J^{-C_1}$ for a fixed large $C_1$, also for complex
$1/n$. After removing the double zero of $s_n$ we can shrink
that radius by a further fixed power of $J$ to bound the
variation by $B/2$ using Cauchy's estimate. Since
$|s_2^\Pi|=B+O(e^{-cJ^2})$, the quotient is then bounded
away from zero. The adjoint row in the real-parameter formula
is continued by conjugating its Taylor coefficients.

\subsubsection{Reduction to the old indices}

Let $T$ be the set of retained $h\ne0$. Denote by $D_T$ the
direct sum of their blocks at zero probe radii. For
$|u_i|\le2z^{B_r}$ the variation of the bounded part of
\eqref{eq:probeoperator}, including the nonlinear diagonal,
is at most $J^C z^{B_r-3}$ in \eqref{eq:distweights}.
Indeed a change of index $h-h'$ requires at least
$|h-h'|_1$ probe factors. The angular weight is absorbed
by replacing $|u_i|$ by $R^3|u_i|$ in the absolute chart
estimates, and all old actions are analytic functions of
the new ones. The bound on $D_T^{-1}$ therefore persists
for $(\mathcal L_{TT})^{-1}$ by a geometric series. We
suppress the rectangular projections in block subscripts.
The old matrix is
\begin{equation}\label{eq:oldschur}
 K=\mathcal L_{00}-
            \mathcal L_{0T}(\mathcal L_{TT})^{-1}\mathcal L_{T0},
 \qquad L_0=D_t+\rho-D_x^2-V .
\end{equation}
Every term that starts and ends at $h=0$ uses equal numbers
of the two signs at each probe. In the estimates for $K$
we can take $b=0$ since the endpoint indices vanish.
The direct change of $\mathcal L_{00}$ is of second order
in the radii and each off-diagonal block contributes at
least one radius. We obtain
\begin{equation}\label{eq:oldKclose}
       K-\Pi_o L_0\Pi_o=O(J^C z^{2B_r-2})
\end{equation}
in the exponentially weighted sums on the old indices.

\paragraph{Localization near a small eigenvalue.}
A small eigenvalue of $K$ can only come from the interior of
the rectangle. More precisely, write $f_{\rm out}$ for the
part outside its inner half. We claim that
\begin{equation}\label{eq:Kboundary}
     \|f_{\rm out}\|\le J^C\|K f\|+e^{-cJ^2}\|f\|.
\end{equation}
Put $D_0=D_t+\rho-D_x^2$, so $|D_0|^{-1/2}$ has norm at
most $J^{C_0/2}$ by \eqref{eq:oldmesh}. On the exterior of
the inner eighth the compression of
$|D_0|^{-1/2} V |D_0|^{-1/2}$ is $o(1)$ in the exponential
sums. In fact transfers $(p',j')$ of length
$|p'|+|j'|/Q>J^2$ are exponentially small on a smaller
width. All remaining transfers have $p'\ne0$ because
$P_x V=0$. If $|p|>J^D/9$, the two diagonal entries differ by
\[
                    j'/Q-2pp'-(p')^2
\]
of modulus $\gtrsim J^D$. At least one therefore has
modulus $\gtrsim J^D$ and the other is bounded below by
$J^{-C_0}$. If $|p|\le J^D/9$, the time frequency on this
exterior is $\gtrsim J^{3D}$ and dominates the spatial
square. In either case there is a gain in the product of
the two half powers. The error in \eqref{eq:oldKclose}
remains $o(1)$ after multiplication by both half powers.

Let $P$ project onto this exterior. Factoring out the half
powers of $|D_0|$ on its two sides leaves the diagonal sign
of $D_0$ plus an $o(1)$ perturbation. Hence $(PKP)^{-1}$
on $\ran P$ has a polynomial bound in the exponential sums.
In
\[
 Pf=(PKP)^{-1}PK f-(PKP)^{-1}P K(1-P)f
\]
the second operator connects the inner eighth to the
exterior of the inner half at a distance $\gtrsim J^D$.
Its norm between these sets is $O(e^{-cJ^2})$, which proves
\eqref{eq:Kboundary}. The same argument applies with any
two fixed nested fractions in place of $1/8,1/2$. This
will also give the localization for sources in the inner
quarter, by using a first cut outside that quarter.

\subsubsection{A pole in the derivative of the Schur complement}

On setting $b=0$ in \eqref{eq:distweights} we can use the
geometric series for $(\mathcal L_{TT})^{-1}$ even on the
complex polydisc $|u_i|\le z^4$. Its bound is $J^C z^{-2}$,
since the variation of the matrix is then $O(J^C z^4)$.
The analytic continuation is in the radii, using the same
$u_i$ on the two signs. Balance of the signs on every
return to $h=0$ gives analyticity of $K$ in $y_i$ for
$|y_i|\le z^8$. Its norm there is bounded by $J^C z^{-2}$.

Fix $i>0$. Evaluate $\partial_{y_i}K$ at $y_j=0$ for
$j>0$, leaving $y_0$ free. This calculation involves just
the probes $i,0$. The two ratios are denoted by $\xi,1$,
respectively. We will combine the values at the actual
$\xi=x_i\in(2,3)$ to take a residue at $\xi=3/2$ of
certain rational coefficients. The inverse matrix itself
will only be needed at the actual ratios. The benefit of
taking the residue is that many larger terms in the derivative
are regular at $3/2$. A single linear combination of evaluations
will annihilate these terms without having to estimate their
quadratic forms on the small spectral subspace.

The choice of $3/2$ is suggested by the simplest way two
large carriers can produce a third kinetic resonance.
For one copy of the first carrier and $j$ conjugate copies
of the second, the leading mismatch, divided by $R^2$, is
\[
        \xi^2-j-(\xi-j)^2=j(2\xi-j-1).
\]
At $j=1$ its zero is just a collision of the two carriers.
At $j=2$ the zero occurs at distinct carriers, so the axial
coefficients are regular there. A return to angle index zero
through this new resonance requires three factors on the way
in and three on the way back. This explains why we shall keep
terms through degree six in the radii.

Here is the source of the rational dependence. Write
$C_T=D_T-\mathcal L_{TT}$ and $B_T=-\mathcal L_{T0}$. For
real radii, the return subtracted in \eqref{eq:oldschur} is
\begin{equation}\label{eq:probeexpand}
 B_T^* D_T^{-1}\sum_{m\ge0}(C_T D_T^{-1})^m B_T .
\end{equation}
Each term in a fixed block of this product can be described
by its successive angle indices. A change of index by $h$
requires degree at least $|h|_1$ in the radii. The factors
$C_T,B_T$ all have positive degree. Consequently, at total
degree $k$ there are at most $k$ such factors and at most
$k+1$ inverses at zero radii. The angle indices encountered
have length at most $k$.

The coefficients of the positive degree factors have the
expansions in $z$ from Proposition~\ref{prop:labels}, also
with the old velocities held fixed. The indices $p,j$ range
over the same rectangle for each $h$. For a block with
$d_h\ne0$ we expand the inverse at $z^2/d_h$. The inverse
for $\mathbf e_i$ has the expansion in $z/\xi$ given by
\eqref{eq:singleinverse}, and the one for $\mathbf e_0$ uses
$z$. Thus at degree $k$ every entry has a Laurent expansion
starting no earlier than $z^{-2k-2}$, with rational coefficients
in $\xi$. On compact sets of ratios satisfying the exclusions,
the coefficients have norm at most $J^C$ and the error after
any fixed order is bounded by $J^C$ times the first omitted
power. Indeed the geometric series for the closed inverses
use only polynomial norms of $D_x,D_t$ on the rectangle, and
Proposition~\ref{prop:labels} gives the required remainders
for the other factors. Here expansions at a fixed section
are estimates for the actual sequence $z=1/R$, with $J$
sufficiently large for each prescribed order.

\paragraph{Which paths contribute to the residue?}
Consider the coefficients of $1,y_0,y_0^2$ in
$\partial_{y_i}K$. Their degrees before differentiation are
$2,4,6$ in the radii. An index $(a,b)$ in the order $(i,0)$
along any of these paths satisfies $|a|\le1$, $|b|\le2$,
since the total list uses at most one of each sign at $i$
and two of each sign at $0$. The field coefficients and
the nonlinear shifts have no pole at $3/2$. A new pole at
that point must therefore come from an inverse with
\[
        a\xi^2+b-(a\xi+b)^2=0,\qquad \xi=3/2 .
\]
The equation is $9a+4b=(3a+2b)^2$. For $a=-1$ its left
side is negative, for $a=0$ it gives $b=0,1$, and for
$a=1$ it gives $b=0,-2$. The old index is never inverted,
and the two positive unit indices have already been treated.
The only possible pole comes from
\[
                 (a,b)=(1,-2),\qquad d_{(1,-2)}=4\xi-6 .
\]
The distance of this index from zero in the sum norm is
three. Since each step costs at least its length in probe
factors, reaching this index and returning costs all six
factors. Thus a pole can occur only at $y_0^2$. On the way in, every
change of index must use only positive factors at $i$ and
negative ones at $0$ and have degree equal to the length
of the change. There can be no intervening step of zero
change. All subdivisions of these three factors into
nonempty steps are allowed. The return uses exactly the
opposite signs.

Let $E(\xi)$ be the sum of the incoming maps up to the
index $(1,-2)$, with $u_i u_0^2$ removed and \emph{before}
applying the inverse at that index. Equivalently one takes
the last factor $B_T$ in \eqref{eq:probeexpand}, followed by
zero, one or two factors $C_T D_T^{-1}$, and extracts this
coefficient in the indicated block. The inverse at $(1,-2)$
will be denoted by $G(\xi)$. The incoming and outgoing paths
are independent and reversal gives the adjoint. Hence the
whole part which can have a pole in $[y_0^2]\partial_{y_i}K$
is given by
\begin{equation}\label{eq:EGE}
       -E(\xi)^*G(\xi)E(\xi),\qquad
       G(\xi)=\frac{z^2}{4\xi-6}\,\mathrm{Id}+O(J^C z^3).
\end{equation}
The minus sign comes from the Schur complement. For rational
continuation of the adjoint we conjugate the scalar coefficients
and keep the indeterminate real. Higher coefficients of $G$
can have poles of higher order. We now determine the order
at which the two copies of $E$ start contributing.

\subsubsection{The contribution of a positive unit index}

An incoming path can pass through $(1,0)$. The loss of $z^{-2}$
in \eqref{eq:singleinverse} is confined to a single row and
column. We use a congruence on the old space to take this
into account. Decompose
\begin{equation}\label{eq:probecong}
       e=e_0+e_1,\qquad e_1\in\C\Pi_o W,\quad
       e_0\perp\Pi_o W,\qquad S_z e=e_0+z^2 e_1 .
\end{equation}
The line is well defined by \eqref{eq:nodrop} for all large
$J$. The reason for its special treatment is that the first
coupling from the old space to the unit index is multiplication
by $2\bar W$ to leading order. Its projection onto the constant
is precisely $2\langle W,e\rangle$. Scaling that direction
by $z^2$ pays for the leading singularity of the inverse.
We use $\mathbf e_i$ for the integer indices to
distinguish them from the two vectors in \eqref{eq:probecong}.

With $n=R\xi$, the first source at $(1,0)$ on input $S_z e$,
after removal of $u_i$, is
\[
                  \Pi_o\big(2(\bar W f_n+W h_n)S_z e\big),
\]
by differentiating $2(|U|^2-M_U)$. Here $f_n$ is the upper
vacant column in \eqref{eq:vaccol}, and $h_n$ denotes the
lower column in the rotating frame. Under the change from
$U_o$ to $W$ the upper envelope stays the same while the
lower is multiplied by $e^{-2i\rho t}$, by their respective
old charges $0,-2$. In particular
\[
 H_n f_n=W^2 h_n,\qquad
 f_n=1+\frac{f_1}{n}+\frac{f_2}{n^2}+\cdots,\qquad
 h_n=\frac{h_2}{n^2}+\cdots ,
\]
where in this calculation $f_r,h_r$ on the right denote
coefficients, $f_1=g_1=-D_x^{-1}V/2$ is imaginary and
$h_2=-\bar W^2/2$.

Let us apply the rank-one part of \eqref{eq:singleinverse}.
The order-zero numerator pairing vanishes exactly because
$\langle W,e_0\rangle=0$. If the section were absent, the
order-one term would also vanish, by $\bar g_1+f_1=0$.
For the actual section, the $z^{-1}$ term in the response
after division by $s_n$ is the constant function of value
\begin{equation}\label{eq:probeedge}
       \frac{2\xi}{s_2^\Pi}
          \av{(\overline{g_1^\Pi}+f_1)\bar W e_0}.
\end{equation}
Its norm is $O(e^{-cJ^2})\|e\|$ by \eqref{eq:columnclip}.
This estimate applies even to an input supported at the
boundary. Indeed the projection in the pairing acts on
$g_n$ and the estimate uses the localized row, with no
projection error estimated on $e_0$ itself.

For the coefficient of $z^2$ in the numerator the same
comparison gives
\[
  2\langle W,e_1\rangle+\xi^{-2}\Gamma(e_0)
                             +O(e^{-cJ^2})\|e\|,\qquad
  \Gamma(e_0)=2\av{\big[\bar W(f_2+\bar g_2+\bar g_1 f_1)
                                       +W h_2\big]e_0}.
\]
All contributions from \eqref{eq:probeedge} to the next
coefficient are exponentially small, as $s_2^\Pi$ stays
away from zero. The complementary inverse $C_n$ at order
zero acts only on spatial constants, by $D_t^{-1}$ off
the joint constant. Thus the order-zero response is, to
the same exponential accuracy, the function of time
\begin{equation}\label{eq:probeB}
 b_\xi(e)=D_t^{-1}(P_x-P_{00})\Pi_o(2\bar W e_0)
          -\frac{2\xi^2\langle W,e_1\rangle+\Gamma(e_0)}{B}.
\end{equation}
The two factors of $\xi$ in the second term come from
$s_n\sim-B z^2/\xi^2$ and the scaling of $e_1$ by $z^2$.
In particular $b_\xi$ is a temporal polynomial in the
old rectangle, of norm at most $J^C\|e\|$.

\paragraph{The constant part of the response.}
A bound for $\Gamma$ independent of the period will be
helpful. The two normalizations of the columns in its
formula are different. The axial column comes from a
canonical transformation, while the column $g$ in the
full-cylinder calculation has average one. Subtracting
$H_n g=s$ from $H_n f_n=W^2 h_n$ first gives
$D_x(f_2-g_2)=0$. Taking the spatial mean at order
$n^{-2}$ and using $P_x V=0$ and $s_2=-B$ gives
\[
        D_t(f_2-g_2)=B-B(t),\qquad
        f_2-g_2=i\mathcal S+\text{constant}
\]
by \eqref{eq:quarticperiod}. This identity removes a
potential factor of $Q$.

To compute the real part of $g_2$, take the difference
of the equation of $g$ multiplied by $\bar g$ and the
conjugate equation multiplied by $g$. The scalar $s$ is
real by formal self-adjointness and $\av{g}=1$. We get
\[
 D_t|g|^2-2nD_x|g|^2-D_x(\bar g D_x g-gD_x\bar g)
                         =s(\bar g-g).
\]
The right side begins at order $n^{-3}$. Since $g_1$
is imaginary, the coefficient of $n^{-1}$ implies that
$g_2+\bar g_2+|g_1|^2+D_x g_1$ is constant in space.
Taking the spatial mean at order $n^{-2}$ shows that it
is also constant in time. Hence
\[
       g_2+\bar g_2+|g_1|^2=V/2+\text{constant}.
\]
Upon substitution in $\Gamma$, the two integration
constants multiply $\langle W,e_0\rangle=0$. Using the
value of $h_2$ yields
\begin{equation}\label{eq:probeGamma}
  \Gamma(e_0)=\av{\bar W\big(|W|^2+2i\mathcal S\big)e_0},
            \qquad |\Gamma(e_0)|\le C\|e_0\| .
\end{equation}
Only the constant part of \eqref{eq:probeB} has been
simplified. The projection in its first term will be
retained in the differential equation for $b_\xi$.

\subsubsection{The square at order six}

It remains to sum the paths defining $E(\xi)S_z$. The possible
intermediate indices are $(0,-1),(0,-2),(1,0),(1,-1)$. We
already know the response at $(1,0)$. For the other indices
the leading inverse is a scalar of order $z^2$.

For a change $(a,-b)$ with $0\le a\le1$, $0\le b\le2$, let
$F^+_{ab},F^-_{ab}$ be the coefficients of $U,\bar U$ at this
index and at degree $a+b$, with the radii and carriers removed.
In a series in $z$ denote the coefficient of $z^r$ by a
superscript $[r]$. Thus the entries at $(0,0)$ are $W,\bar W$,
and the only other nonzero initial entries are
$(F^+_{10})^{[0]}=(F^-_{01})^{[0]}=1$. At every other entry
of the respective signs the coefficients vanish through order
one by Proposition~\ref{prop:labels}. To see the first
remaining terms, one can either use \eqref{eq:string} or
return to the cubic equation. At generic $\xi$ the latter
gives the two multipliers
\[
                  d^\pm_{ab}=\pm(a\xi^2-b)-(a\xi-b)^2.
\]
After multiplication of the field equations by $z^2$ the
right sides at order two are the entries of the products
$(F^\pm)^{[0]}(F^\pm)^{[0]}(F^\mp)^{[0]}$, using convolution
of the two indices. The mass term multiplies a zero initial
entry. No derivative of the envelope contributes at this
order, since the first two terms vanish. For instance the
upper numerator for $(1,1)$ is $2W$ with multiplier
$2(\xi-1)$, whereas the lower numerator for $(1,2)$ is
one with multiplier $-2(\xi-1)^2$. The needed entries are
\[
\begin{array}{c|cccc}
 (a,b)&(0,1)&(0,2)&(1,1)&(1,2)\\ \hline
 (F^+_{ab})^{[2]} & -W^2/2&0&W/(\xi-1)&0\\[2pt]
 (F^-_{ab})^{[2]} & \text{unused}&-W/2&
            -\bar W/(\xi(\xi-1))&-1/(2(\xi-1)^2).
\end{array}
\]
By Proposition~\ref{prop:labels} these are rational identities
regular at $\xi=3/2$, including the entry with $d^+_{12}=0$
there.

The potential transfers in \eqref{eq:probeexpand} have positive
sign and are given by $2F^+F^-$. For $(0,-1),(1,-1)$ they
start with $2W,2$, respectively. For $(0,-2)$ the order-two
coefficient is $2(W(-W/2)-W^2/2)=-2W^2$. For $(1,-2)$ it is
\[
 2\left(-\frac{W}{2(\xi-1)^2}-\frac W2+\frac W{\xi-1}\right)
                =-W\frac{(\xi-2)^2}{(\xi-1)^2} .
\]
Both of the last two transfers start at order two.

It follows that $E(\xi) S_z$ starts at order two, up to
the exponentially small terms from \eqref{eq:probeedge}.
Indeed a direct path has the last transfer just computed.
Any path through a non-unit intermediate index uses an
inverse of order two. The path with sole intermediate index
$(1,0)$ uses the transfer by $(0,-2)$ on the response
\eqref{eq:probeB}. This reasoning holds as an identity of
rational coefficients near $3/2$. In particular in
\eqref{eq:EGE} the first contribution of the two leading
maps has order six and uses just the simple pole of $G$.

We evaluate the incoming coefficient at $\xi=3/2$. Put
$b(e)=b_{3/2}(e)$. The inverses at $(0,-1)$ and $(1,-1)$
start with $-z^2/2$ and $z^2$, respectively. After removing
the radii, the responses at these indices at order two are
\[
                -W e_0,\qquad 2e_0+2W b(e) .
\]
The second comes from a direct transfer and a step from
$(1,0)$. Coming instead from $(0,-1)$ uses two ordinary
inverses and has order at least four. The response at
$(0,-2)$ also starts at order four, since it uses either
the transfer by $(0,-2)$ followed by an inverse, or two
ordinary inverses. Thus the last steps into $(1,-2)$
contribute as follows, writing products for the moment
without intervening old projections.
\[
\begin{array}{c|l}
\text{preceding index}&\text{coefficient at order two}\\ \hline
(0,0)&-We_0\\
(0,-1)&2(-We_0)\\
(1,-1)&2W(2e_0+2W b(e))\\
(1,0)&-2W^2 b(e)
\end{array}
\]
Their sum is
\begin{equation}\label{eq:Nentry}
                      \mathcal N e=W(e_0+2W b(e)).
\end{equation}

There are two types of errors to account for in this calculation.
The error from \eqref{eq:probeedge} is exponentially small in
operator norm. At each of the finitely many orders used, taking a
residue preserves this conclusion, since all other rational
factors have fixed pole orders and polynomially bounded numerical
coefficients. For the products in the table we have removed
projections $\Pi_o$ between multiplications. At order two the
resulting error is bounded by
\[
             J^C\|e_{\rm out}\|+e^{-cJ^2}\|e\| .
\]
Indeed all the factors, including $S_z$ and the map in
\eqref{eq:probeB}, have polynomial bounds in exponential
difference sums. An omitted index reached from the inner half
requires a total distance $\gtrsim J^D$, so the part from that
half is exponentially small. For the other part the polynomial
operator bound suffices. This also bounds the omitted part of the
output of the table.

By \eqref{eq:EGE}, evaluating the two maps at the pole gives the
residue of the $z^6$ coefficient of the quadratic form on $S_z e$,
at $y_0^2$ in $\partial_{y_i}K$. For a unit vector $e$ it is
\begin{equation}\label{eq:proberesidue}
     -\tfrac14\|\mathcal N e\|^2+
               O(J^C\|e_{\rm out}\|+e^{-cJ^2}).
\end{equation}
Here the factor $1/4$ is the residue of $(4\xi-6)^{-1}$.
At lower powers of $z$ the residues are $O(e^{-cJ^2})$.
This last estimate uses the order count with all projections
in place. In particular the coefficient in \eqref{eq:probeedge}
need not vanish on the finite section. More explicitly, its
order $-1$ in the unit response is followed either by a
transfer of order two or by an ordinary inverse of order two.
The incoming map thus has at worst a term of order one with
exponentially small coefficient. In a product at total order
less than six at least one of the two incoming or outgoing
maps must use this term, as $G$ starts at order two.

\subsubsection{Realizing the residue by varying the actions}

We show that one linear combination of derivatives realizes
\eqref{eq:proberesidue} simultaneously for all old vectors
to the accuracy required. The number of derivatives must be
fixed before the old section and the number of retained angle
indices are known.

At $y_0=z^{2B_r}$ the contribution sought has size
$z^{4B_r+6}$. In the coefficients of $1$ and $y_0$ of
$S_z(\partial_{y_i}K)S_z$ we keep powers of $z$ from $-14$
through $4B_r+6$, and in the coefficient of $y_0^2$ from
$-14$ through $6$. The lower endpoint follows from the
bound $-2k-2$ at degree $k\le6$. For a common denominator
put
\[
 \mathcal D_0(\xi)=\xi(\xi-1)
 \prod_{\substack{|a|+|b|\le6\\
        (a,b)\ne(0,0),(1,0),(0,1)}}
                   \big(a\xi^2+b-(a\xi+b)^2\big) .
\]
No factor vanishes identically. Every matrix entry in this
list belongs to the space
\begin{equation}\label{eq:rationalprobe}
 \mathscr R=\{p(\xi)/\mathcal D_0(\xi)^L:
                  \deg p\le(\deg\mathcal D_0+1)L\}
\end{equation}
for some $L$ depending only on $B_r$. We give a count to
make the uniformity explicit.

There are at most seven inverse factors and six factors of
positive degree. Each inverse starts at worst at order $-2$,
so it suffices to expand individual factors through
$m_0=4B_r+20$. At order $r$ the moving axial coefficients
involve at most $r$ factors $1/\xi$ or $1/(\xi-1)$, by
Proposition~\ref{prop:labels}. In the implicit equations
holding the old velocities fixed the inverse twist at zero
probe actions is independent of $\xi$. Products used to
solve those equations have the same total order. A unit
index inverse is independent of $\xi$ or is a Laurent series
in $z/\xi$ whose largest positive power of $\xi$ is two.
An ordinary inverse starts with $z^2/d_{(a,b)}$. Each
successive factor in its geometric expansion has positive
order and adds at most one further copy of that defect
denominator. The kinetic term in this expansion has at most
one linear factor $a\xi+b$. Thus, in one inverse, $m_0+1$
copies of the defect, $m_0$ inverse site or difference
factors and $m_0$ linear numerator factors suffice. The
two copies of $S_z$ are independent of the ratios.
Consequently $L=100(m_0+5)$ suffices both to clear all
finite poles and to bound the order of growth at infinity.
Sums over the old indices leave the same rational space
unchanged.

Take $d=(\deg\mathcal D_0+1)L+1$ distinct points in $(2,3)$
avoiding the zeros of $\mathcal D_0$. We can impose all the
other fixed algebraic exclusions at the same time, since
the complement of a finite union of proper algebraic sets
is open and dense. Choose disjoint small closed intervals
about these points whose product still avoids the excluded
sets. Round $R x_i$ to the prescribed mesh inside these
intervals, which is possible since $\ell=o(R)$. From now
on $x_i$ denotes the \emph{actual} rounded ratio.

Polynomial interpolation after multiplication by
$\mathcal D_0^L$ gives bounded real numbers $\omega_i$
such that
\begin{equation}\label{eq:probefunctional}
       \sum_{i=1}^d\omega_i f(x_i)
                  =\operatorname{Res}_{\xi=3/2} f(\xi)
                         \qquad(f\in\mathscr R).
\end{equation}
Explicitly $\omega_i$ is $\mathcal D_0(x_i)^L$ times
the residue of the $i$th Lagrange polynomial divided by
$\mathcal D_0^L$. Boundedness follows from separation of
the intervals. This is the same linear functional in each
matrix entry. When all other probes are zero, no other
probe index can be reached from zero. Renaming $i$ does
not affect the section or the old field, so the rational
coefficient evaluated at the different $x_i$ is the same
function of the one variable $\xi$.

Set $B'=10B_r+200$. Combining \eqref{eq:probefunctional}
with the absence of poles in the first two coefficients
of the action expansion and \eqref{eq:proberesidue}, we
obtain for every unit $e$
\begin{equation}\label{eq:probederiv}
 \left\langle S_z e,\sum_{i=1}^d\omega_i\partial_{y_i}K\,S_z e\right\rangle
 = z^{4B_r+6}
 \left[-\tfrac14\|\mathcal N e\|^2+
       O\big(J^C(z+\|e_{\rm out}\|)\big)\right]
\end{equation}
throughout $y_0=z^{2B_r}$, $0\le y_i\le4z^{2B'}$ for $i>0$.
For clarity, the truncated Laurent series cost at most
$J^C z^{4B_r+7}$ after inserting $y_0$. The exponential
errors at the finitely many lower orders remain smaller
than this, since $J^C z^{-C}e^{-cJ^2}$ is smaller than
any fixed power of $z$. Cauchy's inequality on $|y_i|\le z^8$
and the bound $J^C z^{-2}$ for $K$ give for terms of
$y_0$-degree at least three in $\partial_{y_i}K$ a total
bound
\[
             J^C z^{-2-8}(z^{2B_r-8})^3=J^C z^{6B_r-34}.
\]
The change in any first derivative on turning on the other
$y_j$ is at most $J^C z^{-2-16+2B'}$ by the second derivative
bound. Both estimates are absorbed in the error in
\eqref{eq:probederiv}.

\subsubsection{Definiteness near the kernel}

To move small eigenvalues we need a lower bound for
\eqref{eq:Nentry} when $S_z e$ is an approximate null
vector. There are two possible sources of cancellation.
The term $2W b(e)$ could cancel $e_0$, and multiplication
by $W$ could be small near its zeros. We treat them separately.

Let $\|f\|=1$, $\|K f\|\le z^{10}$ and put
\[
       \widetilde e=S_z^{-1}f,\qquad
       e=\widetilde e/\|\widetilde e\|.
\]
Then $1\le\|\widetilde e\|\le z^{-2}$. We shall show that
\begin{equation}\label{eq:probeNlower}
                        \|\mathcal N e\|\ge c_2>0
\end{equation}
uniformly in the period. By \eqref{eq:Kboundary} and the
exponential localization of $\Pi_o W$,
$\|e_{\rm out}\|\le J^C z^{10}+e^{-cJ^2}$. Indeed the
change from $f$ to $\widetilde e$ adds only a multiple of
$\Pi_o W$, with coefficient of size $O(z^{-2})$. Also,
\[
            \|L_0 S_z e\|\le J^C z^{10}
\]
on the full cylinder. Inside the section this follows from
\eqref{eq:oldKclose}. Outside, the diagonal has no contribution,
and multiplication by $V$ costs the outer norm plus an
exponentially small error from the inner half. As
$L_0 W=-|W|^2 W$ by the equation of the old motion,
$\|L_0\Pi_o W\|$ is uniformly bounded by \eqref{eq:nodrop}.
The decomposition \eqref{eq:probecong} therefore gives
\begin{equation}\label{eq:probee0}
                       \|L_0 e_0\|\le C z^2 .
\end{equation}

\paragraph{Control of the response.}
Abbreviate $b=b(e)$ and set $v=e_0+2W b$. Let $P_t$ be the
temporal projection to $|j|/Q\le J^{3D}$. The first term of
\eqref{eq:probeB} gives $D_t b=P_t P_x(2\bar W e_0)$,
since $\langle W,e_0\rangle=0$. Substituting $e_0=v-2W b$
and using $P_t b=b$ and $P_x |W|^2=M$ yields
\begin{equation}\label{eq:bt}
           (D_t+4M)b=P_t P_x(2\bar W v)=:F_v .
\end{equation}
The right side satisfies $\|F_v\|\le C\|v\|$. We can
avoid division by the temporal multiplier in \eqref{eq:bt}
by using the equation for $W$. Since $b$ depends only on
time,
\[
 L_0(W b)=W(D_t b-|W|^2 b)=W(F_v-\Lambda_0 b),
                   \qquad \Lambda_0=4M+|W|^2 .
\]
Pair with $e_0=v-2W b$. The term in the real part containing
two copies of $b$ is
\[
                2\av{|W|^2\Lambda_0 |b|^2}
                             \ge8M^2\|b\|^2 .
\]
Every other term is bounded by $C(\|v\|^2+\|v\|\|b\|)$.
By self-adjointness and \eqref{eq:probee0} the whole
pairing has modulus at most
$\|L_0 e_0\|\|W b\|\le C z^2\|b\|$. The lower bound on $M$
therefore gives
\[
             \|b\|+\|e_0\|\le C(\|v\|+z^2).
\]
Averaging \eqref{eq:probeB} in time and applying
\eqref{eq:probeGamma} bounds $|\langle W,e_1\rangle|$
by $C(\|b\|+\|e_0\|)$. The vector $e_1$ is parallel to
$\Pi_o W$ and $\|\Pi_o W\|\ge\sqrt{c_0}/2$, so the same
bound holds for $\|e_1\|$. As $\|e\|=1$, it follows that
$\|v\|\ge c>0$.

\paragraph{Multiplication by the old field.}
The equations for $e_0$ and $Wb$, together with the
bound on $b$, show that
\[
                 \|(D_t-D_x^2)v\|\le C\|v\|.
\]
We claim that under this differential bound and
\eqref{eq:nodrop} one has
\begin{equation}\label{eq:observemass}
                       \|W v\|\ge c'\|v\| .
\end{equation}
At high spatial frequencies a bound on the free equation
makes the off-diagonal terms of multiplication by $|W|^2$
small on average. At the finitely many low frequencies
we will use analyticity of $W$ in space.

For the claim, normalize $v$ to have norm one, put
$a=|W|^2-M$, and write $v_p,a_p$ for spatial Fourier
coefficients. Set $r_p=(D_t-p^2)v_p$. Then
$\sum_p\|r_p\|_{L^2_t}^2\le C^2$. The sums of
$\|a_p\|_\infty$ and of $\|D_t a_p\|_\infty$ over $p$
are uniformly bounded even with a small exponential
weight by \eqref{eq:nodrop}. In $\langle v,a v\rangle$
restrict first to $|p|,|q|>L$ for a large fixed integer
$L$. The terms with $p=q$ vanish, and those with $p=-q$
cost $O(e^{-cL})$. For all other pairs, integration
by parts on the time circle gives
\[
 \begin{split}
 (p^2-q^2)\langle v_p,a_{p-q}v_q\rangle_t
 &=\langle v_p,(D_t a_{p-q})v_q\rangle_t\\
 &\quad+\langle v_p,a_{p-q}r_q\rangle_t
             -\langle r_p,a_{p-q}v_q\rangle_t .
 \end{split}
\]
Here $\langle\cdot,\cdot\rangle_t$ uses the normalized time
measure. The denominator has absolute value at least
$2L$. At fixed $p-q$, Cauchy--Schwarz in $p$ and time
bounds the sum of the right sides by
$C(\|D_t a_{p-q}\|_\infty+\|a_{p-q}\|_\infty)$. Summing
the differences gives a bound $C/L$ for these pairs.

The fields $W(t,\cdot)$ lie in a compact family of
analytic functions, none identically zero by
\eqref{eq:nodrop}. It follows that
\[
  \alpha(\epsilon)=\sup_{W,t}
             |\{x:|W(t,x)|<\epsilon\}|
               \longrightarrow0\qquad(\epsilon\downarrow0)
\]
for normalized length. Otherwise a uniformly convergent
subsequence would have an analytic limit with a zero set
of positive measure. Split the integral defining $v_p(t)$
over this sublevel set and its complement. The first
integral costs at most
$\sqrt{\alpha(\epsilon)}\|v(t)\|_{L^2_x}$ and the second
at most $\epsilon^{-1}\|Wv(t)\|_{L^2_x}$. Thus for the
low-frequency projection
\[
 \|P_{|p|\le L}v\|
 \le \sqrt{2L+1}\big(\sqrt{\alpha(\epsilon)}
                             +\epsilon^{-1}\|W v\|\big).
\]
The remaining terms of $\langle v,a v\rangle$ have
modulus at most $2\|a\|_\infty\|P_{|p|\le L}v\|$.
In $\|Wv\|^2=M+\langle v,a v\rangle$ we can first fix
$L$ large and then $\epsilon$ small, obtaining
$\|Wv\|^2+C_{L,\epsilon}\|Wv\|\ge c_0/2$. This proves
\eqref{eq:observemass}, and hence \eqref{eq:probeNlower}
by \eqref{eq:Nentry} and the lower bound for $\|v\|$.

\subsubsection{Choice of actions and reconstruction}

Returning to the original unit vector $f$, we have proved
by \eqref{eq:probederiv} that whenever $\|K f\|\le z^{10}$,
\begin{equation}\label{eq:probeslope}
 \left\langle f,-\sum_{i=1}^d\omega_i\partial_{y_i}K f\right\rangle
 \ge\|\widetilde e\|^2 z^{4B_r+6}
                  \big(c_2^2/4-O(J^C z)\big)
 \ge z^{4B_r+7}.
\end{equation}
This bound is uniform in the action box. Consider the line
\[
       y_i(t)=\tfrac52 z^{2B'}-t\omega_i,\quad i>0,
       \qquad |t|\le c_3 z^{2B'},
\]
where $t$ in this formula is a scalar parameter. Since the
weights at the rounded positions are uniformly bounded,
$c_3>0$ can be fixed so that all these actions lie between
$z^{2B'}$ and $4z^{2B'}$. Keep $y_0=z^{2B_r}$.

The ordered eigenvalues of $K(t)$ are Lipschitz. Indeed
the minimum over subspaces of a given dimension of the
maximum Rayleigh quotient on their unit spheres changes by
at most the operator norm of the matrix difference. By
expansion in an orthonormal eigenbasis this minimum is the
corresponding eigenvalue in increasing order.
Wherever an ordered eigenvalue $\lambda(t)$ is differentiable
and $|\lambda(t)|\le z^{10}$, its derivative is at least
$z^{4B_r+7}$. This includes multiple eigenvalues. In fact
choose unit eigenvectors for $\lambda(t+\delta)$ converging
along a subsequence to $f$. Their limit belongs to the
eigenspace of $\lambda(t)$. Subtract the eigenvalue
equations after pairing the first with $f$ and using
self-adjointness of $K(t)$. Division by $\delta$ and
passage to the limit give
$\lambda'(t)=\langle f,K'(t) f\rangle$, so
\eqref{eq:probeslope} applies.

Let $q_0=2B'+4B_r+20$. By absolute continuity each ordered
eigenvalue is strictly increasing while in the larger
interval $[-z^{10},z^{10}]$. Hence it crosses the smaller
interval $[-z^{q_0},z^{q_0}]$ at most once. The length of
parameters it excludes is at most
\[
                  2z^{q_0-4B_r-7}=2z^{2B'+13}.
\]
The old matrix has only polynomially many eigenvalues.
Their total excluded length is $o(z^{2B'})$. At a remaining
point $\|K^{-1}\|\le z^{-q_0}$.

For completeness, given the right side $(r_0,r_T)$, write
$G_T=(\mathcal L_{TT})^{-1}$. The section solution is
\[
      f_0=K^{-1}(r_0-\mathcal L_{0T}G_T r_T),\qquad
      f_T=G_T(r_T-\mathcal L_{T0} f_0).
\]
All operators except $K^{-1}$ in these formulas have norm
at most $J^C z^{-2}$ in \eqref{eq:distweights}. The old
Schur complement is unchanged by conjugation with the
angle weights. Thus $q=q_0+20$ suffices for the full
inverse in all the asserted norms.

If the source is supported in the inner quarter, the
effective source for $f_0$ is exponentially small outside
any slightly larger rectangle by the difference estimates
on $G_T$ and $\mathcal L_{0T}$. Apply the exterior inverse
in the proof of \eqref{eq:Kboundary} with a cut at the
inner third. It bounds $f_0$ outside the inner two fifths
by $J^C z^{-q_0-4}e^{-cJ^2}$ times the source norm, using
the global bound on $f_0$ for the interior contribution.
Reconstruction through $G_T$ has a further fixed margin
before the exterior of the inner half. Decreasing $c$
absorbs all polynomial losses and gives the stated
localization.
\end{proof}

\section{The geometry and dynamics of a finite transfer}\label{sec:transfer}

We now construct the finite system underlying one extension. Its
geometry has to serve two purposes. The selected interactions
must move almost all the kinetic energy of a group of modes to
a larger scale. At the same time there must be enough freedom
in the locations of the modes to rule out unwanted resonances.
We describe the geometry first, then prove a stability estimate
for the finite system. The last part of the section constructs
the axial frequencies that generate its coefficients.

\subsection{The high frequencies}\label{sec:closed}

Identify the frequency plane with $\C$. A position $s=(n,k)$
has level $0\le n\le J$ and $k\in\Z/4\Z$. With $u,v$ positive
even integers, put
\begin{equation}\label{eq:geometry}
  \xi_{n,k}=X_s+iY_s=(u+iv)(1+i)^n i^k,\qquad
  P_s=\frac{X_s+Y_s}{2},\quad Q_s=\frac{X_s-Y_s}{2}.
\end{equation}
The ratio $v/u$ will lie in a sufficiently small open interval
about $6/7$. We first work with independent variables $u,v$.
Two decompositions into perpendicular summands will be used,
\begin{equation}\label{eq:twosums}
 \xi_{n+1,k}=\xi_{n,k}+\xi_{n,k+1},\qquad
 \xi_{n,k}=(P_s+iP_s)+(Q_s-iQ_s).
\end{equation}
The first doubles the squared length. The second allows
transfer in the reverse direction from a main position to two
diagonal positions. Two diagonal positions of opposite heights
can in turn be added to reach the horizontal axis, as shown in
Figure~\ref{fig:geometry}.

The vectors in \eqref{eq:twosums} are the leading parts of
the frequencies. A site $h$ with leading coordinates
$(X_h,Y_h)$ and horizontal offset $d_h$ has actual frequency
\begin{equation}\label{eq:individualsite}
                       k_h=(N X_h+d_h,N Y_h).
\end{equation}
Here $N$ is a large integer. We include every site together
with its reflection by $\mathfrak r(x,y)=(x,-y)$, with the
same offset. We call the pair a class, counting a horizontal
site as a class by itself. A main position will have several
copies, that is, several classes with the same leading vector
and different offsets. The number of copies will be polynomial
in $J$. Each main class has a separate group of auxiliary
classes for the second decomposition and the transfer to the
axis. They are assigned the same level as the main class.
We use $j_s=\lfloor n/2\rfloor$ and also write $j_h$ for
this index at a site. The offsets constructed in this
subsection are the initial ones, denoted by $d_h^0$ when
we later translate and dilate them.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.206cm,y=.206cm,>=Latex,
   every node/.style={font=\small}, vec/.style={inkblue,thick,-{Latex[length=1.7mm]}},
   sec/.style={densely dashed,black!60,thin},
   sum/.style={black!78,semithick,-{Latex[length=1.5mm]}}]
 \begin{scope}
 \draw[black!24] (-15,0)--(15,0) (0,-14)--(0,15);
 \draw[sec] (7,6)--(-6,7)--(-7,-6)--(6,-7)--cycle;
 \foreach \a/\b/\c/\d in {7/6/1/13,-6/7/-13/1,-7/-6/-1/-13,6/-7/13/-1}{
   \draw[vec] (0,0)--(\a,\b);
   \draw[sum] (\a,\b)--(\c,\d);
   \fill[inkblue] (\a,\b) circle (1.3pt);
   \fill (\c,\d) circle (1.4pt);
 }
 \draw[sum] (-6,7)--(1,13);
 \draw[sec] (1,13)--(-13,1)--(-1,-13)--(13,-1)--cycle;
 \node[above right] at (7,6) {$\xi_{0,0}$};
 \node[above left] at (-6,7) {$\xi_{0,1}$};
 \node[above right] at (1,13) {$\xi_{1,0}$};
 \node at (0,-17) {(a) Two successive levels};
 \end{scope}
 \begin{scope}[shift={(37,0)}]
 \draw[black!24] (-15,0)--(16,0) (0,-10)--(0,15);
 \draw[vec] (0,0)--(7,7);
 \draw[vec] (0,0)--(-6,6);
 \draw[sum] (7,7)--(1,13);
 \draw[sum] (-6,6)--(1,13);
 \draw[vec] (0,0)--(7,-7);
 \draw[vec] (0,0)--(-6,-6);
 \draw[sum] (7,7)--(14,0);
 \draw[sum] (7,-7)--(14,0);
 \draw[sum] (-6,6)--(-12,0);
 \draw[sum] (-6,-6)--(-12,0);
 \foreach \a/\b in {7/7,7/-7,-6/6,-6/-6}{\fill[inkblue] (\a,\b) circle (1.3pt);}
 \foreach \a/\b in {1/13,14/0,-12/0}{\fill (\a,\b) circle (1.4pt);}
 \node[above right] at (7,7) {$P+iP$};
 \node[above left] at (-6,6) {$Q-iQ$};
 \node[above right] at (1,13) {$\xi_{1,0}$};
 \node[below right] at (14,0) {$2P$};
 \node[below left] at (-12,0) {$2Q$};
 \node[below] at (7,-7) {$P-iP$};
 \node[below] at (-6,-6) {$Q+iQ$};
 \node at (0,-17) {(b) Decomposition at $\xi_{1,0}$};
 \end{scope}
\end{tikzpicture}
\caption{Leading vectors at $v/u=6/7$. On the left the vectors
from the origin are the four main positions at level zero.
Each neighboring pair gives one position at level one. On
the right $P=P_{1,0}$ and $Q=Q_{1,0}$. The two sums on the
horizontal axis will use different copies of the diagonal
positions.}
\label{fig:geometry}
\end{figure}

Fix a positive integer $K\ge4$ bounding the lengths of the
lists of interactions to be tested. It may be arbitrarily
large, but is fixed before $J$ tends to infinity. The main
point of the copies is to permit independent variation of
the offsets subject to the linear kinetic equations in all
the selected triples. We first construct the integer
coefficients of these variations.

\subsubsection{Separating positions with proportional horizontal components}

Write $s\sim s'$ when $X_s,X_{s'}$ are proportional linear
forms in $u,v$. We use $L=O(\log J)$ arrays of nonnegative
integers $C_{s,l}$, $1\le l\le L$, with
\begin{equation}\label{eq:Cstep}
 C_{n+1,k,l}=|C_{n,k,l}\pm C_{n,k+1,l}|.
\end{equation}
The signs can depend on $n,k,l$. We shall need an array in
which a specified position can be distinguished from a
bounded number of other positions in its proportionality
class.

\begin{lemma}\label{lem:streams}
For each fixed positive integer $D$ there are such arrays with
$L=O_D(\log J)$ and the following property. Given at most $D$
distinct positions in one proportionality class and a selected
position among them, some array is nonzero at the selected
position and zero at every other position in the list.
All numbers $2^{-j_s}C_{s,l}$ lie in a finite set of dyadic
rationals depending only on $D$.
\end{lemma}

\begin{proof}
We describe three possible evolutions of the four entries
of an array. Since $X_{n+2,k}=2X_{n,k+1}$, a proportionality
class uses just one parity of $n$. Write $n=2j+r$ with the
parity $r$ fixed. Number the four columns at that level by
$k+j\bmod4$. In this numbering a transition from $j$ to
$j+1$ consists of two applications of \eqref{eq:Cstep}
and then a cyclic shift sending column $l$ to column $l+1$.
A fixed rotation puts the two columns of the class at
$0,2$ with the selected position in column $0$.

Put $B=(0,1,0,1)$, $\mathbf1=(1,1,1,1)$ and $E=(1,0,0,0)$.
The following table gives transitions from $B$. Intermediate
levels of the other parity are written in the column
numbering of the preceding level.
\[
\begin{array}{c|ccccc}
 &j&\text{intermediate}&j+1&\text{intermediate}&j+2\\ \hline
 \text{ordinary}& B&\mathbf1&2B&&\\
 \text{selection}& B&\mathbf1&2E&(2,0,0,2)&2B\\
 \text{compensation}& B&\mathbf1&2\cdot\mathbf1&4\cdot\mathbf1&8B
\end{array}
\]
For example, starting with $\mathbf1$ we can choose any
entries to be $2$ and the others zero before applying the
shift. From $2E$ we obtain $(2,0,0,2)$, and then
$(2,0,2,0)$ before the shift, giving $2B$. This verifies
the second line. The other two follow by the same independent
choices of sums and differences. All lines can be multiplied
by a common integer. In two steps of $j$ the selection line
ends with half the ordinary value and the compensation line
with twice that value. At the intervening $j$ only the
selection line distinguishes columns $0$ and $2$.

Partition the $j$-axis into blocks of length $D+6$, including
all translations of the partition in the family of arrays.
A block may use the ordinary evolution throughout. Its other
possibilities are to start with the selection line and use
the compensation line later, with the middle level of that
line at one of the indices $3,\ldots,D+3$ relative to
the block start. All remaining steps are ordinary. These
$D+2$ choices have identical end values. The construction
can start at a block boundary strictly below level zero,
with one extra preceding block if necessary, and then be
restricted to $0\le n\le J$. It uses only a bounded number
of extra levels, so the normalized entries range over a
fixed finite dyadic set. This also gives the transition from
level zero when the tested parity is odd.

Choose independently and uniformly among the block possibilities.
For any given test, use the translation placing the selected
position at index $1$ of a block. There is an available
compensation index avoiding all the other positions in the
test. Taking the corresponding choice in this block and
ordinary evolution in every other block meeting the test
succeeds, with probability at least $(D+2)^{-D}$. There are
$O_D(J^D)$ tests. With $c_D\log J$ independent repetitions
for each parity, rotation and translation, the sum of the
failure probabilities is less than one for large enough
$c_D$. This gives the required arrays.
\end{proof}

\subsubsection{The sites and their interactions}

Use Lemma~\ref{lem:streams} with $D=10K+10$. For each
position $s$ take all choices of $\sigma_l\in\{-1,1\}$ on
$C_{s,l}>0$ and set $\sigma_l=0$ on the other entries. For
each choice make a main class $h=(s,\sigma)$ with offset
\begin{equation}\label{eq:mainoffset}
          d_h=a+bY_s/X_s+\sum_{l=1}^L t_l\sigma_l C_{s,l}/X_s .
\end{equation}
Here $a,b,t_l$ are free parameters, local to the construction
of the offsets. The number $m_s$ of classes at $s$ is at most
$2^L$, a polynomial bound. Their offsets are distinct as
rational forms. Indeed the coefficient of $b$ distinguishes
the four possible slopes, and two positions of the same slope
have proportional $X_s$. The separating array distinguishes
those two positions. Within a single position, the coefficients
of $t_l$ recover the signs.

An interaction will be specified by an ordered triple of
classes and a choice of heights, with its reflection understood.
We call it a row and write $e=(a_1,a_2;a_3)$, or
$a_1+a_2\to a_3$, calling $a_1,a_2$ its donors and $a_3$
its head. These names specify the orientation of the
identity between leading vectors. The evolution can move
energy in either direction. Each row uses both height
assignments related by simultaneous reflection, with the
same coefficient.

For the main rows take the three positions $(n,k),(n,k+1)$
and $(n+1,k)$ in that order. At each $l$ choose signs on the
three entries, zero signs on the zero entries, so that the
signed sum of the first two equals the signed third.
Equation \eqref{eq:Cstep} permits this. Include all choices
obtained by simultaneous negation of those three signs
independently for each $l$. Give the resulting rows the
probabilities $\pi_e$ induced by independent fair choices
of the negations, adding probabilities if a row repeats.
Each marginal is uniform over the copies at its position.
In particular for any one copy at any of the three positions
$s$,
\begin{equation}\label{eq:marginal}
              \sum_{e\ \mathrm{using\ that\ copy}}\pi_e=1/m_s ,
\end{equation}
where the three positions are fixed in this sum. The linear
identity for the signed entries of the arrays is precisely
the identity needed in the coefficient of $t_l$ after
multiplying \eqref{eq:mainoffset} by $X_s$.

For each main class $h$ introduce three new independent
parameters $z_{h,1},z_{h,2},z_{h,3}$. In its auxiliary group
abbreviate $P=P_s$, $Q=Q_s$, $z_i=z_{h,i}$ and use the
following classes, with $1\le i\le3$ and $1\le i<j\le3$.
\begin{equation}\label{eq:auxtable}
\begin{array}{c|c|c}
 \text{class}&\text{one leading vector}&\text{offset}\\ \hline
 P_i&(P,P)&d_h+z_i\\
 Q_i&(Q,-Q)&d_h-(P/Q)z_i\\
 H^P_{ij}&(2P,0)&d_h+(z_i+z_j)/2\\
 H^Q_{ij}&(2Q,0)&d_h-(P/Q)(z_i+z_j)/2
\end{array}
\end{equation}
We refer to $P_i,Q_i$ as the diagonal classes. The auxiliary
rows are $P_i+Q_i\to h$ with the indicated heights,
$P_i+\mathfrak r P_j\to H^P_{ij}$ and
$Q_i+\mathfrak r Q_j\to H^Q_{ij}$, together with their
reflections. Thus the horizontal classes are each fed by
two triples. All distinct classes have distinct offset
forms, as is seen by the coefficients of the new parameters.
There are still only polynomially many sites and rows.

The row label will be the pair of integers
\begin{equation}\label{eq:pge}
 p_e=d_{a_1}+d_{a_2}-d_{a_3},\qquad
 g_e=d_{a_1}^2+d_{a_2}^2-d_{a_3}^2
\end{equation}
after the offsets have been made integral. To see why only
the offsets enter, write $A,B$ for the leading horizontal
coordinates of the donors and $w_1,w_2$ for their offsets.
Then $A,B,A+B$ are nonzero. In a main row,
\eqref{eq:twosums} and the rule for signs give
\[
                    A w_1+B w_2=(A+B)d_{a_3}.
\]
For $P_i+Q_i\to h$ the contributions $Pz_i$ and $-Pz_i$
cancel. For a horizontal head the last identity is the
arithmetic mean in \eqref{eq:auxtable}. In each case the
donor vectors are perpendicular and their sum is the head
at leading order. Expansion of \eqref{eq:individualsite}
therefore gives the exact identities
\begin{equation}\label{eq:rowmoments}
   k_{a_1}+k_{a_2}-k_{a_3}=(p_e,0),\qquad
   |k_{a_1}|^2+|k_{a_2}|^2-|k_{a_3}|^2=g_e .
\end{equation}
The axial factors of the Hamiltonian will have to supply
these two moments. We turn first to the question of which
other modes can satisfy the same kinetic relations.

\subsubsection{Resonance with one unknown output}

A signed list of sites is specified, after cancellations, by
its integer vector $m$ of net counts. We keep the two members
of a reflected pair separate. Put
\[
   (X,Y)=\sum_i m_i(X_i,Y_i),\qquad d=\sum_i m_i d_i .
\]
Suppose that the signed momentum of this list is the frequency
of one unknown site and that its squared length equals the
signed sum of the kinetic energies identically in $N$. Comparing
the coefficients of $N^2,N,1$ gives
\begin{equation}\label{eq:triplet}
 X^2+Y^2=\sum_i m_i(X_i^2+Y_i^2),\qquad
 Xd=\sum_i m_i X_i d_i,\qquad d^2=\sum_i m_i d_i^2 .
\end{equation}
We first classify identities of rational functions. The
integer choices below will make the classification applicable
to numerical equalities.

\begin{lemma}\label{lem:polyone}
Suppose $|m|_1\le D$ and \eqref{eq:triplet} holds identically
in the parameters. Then $\sum_i m_i$ is zero or one. At charge
zero $X=Y=d=0$. At charge one $(X,Y,d)$ is the leading vector
and offset of a listed site.
\end{lemma}

\begin{proof}
Each offset has coefficient one at the common translation
$a$ in \eqref{eq:mainoffset}. If $q=\sum_i m_i$, comparison
of $a^2$ in the last equation gives $q^2=q$. When $q=0$,
comparison of $a$ also gives $d=0$.

\paragraph{Auxiliary classes.}
In one auxiliary group let $a_i,b_{ij}$ be the signed counts
on $P_i,H^P_{ij}$, adding counts at both heights. Use primes
on the $Q$ side. For the coordinate vectors $e_i$ of $\R^3$
put
\[
 A=\sum_i a_i e_i+\frac12\sum_{i<j} b_{ij}(e_i+e_j),\qquad
 M=\sum_i a_i e_i e_i^t+\frac14\sum_{i<j} b_{ij}
                                 (e_i+e_j)(e_i+e_j)^t .
\]
Here $M$ denotes a matrix, local to the proof. The part
quadratic in $z_1,z_2,z_3$ in the last equation of
\eqref{eq:triplet} is the matrix identity
\[
 M+\xi^2 M'=(A-\xi A')(A-\xi A')^t,\qquad \xi=P/Q .
\]
The ratio $\xi$ is a nonconstant rational function of $u,v$,
whereas all the matrix entries on the left before multiplication
by $\xi^2$ are numerical. Hence
\[
            M=AA^t,\qquad M'=A'(A')^t,\qquad
                       A(A')^t+A'A^t=0 .
\]
If $A_i\ne0$, the $(i,i)$ entry of the last identity gives
$A'_i=0$, and the whole $i$th row gives $A'=0$. A zero vector
forces all the counts on that side to vanish, first by the
off-diagonal and then the diagonal entries of its matrix.
Mixed quadratic terms between two groups likewise show that
at most one group has nonzero counts.

Suppose the active side is $P$. The case of $Q$ follows
by interchanging $P,Q$ and rescaling the three parameters.
Since $M\mathbf1=A$ and $A\ne0$, we have $\sum_i A_i=1$.
Comparing the entries in $M=AA^t$ gives
\begin{equation}\label{eq:auxcounts}
       b_{ij}=4A_i A_j,\qquad
       a_i=A_i^2-\tfrac14\sum_{j\ne i}b_{ij}=2A_i^2-A_i ,
\end{equation}
where $b_{ji}=b_{ij}$. In particular the total count on
this side is one. The coefficient of $z_i$ in the middle
equation of \eqref{eq:triplet} is
\[
        X A_i=P\big(a_i+\sum_{j\ne i}b_{ij}\big)
             =P(3A_i-2A_i^2).
\]
Every nonzero $A_i$ thus has the same value. The entries are
half-integers and sum to one, so either there is one entry
$1$ or there are two entries $1/2$. Formula
\eqref{eq:auxcounts} gives exactly one diagonal class in
the first case and one horizontal class in the second.

If this class has offset $d_*$, the coefficients of the
active variables in $d$ are those in $d_*$. The last equation
of \eqref{eq:triplet}, at first order in these variables,
then gives $d=d_*$. In particular the charge is one. After
subtracting this class, the remaining main counts satisfy
$\sum m_i d_i=\sum m_i d_i^2=0$. This subtraction concerns
scalar sums and does not yet select the sign of the height.

\paragraph{Main positions.}
Let $N_s$ be the signed total at a main position over all
copies and heights. Whether or not an auxiliary class was
subtracted, the scalar offset equation holds for the remaining
main list. For any represented position $s$ choose an array
$l$ isolating it among the represented positions with
proportional $X_s$. In the coefficient of $t_l^2$ multiply
by $X_s^2$ and restrict to the line $X_s=0$ away from the
origin. All other positions with a proportional denominator
have zero entry in this array. The remaining denominators
are nonzero on the chosen line. We obtain
\[
         N_s C_{s,l}^2=C_{s,l}^2
           \left(\sum_{i\ \mathrm{at}\ s}m_i\sigma_{i,l}\right)^2.
\]
In particular $N_s\ge0$. Their sum is zero or one, so all
totals vanish or exactly one is one. This argument determines
totals at positions and allows cancellation between different
copies at a position.

In the latter case denote the position by $s_*$. The
coefficients of $a,b$ in $d$ are those at $s_*$. For any
array $l$, the coefficient of $t_l^2$ on the right of
$d^2=\sum_i m_i d_i^2$ is $C_{s_*,l}^2/X_{s_*}^2$ by
the totals just found. Thus the coefficient of $t_l$ in
$d$ is one of the allowed signed values. All such choices
occur together in \eqref{eq:mainoffset}. This identifies
the main class.

In every case the totals and the auxiliary counts determine
$X$ and $\sum_i m_i(X_i^2+Y_i^2)$. The first equation in
\eqref{eq:triplet} now determines $Y^2$. The two signs of
each nonzero height are available, proving the assertion.
\end{proof}

For a row $e$ write $[e]$ for the formal signed list
$a_1+a_2-a_3$, choosing either of the reflected triples.
It has charge one, zero leading momentum and kinetic energy,
and zero coefficient of $N$ in the kinetic sum. It follows
that for integer $\beta_e$
\begin{equation}\label{eq:strict}
 \begin{gathered}
 |\beta|_1\le K,\quad\sum_e\beta_e=1,\quad
 p=\sum_e\beta_e p_e,\quad g=\sum_e\beta_e g_e
                         \quad\Longrightarrow\quad g\ne p^2
 \end{gathered}
\end{equation}
as rational functions. Otherwise the list $\sum_e\beta_e[e]$
of length at most $3K\le D$ would satisfy \eqref{eq:triplet}
and give a site with zero leading vector. There is no such
site.

\paragraph{Passing from identities to integers.}
Here is the selection principle that we will use several
times. A polynomial number of nonzero rational expressions
of bounded degree in $u,v,a,b,t_l,z_{h,i}$ can be kept
nonzero by choosing these parameters on grids of polynomial
side length, even in prescribed arithmetic progressions.
Indeed the product of their numerators and denominators
is a nonzero polynomial of polynomial degree. A grid having
more members in each coordinate than this degree cannot be
contained in its zero set, by the univariate root bound
applied successively. For a choice in two stages, keep a
nonzero coefficient of the product in the remaining
variables when first choosing $u,v$. The sizes of the
numerical coefficients of the tests play no role.

The grid in $u,v$ can lie in the stated cone with $u,v$
of polynomial size, and we impose
\begin{equation}\label{eq:uvmod}
                         u\equiv2,\qquad v\equiv4\pmod8 .
\end{equation}
This is compatible with the fixed odd congruences to be added
below. At level $2j$ the components of the main vectors
after division by $2^j$ are signed copies of $u,v$, and at
level $2j+1$ of $u+v,u-v$. For the diagonal classes they
are, up to signs, $(u\pm v)/2$ at even levels and $u,v$
at odd levels. Horizontal classes double a diagonal horizontal
component. Hence all nonzero components at level $n$ are
comparable in modulus to $2^{j_s}u$ and divisible by
$2^{j_s}$. Writing $v_2(m)$ for the highest exponent of two
dividing a nonzero integer $m$, we also have
\begin{equation}\label{eq:heightval}
          j_h\le v_2(Y_h)\le j_h+2\qquad(Y_h\ne0).
\end{equation}

For the remaining parameters we will use progressions of
modulus $\exp(O(\log^2 J))$. The offsets have a common
denominator of polynomial size. Indeed $2^{-j_s}X_s$,
$2^{-j_s}Y_s$ and $P_s/Q_s$ use fixed finite lists of
rational forms, and $2^{-j_s}C_{s,l}$ uses the fixed dyadic
list of Lemma~\ref{lem:streams}. Clearing denominators by
a common positive dilation therefore gives offsets of size
$\exp(O(\log^2 J))$. The tests involving offsets at this
stage are homogeneous in them, or imposed separately at
each degree. They include distinctness on different classes
and every nonidentity in \eqref{eq:triplet} and
\eqref{eq:strict} on the indicated lists. If an equality
is still a nonidentity in $N$ after this choice, it excludes
only a bounded number of values of $N$. We specify all tests
involving a given set of parameters before making its grid
choice.

\subsubsection{Resonance with two unknown outputs}

In the transverse linearization a pair of unselected modes
can occur in a single interaction. It is essential here that
the unknowns range over the lattice, since the argument for
a finite list would miss such pairs. Fix a row $e$ and set
$p=p_e$, $g=g_e$. Let $h$ be any high site, including an
auxiliary site, proposed as the head. Write $X=X_h$,
$Y=Y_h$, $d=d_h$, $j=j_h$. We ask which $r,s\in\Z\times N\Z$
can satisfy
\begin{equation}\label{eq:twosplit}
 r+s=k_h+(p,0),\qquad |r|^2+|s|^2=|k_h|^2+g .
\end{equation}

\begin{proposition}\label{prop:twosplit}
Given $a_0>0$ and $0<\gamma<a_0/(3\log 2)$, the preceding
integer choices can be made together with
$N\in[e^{a_0 J},2e^{a_0 J}]$ so that the following statements
hold for every row and every proposed head.
A solution of \eqref{eq:twosplit} requires $h$ to belong to
the head class of $e$. If, in addition,
$2^{\max(0,j-\lfloor\gamma J\rfloor)}$ divides $r_y/N$, then
$\{r,s\}$ is the indicated pair of donors, possibly with their
heights interchanged. The row is reflected if necessary to
give the specified head.
\end{proposition}

\begin{proof}
The distinction between the two assertions has an arithmetic
origin. Congruences at odd primes will exclude the wrong
head classes without any restriction on the two heights
other than membership in $N\Z$. At the correct head we
will use the divisibility of a height by a power of two
to determine the horizontal coordinates.

Put $m=r_y/N$ so $s_y/N=Y-m$. The sum of the horizontal
coordinates is $NX+d+p$. Twice the sum of their squares
minus the square of their sum equals the square of their
difference. Substitution gives
\begin{equation}\label{eq:root}
 \begin{aligned}
 V^2&=N^2[X^2+4m(Y-m)]+2NX(d-p)+\mathcal D,\\
 V&=2r_x-NX-d-p,\qquad
 \mathcal D=(d-p)^2+2(g-p^2).
 \end{aligned}
\end{equation}
In particular $V^2\equiv\mathcal D\bmod N$, independently
of $m$. If the two donors of the given row have leading
horizontal coordinates $A,B$ and offsets $w_1,w_2$, put
$w=w_1-w_2$ and $d_*=(Aw_1+Bw_2)/(A+B)$. Then
\[
  p=w_1+w_2-d_*,\qquad
  g-p^2=-2(w_1-d_*)(w_2-d_*)=\frac{2AB}{(A+B)^2}w^2.
\]
Thus over $\mathbb Q(u,v)$ the constant term is the quadratic
form in the offset parameters
\begin{equation}\label{eq:Dodd}
          \mathcal D=(d-p)^2+\frac{4AB}{(A+B)^2}w^2 .
\end{equation}
The coefficient of $w^2$ is nonzero. If the two linear forms
$d-p$ and $w$ are independent, the rank is two. Dependence
means exactly that $d$ lies on the affine line through
$w_1,w_2$.

\paragraph{The affine line through the donor offsets.}
In a main row $Y_{n,k}=-B$ and $Y_{n,k+1}=A$ for the
unreflected representatives. A form on the affine line
has no auxiliary variables. The four possible coefficients
of $b$ in \eqref{eq:mainoffset} are
\[
       -B/A,\quad A/B,\quad (A-B)/(A+B),\quad -(A+B)/(A-B).
\]
The first two are distinct, so each coefficient specifies
at most one point of the affine line. Solving the linear
equation gives respectively
\[
               w_1,\quad w_2,\quad d_*,\quad
                          (Aw_1-Bw_2)/(A-B).
\]
For a diagonal pair $P_i,Q_i$ feeding a main class, only
the variable $z_i$ of its group can appear. Setting it to
zero fixes the underlying main offset, so the first three
possibilities exhaust the line among listed classes.
For a horizontal head, only $z_i,z_j$ of one group can
appear. The sum of their coefficients is one for a $P$
row and $-P/Q$ for a $Q$ row. By \eqref{eq:auxtable} this
again leaves just the two donors and the head.

When $d=d_*$ formula \eqref{eq:Dodd} gives $\mathcal D=w^2$.
For $d=w_1,w_2$ and the fourth choice, respectively, division
by $w^2$ gives
\[
 \frac{A(A+4B)}{(A+B)^2},\qquad
 \frac{B(B+4A)}{(A+B)^2},\qquad
 \frac{A^4+4A^3B-6A^2B^2+4AB^3+B^4}{(A^2-B^2)^2}.
\]
For example in the last case $d-p=(A^2+B^2)w/(A^2-B^2)$.
When $A=B$ only the first two ratios occur and both equal
$5/4$.

For the nonconstant cases, the possible ratios $t=A/B$,
using the donor order in the construction, are
\[
           -u/v,\qquad v/u,\qquad
             -(u-v)/(u+v),\qquad (u+v)/(u-v).
\]
Indeed a main pair has ratio $-X_s/Y_s$, while a diagonal
pair has ratio $(X_s+Y_s)/(X_s-Y_s)$. Each of the four
fractional linear transformations is invertible modulo
every odd prime. To fix the residue tests explicitly, the
following table lists one prime per ratio in this order
in each of the first three lines.
\[
\begin{array}{c|c|c|c}
 \text{numerator after removing a square}&t&
                  \text{value}&\text{primes}\\ \hline
 t(t+4)&2&12& 7,\ 17,\ 19,\ 29\\
 1+4t&3&13& 11,\ 31,\ 37,\ 41\\
 t^4+4t^3-6t^2+4t+1&2&33& 13,\ 23,\ 43,\ 47\\
 5&1&5&53
\end{array}
\]
For each entry with value $c$ and prime $\ell$,
$c^{(\ell-1)/2}\equiv-1\bmod\ell$, as is checked by
successive squaring. Thus $c$ is a nonsquare. Prescribe
$u,v$ modulo the appropriate prime to give the displayed
$t$ with $B\ne0$ modulo that prime. This is possible by
invertibility, since the common factors in the two leading
components are powers of two. The denominators in these
ratios are then units. The last line needs no condition
on $u,v$. All primes in the table are distinct, so the
conditions are compatible with \eqref{eq:uvmod} by the
Chinese remainder theorem.

Once distinct integral offsets have been chosen, $w\ne0$.
Even if $\ell$ divides $w$, the unit part of
$\mathcal D$ at this prime is a nonsquare. For an integer
$D'\ne0$ its unit part at $\ell$ means $D'/\ell^{v_\ell(D')}$,
where $v_\ell$ is the exponent of the prime in the integer.
Here $v_\ell(\mathcal D)=O(\log^2 J)$ from the size bound on
the offsets. Making $N$ a multiple of $\ell^k$ with
$k>v_\ell(\mathcal D)$ rules out \eqref{eq:root}. Indeed
a square congruent to $\mathcal D$ modulo $\ell^k$ would
have to have the same valuation and the same unit residue.
This explains why a high power of a fixed prime is useful
even though the number of offset differences grows.

\paragraph{Quadratic forms of rank two.}
For these tests we can use new primes simultaneously for
all rows. First choose $u,v$ on the polynomial grid, subject
to the preceding fixed congruences and retaining a nonzero
minor of order two for every rank-two form. After dividing
the leading components at level $n$ by $2^{\lfloor n/2\rfloor}$,
the entries of their linear offset forms range over a fixed
finite list of rational functions of $u,v$. The same holds
for the entries of \eqref{eq:Dodd} and their minors of
order two. Indeed the ratio $A/B$ uses the two donors at
the same level, and each entry in a minor uses only a
bounded number of coefficients. Increasing the number of
parameters adds possible locations for these entries without
increasing the list of values. Consequently the product of
the distinct nonzero numerators and denominators needed for
these forms and minors, evaluated at the chosen $u,v$, is
of polynomial size. We avoid all prime divisors of this
product.

There are enough remaining odd primes of polynomial size
to choose $C\log J$ distinct ones. To see this directly,
\[
      \frac{4^J}{2J+1}\le \binom{2J}{J}
                            \le (2J)^{\pi(2J)},
\]
where $\pi(x)$ counts primes at most $x$. The first bound
uses the largest binomial coefficient. For the second,
the exponent of each prime $\ell$ in the middle quantity
is the sum of
$\lfloor2J/\ell^k\rfloor-2\lfloor J/\ell^k\rfloor$ over
$k\ge1$, so its contribution is at most $2J$. The number
of forbidden prime divisors is only $O(\log J)$.

At each new prime $\ell$ choose all the remaining offset
parameters independently and uniformly modulo $\ell$, with
independent choices for distinct primes. A form of rank at
least two takes a nonzero nonsquare value with probability
bounded below by an absolute constant for all sufficiently
large primes. Indeed diagonalize the form over the field,
a change preserving the uniform distribution. Fix all but
two nondegenerate coordinates, and vary the second so that
the constant term in the first coordinate is nonzero.
At most two choices are excluded. The resulting polynomial
in the first variable is $\alpha(x^2-c)$ with $\alpha c\ne0$.
Writing $\chi$ for the quadratic character extended by zero,
\[
                      \sum_{x\bmod\ell}\chi(x^2-c)=-1
\]
because $(x-y)(x+y)=c$ has $\ell-1$ solutions. At most
two values are zero, giving the asserted lower bound on
the probability.

There are only polynomially many forms, so the union bound
gives a choice making each of them a nonsquare at some new
prime, if $C$ is large enough. Lift all the choices by
the Chinese remainder theorem. The resulting modulus is
$\exp(O(\log^2 J))$. The remaining nonidentity tests can
be imposed by the polynomial grid inside these progressions.
A common denominator can be chosen prime to all the new
primes by their construction. The dilation clearing that
denominator multiplies \eqref{eq:Dodd} by a unit square
at each new prime. Taking $N$ divisible by all of them
therefore excludes every remaining incorrect head.

\paragraph{The remaining choices of $N$.}
Let $U$ be the product of the new primes and of sufficiently
large powers of the fixed primes in the table, enlarged by
any prescribed fixed odd multiple. Then
$\log U=O(\log^2 J)$. Choose
\begin{equation}\label{eq:Nprogress}
 N=2^{b_2} U t,\qquad b_2=\lfloor9a_0J/(10\log2)\rfloor,
 \qquad t\ \text{odd},\qquad e^{a_0J}\le N\le2e^{a_0J}.
\end{equation}
The progression contains more than $\exp(a_0J/12)$ terms
for large $J$, since its length in $t$ is
$\exp(a_0J/10-O(\log^2 J))$. The odd part of each $N$
also exceeds $\exp(a_0J/12)$. This leaves room both for
fixed divisibility requirements and for discarding the
exceptional values of the nonidentities in $N$.

\paragraph{Determination of the donors.}
For the correct head $\mathcal D=w^2$. By \eqref{eq:root},
\eqref{eq:heightval} and the divisibility hypothesis on
$m$, we have
\[
                V^2\equiv w^2\bmod 2^{b_2+j-\lfloor\gamma J\rfloor}.
\]
In fact $2^j$ divides $X,Y$ and both $m,Y-m$ are divisible
by $2^{\max(0,j-\lfloor\gamma J\rfloor)}$. One of $V-w,V+w$
has valuation at most $1+v_2(w)$, since they differ by $2w$.
Thus for some $\varepsilon\in\{-1,1\}$ the integer
$Z'=V-\varepsilon w$ is a multiple of
\[
                L=2^{b_2+j-\lfloor\gamma J\rfloor-1-v_2(w)} .
\]
Substitution in \eqref{eq:root} gives
\begin{equation}\label{eq:smallremainder}
 (Z')^2-N^2[X^2+4m(Y-m)]=2NX(d-p)-2\varepsilon w Z'.
\end{equation}
Each term on the left is divisible by $L^2$.
On the right, \eqref{eq:twosplit} bounds $|V|$ by
$J^C N2^j$, and the offsets are of size $\exp(O(\log^2 J))$.
Thus the right side has size at most
$N2^j \exp(O(\log^2 J))$. Since $v_2(w)=O(\log^2 J)$ and
$2(0.9a_0-\gamma\log2)>a_0$, this is $o(L^2)$.
The right side must vanish.

Finally $X=A+B$ and $d-p=(A-B)w/(A+B)$, whence
$Z'=\varepsilon N(A-B)$. It follows that
$V=\varepsilon(N(A-B)+w)$, so the two horizontal
coordinates are precisely $NA+w_1,NB+w_2$ up to order.
The sum and sum of squares of the two heights fix their
unordered pair. This proves the proposition.
\end{proof}

\paragraph{Distinct rows and interchange of heights.}
In particular the pairs $(p_e,g_e)$ distinguish rows up
to reflection. Indeed a second row with the same moments
gives a splitting at its own head, which must belong to the
first head class. The divisibility hypothesis of
Proposition~\ref{prop:twosplit} holds for the listed donors
at this level, since their level indices differ from the
head index by at most one. Interchanging the heights at a
horizontal head gives the reflection. For a nonhorizontal
head, there are two cases. Up to simultaneous reflection
the leading vectors of the donors are
\[
 \begin{array}{c|cc}
     &\text{first donor}&\text{second donor}\\ \hline
   \text{main row}&(A,-B)&(B,A)\\
   P_i+Q_i\to h &(A,A)&(B,-B)
 \end{array}
\]
with $A=P_s$, $B=Q_s$ in the second line. In either case
$A^2\ne B^2$, and interchanging the heights takes one
displayed pattern to the other. Thus the absolute heights
change at both horizontal coordinates. Neither new site occurs in the list, since
each offset belongs to just one class and $N$ is larger
than twice every offset in modulus.

The distinction also appears in the nonlinear frequencies.
For a correction of the form $A_0/X^2-B_0/(X^2+Y^2)$
evaluated at leading coordinates, the difference of the
sums of the two corrections before and after interchange
is, up to sign,
\begin{equation}\label{eq:exchangedisp}
 B_0\left(\frac1{2A^2}+\frac1{2B^2}-\frac2{A^2+B^2}\right)
       =B_0\frac{(A^2-B^2)^2}{2A^2B^2(A^2+B^2)} .
\end{equation}
The horizontal part cancels. For the first pattern the
two squared lengths are both $A^2+B^2$, and for the second
they are $2A^2$ and $2B^2$. This accounts for the change of
sign between the two cases and gives a nonzero difference
if $B_0\ne0$. Section~\ref{sec:frequencies} will
derive the correction from the Hamiltonian. We first
construct the motion on the selected rows.

\subsection{Dynamics on the selected triples}
\label{sec:controlled}

For the moment each row has a prescribed coefficient depending
on time. We want a path on which the main amplitudes increase
the frequency scale up to level $J$ and then disappear, leaving
only horizontal amplitudes. The path should persist in the
presence of small errors in all the equations. To achieve this
we allow a small number of variations of the coefficients,
called controls. Later each control will be realized by a choice
of initial data for NLS.

\subsubsection{Normalization and equations}

We work in the subspace even in the vertical variable. Thus
two reflected amplitudes are equal. In physical time, with
amplitudes before normalization denoted by $u_v$, a row
$a+b\to c$ with complex coefficient $k$ contributes
\begin{equation}\label{eq:rowfield}
  (\dot u_a,\dot u_b,\dot u_c)
       =(-\bar k u_c\bar u_b,-\bar k u_c\bar u_a,k u_a u_b)
\end{equation}
to the equations on the three sites. The factor $-i$ of
Hamilton's equation is incorporated in $k$. For example the
real Hamiltonian $i k u_a u_b\bar u_c+\text{complex conjugate}$
gives \eqref{eq:rowfield}. We sum these contributions over
all triples, including the reflected ones, before restricting
to the even subspace.

Fix $0<\tau<1$, which can be arbitrarily close to one. Define
\[
  L_*=\operatorname{arctanh}\tau,\qquad
  d_*=\sqrt{1-\tau^2},\qquad
  d_n=d_*\ (0\le n<J),\qquad d_J=1 .
\]
Here $d_n$ denotes an amplitude at a level, as distinct from
the offset $d_h$ at a site. Let $\mu=\Lambda J$ for a large
fixed $\Lambda$ to be chosen below. For positive $r,g$ use
the time and amplitude scales
\begin{equation}\label{eq:levelunits}
 T_n=\frac{2^{n/2}}{gr},\qquad s_n=\frac{t}{T_n},\qquad
 A_n=r\,2^{-n/2}\tau^n,\qquad
 K_n=(T_n A_n)^{-1}=g\,\tau^{-n}.
\end{equation}
In the rest of this subsection the letters $X,P_i,Q_i,H_{ij}$
denote normalized amplitudes. We retain $X_s,Y_s,P_s,Q_s$
for leading coordinates at a position $s=(n,k)$ when
computing kinetic energy. In a main class at $s$ and its
auxiliary group, the normalization is
\[
 u_{\rm main}=\frac{A_n X}{\sqrt{m_s}},\qquad
 u_{\rm diagonal}=\frac{A_n P_i}{\sqrt{3m_s}}\ \text{or}\
                 \frac{A_n Q_i}{\sqrt{3m_s}},\qquad
 u_{\rm horizontal}=\frac{A_n H^{P,Q}_{ij}}{\sqrt{3m_s}}.
\]
Symmetric indices $ij$ and $ji$ refer to the same horizontal
variable. We write $s$ for the local time $s_n$ in equations
where the position is fixed.

In the row $P_i+Q_i\to X$ take coefficient
$-K_n\sqrt{m_s}\,\alpha_i$. For the two rows with horizontal
heads use $K_n\sqrt{3m_s}\,\beta^{P,Q}_{ij}/2$. Substituting
the normalizations in \eqref{eq:rowfield}, the contribution
of the auxiliary group in local time is
\begin{equation}\label{eq:private}
\begin{aligned}
 X'&=-\tfrac13\sum_i \alpha_i P_i Q_i,\\
 P_i'&=\bar\alpha_i X\bar Q_i
       -\tfrac12\sum_{j\ne i}\bar\beta^P_{ij} H^P_{ij}\bar P_j,
 & (H^P_{ij})'&=\beta^P_{ij} P_i P_j,\\
 Q_i'&=\bar\alpha_i X\bar P_i
       -\tfrac12\sum_{j\ne i}\bar\beta^Q_{ij} H^Q_{ij}\bar Q_j,
 & (H^Q_{ij})'&=\beta^Q_{ij} Q_i Q_j .
\end{aligned}
\end{equation}
For instance the two diagonal amplitudes in the first
equation give $1/(3m_s)$ after removing $A_n^2$, and the
row coefficient and output normalization give $m_s$ after
using $T_n A_n K_n=1$. In each horizontal equation both
assignments of the heights contribute, which cancels the
factor $1/2$. For a diagonal donor only one of these
assignments occurs. The reference coefficients are
$\alpha_i=\beta^{P,Q}_{ij}=\mu$.

On a main row $e=(a,b;c)$ from level $n$ to $n+1$ take
\[
           k_e=\frac{K_n}{\sqrt2}\,
                    \pi_e\sqrt{m_a m_b m_c}\,F_e(s_n),
\]
where $m_a,m_b,m_c$ are the numbers of copies at the indicated
positions. Since $A_{n+1}/A_n=\tau/\sqrt2$, the contributions
in the donor time $s_n$ are
\begin{equation}\label{eq:mainfield}
 \begin{aligned}
 X_a'&=-\tfrac{\tau}2 m_a\pi_e\,\overline{F_e} X_c\bar X_b,
 & X_b'&=-\tfrac{\tau}2 m_b\pi_e\,\overline{F_e} X_c\bar X_a,\\
 X_c'&=\tau^{-1} m_c\pi_e F_e X_a X_b .
 \end{aligned}
\end{equation}
When written in physical time a contribution in $s_n$ is
divided by $T_n$. At a fixed donor the sum over incident
rows consists of two probability averages by
\eqref{eq:marginal}, one with each neighbor. At a head it
consists of one such average. Thus for bounded $F_e$ the
bounds for the main vector field and its first two derivatives
on bounded sets, in the maximum norm and the local time,
are independent of the number of copies.

\subsubsection{The reference motion}

Let $f$ be a smooth nonnegative profile supported in
$(2,2.3)$ of integral $L_*$. Set $F_e=f$ for every main
row at its own level. At the start of a transfer take
every donor equal to one and every head equal to zero in
the normalized variables. By the marginal identities
the common donor and head values $D,H$ solve
\[
              D'=-\tau f H D,\qquad H'=\tau^{-1}f D^2.
\]
The conserved quantity $D^2+\tau^2 H^2=1$ and separation
of variables give
\begin{equation}\label{eq:mainpulse}
    D(s)=\operatorname{sech} a(s),\qquad H(s)=\tau^{-1}\tanh a(s),
                 \qquad a(s)=\int_{-\infty}^s f(v)\,dv .
\end{equation}
The final values are $d_*$ and $1$. Since
$2.3/\sqrt2<1.8<2$, a receiving level has reached one
by $s_{n+1}=1.8$, before it acts as a donor. Level zero
starts at one, and all higher levels start at zero.

The remaining main amplitude $d_n$ at level $n$ is now
moved to the horizontal classes. At level $J$ the entire
incoming amplitude is available for this purpose. Up to
this transfer all auxiliary variables of the group vanish.
With
\[
                         \sigma=\mu d_n(s_n-3)
\]
the following is an exact orbit of \eqref{eq:private} at
the reference coefficients,
\begin{equation}\label{eq:pulse}
 X=\tfrac{d_n}2(1-\tanh\sigma),\qquad
 H^{P,Q}_{ij}=d_n-X,\qquad
 P_i=Q_i=\tfrac{d_n}{\sqrt2}\operatorname{sech}\sigma .
\end{equation}
Indeed if $p$ and $h$ are the common diagonal and horizontal
values, \eqref{eq:private} reduces to
$X'=-\mu p^2$, $h'=\mu p^2$, $p'=\mu(X-h)p$. Formula
\eqref{eq:pulse} satisfies these equations with
$p^2=2Xh$.

To join this orbit to the main motion, multiply its deviation
from the left constant state $(X,p,h)=(d_n,0,0)$ by a smooth
cutoff rising from zero to one on $2.6<s_n<2.7$. On the
right cut off the deviation from $(0,0,d_n)$ in the same
way, decreasing from one to zero on $3.3<s_n<3.4$. The
main motion is already constant on the first interval.
The resulting reference path is denoted by $Z^0$. Its
defect in the equations in local time is bounded by
\begin{equation}\label{eq:cutpulseerror}
 C(1+\mu)e^{-0.3\mu d_n}\le C e^{-\Lambda d_*J/5},
\end{equation}
since the deviation and its derivative in $\sigma$ are
$O(e^{-|\sigma|})$ there. The initial and final states of
this joined path have exactly the required coordinates.

\paragraph{Distribution of the kinetic energy.}
A single triple changes the squared moduli in the proportions
$(-1,-1,1)$ with common rate $2\Rea(k u_a u_b\bar u_c)$.
The sum with weights $X_s^2+Y_s^2$ at the leading vectors
is therefore conserved for any time dependence of $k$.
Put $\mathfrak e_n=2^n(u^2+v^2)$ with the two integer
parameters of the geometry. When the normalized main
amplitudes at a level equal one, all four positions together
carry $8\mathfrak e_n A_n^2$, since the two heights of each
class are counted separately. The ratio of this quantity
at $n+1$ to that at $n$ is $\tau^2$.

For one main class and its auxiliary group during
\eqref{eq:pulse}, there are six diagonal entries and three
horizontal ones on each of the $P,Q$ sides. Their contribution
together with the main class is
\[
 \frac{A_n^2}{m_s}
 \big(2\mathfrak e_n X^2+4(P_s^2+Q_s^2)(p^2+h^2)\big)
    = \frac{2\mathfrak e_n A_n^2}{m_s}(X^2+p^2+h^2).
\]
Since $p^2=2Xh$ and $X+h=d_n$, the last parenthesis equals
$d_n^2$. This accounts for exactly the remainder at each
level and for all of the incoming energy at level $J$. On either cutoff interval let $\chi$ be the cutoff and
$y=\min\{X,h\}$ for the uncut orbit. The cut amplitudes satisfy
\[
 X_c+h_c=d_n,\qquad
 X_c^2+p_c^2+h_c^2=d_n^2-2\chi(1-\chi)d_n y .
\]
Since $y/d_n=(1+e^{2|\sigma|})^{-1}$, the relative error
in the total leading kinetic energy of the group is
$O(e^{-0.6\mu d_n})$.

\paragraph{A common receiving profile.}
In Section~\ref{sec:flux} it will be useful to keep the
normalized receiving profile independent of $\tau$. Take
a fixed nonnegative probability density $\psi_0$ supported
in $(2,2.3)$ of Gevrey order two, meaning that its $l$th
derivative has supremum norm at most $C^{l+1}(l!)^2$.
Define
\begin{equation}\label{eq:commonprofile}
 F_0(s)=\int_{-\infty}^s\psi_0(v)\,dv,\qquad
 f(s)=\frac{\tau\psi_0(s)}{1-\tau^2 F_0(s)^2}.
\end{equation}
Then $a(s)=\operatorname{arctanh}(\tau F_0(s))$ in
\eqref{eq:mainpulse} and the head value is $F_0(s)$.
The function $f$ is of the same Gevrey order, with constants
depending on $\tau$. In fact Leibniz's formula bounds the
derivatives of a product in this class. For the reciprocal
of $D=1-\tau^2 F_0^2\ge1-\tau^2$, differentiate $D D^{-1}=1$
and argue by induction with target bound $C_1 C_2^l(l!)^2$.
Dividing the terms with $j\ge1$ derivatives on $D$ by this
bound gives at most
$C(1-\tau^2)^{-1}(C/C_2)^j/\binom{l}{j}$ each. A fixed
large $C_2$ makes their sum less than one, proving the claim.

\paragraph{Variations of the coefficients.}
There will be one complex parameter $\zeta_c$ for each
main class at a level $n+1>0$. In every row ending at this
class replace $f(s_n)$ by
\[
                F_e(s_n)=f(s_n)+\zeta_c f_1(s_n)
\]
where $f_1$ is a smooth probability density supported in
$(2.31,2.39)$. The separation from the support of $f$ will
make the effect of this variation on the head particularly
simple. In each auxiliary group we also vary $\alpha_1$
and all six $\beta^{P,Q}_{ij}$ by adding complex multiples
of
\begin{equation}\label{eq:controlbump}
                      \mu d_n\psi(\sigma-S),
\end{equation}
which has integral one in $s_n$. Here $S$ is sufficiently
large and fixed, and $\psi$ is a smooth probability density
supported in $(-\epsilon,\epsilon)$ for a sufficiently
small fixed $\epsilon>0$. Only an eight-dimensional real
subspace of these fourteen real parameters will be used.
Both $f_1$ and $\psi$ can be taken of Gevrey order two.

\subsubsection{An inverse on the half-line}

The linear estimate must accommodate two different boundary
conditions. At the initial time we can choose very small
diagonal amplitudes. At infinity every nonhorizontal amplitude
has to vanish. The data that can be varied in a main transfer
and the controls in \eqref{eq:controlbump} will be used for
different parts of this problem.

Write $l=v_2(Y)$ at a site with nonzero leading height $Y$.
By \eqref{eq:heightval} it lies between $\lfloor n/2\rfloor$
and $\lfloor n/2\rfloor+2$. The estimates here allow any
fixed upper excess instead of $2$. With $M_0>0$, $B_0\ge20$
fixed, put
\begin{equation}\label{eq:tailweight}
 W_l(t)=\exp[J(grt/2^l-B_0)_+],\qquad
 G_n(t)=\exp[M_0 J\,b(s_n)] .
\end{equation}
Here $b$ is smooth nonincreasing, one up to $2.45$ and
zero from $2.55$ on. Choose
\begin{equation}\label{eq:Lambdactrl}
              \Lambda d_*\ge100(1+M_0)(1+\|b'\|_\infty).
\end{equation}
Thus $\mu$ grows linearly with $J$. This will matter for the
exterior estimates of Section~\ref{sec:partial}. The weight
$w_i$ at a normalized coordinate $i$ is $W_l$ for a main
coordinate, $G_n W_l$ for a diagonal coordinate and one for
a horizontal coordinate. The factor $G_n$ ensures smallness
at the initial time on the only coordinates whose initial
values are free. The use of $v_2(Y)$ in the late weight
will permit multiplication estimates in the full equation.

For a forcing $F$ in physical time and a response $v$ put
\begin{equation}\label{eq:controlnorms}
 \begin{aligned}
 \|F\|_{\rm in}&=\max_i\int_0^\infty w_i(t)|F_i(t)|\,dt,\\
 \|v\|_{\rm sol}&=\max_i\left(\sup_{t\ge0} w_i(t)|v_i(t)|
  +\int_0^\infty w_i(t)|\dot v_i(t)|\,dt
  +\mathbf1_{\{Y_i\ne0\}}\int_0^\infty
               w_i(t)|v_i(t)|\,\frac{dt}{T_{n(i)}}\right).
 \end{aligned}
\end{equation}
Here $n(i)$ is the level of the coordinate. In local time
the forcing becomes $T_n F_i(T_n s_n)$, so both its integral
and the weighted variation of the response are unchanged.
There is no integral of the horizontal response itself,
since its limit is to be part of the new axial motion.

\begin{proposition}[Linear response of the finite system]\label{prop:control}
Linearize \eqref{eq:private} and \eqref{eq:mainfield} about
$Z^0$ at the reference coefficients, including the first
variations of the controls. For every continuous additive
forcing $F$ of finite input norm there is a real linear choice
of response $v$ and control parameters $\mathbf a$ satisfying
\begin{equation}\label{eq:response}
               \|v\|_{\rm sol}+\|\mathbf a\|_\infty
                            \le J^C\|F\|_{\rm in}.
\end{equation}
The main and horizontal responses start at zero. All main
and diagonal responses tend to zero at infinity. At each
level $n>0$ every main response vanishes at $1.8T_n$.
The initial diagonal responses are bounded by
$e^{-M_0J}J^C\|F\|_{\rm in}$. The constants may depend on
the fixed weights and $\tau$.
\end{proposition}

\begin{proof}
We first prescribe the values of the main responses between
their incoming and outgoing transfers. This prevents a loss
from repeated propagation through the levels. With those
values fixed, the remaining boundary problem splits into
groups of fixed dimension, one per main class.

\paragraph{The condition at a receiving level.}
Up to the time of the auxiliary transfer in a given group,
both diagonal families and all horizontal entries in the
reference path of that group vanish. Hence the differential
of the auxiliary contribution to $X'$ is zero. On an interval
where a main row acts, the linearized main equations are
independent of the auxiliary responses of all three incident
classes. This property is local to the classes and is
unaffected by any overlap in physical time of auxiliary
transfers at other levels.

For the main transfer out of level $n$, the incoming head
response at $s_n=2$ is obtained by integrating its forcing
from zero. The donor response there is determined by the
forcing since its value is prescribed to be zero at
$s_n=1.8$ for $n>0$, or at time zero for $n=0$. The weights
on these main components are one throughout the indicated
intervals by \eqref{eq:tailweight}. On $[2,2.3]$ the linearized
main matrix has a uniform bound in the maximum norm by
\eqref{eq:marginal}. In the integral equation on this
interval the inhomogeneous term has maximum norm at most
a constant times $\|F\|_{\rm in}$, since each component
has this integral bound. Iterating the integral equation,
the $k$th term is bounded by $C^k(0.3)^k/k!$ times that
bound. Thus the final values and the variations on this
interval have bounds independent of the number of copies.

On the support of $f_1$ the reference main coefficient
vanishes and the reference donor values are $d_*$. The
variation of $F_e$ contributes to a given head, after
integration,
\[
       \tau^{-1}d_*^2\,m_c\sum_{e\ \mathrm{into}\ c}
                                      \pi_e\zeta_c
                         =\tau^{-1}d_*^2\zeta_c .
\]
The next prescribed zero of its response is at
$s_n=1.8\sqrt2$, after $2.39$ and before the next outgoing
transfer. We can therefore choose $\zeta_c$ uniquely to
cancel the value there, including the intervening forcing.
The simultaneous changes on all donors are bounded by
$C\max_c|\zeta_c|$ by the two marginal sums. The estimate
for a donor at the start of its auxiliary transfer depends
only on these bounds and on the forcing since its previous
prescribed zero. In particular no bound is raised to the
power $J$ in this argument.

\paragraph{Approach to the auxiliary transfer.}
Fix one group. On the left of the cutoff $s_n=2.6$ the
diagonal differential, in local time, is
\[
          \mu X(s_n)\mathcal B,\qquad
          \mathcal B(P,Q)=(\bar Q,\bar P)
\]
on the two triples of diagonal components. The map
$\mathcal B$ is a real orthogonal involution and the
reference $X$ is nonnegative, including its earlier
main transfer. The horizontal differential is zero on
this interval. We take zero initial values for the
negative projection of the diagonal response and for
all horizontal responses. For the positive projection
we impose zero value at $\sigma=-S$, using $S$ fixed
and large as in \eqref{eq:controlbump}.

To see the bounds for this mixed condition, first continue
the left matrix with $X=d_n$ from $s_n=2.6$ up to
$\sigma=-S$. Integrate the negative projection forward
and the positive one backward. All late weights are one
here. In the positive projection the weighted kernel
for $s\le u$ is bounded by
\[
 \frac{G_n(T_n s)}{G_n(T_n u)}
          \exp\left(-\mu\int_s^u X(v)\,dv\right)\le1.
\]
Indeed the change of $G_n$ occurs where $X=d_n$ and
$|(\log G_n(T_n s))'|\le\mu d_n/10$ by
\eqref{eq:Lambdactrl}. The forward kernel on the negative
projection uses the reciprocal weight ratio and is also
bounded by one. These estimates cover the initial waiting
interval even when $X=0$.

From the left cutoff to $\sigma=-S$ the difference of
the actual linearization and the continued left matrix
in $\sigma$ time, on the full group, is bounded by
$C e^\sigma$ by \eqref{eq:pulse}. Here all weights are
one. The kernels just obtained, together with forward
integration for the main and horizontal responses starting
at the cutoff, give a perturbation of supremum norm at most
$C e^{-S}$. For large $S$ the geometric series constructs
the actual solution up to $-S$, including the required
initial positive projection. This projection has size at
most $C e^{-M_0J}\|F\|_{\rm in}$ by the first weight.
All intervals used so far are bounded in local time and
the coefficients in that time are $O_\Lambda(J)$. The
equations therefore give the weighted variation and local
integral bounds in \eqref{eq:controlnorms} with at most a
polynomial loss. We may now continue forward over any fixed
central interval in $\sigma$ since its coefficient matrix
is bounded there. Initially we set the added auxiliary
controls equal to zero.

\paragraph{Traces leading to decay.}
At the right constant state $X=0$, $P=Q=0$, $H_{ij}^{P,Q}=d_n$,
the homogeneous main and horizontal differentials vanish.
In $\sigma$ time the diagonal differential on each triple is
$P\mapsto-C\bar P$ with
\[
             C=\tfrac12
                \begin{pmatrix}0&1&1\\1&0&1\\1&1&0\end{pmatrix}.
\]
Its eigenvalues as a real matrix on $\R^3$ are
$1,-1/2,-1/2$. The real and imaginary parts of the
differential use opposite signs of $C$. The two triples
therefore have together six stable and six unstable
real directions, with rates of modulus at least $1/2$.

Take a matching point $\sigma_0\ge S$ within a fixed
distance of $S$. First use the constant right matrix on
$[\sigma_0,\infty)$. Prescribe the stable and horizontal
coordinates at $\sigma_0$ and integrate them forward. Integrate
the unstable projection and the complex main component
backward from zero at infinity. The three entries of a
given diagonal triple have the same absolute height. In
$\sigma$ time their weight satisfies, almost everywhere,
\[
          0\le \frac{d}{d\sigma}\log W_l
                \le \frac{2^{n/2-l}}{\Lambda d_n}
                \le\frac{\sqrt2}{\Lambda d_*}<1/10 .
\]
The stable forward and unstable backward kernels thus retain
exponential decay after insertion of the weights. For the
backward main integral the ratio of the weights is at most
one by monotonicity. The forward horizontal integral is
unweighted. These estimates bound the supremum norm by
the weighted integral of the forcing and the prescribed
trace.

The integrals in \eqref{eq:controlnorms} also have uniform
bounds. For the diagonal components one integrates the
exponential kernels. For the main component interchange the
forcing and time integrals, writing $s_0$ for the local
time of $\sigma_0$. For $u\ge s_0$ one has
\[
 \int_{s_0}^u\frac{W_l(T_ns)}{W_l(T_n u)}\,ds
       \le B_0\,2^{l-n/2}+2^{l-n/2}/J .
\]
The first term bounds the length before the weight grows,
and the second integrates its exponential ratio thereafter.
Here the upper bound on $l-\lfloor n/2\rfloor$ is used.

The actual matrix differs from the constant one by
$O(e^{-\sigma})$ up to the right cutoff and is equal
to it afterwards. The late weights are one throughout
the support of the difference. The corresponding integral
operator has norm at most $C e^{-\sigma_0}$ in weighted
supremum norm. Inverting by its geometric series and using
the previous integral estimates gives the same bounds for
the actual solution. The weighted variation follows by
substitution in the equations, with at most a factor
$O_\Lambda(J)$ in local time. In particular the allowable
traces at $\sigma_0$ are a graph over the stable and
horizontal coordinates. The graph gives the main and
unstable coordinates, has linear part of norm at most
$C e^{-\sigma_0}$ and has constant part bounded by
$C\|F\|_{\rm in}$. We have eight real conditions to meet,
two for the main variable and six for the unstable
projections.

\paragraph{Matching the eight conditions.}
Consider first a control of prescribed integral in local
time concentrated at $\sigma=S$. It adds the control column
of the differential, multiplied by that integral, to the
left trace. At $S$ write
\[
            p=\frac{d_n}{\sqrt2}\operatorname{sech} S,\qquad
            h=d_n-X.
\]
The $\alpha_1$ column acts on the complex main variable by
$-p^2/3$ and on the two affected diagonal variables with
coefficients of modulus $Xp$. Since $X=p^2/(2h)$ and
$h$ is bounded below, a normalization giving a unit main
change gives only $O(p)$ on the other components. The
three horizontal row controls on either side act on the
corresponding diagonal triple by
\[
            -\frac{hp}{2}
              \begin{pmatrix}1&1&0\\1&0&1\\0&1&1\end{pmatrix}
\]
on conjugated inputs in the order $12,13,23$. This matrix
is invertible since the integer matrix has determinant
$-2$. These controls have zero main component. A change
of size one on the diagonals gives a horizontal change
of size $O(p)$ because the latter coefficients are $p^2$.

Restrict the six complex horizontal controls to the inverse
images of the six real unstable directions, with zero stable
projection. Together with the complex $\alpha_1$ column
this gives eight real parameters. Subtracting the required
graph value from the main and unstable coordinates defines
eight discrepancies. In the stated normalizations their
matrix is the identity plus $O(e^{-S})$, including the
effect of the graph slope. The normalizations can depend
on $S$ and $d_*$, since $d_n$ has just two possible values.

Fix $S$ large. For the smooth profiles \eqref{eq:controlbump}
take $\sigma_0=S+\epsilon$. The contribution to the trace is
the integral of the control columns transported to
$\sigma_0$ by the homogeneous evolution. On this interval
of length $2\epsilon$ the matrix and the derivatives of
the columns in $\sigma$ are uniformly bounded. Thus the
difference from the normalized instantaneous contribution
transported from $S$ is $O_S(\epsilon)$, by variation of
constants. The homogeneous graph at $\sigma_0$ pulls back
to the homogeneous graph at $S$ under the same evolution.
The discrepancy matrix stays invertible for all sufficiently
small fixed $\epsilon$. Its inverse gives the desired
linear choice of parameters with a uniform bound. The
estimates on both sides of the match and on the fixed
central interval now give \eqref{eq:response}. The backward
integrals impose the required decay, and the earlier main
conditions are unchanged because these controls act only
after the last main interaction of their class.
\end{proof}

We shall realize the time dependence in this proposition by
a finite Fourier series. The estimate needed for that purpose
is local in the scaled time.

\begin{remark}[Fourier approximation]\label{rem:fourier}
A density proportional to $\exp(-1/(1-t^2))$ on $|t|<1$,
extended by zero and then translated and rescaled, may be
used for the profiles. At distance $d$ from the nearest
endpoint, Cauchy's formula on a circle of radius $c d$
applies with modulus bounded by $C e^{-c'/d}$. Indeed
the real part of $1/(1-z^2)$ there is at least $c'/d$
for small $c$. Maximizing $d^{-k}e^{-c'/d}$ costs at most
$C^k k!$, giving derivative bounds $C^{k+1}(k!)^2$.
After the scalings used above the bound in local time is
$J C_\Lambda^{k+1}J^k(k!)^2$.

Periodize the profiles on a fixed interval containing their
supports in its interior. If the period is $T$, integration
by parts $k$ times bounds the absolute value of the $m$th
coefficient, $m\ne0$, by
\[
                C_\Lambda J
               \left(\frac{C_\Lambda T J}{2\pi |m|}\right)^k
                        (k!)^2 .
\]
With $k$ the integer part of a small multiple of
$\sqrt{|m|/J}$ and $k!\le k^k$ this gives
$C J\exp(-c\sqrt{|m|/J})$. The sum for $|m|>J^{10}$
is at most $e^{-J^2}$ for large $J$. The constant
coefficients $\mu$ remain unchanged. The approximation
repeats outside the chosen interval. Its subsequent copies
are estimated with \eqref{eq:tailweight} in
Section~\ref{sec:fixed}.
\end{remark}

\subsubsection{Control through the horizontal equations}

The impulse calculation in Proposition~\ref{prop:control}
uses the direct effect of $\alpha_1$ on the main component.
There is also an indirect way to control that component.
It gives additional freedom in the position and moments of
the profiles. We record the argument because it identifies
the role of the free terminal horizontal amplitudes.

\begin{corollary}\label{cor:horizontalctrl}
The conclusion of Proposition~\ref{prop:control} holds
with the main row controls $\zeta_c$ retained and all
$\alpha_i=\mu$. In each auxiliary group only the six
coefficients $\beta^{P,Q}_{ij}$ are varied. These variations
can be taken of the form $\mu$ times linear combinations of
fixed Gevrey profiles of order two supported in any prescribed
bounded nonempty open interval of $\sigma$. For any fixed
integer $r\ge0$ all their moments of orders $0,\ldots,r$ in
$\sigma$ may be required to vanish. Eight real parameters
per auxiliary group suffice for these variations, with the
same profiles for both possible values of $d_n$ and all
sufficiently large $J$.
\end{corollary}

\begin{proof}
First consider the uncut orbit \eqref{eq:pulse}. Divide the
state by $d_n$ and use $\sigma$ as time. The orbit is then
\[
  x=(1-\tanh\sigma)/2,\qquad h=1-x,\qquad
  p=2^{-1/2}\operatorname{sech}\sigma,\qquad h'=p^2 .
\]
The linearized equation is independent of $d_n$. It splits
into real and imaginary systems, labeled by $\epsilon=1,-1$,
respectively. In either system write $X_1$ for the main
variation and $a_i,c_i$ for the two triples of diagonal
variations. On the $P$ side denote the horizontal variations
by $b_{ij}$ and the variations of $\beta_{ij}^P/\mu$ by
$l_{ij}$. With the same notation on the $Q$ side bearing
a superscript $Q$ when needed, the equations on the first
side are
\begin{equation}\label{eq:adjpulse}
\begin{aligned}
 X_1'&=-\tfrac p3\sum_i(a_i+c_i),\\
 a_i'&=p X_1+\epsilon x c_i
  -\tfrac12\sum_{j\ne i}
       (p b_{ij}+\epsilon h a_j+\epsilon hp\,l_{ij}),\\
 b_{ij}'&=p(a_i+a_j)+p^2 l_{ij}.
\end{aligned}
\end{equation}
The equations on the other side are obtained by interchanging
$a,c$ and using its own horizontal variations and controls.
The factor $\epsilon$ in the diagonal control term comes
from conjugation. The same control occurs without this
factor in the horizontal equation.

\paragraph{The adjoint of the terminal condition.}
Let $L(\sigma)$ be the combined $26\times26$ homogeneous
matrix and $C(\sigma)$ the matrix of all twelve real controls.
Take $S$ sufficiently large beyond the chosen interval.
On $[S,\infty)$ the matrix is its constant limit plus
$O(e^{-\sigma})$. Use the same forward and backward
kernels as above, in unweighted supremum norm, prescribing
the stable and horizontal coordinates at $S$, and
requiring the main coordinate to tend to zero and
the solution to be bounded. The resulting graph of
homogeneous traces has codimension eight. Let $D_S$
be the map to $\R^8$ taking the constrained coordinates
minus their graph values. Write $U(t,s)$ for homogeneous
evolution from $s$ to $t$ and put
\[
                   A(\sigma)=D_S U(S,\sigma).
\]
For $\sigma\ge S$ this matrix is bounded and its columns
at horizontal variations are $O(e^{-\sigma})$. To prove
boundedness insert a jump $v$ at time $\sigma$ in the
bounded right problem with zero stable and horizontal data
at $S$. Thus the solution is homogeneous on either side
and its two traces differ by $v$, right minus left.
The constant limiting kernels have norm at most one on
the jump, and the integral of the perturbation is
$O(e^{-S})$. The trace at $S$ is therefore bounded by
$C|v|$. Adding $U(S,\sigma)v$ to this trace gives the
initial state of a homogeneous solution agreeing with
the right part after the jump. Its discrepancy vanishes.
Thus the discrepancy of the original trace is
$-A(\sigma)v$, proving the bound. At time $\sigma$ itself
the same graph construction has slope $O(e^{-\sigma})$.
The map $A(\sigma)$ vanishes on this graph by definition.
Any horizontal unit vector differs from a vector on the
graph by at most $C e^{-\sigma}$, which proves the second
estimate.

For a real row $\lambda$ on the eight discrepancies put
$w(\sigma)=\lambda A(\sigma)$. It satisfies
$w'=-wL$. All entries are real analytic on the real
line. Indeed the coefficients in \eqref{eq:adjpulse}
extend holomorphically to a disc at each real point,
and the iterated integrals for the evolution converge
uniformly on smaller discs. Suppose $w C$ vanishes on the given
open interval, hence everywhere. Write $r_i$ for
the adjoint components at $a_i$ and $t_{ij}$ for
those at $b_{ij}$. The two appearances of $l_{ij}$ in the
diagonal equations have the same coefficient. Thus the
vanishing of the corresponding control column, and then
the adjoint equation at $b_{ij}$, give
\[
 p^2 t_{ij}=\epsilon hp(r_i+r_j)/2,\qquad
 t_{ij}'=p(r_i+r_j)/2
        =\epsilon(h'/h)t_{ij}.
\]
Consequently $t_{ij}$ is a constant times $h^\epsilon$.
But $h\to1$ and the horizontal adjoint entries tend
to zero. Hence $t_{ij}=0$ for every edge. The three
pair sums $r_i+r_j=0$ force all $r_i=0$, on each side
and for both signs $\epsilon$. The adjoint equation at
$a_i$ now gives $p w_{X_1}/3=0$. Thus $w=0$, and
$\lambda=0$ by surjectivity of $D_S$.

\paragraph{Profiles and their moments.}
By variation of constants the map from the controls to
the eight homogeneous discrepancies at $S$ is
\[
            l\longmapsto\int A(\sigma)C(\sigma)l(\sigma)\,d\sigma .
\]
If a row annihilates its range on smooth controls supported
in the prescribed interval, then $wC$ vanishes on the
interval. The preceding calculation proves surjectivity.
For the moment conditions use the $(r+1)$-st derivatives
of translated and rescaled Gevrey densities supported
there in individual real control coordinates. Integration
by parts against $\sigma^j$, $j\le r$, gives zero. If a row annihilates
all such tests, integration by parts and shrinking
the bumps imply that the $(r+1)$-st derivative of
$wC$ vanishes on the interval. Analyticity makes
$wC$ polynomial on the entire line. It tends to zero
at $+\infty$ since $A$ is bounded there and $C$ tends
to zero, so the preceding argument applies. Eight
fixed real tests therefore suffice by finite-dimensional
linear algebra. In particular one can leave the constant
Fourier coefficients on the six edges unchanged.

Finally use the cut trajectory in the actual problem.
The linearization on each fixed central interval is
identical for large $J$. On the right of $S$ the change
in the tail matrix due to the cutoff has integral
$O(e^{-0.3\mu d_n})$ in $\sigma$, by \eqref{eq:pulse}.
The integral maps determining the two right problems
have contraction constants at most $1/2$ for $S$ large.
Their difference on bounded sets has the same integral
bound. Subtracting their fixed point equations shows that
the homogeneous trace graphs differ in norm by
$O(e^{-0.3\mu d_n})$.
For the cut trajectory the unweighted homogeneous
condition gives the same graph as the weighted one
because after the cutoff the main and unstable components
are zero and the stable exponent exceeds the weight
slope. Thus the fixed eight-column response stays
invertible with a uniform bound. A control supported
before the earlier matching point can be handled
by taking the left matching point farther left at the
outset. The bounded central evolution and all the
weighted estimates of Proposition~\ref{prop:control}
apply. Scaling the state back costs constants depending
only on $d_*$. Taking a fixed number of derivatives preserves Gevrey
order two, since $(k+r+1)!/k!$ grows polynomially in $k$.
Thus Remark~\ref{rem:fourier} still applies.
\end{proof}

\paragraph{Ranks at one point of the orbit.}
There is a useful distinction between prescribing the
terminal graph and prescribing the entire terminal state.
For each of the two thirteen-dimensional real systems in
\eqref{eq:adjpulse}, now using $L,C$ for the matrices
on that system alone, consider the successive groups
of columns
\[
 C,\qquad C'-LC,\qquad C''-L'C-2LC'+L^2 C .
\]
The ranks after adjoining each group, at any finite
$\sigma$, are $6,9,9$ on the real side and $6,12,13$
on the imaginary side. Thus one finds four relations on
the real side even after two differentiations.

To verify the ranks, start an adjoint at this time
with arbitrary row values and write
$R=w_{X_1}$, $r_i=w_{a_i}$, $s_i=w_{c_i}$.
The successive constraints are the vanishing of
$w C$ and its first and second derivatives. The
first six constraints determine $t_{ij}$ on each
side as above. Differentiating those equations
once and using the equation for $t_{ij}'$ gives
\[
 r_i'=(2\epsilon x-1)r_i,\qquad
 s_i'=(2\epsilon x-1)s_i .
\]
Indeed the differentiated identity for $r_i+r_j$
has logarithmic factor $\epsilon h'/h-h'/h+p'/p$.
Since $h'/h=2x$ and $p'/p=2x-1$, this factor is
$2\epsilon x-1$. The three pair sums determine all
three entries. Meanwhile the adjoint
equation at each $a_i$, after eliminating $t_{ij}$, gives
$r_i'=p R/3-\epsilon x s_i-\epsilon h r_i$.
Thus the additional conditions are
\[
 pR/3=(\epsilon(1+x)-1)r_i+\epsilon x s_i
       =(\epsilon(1+x)-1)s_i+\epsilon x r_i .
\]
For $\epsilon=1$ there are four free parameters,
since $r_i+s_i=pR/(3x)$. These row values continue
to solve the adjoint constraints for all times by
taking $R$ proportional to $x$ and $r_i,s_i$
proportional to $p$, with the determined horizontal
values proportional to $h$. In fact
$R'=-p\sum_i(r_i+s_i)=-2hR$.
For $\epsilon=-1$ there is only one free parameter,
since $r_i=s_i=-pR/(6(1+x))$. If the second
derivatives vanish too, the last relations hold
through the first derivative at this time. For
$R\ne0$ we have $R'/R=p^2/(1+x)$, hence
\[
 r_i'/r_i=2x-1+2p^2/(1+x),
\]
which cannot equal $-2x-1$ as $x>0$.
This proves the ranks. For the four real relations the
horizontal entries are proportional to $h$, which tends
to one. Their required decay in the terminal adjoint
condition forces their coefficients to vanish, exactly
as in the proof of Corollary~\ref{cor:horizontalctrl}.

We have so far allowed coefficients to be specified as
functions of time. We next construct the finite axial lists
that will produce their Fourier components in the autonomous
equation.

\subsection{Axial packets with two prescribed integer moments}
\label{sec:packets}
For each row $e$ we need a signed list of axial frequencies
of charge one with first and second moments $p_e,g_e$ from
\eqref{eq:rowmoments}. A single axial frequency would give
$g_e=p_e^2$, excluded by \eqref{eq:strict}. Moreover the same
two moments must be available on many disjoint lists, one
for each Fourier component of the time profile. We call such
a list a packet. The positions within a packet have to
meet an additional condition. The sum of their nonlinear
frequency shifts with the prescribed signs should be very
small before any of the packet coordinates is used. We
first prepare the axial motion at which these shifts are
to be computed.

\subsubsection{A common period for the old motion}

Fix a nonzero finite axial input on support $F$ in the
small chart of Proposition~\ref{prop:axial}, with positive
actions there. We may perturb these actions by $O_F(J^{-1})$
so that \eqref{eq:oldmesh} holds, with some fixed $C_0$, and
\[
      \Omega_k=k^2+\rho+b_k/Q\quad(k\in F),\qquad b_k\in\Z .
\]
We choose the grid so that for $0<|l|_1\le J^3$,
$l\in\Z^F$, $\sum l_k=0$, the number $l\cdot b/Q$ is
nonintegral. We also impose
\begin{equation}\label{eq:grid}
 \begin{gathered}
 \dist(t\rho,Q^{-1}\Z)\ge J^{-C_0}
                     \qquad(1\le t\le J^3),\\
 \dist(t\rho-\chi_k,Q^{-1}\Z)\ge J^{-C_0}
                     \qquad(t=1,2,\ k\notin F).
 \end{gathered}
\end{equation}
Here and in the next display $t$ is an integer, and shifts
at vacancies are evaluated at the perturbed old actions.
Writing $M$ for the mass there, we may further require
\begin{equation}\label{eq:massgrid}
 \dist(4M,Q^{-1}\Z)\ge J^{-C_0},\qquad
 \dist(t(\rho+2M),Q^{-1}\Z)\ge J^{-C_0}
                         \quad(1\le t\le J^3).
\end{equation}
The last condition will give a density statement about the
phases of the limiting axial motion.

To prove these assertions use the shift coordinates
$\chi_F$ given by \eqref{eq:twistlocal}. Choose $Q$ a
sufficiently large fixed integer power of $J$. In a box
of radius $J^{-1}$ about the input shifts choose $b/Q$
avoiding the stated integer relations. There are at most
$O_F(J^3)(2J^3+1)^{|F|}$ hyperplanes to avoid, since
$|l\cdot b/Q|\le C_F J^3$ on this box. Along any coordinate
with nonzero coefficient each hyperplane removes at most
one grid point for fixed values of the others. Taking
$Q/J$ larger than a sufficiently large multiple of the
number of hyperplanes suffices. Addition of the common
shift $\rho$ leaves the charge-zero tests unchanged.

Now vary $\rho$ in $[1/(8Q),1/(4Q)]$. The derivative of
the old actions is $(D\chi_{FF})^{-1}\mathbf1$, where
$D\chi_{FF}$ denotes the derivative restricted to $F$.
At a vacant label the summable bound in \eqref{eq:twistlocal}
therefore gives $|d\chi_k/d\rho|\le1/4$ by smallness of
the chart. When $|k|>C_F Q$ the shift is $O_F(Q^{-2})$
by \eqref{eq:vactrue}, uniformly in this fixed neighborhood.
For $t=1,2$ the tests at these labels are automatic. For
each of the remaining $O_F(Q)$ labels the tested function
is monotone with derivative bounded below and range of
length $O(1/Q)$, so the total excluded length is
$O_F(Q J^{-C_0})$.

For \eqref{eq:massgrid} we have
\[
       \frac{dM}{d\rho}=\mathbf1^t(D\chi_{FF})^{-1}\mathbf1
                    \in[-5|F|/4,-3|F|/4]
\]
by the same summable estimate on the inverse twist.
Since $|F|\ge1$, both $4M$ and $\rho+2M$ have derivatives
bounded away from zero. For each $t$ the number of grid
values met by $t(\rho+2M)$ or $t\rho$ is $O_F(1+t)$.
Summing these bounds, the remaining excluded length in
\eqref{eq:grid} and \eqref{eq:massgrid} is at most
$O_F(J^6 J^{-C_0})$. Choose $C_0$ after the power of $Q$
so the total length removed is less than $1/(8Q)$. The
fixed positive actions stay positive for large $J$.
These margins can be halved under further exponentially
small changes of the actions, by \eqref{eq:twistlocal}.
This includes a label at which an exponentially small
positive action replaces a zero action.

\paragraph{Relation with the transverse gap.}
The two extra separations in \eqref{eq:massgrid} also give
a short way to obtain the slope needed in
\eqref{eq:probeslope} on this particular grid. In the notation
of that proof, \eqref{eq:bt} and the first separation give
$\|b\|\le 2J^{C_0}\|Wv\|$. Since $e_0=v-2Wb$ we get
$\|W e_0\|\le C J^{C_0}\|Wv\|$. Next
\[
 (D_t+\rho+2M-D_x^2)e_0=L_0 e_0+2|W|^2 e_0
\]
has diagonal on the left separated from zero by the second
condition at $t=1$. By \eqref{eq:probee0} this gives
$\|e_0\|\le C J^{2C_0}(\|Wv\|+z^2)$ for the normalized $e$.
The mean in \eqref{eq:probeB} then controls $e_1$ with
polynomial cost. Since $J^C z^2=o(1)$, we conclude that
$\|\mathcal N e\|\ge J^{-C}$, already sufficient for
\eqref{eq:probeslope}. The uniform bound
\eqref{eq:probeNlower} holds on the more general grids
of Section~\ref{sec:glance}.

\paragraph{The reference actions.}
Let $\mathfrak M$ be a power of two between $J^C$ and
$2J^C$, for a fixed exponent to be specified. Take
$R=\exp(cJ+o(J))$, $c>0$, divisible by $\mathfrak M$.
Choose the probes of Proposition~\ref{prop:probe} on this
mesh. For every nonzero integer vector $h$ up to any fixed
length include the exclusions
\begin{equation}\label{eq:proberatios}
    h\cdot x\ne0,\qquad h\cdot x^{-2}\ne0,\qquad
    h\cdot x^2-(h\cdot x)^2\ne0
                 \quad(h\ne\mathbf e_i\ \text{in the last test}).
\end{equation}
Powers of vectors here and below are coordinatewise. The
conditions are proper by variation of the ratios with
$x_0=1$. The choice gives fixed positive margins in these
tests. Denote by $I^\circ$ the adjusted old actions and
the probe actions, with all other entries zero. They are
fixed before selecting any packet. For the field $U$ at
these actions, put
\begin{equation}\label{eq:ABbackground}
 A=\av{(|U|^2-M_U)^2},\qquad B=\av{|U|^4}/2,\qquad
                         \kappa=A-B ,
\end{equation}
with full angle and space averages. By \eqref{eq:vackappa},
$|\kappa|$ is bounded below for all large $J$ for the
given nonzero old input. The perturbation of that input
is $o(1)$ in the absolute norm of the radii.

\subsubsection{The packet conditions}

Let $B_f$ be a positive integer. Take $P=\exp(bJ+o(J))$
a power of two with $b>3c$. In the configuration from
Section~\ref{sec:closed} use the initial integral offsets
$d_v^0$ of size $\exp(O(\log^2 J))$ and put
\begin{equation}\label{eq:translated}
             Z=2^{\lceil(\log J)^3\rceil},\qquad
                      d_v=P(1+d_v^0/Z).
\end{equation}
In particular $P/Z$ is an integer for large $J$. Write
$p_e^0,g_e^0$ for the moments of the initial offsets and
$p_e,g_e$ for those of the new ones. Since the signed
count in a row is one, the normalized targets are
\begin{equation}\label{eq:twomom}
       m_e=p_e/P=1+p_e^0/Z,\qquad
       q_e=g_e/P^2=1+2p_e^0/Z+g_e^0/Z^2 .
\end{equation}
They approach $1,1$ faster than any negative power of $J$.
Repeat each row a polynomial number of times as needed
for its Fourier components.

\begin{proposition}[Selection of the axial packets]\label{prop:realpackets}
There is a length $D_*=4k+1$ depending only on $B_f$ with
the following property. For each repeated row one can
choose a disjoint list of $D_*$ sites $f_i\in\mathfrak M\Z$
with signs $s_i\in\{-1,1\}$ such that
\begin{equation}\label{eq:fitnear}
 \sum_i s_i=1,\quad \sum_i s_i f_i=p_e,\quad
 \sum_i s_i f_i^2=g_e,\quad
 \left|\sum_i s_i\chi_{f_i}(I^\circ)\right|\le P^{-2B_f-2}.
\end{equation}
All ratios $f_i/P$ are bounded, separated by fixed constants
from $0,1$, and separated from one another by $J^{-C'}$,
including between different lists. On each list the
coefficient $W_+(s;f/P)$ in \eqref{eq:string} has modulus
bounded below by a positive constant independent of $J$.

Extend each packet sign vector by zero to the entire set of
packet sites. We call an integral combination of these vectors
a combination of whole packets. For every fixed length bound
one can impose the following tests at the same time. Given an
integer vector $l$ on the packet sites and an integer $a$
with $|l|_1+|a|$ within that bound, let
\[
       M_l=l\cdot(f/P),\qquad E_l=l\cdot(f/P)^2,\qquad
                         Z_l=l\cdot(f/P)^{-2}.
\]
The following quantities have modulus at least $J^{-C'}$
outside the indicated exceptions.
\begin{enumerate}
\item $a+M_l$, except when $l$ is a combination of whole
packets and $a+\sum l_i=0$.
\item $Z_l$, except when $l$ is a combination of whole packets.
\item $a+E_l-(a+M_l)^2$, except when $l=w$ is a combination
of whole packets with $a+\sum w_i\in\{0,1\}$, or when
$l=w+e_i$ for such a combination $w$ with $a+\sum w_i=0$.
Here $e_i$ is a coordinate vector.
\end{enumerate}
The exponent $C'$ may depend on all the fixed bounds.
\end{proposition}

\begin{proof}
We start with real ratios. There are three constraints on
them, suggested by \eqref{eq:twomom} and the term
$\kappa/f_i^2$ in the shift at a vacancy. Two of these
constraints will then be satisfied exactly on a rational
grid. The grid will contain a product of long arithmetic
progressions along which the two polynomial moments are
fixed. We will use these progressions to approximate the
sum of the \emph{actual} vacancy shifts to much higher
accuracy than the mesh size.

Choose an integer $K_0>2B_f+3$, and set
\begin{equation}\label{eq:packetparameters}
    K_1=K_0+3,\qquad \tau_0=\frac{1}{16(K_1+1)},\qquad
    \eta_0=\tau_0 2^{-K_1}/16 .
\end{equation}
Take $k\ge4$ so large that $k\eta_0>K_1+2$, and set
$D_*=4k+1$. There will be $2k+1$ plus signs and $2k$
minus signs, in an order common to all packets.

\subsubsection{The real constraints and the field coefficient}

For one packet let $v$ denote the vector of real ratios.
Consider the surface
\begin{equation}\label{eq:realsurface}
             s\cdot v=s\cdot v^2=1,\qquad s\cdot v^{-2}=0 .
\end{equation}
We seek a relatively open set of this surface on which all
the entries are distinct, none equals zero or one, and
$W_+(s;v)\ne0$. We shall also arrange that just one entry
of $v$ is negative. This last condition concerns the signs
of the positions, as opposed to the prescribed signs $s_i$
in the moments.

Begin with five entries $1+t u_i$, where the $u_i$ are
$-1,3,4$ on the plus side and $1,5$ on the minus side.
The two signed moments of $u$ vanish, so the two polynomial
equations in \eqref{eq:realsurface} hold for every $t$.
For $-1/4<t<-1/5$ the reciprocal sum is continuous and
has limits $+\infty,-\infty$ at the two endpoints because
of $1+4t$ and $1+5t$, respectively. Choose a zero in this
interval. Only $1+5t$ is negative. In \eqref{eq:string}
there are twelve orders with four differences per summand.
Removing the common factor $t^{-4}$, the contributions
grouped by the middle plus entry are
\[
\begin{array}{c|ccc}
   u_{\rm middle}&-1&3&4\\ \hline
   \text{sum}&-1/36&-1/18&-1/36 .
\end{array}
\]
Indeed for middle entry $b$ and remaining plus entries
$a,c$ in that order the contribution at minus order $i,j$
is $1/(4(a-i)(b-i)(b-j)(c-j))$. Summing the two orders
of $a,c$ and of $1,5$ gives the table. Thus the coefficient
is $-1/(9t^4)$.

Suppose a point has been constructed at a given odd length.
Add a plus entry $x+\epsilon$ and a minus entry $x$, with
$x>0$ distinct from one and the previous entries. At
$\epsilon=0$ the constraints are unchanged. Adjust three
previous positive positions analytically in $\epsilon$ to
maintain them. Indeed the derivative columns, after dividing
by their signs and fixed row factors, are
$(1,v_i,v_i^{-3})^t$. Three distinct positive positions
give independent columns by strict convexity of
$v\mapsto v^{-3}$ on the positive axis.

The new coefficient has at most a simple pole in
$\epsilon$. Its residue is
\begin{equation}\label{eq:insertres}
                   W_+^{\rm old}\sum_i\frac{s_i}{x-v_i},
\end{equation}
where the sum uses the previous entries. To verify the
identity, the new entries must be adjacent in the alternating
order to produce a pole. Insert them in the edge between
an old plus $p$ and an old minus $v$. In the residue the
old factor $1/(p-v)$ is replaced by
$(-1/2)/((p-x)(x-v))$, with the same formula for the
reversed edge. Their ratio is
\[
       -\frac{p-v}{2(p-x)(x-v)}
                =\frac12\big((x-p)^{-1}-(x-v)^{-1}\big).
\]
Insertion at either end gives $1/(2(x-p))$ for the adjacent
plus. Each previous vertex contributes two half terms, with
its own sign, which proves \eqref{eq:insertres}. The sum
is a nonzero rational function of $x$, by its distinct
poles. Choosing $x$ off its zeros and $\epsilon$ small and
nonzero gives the induction.

At length $D_*$ this yields a compact patch with nonempty
relative interior, parametrized by a closed box in an
analytic chart, with all the indicated strict inequalities
uniform on the patch. We can take the chart on a connected
open neighborhood of the box. Any $D_*-4$ positions are
locally independent variables. Indeed among the four
remaining positions at least three are positive and their
derivative columns are independent. In particular every
projection to at most five positions has open image locally
on the surface.

\subsubsection{Identities on products of the surface}

Take one copy of the patch for each packet. We first show
that the exceptions in the proposition exhaust the tests
which vanish identically on a product of these patches.
On one packet write $c_i=l_i/s_i$. After division of each
row by $s_i$, the columns normal to the surface are
$\mathbf1,v,v^{-3}$, up to scalar factors.

If either $l\cdot v$ or $l\cdot v^{-2}$ is constant on a
packet, differentiation along the surface shows that the
column $c$ or $c v^{-3}$ belongs to the span of those
three columns. In a four-row determinant all four positions
can vary independently. For the first column choice,
the coefficient of a monomial with exponents $1,-3,0,0$
on the four rows equals, up to sign, the difference of
the $c_i$ on the last two rows. For the second choice use
exponents $0,1,-3,-3$. Every such difference must vanish,
so $l$ is a multiple of the sign vector on that packet.
The multiple is integral. Since different packets vary
independently, the first two exceptions now follow from
\eqref{eq:realsurface}.

For the third test, if $a+E_l-(a+M_l)^2$ vanishes
identically at the real ratios, then
$dE_l=2(a+M_l)dM_l$. On each packet this implies dependence
of the five columns
\[
                          \mathbf1,\quad v,\quad v^{-3},
                          \quad c,\quad c v .
\]
Suppose two disjoint pairs have unequal $c_i$ within each
pair. Use these four rows and one additional row in the
determinant. The coefficient with exponents $0,0$ on
the first pair, $1,1$ on the second and $-3$ on the
last row is, up to sign, the product of the two differences.
The five positions can vary on an open set, a contradiction.
If there is any unequal pair, all other entries of $c$ must
therefore be equal. At least one member of the pair has
that common value, since otherwise pairing each with a
different outside entry gives two disjoint unequal pairs.
After subtracting an integral multiple of the sign vector,
at most one coordinate per packet remains.

There cannot be exceptions in two distinct packets. After
removal of the whole packets, write $c_1,c_2$ for the
actual remaining counts on two such exceptional coordinates.
These are nonzero and give
Jacobian determinant $2c_1c_2(v_2-v_1)$ for the two
moments in their independent variables. This contradicts
dependence of the differentials on an open set. With one
exception of coefficient $c\ne0$ and remaining combination
$w$ of whole packets, let $t=a+\sum w_i$. The identity
in the exceptional variable is
\[
                   t(1-t)-2tcv+(c-c^2)v^2=0.
\]
It forces $c=1,t=0$. With no exception the identity is
$t(1-t)=0$. This proves the asserted classification.

\subsubsection{Directions preserving the polynomial moments}

For the later grid construction divide the positions into
$k$ disjoint groups, $k-1$ groups with two plus and two
minus entries and one group with three plus and two minus
entries. In one group write $v^+,v^-$ for the two lists.
Let $O$ be the identity in dimension two and take
\[
                         O=\tfrac23\mathbf1\mathbf1^t-\mathrm{Id}
\]
in dimension three. This is rational orthogonal and fixes
the all-ones vector. With $d=O^t v^+$, define a direction
$u_g$ supported on the group $g$ by
\begin{equation}\label{eq:nullvector}
 u_g^-=(d_2-v^-_2,v^-_1-d_1)^t,\qquad
 u_g^+=
 \begin{cases}
     O u_g^-&\text{in dimension two},\\
     O((u_g^-)_1,(u_g^-)_2,0)^t&\text{in dimension three}.
 \end{cases}
\end{equation}
Once the center $v$ is chosen we hold this direction fixed.
With $[v,w]=\sum_i s_i v_i w_i$ one has
\[
               s\cdot u_g=0,\qquad [u_g,u_g]=0,\qquad
                                 [v,u_g]=0 .
\]
The first two follow from $O^t\mathbf1=\mathbf1$ and
orthogonality. The third is the orthogonality of $u_g^-$
to $(d_1-v^-_1,d_2-v^-_2)^t$. The directions have disjoint
supports, so every movement along their span preserves the
two polynomial moments.

We will require variation of the signed sum of inverse
squares at several orders. The $j$th derivative at zero of the sum of inverse
squares along the line in direction $u_g$ is
\begin{equation}\label{eq:invline}
             (-1)^j(j+1)!\sum_{i\in g}
                         s_i (u_g)_i^j v_i^{-2-j}.
\end{equation}
For $1\le j\le K_1+2$ this rational expression is nontrivial
in the positions of the group. In fact $(u_g^+)_1$ has
coefficient $-O_{11}\ne0$ at $v^-_2$, so the summand at
$v^+_1$ has a pole at $v^+_1=0$ that no other summand has.
The positions in that group have open projection, proving
nontriviality on the surface. Shrinking the patch about a
point avoiding the finitely many zero sets gives positive
lower bounds in modulus for all the derivatives in
\eqref{eq:invline}, including in a small neighborhood of
the patch.

\paragraph{Simultaneous margins.}
There is a choice of real centers such that all nonidentity
tests in the proposition and all pairwise separations have
margins $2J^{-C'}$. To prove this, note that up to relabeling
the packets each test is one of finitely many analytic
functions of a bounded number of copies of the parameter
box. This uses the fixed length bound. For each nonzero
such function $F$, the measure of $|F|<\epsilon$ in the
box is $O(\epsilon^\delta)$ for some $\delta>0$. In fact
at every zero there is some directional derivative of
finite order $r\ge1$ bounded away from zero on a small
ball, by analyticity. On a parallel segment let $m$ be
the length of the sublevel set. If $m>0$ it contains
$r+1$ points separated by $m/(3r)$, by successively
removing intervals of twice this length. The divided
difference at these points is at most $C_r\epsilon/m^r$
and is equal to the $r$th derivative at an intermediate
point divided by $r!$. Thus $m\le C\epsilon^{1/r}$.
Integration in the other variables and a finite cover
give the estimate. Outside the cover $|F|$ is bounded
below by compactness.

Choose centers independently with uniform measure on
the parameter boxes. The number of tests is polynomial
in $J$ and all use the finite collection of bounds just
obtained. Taking $C'$ sufficiently large makes the sum
of the failure probabilities less than one. We can
thereafter move along the lines in intervals of radius
\begin{equation}\label{eq:linewidth}
                                w=J^{-C'-3}
\end{equation}
and perturb the centers by $o(w)$ while keeping margins
$J^{-C'}$, since the tested functions have bounded first
derivatives and only a bounded number of coordinates
occurs in each test.

\subsubsection{Exact integer moments on a common grid}

We now move each center onto the two polynomial surfaces
with right sides $m_e,q_e$, keeping rational denominators
small enough to allow many independent line parameters.
Let $D$ be a power of two of size comparable to
$J^{10(C'+5)}$. Translate every position in a given packet
by $m_e-1$. Its first moment becomes $m_e$, since
$\sum_i s_i=1$. Its second becomes $m_e^2$, differing from
$q_e$ by $( (p_e^0)^2-g_e^0)/Z^2$, smaller than any fixed
power of $J^{-1}$.

There is a reason to use two denominators in the rounding.
Rounding independently on a very fine grid would leave a small
error in the second moment. To correct it exactly, we first
build two directions in which the second moment is affine with
relatively prime integer slopes after a common rescaling. This
allows an exact correction on a finer grid and leaves room for
the much smaller spacing in \eqref{eq:linegrid}.

Take two disjoint pairs of one plus and one minus entry.
Let $e'_1,e'_2$ be one on their respective pairs and zero
elsewhere. Then $s\cdot e'_i=0$ and $[e'_i,e'_j]=0$ for all
$i,j$. Round the center to $v^0$ with
\begin{equation}\label{eq:coprime}
 s\cdot v^0=m_e,\qquad a_i=D[v^0,e'_i]\in\Z,\qquad
       |a_i|\asymp D,\qquad \gcd(a_1,a_2)=1.
\end{equation}
The two quantities to round first are the two signed
differences within the pairs. They are separated from zero
on the original compact patch. Choose $a_1$ an odd integer
within one of its desired value. Choose $a_2$ in an
interval of length $D^{1/3}$ about its desired value.
If $n=|a_1|$ has $\omega(n)$ distinct prime factors,
inclusion-exclusion counts the choices coprime to $n$ as
\[
       D^{1/3}\prod_{\ell\mid n,\ \ell\ \mathrm{prime}}
                         (1-\ell^{-1})+O(2^{\omega(n)}) .
\]
The product is at least $2^{-\omega(n)}$ and
$2^{\omega(n)}=n^{o(1)}$, since $n\ge(\omega(n)+1)!$.
Hence a choice exists. Round one entry of each pair on
denominator $D$, determining the other by the difference.
Round the unpaired entries on the same grid except for one
last unpaired entry, which enforces the first moment. This
gives error $O(D^{-2/3})$, and every denominator divides
$DZ$.

To correct the remaining error $E=q_e-[v^0,v^0]=O(D^{-2/3})$
put $v^1=v^0+h_1 e'_1+h_2 e'_2$. The quadratic correction
vanishes by the identities for $e'_i$. It remains to solve
\[
 a_1 h_1+a_2 h_2=DE/2,\qquad h_i\in D_0^{-1}\Z,\qquad
                            D_0=2D^3 Z^2 .
\]
The number $D_0 DE/2$ is integral since the denominator
of $E$ divides $D^2 Z^2$. By \eqref{eq:coprime} there are
solutions, separated on the solution line by the vector
$(a_2,-a_1)/D_0$ up to sign. The real solution of least
norm is $(DE/2)(a_1,a_2)/(a_1^2+a_2^2)$, of size
$O(D^{-2/3})$. The nearest lattice solution is at distance
$O(D/D_0)$ from it. Both bounds are $o(w)$, so $v^1$ is
within $o(w)$ of the original real center, satisfies both
moments exactly and has denominator dividing $D_0$.

Compute the directions \eqref{eq:nullvector} at $v^1$ and
freeze them. They have denominators dividing $C_O D_0$
for an absolute integer $C_O$, since their entries are
fixed rational linear forms in $v^1$. Use the grid
\begin{equation}\label{eq:linegrid}
 \begin{aligned}
 f&=P\left(v^1+\sum_{g=1}^k\Delta n_g u_g\right),\\
 \Delta&=\mathfrak M C_O D_0/P,\qquad
            n_g\in\Z,\qquad |\Delta n_g|\le w .
 \end{aligned}
\end{equation}
Since $\mathfrak M D_0$ is a power of two of logarithm
$O(\log^3 J)$, it divides $P$ for all sufficiently
large $J$. The first term $P v^1$ is therefore on the
mesh $\mathfrak M\Z$, as is each increment by the definition
of $\Delta$. The integer $C_O$ need not divide $P$.
Every point of \eqref{eq:linegrid} has the required signed
moments $p_e,g_e$, preserves the ordinary margins and
retains the lower bound for $W_+$.

\subsubsection{Smallness of the sum of nonlinear shifts}

It remains to choose $n_g$ in \eqref{eq:linegrid}. At a
vacancy, Proposition~\ref{prop:labels} defines an analytic
interpolation in the scaled position $v$,
\[
              \Phi(v)=P^2\chi_{Pv}(I^\circ)/\kappa,
       \qquad
              \|\Phi-v^{-2}\|_{C^{K_1+2}}=O(R^3/P).
\]
Indeed the largest occupied index at $I^\circ$ is $O(R)$.
In the series in $1/(Pv)$ the first nonzero term of the
shift is $\kappa/(Pv)^2$. The absolute expansion on a disc
of radius $\gtrsim1/R$ in that reciprocal variable has
remainder $O((R/P)^3)$ after this term, on fixed complex
neighborhoods of the ratio intervals separated from zero.
Multiplication by $P^2/\kappa$ and Cauchy's estimate on
smaller neighborhoods give the stated bound. The condition
$b>3c$ makes this error exponentially small. At integral
$Pv$ the interpolation agrees with the actual vacancy shift.

For real $|x|\le w$ put
\[
            F_g(x)=\sum_{i\in g}s_i\Phi(v_i^1+x(u_g)_i).
\]
By \eqref{eq:realsurface} and the $o(w)$ perturbation
of the center, $\sum_g F_g(0)=o(w)$. The functions $F_g$ are real on this
interval since the interpolation of the shift has real
coefficients. By \eqref{eq:invline}
the derivatives of each $F_g$ of orders $1$ through $K_1+2$
have fixed upper and positive absolute lower bounds on
$[-w,w]$. The number of mesh points on each line is
$L=2\lfloor w/\Delta\rfloor+1=P^{1+o(1)}$, because
$\Delta=P^{-1+o(1)}$ and $w=P^{o(1)}$. Our target accuracy
will be $P^{-K_0}$. We prove density on this scale by using
the product of the $k$ exponential sums.

\paragraph{Cancellation along one line.}
Take each $n_g$ uniformly from its integer range, the choices
being independent. Write $\mathrm e(x)=\exp(2\pi i x)$ and
$\mathbb E$ for expectation. We claim that
\begin{equation}\label{eq:expbound}
  \left|\mathbb E\,\mathrm e(\xi F_g(\Delta n_g))\right|
       \le P^{-\eta_0}\qquad(P^{1/4}\le|\xi|\le P^{K_1}).
\end{equation}
Here are the details of the differencing argument. Choose
$j=\lfloor\log_P|\xi|\rfloor$ and $H=\lfloor P^{\tau_0}\rfloor$.
For a sequence $b_n$ of modulus one on a consecutive
interval $I$ of length $L'$ and zero elsewhere, average
the translates $\sum_{h=1}^H b_{n+h}$ in $n$. Cauchy--Schwarz
over at most $L'+H$ values of $n$, followed by expansion
of the square, gives for $H\le L'$
\[
 \left|\frac1{L'}\sum b_n\right|^2
       \le \frac{2}{H}+\frac4H\sum_{h=1}^{H-1}
                \left|\frac1{L'}\sum_n b_{n+h}\bar b_n\right|.
\]
The lags $h<P^{\tau_0/2}$ cost $O(P^{-\tau_0/2})$ on
the right. For larger lags use the maximum absolute average
of the correlations on their intersection intervals.
Repeat this procedure $j$ times on the phases, each time
replacing a phase $\phi$ by $\phi(\,\cdot+h)-\phi$.
All final intervals have lengths between $L-K_1H$ and $L$.

On such an interval, in the real index variable $x$, the
final phase is the $j$-fold difference of
$\xi F_g(\Delta x)$. Its second derivative has one sign and
modulus comparable to
\[
                \lambda=|\xi|\Delta^{j+2}\prod_{i=1}^j h_i .
\]
Indeed integrate $F_g^{(j+2)}$ over the product of the
lag intervals, using its fixed sign and two bounds. For
$j=0$ use the second derivative directly. We have
\[
                      P^{-2+\tau_0/3}\le\lambda\le P^{-7/8}
\]
for all large $J$. The lower bound follows from
$|\xi|\ge P^{1/4}$ for $j=0$, and from $|\xi|\ge P^j$
and $\prod h_i\ge P^{j\tau_0/2}$ otherwise. For the
upper bound use $|\xi|\le P^{j+1}$ and $j\tau_0<1/16$.

We give the second derivative estimate in this normalization.
If $\phi''$ has one sign and modulus comparable to $\lambda$,
the increments $v_n=\phi(n+1)-\phi(n)$ are monotone with
successive differences comparable in modulus to $\lambda$.
They meet $O(1+L\lambda)$ consecutive unit intervals. In
each interval at most $O(1+\lambda^{-1/2})$ increments
are within $\sqrt\lambda$ of an integer. On a remaining
consecutive part use
\[
 \mathrm e(\phi(n))=
 \big(\mathrm e(\phi(n+1))-\mathrm e(\phi(n))\big)
                       \big(\mathrm e(v_n)-1\big)^{-1}.
\]
The last factor has supremum and total variation
$O(\lambda^{-1/2})$ there. For the variation integrate
the bound $C\,\dist(v,\Z)^{-2}$ for its derivative.
Summation by parts therefore gives the same bound for
the sum on this part, with an endpoint term allowed.
Summing the intervals and dividing by the length gives
\[
        O\big(\sqrt\lambda+(L\sqrt\lambda)^{-1}\big)
                             \le P^{-\tau_0/6+o(1)} .
\]
Taking at most $K_1$ successive square roots in the
differencing inequalities, including the error
$O(P^{-\tau_0/2})$ at each step, proves \eqref{eq:expbound}
with $\eta_0$ as in \eqref{eq:packetparameters}.

\paragraph{Comparison with a continuous density.}
Let $h=P^{-K_0}$ and let $\psi$ be smooth and nonnegative,
of integral one and supported in $(-1,1)$. Write
$\psi_h(x)=h^{-1}\psi(x/h)$, and
$\widehat\psi(\xi)=\int_\R\psi(x)\mathrm e(-x\xi)\,dx$.
By Fourier inversion and independence,
\begin{equation}\label{eq:meshdensity}
 \mathbb E\,\psi_h\left(\sum_g F_g(\Delta n_g)\right)
  =\int_\R\widehat\psi(h\xi)
       \prod_{g=1}^k\mathbb E\,\mathrm e(\xi F_g(\Delta n_g))\,d\xi.
\end{equation}
All integrals converge absolutely by repeated integration
by parts on the smooth test function.

For $|\xi|>P^{K_1}$ the integral is
$O_A(h^{-1}(hP^{K_1})^{-A})=o(1)$ with $A$ fixed large,
since $K_1-K_0=3$. For
$P^{1/4}\le|\xi|\le P^{K_1}$ the bound is
$O(P^{K_1-k\eta_0})=o(1)$ by \eqref{eq:expbound}.
On the low frequencies replace each discrete average by
\[
                 \frac1{2w}\int_{-w}^w
                                  \mathrm e(\xi F_g(x))\,dx .
\]
The error per factor is $O(\Delta/w+|\xi|\Delta)$, from the
two incomplete endpoint intervals, the normalization, and
the derivative bound on each full interval. All factors
have modulus at most one. The integrated error is therefore
$O(P^{-1/2+o(1)})$ since $k$ is fixed. Each continuous
factor is $O(\min(1,(w|\xi|)^{-1}))$, by one integration
by parts using $|F_g'|\gtrsim1$ and bounded $F_g''$.
The integral with these continuous factors can be extended
to the entire real line with an additional error
$O(w^{-k}P^{(1-k)/4})=o(1)$.

The extended integral is the expectation of $\psi_h$ of
the sum with the arguments independent and uniform on
$[-w,w]$. Its density is bounded below by $c_2/w$ on
$[-h,h]$. Indeed keep all but the last argument within
$\delta w$ of zero, with fixed $\delta>0$ sufficiently
small in terms of $k$ and the derivative bounds. This
has probability $\delta^{k-1}$. Since $\sum_g F_g(0)=o(w)$,
monotonicity and the lower derivative bound of the last
function ensure that its range after adding the other
terms contains $[-h,h]$. Change of variables and the
upper derivative bound give the claimed density there.
Thus \eqref{eq:meshdensity} is positive for all large $J$.
For at least one mesh tuple,
\[
  \left|\sum_i s_i\chi_{f_i}(I^\circ)\right|
     =\frac{|\kappa|}{P^2}
          \left|\sum_g F_g(\Delta n_g)\right|
     \le |\kappa|P^{-K_0-2}\le P^{-2B_f-2}.
\]
All these choices are independent from one packet to
another once the real centers have been fixed. In fact
the shifts in this last argument are evaluated at the
same $I^\circ$ for every packet, and the separation tests
hold on the full product of the small line intervals.
This finishes the proof.
\end{proof}

\subsection{Resonance in the full configuration}\label{sec:words}

The new sites now consist of the high sites in
\eqref{eq:individualsite}, including the horizontal ones,
the probes, and the packet sites. In the analysis of a
Taylor monomial we use a signed list of these sites. We will
occasionally refer to the list as a word and to each
occurrence, with its sign, as a letter. Length counts
occurrences before cancellation. The net counts form
the integer vector obtained after cancellation. We say that
the packet counts are whole when this vector on the packet
sites is a combination of whole packets in the sense of
Proposition~\ref{prop:realpackets}.

We study such lists through any fixed length. The cutoff
used for the construction of the sites can always be taken
larger than the length used in a given argument. Old axial
sites may contribute two more integers $p_0,g_0$ to the
horizontal momentum and the kinetic sum. We allow arbitrary
values of these integers up to any prescribed polynomial
bound in $J$. In particular $g_0$ can include a kinetic
error of polynomial size. It is the sums that matter, so
these bounds do not limit the number of old factors in an
analytic expansion. As before let $j_v=\lfloor n_v/2\rfloor$
at a high site $v$, and denote by $j_e$ the largest such
index in a row $e$.

The key operation is to replace a whole packet by the
formal high list $[e]=a_1+a_2-a_3$, with the same signed
multiplicity. By \eqref{eq:fitnear} and \eqref{eq:rowmoments}
this preserves charge, momentum and kinetic energy. It
also preserves both moments when only the offsets of the
high sites are used. Either orientation under reflection
can be used, and counts of reflected classes in what
follows add the two height signs. The operation increases
a fixed length bound by at most a factor of three.

\paragraph{Integer choices after translation.}
Take $a_0=a$ in \eqref{eq:Nprogress}, with $b$ sufficiently
small compared with $a$ that
\begin{equation}\label{eq:twoscalecondition}
             2(0.9a-\gamma\log2-b)>a+b,\qquad 2b<a .
\end{equation}
The common translation and dilation in \eqref{eq:translated}
preserve the row identities, since the three leading
horizontal components satisfy $A+B=X_h$. In
\eqref{eq:Dodd}, $d-p$ and $w$ are both multiplied by
$P/Z$, so $\mathcal D$ is multiplied by $(P/Z)^2$.
This power of two preserves all the nonsquare tests at
odd primes. For the last part of
Proposition~\ref{prop:twosplit} the bound on $v_2(w)$
is now $bJ/\log2+o(J)$. In \eqref{eq:smallremainder} the
right side is bounded by $e^{(a+b)J+o(J)}2^j$, while the
squared modulus $L^2$ is at least
$e^{2(0.9a-\gamma\log2-b)J+o(J)}4^j$. The first inequality
in \eqref{eq:twoscalecondition} thus preserves the conclusion
about the two donors. Also $\mathfrak M$ divides every
new component, since it divides $N,P/Z$ and the probes
and packet positions.

Once the offsets, probes and packet positions are fixed
we discard roots in $N$ of the nonidentities in the tests
of this subsection. There are only polynomially many
lists and choices of $p_0,g_0$, and each nonidentity
excludes at most two values. Section~\ref{sec:transport}
will make a further deletion of $e^{o(J)}$ choices on
the same progression, to treat unbounded heights. All
purely algebraic tests on the leading vectors and initial
offsets are included in the preceding grid selections.

\paragraph{Counts determined by the offsets.}
Before applying the full kinetic identity, it is useful
to isolate its constant term. For a high list with net
counts $m_v$, let
\[
     p^0=\sum_v m_v d_v^0,\qquad
     g^0=\sum_v m_v(d_v^0)^2.
\]
Suppose $g^0=(p^0)^2$ as an identity in the initial offset
variables. We give the conclusions of the proof of
Lemma~\ref{lem:polyone} that use only this equation.
The common translation parameter first gives charge
zero or one.

At charge zero $p^0=0$. In every auxiliary group the
linear coefficient vector $A-\xi A'$ of that proof
therefore vanishes. The quadratic coefficient identity
forces all auxiliary class counts to be zero. The
separating arrays give nonnegative totals at all main
positions, so these too vanish, after summation over
copies and heights.

At charge one, if all auxiliary class counts are zero,
one main position has total one, the others zero, and
$p^0$ is the offset of a main copy at that position.
Otherwise only one side of one auxiliary group has nonzero
counts. On that side there is a vector $A\in(\frac12\Z)^3$
with $\sum_i A_i=1$ and counts as in \eqref{eq:auxcounts}.
The restriction to one entry $1$ or two entries $1/2$ used
the linear kinetic equation and is not needed here. To see
why the main totals all vanish in this case, write the
offsets on the active side as $d_h^0$ plus forms in the
three group variables, rescaling on the $Q$ side.
The total charge of the group is one. Its first moment
is $d_h^0+A\cdot z$ in these variables and the part of
its second moment linear in $z$ is $2d_h^0 A\cdot z$.
Comparison with $(p^0)^2$ forces the main contribution
to $p^0$ to vanish. The quadratic identity for the group
then gives zero main contribution to $g^0$ as well. The
separating arrays again force all main totals to vanish.

In either charge-one case $p^0$ determines the position
or auxiliary group, and hence its level index. In the
second case it also determines the side and the vector
$A$, since the two possible coefficients of the group
variables differ by the nonconstant ratio $-P_s/Q_s$.
The polynomial grid ensures that numerical equalities
between the first moments under consideration imply the
corresponding identities. The same choice retains every
nonidentity of the separate coefficients in
\eqref{eq:triplet}. The following lemma shows how these
observations are used in the presence of the lower
frequencies.

\begin{lemma}[The constant equation]\label{lem:constant}
Use the offsets $d_v$ in place of the high sites and the
actual frequencies for the packet sites and probes. Denote
the two signed moments of the resulting list of integers
by $p,g$. If
\begin{equation}\label{eq:constant}
                         g+g_0=(p+p_0)^2 ,
\end{equation}
one of the following holds after substitution of whole
packets and cancellation at the lower sites.
\begin{enumerate}
\item Only a high list of charge one remains. It satisfies
$g^0=(p^0)^2$ and $p_0=g_0=0$.
\item The high list has charge zero and $p^0=g^0=0$.
There is either one additional positive packet site or
probe with $p_0=g_0=0$, or no additional site and
$g_0=p_0^2$.
\end{enumerate}
If only $p+p_0=0$ is imposed, all packet counts are whole,
the probe counts and $p_0$ vanish, and the substituted
high list has charge zero and vanishing first moment.
\end{lemma}

\begin{proof}
Divide the linear test by $P$ or the quadratic test by
$P^2$. In the resulting tests each high offset can be
replaced by one and the probes and old integers by zero
at an error smaller than every fixed negative power of
$J$. This follows from \eqref{eq:translated},
$R/P=\exp(-(b-c)J+o(J))$ and the fixed length bound.
Thus items 1 and 3 of Proposition~\ref{prop:realpackets}
apply with $a$ there equal to the original high charge.
Only the listed exceptional counts can occur.

After substituting all whole packets in one of these
exceptions let $t$ denote the resulting high charge and
$p_H,g_H$ the resulting high moments. Explicitly
\begin{equation}\label{eq:submoments}
  p_H=Pt+(P/Z)p^0,\qquad
  g_H=P^2t+2(P^2/Z)p^0+(P^2/Z^2)g^0 ,
\end{equation}
where $p^0,g^0$ are integers of size $\exp(O(\log^2 J))$.
Let $h$ be the probe count vector and put
\[
                  p_L=R h\cdot x+p_0,\qquad
                  g_L=R^2 h\cdot x^2+g_0 .
\]
In the linear test $t=0$ and there is no extra packet site.
Since $P/Z\gg R$, the equality $p_H+p_L=0$ forces $p^0=0$.
The first test of \eqref{eq:proberatios} now gives $h=0$,
and then $p_0=0$.

Consider the quadratic test, first with no extra packet
site. Then $t=0$ or $1$. Using \eqref{eq:submoments},
the equation is
\[
 \frac{2P^2}{Z}(1-t)p^0+
 \frac{P^2}{Z^2}\big(g^0-(p^0)^2\big)
                      =2p_H p_L+p_L^2-g_L .
\]
The right side is $O(J^C PR)=o(P^2/Z^2)$. After division
by $P^2/Z^2$ the left side is the integer
$2Z(1-t)p^0+g^0-(p^0)^2$. It must vanish. Since
$|g^0-(p^0)^2|=o(Z)$, if $t=0$ we must have first $p^0=0$
and then $g^0=0$. If $t=1$ we get $g^0=(p^0)^2$. These are
identities by the selection of the initial offsets.

When $t=1$, $|p_H|\asymp P$. If $h\ne0$ then
$|p_L|\gtrsim R$ by \eqref{eq:proberatios}, so the term
$2p_Hp_L$ dominates $p_L^2-g_L$, a contradiction.
With $h=0$, the same comparison at the polynomial scale
forces $p_0=0$ and then $g_0=0$. When $t=0$ the remaining
equation is $g_L=p_L^2$. At order $R^2$ the last test in
\eqref{eq:proberatios} gives $h=0$ or $h=\mathbf e_i$.
In the first case $g_0=p_0^2$. In the second the term
$2R x_i p_0$ forces $p_0=0$, whence $g_0=0$.

The last possible exception consists of a substituted list
of charge $t=0$ and one additional positive packet site $f$.
Its square cancels its own contribution to the second
moment. The left side of the preceding comparison now reads
\[
     \frac{2P^2}{Z}(1-f/P)p^0+
     \frac{P^2}{Z^2}\big(g^0-(p^0)^2\big),
\]
and the right side uses $p_H+f$ in place of $p_H$.
Since $f/P$ stays away from one, we still get $p^0=g^0=0$.
Since $|f|\asymp P$, the cross term with the lower
frequencies again forces $h=0$ and $p_0=g_0=0$.
\end{proof}

We can now restore the large components of the high
frequencies. In particular, a resonance with a single
unknown output cannot produce an unlisted transverse site.

\begin{corollary}[One output]\label{cor:one}
Take a signed list of new sites and add $(p_0,0)$ to
the momentum and $g_0$ to the kinetic sum. Suppose the
squared length of the resulting momentum equals the
resulting kinetic sum. The momentum is either a selected
high site, a packet site or a probe, with $p_0=g_0=0$
in all three cases, or it is $(p_0,0)$ with $g_0=p_0^2$.
In the last case the new sites contribute zero momentum
and kinetic energy, and the high counts after substitution
satisfy the charge-zero conclusions above.
\end{corollary}

\begin{proof}
The equation is an identity in $N$ by the exclusion of
roots. Apply Lemma~\ref{lem:constant} to its constant
coefficient. In the first case the two higher coefficients
give the leading and linear kinetic equations. In the
linear one, translation by $P$ adds the same term $PX$
to both sides because the high charge is one. Dividing
the remaining equation by $P/Z$ gives the linear equation
for the initial offsets. All three equations of
Lemma~\ref{lem:polyone} therefore hold, and it gives a
listed high site whose offset becomes the correct one
under \eqref{eq:translated}.

In the second case the high counts give zero leading
horizontal component and zero signed sum of squared
leading lengths. Indeed these quantities agree across
all copies and both heights at a main position, and
across a reflected auxiliary class. The coefficient of
$N^2$ now gives zero total leading height, and that of
$N$ gives zero linear kinetic term. Only the extra
packet site, the probe or the old momentum described in
the lemma can remain.
\end{proof}

This classification concerns the integer kinetic energies.
The next step is to isolate the corresponding terms in
the Hamiltonian and compute how their frequencies and
coefficients change in the presence of the axial motion.

\section{Frequency selection in the nonlinear equation}\label{sec:frequencies}

The integer identities of Section~\ref{sec:transfer} determine
which monomials can survive a normal form based on the free
Schr\"odinger frequencies. We need two further pieces of
information about the surviving Hamiltonian. The coefficient
of each prescribed triple must be nonzero at the chosen axial
motion, and a mode off the axis must acquire a different
frequency shift from the corresponding axial mode. Both
calculations require estimates on the change of variables.
We develop these on the entire lattice $\Z\times N\Z$.

\subsection{The kinetic normal form}\label{sec:kinetic}

Our first transformation gains one inverse power of the
horizontal frequency in the transverse quadratic matrix
and two on its ordinary diagonal. We will need the diagonal
estimate with only one absolute moment of the axial input.
A second transformation removes terms with large integer
kinetic difference to any prescribed exponential accuracy.
The order of the two operations allows the second to
preserve the estimates of the first.

\subsubsection{The Hamiltonian and its coefficient norms}

Use the coordinates $z$ of Proposition~\ref{prop:axial} on
the horizontal axis and ordinary Fourier coefficients $w_k$
off that axis. Put $U=\Psi(z)$ and use $w$ also for the
transverse field $\sum_{k_y\ne0} w_k e^{i(k_x x+k_y y)}$.
The mass gauge subtracts the square of the total mass from
the Hamiltonian. In this section $\HH$ denotes the resulting
Hamiltonian. With $M_z=\sum_a |z_a|^2$, $M_w=\sum_{k_y\ne0}|w_k|^2$
and $I_a=|z_a|^2$, it has the expansion
\begin{equation}\label{eq:kham}
\begin{aligned}
 \HH&=h(I)+\sum_{k_y\ne0}|k|^2 |w_k|^2+\HH_2+\HH_3+\HH_4,\\
 \HH_2&=\int V|w|^2+\Rea\int U^2\bar w^2,\qquad
 V=2(|U|^2-M_z),\\
 \HH_3&=2\Rea\int\bar U |w|^2 w,\qquad
 \HH_4=\tfrac12\int |w|^4-M_w^2 .
\end{aligned}
\end{equation}
The subscript counts transverse factors. Indeed terms with
one transverse factor have zero vertical mean. The cross
term $-2M_z M_w$ in the gauge combines with $2\int |U|^2|w|^2$
to give $V$. As $\Psi$ preserves mass, $V$ has zero
spatial mean for every $z$, including when the input to
$\Psi$ is restricted to any set of labels. Also
$\partial_{I_a} h=a^2+\chi_a$. Write
\[
          h_0=\sum_a a^2 I_a,\qquad
          \HH_0=h_0+\sum_{k_y\ne0}|k|^2 |w_k|^2 .
\]
All integrals are normalized. In coefficient estimates the
variables and their conjugates are independent. For a real
Hamiltonian $G$ our bracket convention is
\[
        \{F,G\}=i\sum_\zeta
                 (\partial_{\bar\zeta}F\,\partial_\zeta G
                  -\partial_\zeta F\,\partial_{\bar\zeta}G),
\]
where $\zeta$ ranges over $z_a,w_k$. Thus $\{F,G\}$ is the
derivative of $F$ along the flow of $G$.

\paragraph{Ordered coefficients.}
For a series $F$ of momentum zero, separate the four
species $z,\bar z,w,\bar w$. At a multi-degree $\nu\in\N_0^4$
write it as a sum over ordered frequency lists, symmetrizing
within each species as in Section~\ref{sec:chart}. Let $c_\nu$
be the supremum of the absolute ordered coefficients over
these lists. Our absolute series norm at radius $t>0$ is
\[
                        |F|_t=\sum_\nu c_\nu t^{|\nu|_1}.
\]
For a map with one output use the same convention, requiring
total signed input momentum equal to that output and taking
the supremum also over the output. The homogeneous bounds
evaluate directly on $\ell^1$ balls since the input determines
the output. Projections retaining or deleting whole monomials
are contractions. When a Hamiltonian symmetry is to be
preserved we apply the same rule to the symmetric partners.

At degrees $d_1,d_2$ the coefficient bound for a Poisson
bracket in degree $d_1+d_2-2$ is at most $C d_1d_2$ times
the product of the bounds summed over the multi-degrees at
the two input degrees. In fact fix a differentiated species
in each factor. For a remaining species with $b$ positions
split in sizes $j,b-j$, the symmetrization is the average
over the $\binom b j$ subsets of these positions. This holds
with repetitions by initially distinguishing the positions.
With the partition fixed, momentum in one factor determines
the contracted index. The other factor either requires this
same index or gives zero. The two choices of differentiated
positions account for the factor $d_1d_2$. In particular
no summation over a free frequency or a growing number of
permutations is needed.

The bounds of Proposition~\ref{prop:axial} on $U,\chi$ and
$h-h_0$ are geometric in degree in this convention as well.
For example, expanding an action polynomial into positive
and negative variables only increases the number of
orderings of a given monomial. A change between ordering
all signed inputs together and ordering within species
costs at most $4^d$ at degree $d$. Thus $\HH-\HH_0$ has
finite norm at a fixed radius independent of $N$.

\paragraph{A norm for the transverse matrix.}
A Hamiltonian $Q$ of transverse degree two gives a doubled
matrix in the equations for $w,\bar w$. Use the frequency
$k$ for $w_k$ in the upper component and $-k$ for $\bar w_k$
in the lower component. Entries preserving the component
will be called ordinary, and those between the components,
which couple a variable to a conjugate, anomalous. The
two frequencies of an entry will be called its endpoints.
At fixed endpoints $k,k'$ and axial inputs $p_1,\ldots,p_d$
multiply the absolute ordered coefficient by
\begin{equation}\label{eq:matrixgain}
 \frac{1}{\prod_{a=1}^d\langle p_a\rangle}
 \begin{cases}
       \langle k_x\rangle^2&
              \text{on an ordinary diagonal},\\
       \max(\langle k_x\rangle,\langle k'_x\rangle)&
              \text{otherwise}.
 \end{cases}
\end{equation}
Take the sum in degrees of the corresponding suprema as
above and include the ordinary unweighted norm. We denote
this stronger norm by $|Q|_{t,*}$. For Hamiltonians the
power of $t$ counts both transverse factors. For the
matrix itself only the axial degree is counted. The
conventions differ by a factor $t^2$ up to the constant
factors from differentiation, and we iterate on fixed
intervals of positive radii.

The matrix version of this norm is submultiplicative up
to an absolute constant. Given a partition of the axial
inputs, the intermediate frequency is determined by
momentum and there are just two intermediate components.
Except on an ordinary diagonal, use the larger outer weight
on the factor containing it and the unweighted bound for
the other factor. At an ordinary diagonal one can use a
power on each factor since
\[
 \langle k_x\rangle^2\le
 \max(\langle k_x\rangle,\langle k'_x\rangle)
 \max(\langle k'_x\rangle,\langle k_x\rangle).
\]
The denominators in \eqref{eq:matrixgain} multiply, and
unused input weights are at least one. Differentiation
along $\dot z_p=-i\chi_p z_p$ costs just one degree
factor and multiplication by a bounded series. Indeed
the original input $z_p$ is retained and the added
variables are action pairs.

\paragraph{Analytic flows.}
We record how coefficient bounds justify the transformations
on the infinite lattice. For a generator $G$ of norm
$\gamma=|G|_t$ let $T F=\{F,G\}$. The degree estimate
gives, for $t'<t$,
\begin{equation}\label{eq:Lieanalytic}
       |T F|_{t'}\le\frac{C\gamma}{(t-t')^2}|F|_t,\qquad
       \frac{|T^jF|_{t'}}{j!}
       \le\left(\frac{C\gamma}{(t-t')^2}\right)^j |F|_t .
\end{equation}
For the first bound use $d(t')^{d-1}\le t^d/(t-t')$ in
each series. For the second reserve half the gap once
for the derivative of $G$, and divide the remaining half
equally among the $j$ differentiated successive arguments.
The factor $j^j/j!$ is at most $e^j$. The same estimate
holds for the combination of the ordinary norm and the
additional norm on transverse degree two when the generators
have at least two transverse factors and the terms of
transverse degree zero are nonlinear action Hamiltonians.
In this version $\gamma$ and the norm of $F$ both include
the additional norm on the corresponding quadratic parts.
At transverse degree two a transverse contraction gives a
matrix commutator up to a fixed factor. An axial contraction
can contribute only by a rotation of the kind just estimated.
In the ordered partition estimate the partner of the
differentiated axial letter in the action Hamiltonian supplies
the weight of the contracted input to the quadratic matrix.
Thus the factor $C d_1d_2$ for the bracket still suffices.

When $C\gamma/(t-t')^2$ is small these series give actual
pullbacks. Indeed the auxiliary vector field has $\ell^1$
norm at most $C\gamma/(t-t')$ inside the middle radius and
a Lipschitz bound $C\gamma/(t-t')^2$ there. The integral
equation gives its flow up to time one and the inverse
by reversing time on the smaller ball. The estimates
also hold for complex time in a slightly larger disc,
so the series of the pullback is obtained by differentiating
at zero. Applying the same argument to the coordinate functions
gives the ordered coefficient estimates for the maps.
For a coordinate of nonzero momentum the contracted label is
still fixed by the partition, this time with the output
momentum prescribed. Momentum gives for any fixed $m\ge0$
\[
      (1+|k|)^m\le d^m\sum_{i=1}^d(1+|k_i|)^m
\]
at a nonconstant term of a map with input frequencies
$k_i$ and output $k$. On a smaller ball the degree factor
is summable. The vector field in $\A^m$ is thus bounded by
a constant times the corresponding input norm, and the
auxiliary flow and its inverse preserve each finite moment
by the integral inequality. The same conclusion holds in
$H^m$ with other factors in $\A$, by convolution of one
square-summable sequence with absolutely summable sequences.
In particular the linearization at an axial state acts on
the transverse $\ell^2$ space.

Canonicity follows by differentiating the symplectic pairing
of two solutions of the variational equation. The two
terms cancel by symmetry of the Hessian. For the unbounded
free Hamiltonian we only use \eqref{eq:Lieanalytic} after
one bracket has been estimated. More precisely, if
$\Phi_G^s$ is the auxiliary flow, then on smooth inputs
\[
       \HH_0\circ\Phi_G^1-\HH_0
                 =\int_0^1\{ \HH_0,G\}\circ\Phi_G^s\,ds .
\]
The moment bounds justify the differentiation. Whenever
the bracket on the right has finite norm, the integral
extends as a bounded series and its expansion is justified
by \eqref{eq:Lieanalytic}. This proves the conjugacy on
smooth trajectories and also bounds the nonlinear parts
of the equations on a smaller absolute Fourier ball.
A fixed number of derivatives obey the corresponding
estimates there by marking the differentiated positions.

\subsubsection{The gain on the diagonal}

To obtain \eqref{eq:matrixgain} the first division will
use just the two transverse kinetic energies. The large
time derivatives of the axial potential require a separate
cancellation.

\begin{lemma}[First spatial transformation]\label{lem:spatial}
There is a canonical change of variables given by the time-one
flow of a Hamiltonian quadratic in $w$ and of total order at
least four, fixing the axis pointwise. On a sufficiently small
fixed radius the changed Hamiltonian minus $\HH_0$ is bounded
in $|\cdot|_t$, and its transverse quadratic part is bounded
in $|\cdot|_{t,*}$. The transformation is analytic on the
absolute Fourier space, respects the phase, translations and
height reflection, and the estimates are independent of $N$.
\end{lemma}
\begin{proof}
Let $Q=\HH_2$ and write $H_w=\HH_0-h_0$ for the free
transverse Hamiltonian. We choose a part $Q_c$ of $Q$
to remove using $H_w$. For an ordinary entry between
$(m,y)$ and $(n,y)$ put $L=\max(|n|,|m|)$. Include it
in $Q_c$ only when
\begin{equation}\label{eq:ordinarywindow}
                         0<|n-m|\le L/2 .
\end{equation}
In this entry use the potential computed from the axial
input restricted to $|p|\le L$. For an anomalous term
joining physical sites $k,k'$ of opposite heights put
$L=\max(|k|,|k'|)$ and use the same restriction of the
axial input in $U^2$ or its conjugate. These prescriptions
respect reality and all the symmetries in the statement.

Let $\Delta_w$ be the signed kinetic difference of the
two transverse factors of a monomial. Define the generator
by multiplying each coefficient of $Q_c$ by $i/\Delta_w$.
It is real on the real locus since conjugation reverses
$\Delta_w$, and $\{H_w,G\}=-Q_c$. The absolute divisors are
\[
 \begin{cases}
 |n-m|\,|n+m|\ge L|n-m|&\text{in \eqref{eq:ordinarywindow}},\\
 |k|^2+|k'|^2\ge L^2&\text{for the anomalous entries}.
 \end{cases}
\]
In particular $G$ has no ordinary diagonal and is bounded
even with the additional numerator
$\max(\langle k_x\rangle,\langle k'_x\rangle)$ and no
input weights. The difference $Q-Q_c$ already has the bound
\eqref{eq:matrixgain}. Indeed an omitted axial input has
$|p|>L$ and supplies the required weight. A displacement
$|n-m|>L/2$ is at most $\sum_a |p_a|$ by momentum, hence
at most $d\prod_a\langle p_a\rangle$ with $d$ axial inputs.
The ordinary diagonal vanishes exactly by the mean of $V$.

\paragraph{Differentiation along the axial motion.}
To bound $\{h,G\}$ we differentiate the truncated potential
as a function of time. First let its inputs follow their
own axial flow with all $|p|>L$ set to zero in the frequency
formulas. The resulting field solves the gauged axial
equation, so
\[
         \partial_t |U|^2=-2\partial_x\Ima(\bar U\,\partial_x U).
\]
This follows by substituting the equation in
$2\Rea(\bar U\,\partial_t U)$, where the real potential
drops out. Thus the derivative of the Fourier coefficient
$V_{n-m}$ has a factor $|n-m|$ and one more spatial derivative
on a field factor. At axial degree $d$ the latter costs
at most $\sum_a|p_a|$ by momentum. After dividing by the
ordinary divisor, the remaining factor is bounded by
\[
           \frac{\sum_a|p_a|}{L}
        \le \frac{d\prod_a\langle p_a\rangle}{L},
        \qquad \frac{\sum_a|p_a|}{L}\le d .
\]
This gives both the additional and the unweighted bounds.

For the anomalous part, differentiating $U^2$ by the axial
equation costs at most two spatial derivatives and a
bounded nonlinear series. In the differentiated monomials
which use only $|p_a|\le L$,
\[
       \left(\sum_a |p_a|\right)^2
              \le d L\sum_a |p_a|
              \le d^2 L\prod_a\langle p_a\rangle ,
       \qquad
       \left(\sum_a |p_a|\right)^2\le d^2 L^2 .
\]
The divisor $L^2$ again gives both bounds. The degree
factors are absorbed by a fixed decrease of radius.
Finally the difference between the true axial motion of
each retained coordinate and its motion under the truncated
actions is a rotation by the difference of two nonlinear
shifts. It is bounded by the action series estimate following
\eqref{eq:matrixgain}. This proves $|\{h,G\}|_{t,*}<\infty$
at a fixed radius.

\paragraph{Cancellation on the ordinary diagonal.}
In the Lie series the bracket of $Q$ with $G$, and also
that of $Q_c$ with $G$, contributes at transverse degree
two by a commutator of matrices. Off the diagonal, if the
endpoint with larger horizontal frequency belongs to $G$,
its divisor gives the required decay. Otherwise the intermediate
horizontal frequency is either comparable to the larger one
or the other matrix makes a displacement at least half that
large. In the former case use the bound on $G$ at the
intermediate endpoint, and in the latter use momentum and an
axial input weight in the other factor. On an ordinary
diagonal, two anomalous entries already give both powers
through the anomalous divisor of $G$.

Consider two ordinary entries with outer horizontal
frequency $n$ and intermediate one $n+l$. We may assume
$|n|$ large. If $|l|>|n|/4$ or some axial input is larger
than $|n|/2$, the displacement or input weight supplies one
power and $G$ supplies the other. In the remaining terms
$l\ne0$ because $G$ has no ordinary diagonal. For both
$l$ and $-l$ the cutoffs in the two matrices retain every
factor of the given monomial. In particular the same
potential coefficients $V_l,V_{-l}$ enter for these two
intermediate frequencies. The ordinary diagonal commutator
is a fixed multiple of the sum of
$V_l V_{-l}/((n+l)^2-n^2)$. Pair the terms at $l,-l$
before taking absolute values. We obtain
\begin{equation}\label{eq:pairedkinetic}
       \frac{1}{(n+l)^2-n^2}+\frac{1}{(n-l)^2-n^2}
                       =\frac{2}{l^2-4n^2}=O(|n|^{-2}).
\end{equation}
This is a coefficient identity. Exchanging $l$ and $-l$
interchanges the two factors in the product, and the
symmetrization retains every partition of the axial inputs.
It gives the desired two powers for both commutators.

\paragraph{Completion of the transformation.}
In the pullback by the time-one flow of $G$, the term
$\{H_w,G\}$ subtracts $Q_c$. At transverse degree two
the new terms besides $Q-Q_c$ are $\{h,G\}$, the two
commutators just estimated and their further brackets.
An axial contraction of two transverse quadratics has
transverse degree four. The degree-two contributions in
the further brackets are therefore bounded by the
matrix product estimate for \eqref{eq:matrixgain}.
For all degrees in the ordinary norm the first free
bracket is bounded, since
\[
          \{\HH_0,G\}=-Q_c+\{h,G\}-\{h-h_0,G\}.
\]
All remaining brackets converge by \eqref{eq:Lieanalytic}
at small fixed radii, as $|G|_t=O(t^4)$. The vector field
of $G$ vanishes on $w=0$. This proves the lemma.
\end{proof}

\subsubsection{Removal of large kinetic differences}

We now use all the input frequencies in the divisor.
The first transformation permits this step without
losing the additional decay on the ordinary diagonal.

\begin{proposition}[Kinetic cutoff]\label{prop:knf}
Fix any $\mathcal D>8$. There is a canonical transformation
with the symmetries above giving
\[
 \HH'=h(I)+\sum_{k_y\ne0}|k|^2 |w_k|^2+\mathcal P+\mathcal R ,
\]
where all terms of $\mathcal P,\mathcal R$ have at least two
transverse factors. Use the integer
$\Delta=\sum_\nu \sigma_\nu |k_\nu|^2$ with $\sigma_\nu=1$
on unconjugated variables and $-1$ on conjugates, including
all axial letters. Every term of $\mathcal P$ satisfies
$|\Delta|\le J^{\mathcal D}$. The two norms above of
$\mathcal P$ and its quadratic part, respectively, are bounded
at a fixed radius, and those of $\mathcal R$ are
$O(\exp(-2J\log J))$. The change and inverse are uniformly
analytic at a fixed smaller radius, and the transverse
linear part of the change differs from the identity by a
matrix bounded in the starred norm.
\end{proposition}
\begin{proof}
Start with the Hamiltonian of Lemma~\ref{lem:spatial}.
At each step write the current Hamiltonian as $\HH_0+B$,
and let $P_>$ be the projection of $B$ onto
$|\Delta|>J^{\mathcal D}$. The axial terms of $B$ are
functions of the actions, so $P_>$ has at least two
transverse factors. Use the real generator whose coefficient
at such a monomial is $i/\Delta$ times that of $P_>$.
For $T F=\{F,G\}$ one has
\[
      T\HH_0=-P_>,\qquad
      e^T\HH-\HH_0=B-P_>
          +\sum_{l\ge1}\frac{T^l B}{l!}
          -\sum_{l\ge1}\frac{T^l P_>}{(l+1)!} .
\]
This formula uses the free Hamiltonian just once in a
bracket with known value.

For this proof let $\|B\|_t$ denote the sum of its ordinary
series norm and the additional norm on the part of transverse
degree two. Then $\|G\|_t\le J^{-\mathcal D}\|P_>\|_t$.
Decrease the radius by $c_1/J$ at each of $J$ steps with
$c_1>0$ sufficiently small to reserve a fixed final radius.
By \eqref{eq:Lieanalytic}, on the smaller radius the norm of
the last two series is bounded by
\[
       (\|B\|_t+\|P_>\|_t)
             \sum_{l\ge1}\big(C J^{2-\mathcal D}\|P_>\|_t\big)^l .
\]
As long as $\|B\|_t$ is at most twice its initial bound, this
is at most $J^{-3}\|P_>\|_t$ for large $J$. Since $B-P_>$
has no term in the discarded region and projection is a
contraction, the next discarded norm decreases by the
factor $J^{-3}$. Summing the changes proves the assumed
bound inductively. At the end
$O(J^{-3J})\le e^{-2J\log J}$ for large $J$. Keeping the
two projections of the last bounded part defines
$\mathcal P,\mathcal R$ after removing $h-h_0$. No pure
axial term has been generated, because brackets with the
generators preserve transverse degree at least two on
terms of that degree or higher.

Each bounded part starts at total degree four. A bracket
with it raises the degree of a generating monomial by at
least two. The displayed series therefore also shows that
at each step the least possible total degree in the
discarded part increases by at least two. In particular
the final remainder has no coefficient of any fixed
degree for all large $J$.

The sum of the generator norms over the $J$ steps is
$O(J^{-\mathcal D})$ at the last radius. The auxiliary
flow bounds on a smaller fixed ball thus apply to the
composition and its inverse. The axis is fixed pointwise
throughout. At the axis the transverse linearization is
a product of exponentials of the generating matrices,
since the axial variables do not move there. The first
matrix from Lemma~\ref{lem:spatial} is bounded in the
additional norm, and the remaining ones have summable
bounds in it. The matrix product estimate therefore
bounds the difference of this product from the identity
in the same norm, also for the inverse product.
\end{proof}

\subsection{Two coefficients of the transformed Hamiltonian}
\label{sec:symbol}
The kinetic transformation is useful only if we can still
identify the interactions which drive the transfer. A
balanced pair of low variables has zero kinetic difference,
so an evaluation of a coefficient at the origin alone would
leave out infinitely many terms of the same kinetic type.
We first sum these terms and estimate the change of the
coefficient in the two transformations. We then compute the
mean of the transverse diagonal at the same actions.

In each packet distinguish one position of positive sign,
called its weak site. Its amplitude will prescribe the
complex coefficient of the corresponding Fourier component
of a row. The other positions are called strong sites. Write
$F_+$ for the union of the old support $F$, the probes and
the strong sites. We refer to these as the low sites when
the weak amplitudes are being treated separately. The
subspace with just these coordinates present is called the
low axial subspace. We use the bounds
\begin{equation}\label{eq:lowsymbol}
       |z_p|\le C R^{-B_r}\ \text{on probes},\qquad
       |z_p|\le C P^{-B_f}\ \text{on strong sites},\qquad
       B_f,B_r\ge100 .
\end{equation}
The old support is fixed, and we take its absolute first
moment sufficiently small for the series estimates of
Section~\ref{sec:kinetic}. The total first moment on $F_+$
then stays in a fixed smaller ball since the number of
added sites is polynomial in $J$. Use the scales
\begin{equation}\label{eq:largescales}
 \begin{gathered}
     N\asymp e^{aJ},\qquad P=e^{bJ+o(J)},\qquad R=e^{cJ+o(J)},\\
                 a>10(D_*+10)b,\qquad b>10(D_*+10)c .
 \end{gathered}
\end{equation}

When evaluating a coefficient with a fixed number of
specified variables at these inputs, we can work to
accuracy $e^{-A_*J}$ for any fixed $A_*>0$ with finite
expansions. Indeed on a smaller absolute ball, the terms
of degree $>J^2$ in old inputs are $O(e^{-c_0 J^2})$
for some $c_0>0$. The same bound holds for old angular
indices longer than $J^2$ by counting their minimum degree.
For added inputs in \eqref{eq:lowsymbol} every further
factor gives exponential decay in $J$, even with one
input moment. It suffices to keep a large fixed number
of them, depending on $A_*,b,c$. Any fixed number of
marked derivatives can be included by increasing the
number retained. The polynomial factors $J^C$ below
may depend on these fixed choices.

\subsubsection{The terms associated with the selected rows}

Fix one copy of a row $a_1+a_2\to h$, and let $\beta$
be its packet sign vector extended by zero. The monomial
$z^\beta$ uses $z_f$ for $\beta_f=1$ and $\bar z_f$ for
$\beta_f=-1$. Write $U_v$ here for the selected coordinate
at a high site, $w_{k_v}$ off the axis or $z_{(k_v)_x}$ on
the axis. Extract from $\mathcal P$ in
Proposition~\ref{prop:knf} the terms
\begin{equation}\label{eq:rowterm}
 U_{a_1}U_{a_2}\bar U_h\,\overline{z^\beta}\,C_\beta(I_+)
     +\text{complex conjugate}.
\end{equation}
Here $I_+$ denotes the actions on $F_+$, and $C_\beta$
sums all additional balanced pairs from $F_+$. There
are no further weak or high factors. The coefficient is
the ordinary commutative monomial coefficient, so it
includes the sum over the two orders of the donors.
By \eqref{eq:rowmoments} and \eqref{eq:fitnear} every
term in \eqref{eq:rowterm} has zero momentum and kinetic
difference. Denote by $W_+(\beta)$ the number in
\eqref{eq:string} with ratios $f/P$ on this packet.

\begin{proposition}[The interaction coefficient]\label{prop:rowconstant}
Under \eqref{eq:lowsymbol} and \eqref{eq:largescales},
uniformly over the rows,
\begin{equation}\label{eq:actualrow}
 C_\beta(I_+)=2P^{-(D_*-1)}
                 \big(W_+(\beta)+O(P^{-1/2})\big).
\end{equation}
The error holds for the balanced coefficients also on a
fixed small complex neighborhood of the old actions and
with the bounds on the other low radii doubled.
\end{proposition}

\begin{proof}
We consider the coefficient in \eqref{eq:kham} first.
The subsequent estimate of its change will use the fact
that every intermediate transverse frequency on a contributing
term stays large.

\paragraph{The axial factors before the transformations.}
When all three high sites are transverse, the relevant
part of $\HH_3$ is $\int\bar U |w|^2 w$. There are two
orders of the donors. In $U$, before conjugation, the
coefficient of the packet with no additional packet pairs
is, by \eqref{eq:string},
\[
        P^{-(D_*-1)}W_+(\beta)+O\big(J^C(R/P)^{D_*}\big).
\]
In fact the charge is one, so the exponent $b_+(\beta)$
is $D_*-1$ and no power of the background field occurs
in the leading coefficient. The old sites and the probes
have size $O(R)$ in frequency. All packet positions may
be viewed as moving labels at once, since their minimum
ratio separation is at least $J^{-C}$. Thus the common
expansion disc of Proposition~\ref{prop:labels} has radius
at least $J^{-C}/R$ in the reciprocal scale.

The same vanishing order $D_*-1$ holds for this net count
in the presence of additional matched packet pairs. For
the bound, mark and remove the $D_*$ specified occurrences,
and mark a further pair in any term containing one. The
absolute sum of the radii at each of these last two
marks is $O(J^C P^{-B_f})$. Dividing the series by its
vanishing power on the common disc, as in the proof of
Proposition~\ref{prop:labels}, bounds the sum with an
additional pair by
\[
                     J^C P^{-2B_f}(R/P)^{D_*-1}.
\]
The fixed number of choices of types of marks costs at
most a polynomial in the total degree, absorbed on a
smaller radius. Taking the remaining balanced coefficients
means projecting onto zero net counts at the old sites
and probes, which preserves the estimates. After removing
the factor $P^{-(D_*-1)}$, the two error bounds are
$J^C R^{D_*}/P$ and $J^C R^{D_*-1}P^{-2B_f}$, both
$O(P^{-1/2})$ by \eqref{eq:largescales}.

For a horizontal head the contribution comes from
$\frac12\int\bar U^2 w^2$. The two orders of the donors
cancel the factor $1/2$. Write $\xi_h=(k_h)_x$.
Differentiating $\bar U^2$ in $\bar z_{\xi_h}$ at that
vacancy gives $2\bar U e^{-i\xi_h x}\bar f_{\xi_h}$ with
the upper column of \eqref{eq:vactrue}. The carrier
accounts for the momentum of the head. Replacing
$\bar f_{\xi_h}$ by one gives exactly the same coefficient
as for three transverse sites. The error in the required
coefficients is at most $J^C P^{D_*+3}/N$. To see this,
view only $\xi_h$ as moving, with the other inputs of
frequency $O(P)$, and use $|\xi_h|\gtrsim N$. The
expansion disc now has radius $\gtrsim1/P$ and the
nonconstant part of the column is $O(P/N)$ in the
absolute series at a smaller radius. Extracting the fixed
packet occurrences costs at most a constant in this
unweighted estimate, or $J^C P^{D_*}$ if a first moment
is included. Summing the remaining pairs gives the
stated bound.

\paragraph{The two relevant transverse degrees.}
We explain how to follow these coefficients under the
canonical maps. Split the Poisson bracket into contractions
in axial and transverse variables, written
$[\ ,\ ]_z$ and $[\ ,\ ]_w$. Denote the free transverse
Hamiltonian by $H_w$ as in Lemma~\ref{lem:spatial}.
Write the current Hamiltonian in transverse degrees as
$h+H_w+Q+C+\cdots$, with $Q,C$ of degrees two and three.
During a generating flow with fixed generator
$G=G_2+G_3+\cdots$ starting at transverse degree two, the
derivatives in its flow parameter satisfy exactly
\begin{equation}\label{eq:QCflow}
\begin{aligned}
 \dot Q&=[h,G_2]_z+[H_w,G_2]_w+[Q,G_2]_w,\\
 \dot C&=[h,G_3]_z+[H_w,G_3]_w+[Q,G_3]_w+[C,G_2]_w .
\end{aligned}
\end{equation}
An axial contraction of two terms each of transverse
degree at least two gives degree at least four. A transverse
contraction reduces the sum by two, proving these formulas.
For the first spatial transformation $G_3=0$. The formulas
also apply in old action and angle coordinates, with
their contractions in the axial bracket.

Replacing $h$ by $h_0$, the first two terms on either
line combine to multiply a generating coefficient by
$i\Delta$ for its \emph{full} kinetic difference. The
remaining $[h-h_0,G_j]_z$ multiplies it by $i$ times a
signed sum of nonlinear shifts. It adds only balanced
pairs, preserving the difference and the angle counts.
The other contractions are matrix commutators or the
action of a transverse matrix on one of the three
variables of a trilinear form. At a fixed partition of
the axial factors each intermediate frequency is fixed
by momentum.

\paragraph{Terms containing a matrix at large frequency.}
Consider first a horizontal head. The transverse factors
form a product of matrices between the two donors in the
doubled convention of Section~\ref{sec:kinetic}. There is
only one occurrence of the large axial head. At total
degree at most $J^2$, every intermediate horizontal frequency
is within $O(J^2P)$ of one of the two outer frequencies.
Indeed the steps on either side of the possible factor
containing the head use only low inputs, and their total
displacement has this bound. Both outer frequencies have
modulus $\gtrsim N$, so every intermediate one does too.
The larger degrees give $O(e^{-c_0 J^2})$ by the radius
margin, including after the fixed coefficient extraction.

For the first spatial transformation the single free
bracket in \eqref{eq:QCflow} vanishes on the target term
because $\Delta=0$. The single bracket with $h-h_0$
has a factor from the original generator. By the divisor
estimate in Lemma~\ref{lem:spatial} this factor has
unweighted bound $O(1/N)$ at these endpoints, even if
it contains the head. All changes involving two or more
matrices contain at least one copy of the same generator,
with that bound. If the first free bracket occurs inside
a longer term, it is bounded as a whole by the proof of
Lemma~\ref{lem:spatial}.

In each subsequent kinetic step the generator is supported
at $|\Delta|>J^{\mathcal D}$. Neither the single free
bracket nor the single nonlinear axial rotation has a
projection on the target term. Every remaining change
contains at least two transverse matrix factors. At
least one of them contains only low axial inputs. It
gives the gain $O(1/N)$ by \eqref{eq:matrixgain} when we
put a first moment on each of those inputs. We use the
ordinary bound on a factor containing the head. Here the
first free bracket, when it occurs inside a product, is
the negative of the discarded projection and has the
same matrix bounds as the current quadratic part.

For three transverse sites the input from the axis is
entirely low. The large horizontal frequency on any
of the three transverse factors can change by only
$O(J^2 P)$ along the matrices acting on it. The first
spatial transformation changes the cubic term by
$[C,G_2]_w$ and its iterates. In the later kinetic steps,
a single bracket of $G_3$ with the free or axial Hamiltonian
again cannot contribute. The two other terms in the
second line of \eqref{eq:QCflow} and their iterates all
contain a quadratic matrix with the gain just proved.

\paragraph{Summation over degrees and steps.}
For precision, estimate the increment at each step using
the bounds for the Hamiltonian at the beginning of that
step. The total first moment of the low variables fits
inside the absolute series radius with a fixed margin.
The weights on the factors to which \eqref{eq:matrixgain}
is applied cost at most the product of the first moments
on the low variables. Extracting the $D_*$ designated
packet factors costs at most $C_{D_*}P^{D_*}$ in this
estimate. The fixed row factors can be chosen and marked
in at most $C_{D_*}d^{D_*+3}$ ways at total degree $d$,
absorbed by the fixed margin. The estimate is applied
after each partition in the ordered sum. The average
over those partitions has total weight one.

In a term with $l$ brackets there are at most $l+1$
matrix or trilinear factors. Choosing a factor with the
head, when present, and one giving the gain costs at
most $(l+1)^2$. By \eqref{eq:Lieanalytic} the increments
at one kinetic step are bounded, apart from the degree
tail, by
\[
          \frac{J^C P^{D_*}}{N}
             \sum_{l\ge1}(l+1)^2(C J^{2-\mathcal D})^{l-1}.
\]
Indeed after the first bracket each further bracket has
a generator of size $O(J^{-\mathcal D})$ with a loss
$O(J^2)$ in the divided Lie series. For the spatial step
the same argument uses a fixed geometric ratio less than
one. We add these bounds over the $J$ steps. The fixed
coefficient extraction is applied to each increment only
once. Thus $J^C P^{D_*+3}/N$ bounds all the errors of
this kind, which is $O(P^{-(D_*-1)-1/2})$ by
\eqref{eq:largescales}. The target coefficient is retained
in $\mathcal P$ because its kinetic difference is zero.

The bounds use absolute series on a neighborhood of the
indicated radii. In a balanced term a pair of radius
factors can be replaced by the absolute value of its
complex action, and one can sum on a slightly enlarged
ball. This proves \eqref{eq:actualrow} with the claimed
uniformity.
\end{proof}

\subsubsection{The coefficient at the origin}\label{sec:bare}

At zero low actions the coefficient also admits an exact
formula in terms of the original cubic equation. This
gives a direct explanation of the two donor orders and
of the first correction involving a high frequency. We
keep the integer positions fixed for each application
of the formula, before passing to old action and angle
variables.

\begin{lemma}\label{lem:bare}
Use the two donors of a row with positive signs and the
packet sites with signs $-s_f$ as inputs. In the equation
$i\dot U_h$ after the kinetic transformation, the coefficient
on just these inputs equals the following finite sum.
Take all ordered rooted ternary trees with these distinct
signed leaves. The root has sign $+$, and the three children
of any vertex of sign $\sigma$ have signs
$\sigma,-\sigma,\sigma$ in that order. For each non-root
internal vertex with descendant list $L$ use the factor
\begin{equation}\label{eq:treediv}
  \left(\sigma\sum_{\alpha\in L}\sigma_\alpha |k_\alpha|^2
         -\left|\sum_{\alpha\in L}\sigma_\alpha k_\alpha
                        \right|^2\right)^{-1}.
\end{equation}
The coefficient is the sum of the products of these factors.
In the scales \eqref{eq:largescales} it is
\[
                   2P^{-(D_*-1)}W_+(\beta)+O_{D_*}(1/N).
\]
\end{lemma}

\begin{proof}
We first show that every proper sublist of at least three
inputs and charge $\sigma=\pm1$ has divisor of modulus
larger than $J^{\mathcal D}$. Here divisor means the
quantity inverted in \eqref{eq:treediv}.

For a list of packet sites alone, reverse all signs if
needed to give charge one. For a proper part of a packet,
item 3 of Proposition~\ref{prop:realpackets} with $a=0$
gives a bound $P^2 J^{-C}$ from below. Indeed no nonempty
proper sublist has whole counts and there is no nonzero
combination of a single whole packet of charge zero.
The exception with one extra site would be a singleton.
For the entire packet the modulus of the divisor is
\[
                |g_e-p_e^2|=
         \frac{2|A_1 A_2|}{(A_1+A_2)^2}(d_{a_1}-d_{a_2})^2,
\]
where $A_i$ are the leading horizontal components of the
donors. The ratio is bounded below in the chosen cone
and $|d_{a_1}-d_{a_2}|\ge P/Z$.

On a list containing a donor with total charge $-1$,
the sign before the sum of energies in \eqref{eq:treediv}
makes its leading part negative with magnitude $\gtrsim N^2$.
The lower terms are smaller by \eqref{eq:largescales}.
At charge one with a single donor $i$ the squared leading
lengths cancel, and the linear term in the divisor is
$-2N A_i p'$, where $p'$ is the signed sum of the packet
positions included. This nonempty partial list has charge
zero and is proper. Its momentum is nonzero by item 1
of Proposition~\ref{prop:realpackets}. With both donors,
orthogonality cancels the quadratic term. The linear
term is
\[
                   -2N(A_1+A_2)(p_e+p')
\]
by the linear offset equation. It too is nonzero. Indeed
$p_e/P=1+o(J^{-C})$ for every fixed $C$ and the proper
sublist is covered by the first test with $a=1$.
In both cases the linear term has modulus at least
$2N$ by integrality and the remaining term is $O_{D_*}(P^2)$.
In particular all these mixed proper divisors have
modulus $\gtrsim N$.

\paragraph{Conjugacy on sublists.}
For large $J$, the large-difference part of the final
Hamiltonian starts at degree at least $4+2J$ by the proof
of Proposition~\ref{prop:knf}. Thus a nonlinear vector
field coefficient in the new coordinates on any of the
proper sublists just considered vanishes. Indeed its output
is forced by momentum and its kinetic difference is, up
to sign, the divisor above. Purely axial rotations also
give zero since the input variables are distinct with
no pair of opposite signs at a common site.

For an input list $L$ of charge $\sigma$ write $A(L)$
for the corresponding monomial coefficient of the map
from the new coordinates to the original field, using
the conjugate field for $\sigma=-1$. The map has identity
linear part under the Fourier identification, so $A$ is
one on singletons. Apply the original gauged equation to
this map. On a proper sublist differentiation of the inputs
uses only their free rotations, by the preceding vanishing.
The mass term is absent on the list since total mass in
the new coordinates is the diagonal quadratic mass.
Indeed all generating Hamiltonians preserve charge.
Multiplying the equation for sign $\sigma$ by $\sigma$
therefore gives
\[
 \begin{aligned}
 \left(\sigma\sum_{\alpha\in L}\sigma_\alpha|k_\alpha|^2
       -\left|\sum_{\alpha\in L}\sigma_\alpha k_\alpha\right|^2\right)
          A(L)
     =\sum_{L=L_1\sqcup L_2\sqcup L_3}
                      A(L_1)A(L_2)A(L_3),
 \end{aligned}
\]
where the parts have charges $\sigma,-\sigma,\sigma$
respectively. The parts are ordered because the original
equation contains two occurrences of the same sign.
On the full list the divisor is zero. Differentiation
of the linear term of the coordinate map now contributes
the sought coefficient of $i\dot U_h$, and all nonlinear
terms in the map still differentiate only through proper
sublists and free rotations. We obtain the same right side
with no division at the root. Iterating the proper-sublist
recursion proves the tree formula.

Every tree with a donor below a non-root internal vertex
is $O_{D_*}(1/N)$ since the other divisors are nonzero
integers. In all remaining trees the two positive children
of the root are the two donors in either order. The middle
branch uses the full signed axial packet. With no other
inputs, \eqref{eq:twoedges} gives exactly the alternating
sum \eqref{eq:string} in the original frequency units.
Equivalently the recursion on each axial branch is the one
proved there, with no vanishing proper divisor. This gives
the asserted leading coefficient.
\end{proof}

\paragraph{The first correction with fixed packet positions.}
Expand the rational tree sum in $1/N$ with the integer
offsets and the packet held fixed. Let $L$ consist just
of the axial inputs with signs $-s_f$. For a sublist $E$
write $q(E),p(E)$ for its charge and signed momentum.
When $q(E)=\pm1$, denote by $F(E)$ the value of
\eqref{eq:string} with $\sigma=q(E)$, in the original
units and with no zeros appended. For a nonempty neutral
sublist $D$ let
\[
 C(D)=\sum_{\substack{D=D_+\sqcup D_-\\q(D_\pm)=\pm1}}
                              F(D_+)F(D_-).
\]
The coefficient of $1/N$ in the sum of Lemma~\ref{lem:bare}
is
\begin{equation}\label{eq:firstbare}
 2\left(\frac1{A_1+A_2}-\frac1{A_1}-\frac1{A_2}\right)
  \sum_{\substack{\varnothing\ne D\subset L\\q(D)=0}}
                     \frac{C(D)F(L\setminus D)}{p(D)} .
\end{equation}
The linear test in Proposition~\ref{prop:realpackets} gives
$p(D)\ne0$. To obtain the coefficient, a tree must have
exactly one non-root internal vertex with a donor below
it, since each such vertex costs at least one inverse
power of $N$. That vertex is a child of the root and
has positive charge by the quadratic divisor calculation
in the proof.

If the vertex contains only donor $i$ and the letters $D$,
its divisor has linear coefficient $-2A_i p(D)$. The
other donor is a positive child of the root. The donor
and the branch containing it can each occupy either
positive position at their respective parents, giving
four choices. The axial branches contribute $C(D)$ at
the lower vertex and $F(L\setminus D)$ at the root.
If the vertex contains both donors, it also contains
$L\setminus D$. Its divisor has linear coefficient
\[
          -2(A_1+A_2)(p_e+p(L\setminus D))
                         =2(A_1+A_2)p(D).
\]
There are again four choices, ordering the two donors and
placing their branch at the root. The axial branches now
give $C(D)$ at the root and $F(L\setminus D)$ at the lower
vertex. These two possibilities give \eqref{eq:firstbare}.
The uniform estimate as the packet positions vary is
\eqref{eq:actualrow}.

\paragraph{Two examples.}
For a horizontal head take donors $(N+1,N),(N-1,-N)$,
head $(2N,0)$, and packet positions $-13,-5,-1$ with
positive signs and $-12,-7$ with negative signs. The
moments are $0,2$. An example with a nonhorizontal
head is
\[
       (42N+1,36N),\qquad(-36N,42N),\qquad(6N+7,78N).
\]
Here the moments are $-6,-48$ and one can take $-4,-3,-1$
against $-7,5$.

These examples use fixed integer positions. To see why
the preceding calculation still applies, fix a sufficiently
large depth $J$ and let $N$ grow. The axial triples of the
required charge have nonzero divisor by distinctness and
the whole packet has $g_e\ne p_e^2$. These axial divisors
can be smaller than $J^{\mathcal D}$. Their nonvanishing
suffices for the recursion, since the nonlinear axial
rotations vanish on these lists by the absence of matched
pairs. For the mixed proper sublists the large-divisor
test holds as before. Indeed no nonempty neutral sublist
of the axial inputs has zero momentum, so the terms linear
in $N$ in the proof of Lemma~\ref{lem:bare} are nonzero
whenever the quadratic terms cancel.

For these five-site packets let $S_j$ denote the sum in
\eqref{eq:firstbare} restricted to $|D|=j$. There are six
terms for $j=2$ and three for $j=4$. For $j=2$ one has
$C(D)=1$ and the remaining triple with two like entries
$a,b$ and opposite entry $c$ has value
$-1/((a-c)(b-c))$. For $j=4$ one of the two parts in
$C(D)$ is a singleton and the other a triple. This
reduces both calculations to the same formula. The
values are
\[
\begin{array}{c|ccc|c}
  &F(L)&S_2&S_4&\text{coefficient of }N^{-1}\\ \hline
 \text{horizontal}&-13/2772&-461/2772&107/2772&59/154\\
 \text{nonhorizontal}&17/5184&-5/432&-55/5184&-4945/653184 .
\end{array}
\]
Here the constant coefficient in each row is $2F(L)$.
For example the second row uses
$2(1/6-1/42+1/36)=43/126$ multiplying $S_2+S_4$.
The signs of the first corrections can thus differ for
the two geometries.

\subsubsection{The ordinary diagonal and the plane wave}

We now turn to the second coefficient. For a transverse
site $(n,y)$, $y\ne0$, let $d$ denote the ordinary
diagonal of the transformed linear equation at that site,
minus $n^2+y^2$. It is a function of the axial coordinates.
Write $D(n,y;I)$ for its mean over all axial angles at
actions $I$. Throughout this calculation we use the
exact transformed coefficient, including the remainder
$\mathcal R$ of Proposition~\ref{prop:knf}. At an axial
vacancy $(n,0)$ put $D(n,0;I)=\chi_n(I)$. The diagonal
estimate in the kinetic transformation gives a uniform
bound on the change of $D$ when an action is varied,
even at a site where it was zero. This also allows an
explicit comparison near a plane wave.

\begin{proposition}\label{prop:diagonal}
Suppose that $\sum_p(1+|p|)\sqrt{I_p}$ is sufficiently small. For $y\ne0$ and every axial
index $f$,
\begin{equation}\label{eq:markedd}
 |D(n,y;I)|\le C\langle n\rangle^{-2},\qquad
 |\partial_{I_f}D(n,y;I)|\le
             C\langle f\rangle^2\langle n\rangle^{-2}.
\end{equation}
Constants here are uniform in the input list and in the
depth. Take a small $\sigma>0$, and assume
\[
 \sum_p \langle p\rangle
      \left|\sqrt{I_p}-\sigma\mathbf1_{p=0}\right|
                    \le \varepsilon .
\]
For $K=n^2+y^2\ge N^2$, with $N\asymp e^{aJ}$ and
$y\ne0$, one has at every fixed $A_*>0$
\begin{equation}\label{eq:planeD}
 \left|D(n,y;I)-
            \big(\sqrt{K^2+2\sigma^2K}-K-\sigma^2\big)\right|
 \le C\varepsilon\langle n\rangle^{-2}
                              +O(e^{-A_*J}).
\end{equation}
\end{proposition}
\begin{proof}
Use the ordinary diagonal estimate of
Proposition~\ref{prop:knf} on the full sum. Averaging in
all angles keeps only balanced products. The ordered
series with paired factors is analytic on every finite
action space in the region
$\sum_p\langle p\rangle\sqrt{|I_p|}<\delta$
with $\delta$ sufficiently small. The estimates are uniform
on a smaller such region, independently of the finite set,
and extend by absolute summation to infinite lists satisfying
that bound. Indeed marking a pair at $f$ and deleting it costs two
input moments $\langle f\rangle^2$ and at most a squared
degree factor. More precisely, to differentiate a
commutative monomial with $b$ matched pairs at $f$,
one can use $b$ of the $b^2$ choices of marked opposite
letters at this label. In the ordered sum this is
bounded by counting all choices of two positions and
then summing the other inputs by their absolute values.
This proves \eqref{eq:markedd}, including when $I_f=0$,
and the same proof gives analytic bounds at the
absolute values of complex actions in this ball.
Marking one changed input between two radius lists
with the same phases gives the first term on the
right of \eqref{eq:planeD}.

For the remaining assertion take the single axial
coordinate $z_0=\sigma e^{i\sigma^2 t}$. The corresponding
axial field in the mass gauge is $U=\sigma e^{i\sigma^2 t}$.
Indeed momentum fixes its spatial frequency to zero and
charge fixes its phase dependence. Its modulus is fixed
by mass, and reality of the Taylor coefficients and the
linear normalization give the positive sign. In the
linearized equation before the change of variables one
has $V=0$ and the anomalous multiplier is
$\sigma^2 e^{2i\sigma^2 t}$. In the frame rotating with
$U$, the two entries $w_k,\bar w_{-k}$, with
$k=(n,y)$, therefore have matrix
\[
 \begin{pmatrix}
 K+\sigma^2 & \sigma^2\\
 -\sigma^2 & -K-\sigma^2
 \end{pmatrix}
\]
in the equation with time derivative $i\partial_t$.
The positive eigenvalue is $\sqrt{K^2+2\sigma^2K}$.
The transformed equation in the same frame has a
constant two-by-two matrix similar to this one.
Indeed the transverse derivative of the canonical
map preserves this pair by momentum, and is constant
in the frame by phase covariance. Its upper diagonal
is $K+\sigma^2+D(n,y;I)$ by charge, and its lower
diagonal is $-K-\sigma^2-D(-n,-y;I)$. The two
off-diagonal entries are $O(e^{-2J\log J})$ by the
kinetic cutoff since their integer difference has
modulus $2K$. The lower diagonal is a distance at
least $K$ from the positive eigenvalue. The characteristic
equation now gives the asserted precision for the
upper diagonal. The first-moment comparison completes
the proof.
\end{proof}

In particular take $I=I^\circ$ and let $p$ be any packet
position, still vacant, with $|p|\asymp P$ and
$|y|\ge N\gg P$.
By \eqref{eq:vactrue}, if $\varepsilon$ is sufficiently
small depending only on $\sigma$,
\begin{equation}\label{eq:packetgap}
 \chi_p(I^\circ)-D(p,y;I^\circ)\le-\frac{\sigma^4}{8p^2}.
\end{equation}
Indeed $A-B=-\sigma^4/2$ on the plane, and the two
averages change by $O(\varepsilon)$ by the same
absolute estimates. The vacancy error $O(R^3/P^3)$
is $o(P^{-2})$. The plane correction at height $y$
is $O(\sigma^4/N^2)$, so \eqref{eq:planeD} suffices.
The required smallness of $\varepsilon$ depends on the
plane amplitude and is uniform in the number of axial
labels.

\subsubsection{A comparison for general axial motions}

The calculation near a plane illustrates the sign of
the gap. For general inputs a different description is
more informative. The shift has one term depending on
the horizontal frequency alone and another depending
on the full kinetic energy. When the vertical frequency
is large, it is the second term that distinguishes the
axial and transverse equations.

\begin{proposition}\label{prop:generalD}
Suppose the axial radii lie in the same small first-moment
ball and vanish outside $[-L_o,L_o]$, $L_o\ge2$. Use the
full angle and spatial averages $A,B$ of \eqref{eq:vactrue}
at these actions. Let $n$ be an integer with
$J^C L_o^2=o(|n|)$ for every fixed $C$, and suppose
$|y|\ge N$, $|n|+|y|\le e^J$ on the lattice.
Write $K=n^2+y^2$. Then, for every fixed $A_*>0$,
\begin{equation}\label{eq:generalD}
        D(n,y;I)=\frac{A}{n^2}-\frac{B}{K}
                  +O(L_o^2/|n|^3)+O(e^{-A_*J}) .
\end{equation}
The constants are uniform in the number of occupied axial
sites.
\end{proposition}

\begin{proof}
The mean can be read from a single column of the transverse
derivative of the map from the kinetic coordinates to the
original variables. We compare the two sides of the
linearized equation on this column before averaging.

\paragraph{Bounds for the column.}
Use spatial coordinates $(x_1,x_2)$, reserving $y$ for the
vertical frequency. Apply the transverse derivative to
the upper unit at $(n,y)$. Denote the resulting components
by $f,h$ after removing the common carrier
$e^{i(nx_1+yx_2)}$ from both, using the conjugate field
in the lower component. The envelopes depend only on
$x_1$ and the axial angles. Let $D_x=-i\partial_{x_1}$
and $T$ be the angular transport at the axial velocities
$\Omega$. We use the norm of absolute sums over the
spatial and angle coefficients, retaining the individual
angular indices. Products have norm bounded by the
product of norms.

The matrix estimate of Proposition~\ref{prop:knf} gives
for fixed $j,l\in\N_0$
\begin{equation}\label{eq:columnbounds}
 \|D_x^j T^l(f-1)\|+\|D_x^j T^l h\|
                        \le C_{j,l} L_o^{j+2l}/|n| .
\end{equation}
Indeed at degree $r$ in axial inputs the residual horizontal
frequency has magnitude at most $rL_o$ by momentum and
the absolute angular velocity is at most $C r L_o^2$.
The input endpoint alone gives a power $1/|n|$ in
\eqref{eq:matrixgain}. Use one absolute moment on each
axial input and absorb the powers of $r$ in the fixed
margin of convergence. The same argument without $1/|n|$
bounds derivatives of the original axial field $U$.

The transformed linear equation on the same upper unit
has just its own diagonal up to $O(e^{-A_*J})$, before
angle averaging. In fact through degree $J^2$ in axial
inputs, a nonzero horizontal displacement $p$ on the
ordinary component gives the kinetic term $2np$. The
square $p^2$ and the axial kinetic sum are
$O(J^4 L_o^2)$ together, so the absolute kinetic difference
is greater than $J^{\mathcal D}$. In the anomalous
component the sum of the two transverse energies dominates
directly. Proposition~\ref{prop:knf} bounds the discarded
part, and the higher degrees are $O(e^{-c_0J^2})$ on
the smaller ball. The same estimates hold with a fixed
number of residual spatial or angular transport derivatives
by the degree bounds. In taking absolute sums of the column
we use that a list of axial inputs and the initial transverse
site determine the output site on each component. This avoids
a multiplicity factor from summing over the output frequencies. Multiplication by any fixed power
of $e^J$ is harmless here, since we can start with a
larger constant than $A_*$. The remaining diagonal
correction $d$ has no spatial dependence and satisfies
$\|d\|\le C n^{-2}$ by \eqref{eq:matrixgain}.

\paragraph{The two equations.}
For the transverse derivative $\mathcal C$ of the change of
variables, write $\mathcal A_{\rm old},\mathcal A_{\rm new}$
for the two doubled linearized generators in the convention
$i\partial_t$. Differentiation of the conjugacy gives
\[
                \mathcal A_{\rm old}\mathcal C
                         =iT\mathcal C+\mathcal C\mathcal A_{\rm new}.
\]
This identity is evaluated on all axial phases. At the unit
input, the diagonal $K+d$ on the right multiplies the
column itself. The small off-diagonal remainder is acted on
by the bounded matrix $\mathcal C$. Removing the common
carrier and subtracting $K$ yields
\begin{equation}\label{eq:pencil}
 \begin{aligned}
     (2nD_x+D_x^2+V-iT)f+U^2 h
                     &=df+O(e^{-A_*J}),\\
    -\bar U^2 f-(2K+2nD_x+D_x^2+V+iT)h
                     &=dh+O(e^{-A_*J}).
 \end{aligned}
\end{equation}
The sign of the lower free energy gives $2K$ instead of
zero after the subtraction. The formula involves no
derivative of $d$ in the angles.

We need a better bound on $D_x h$ than the initial one in
\eqref{eq:columnbounds}. Apply $D_x$ to the second equation,
leaving $2K D_x h$ on the left. The derivative of $\bar U^2 f$
costs $O(L_o)$, the term $2nD_x^2 h$ costs $O(L_o^2)$ and
$D_x^3 h,D_x T h$ cost $O(L_o^3/|n|)$. The product terms
are bounded by $O(L_o/|n|)$, since $D_x d=0$, and the error
obeys the differentiated estimate above. As $L_o\ll |n|$,
\[
                \|D_x h\|\le C L_o^2/K+O(e^{-A_*J}).
\]
Thus $2nD_x h$ in the undifferentiated equation is
$O(L_o^2/|n|)+O(e^{-A_*J})$ because $K\ge n^2$. The
other terms besides $2K h,\bar U^2 f$ have the same bound
by \eqref{eq:columnbounds}. It follows that
\[
         h=-\frac{\bar U^2 f}{2K}
                       +O\left(\frac{L_o^2}{|n|K}\right)
                       +O(e^{-A_*J}) .
\]
The upper equation now gives
\[
          D_x\log f=-\frac{V}{2n}
                       +O(L_o^2/n^2)+O(e^{-A_*J}) .
\]
Indeed $\|f-1\|=O(1/|n|)$ allows division by $f$ and the
series for its logarithm, and $D_x^2 f,Tf$ are
$O(L_o^2/|n|)$.

\paragraph{The mean.}
Divide the upper equation of \eqref{eq:pencil} by $f$
and take the full average. The terms $D_x\log f$,
$D_x^2\log f,T\log f$ and $V$ have zero mean. Using
$D_x^2 f/f=D_x^2\log f+(D_x\log f)^2$ gives
\[
        D(n,y;I)=\av{(D_x\log f)^2+U^2 h/f}+O(e^{-A_*J}).
\]
Since $\av{V^2}=4A$ and $\av{|U|^4}=2B$, the leading
terms are $A/n^2$ and $-B/K$. The first square has error
$O(L_o^2/|n|^3+L_o^4/|n|^4)=O(L_o^2/|n|^3)$, using
$L_o^2=o(|n|)$. The second product has error
$O(L_o^2/(|n|K))$ in addition to the exponential term.
This proves \eqref{eq:generalD}.
\end{proof}

In our applications the largest axial position is $O(R)$
when $|n|\asymp P$, or $O(P)$ when $|n|\gtrsim N$.
In particular at a vacant packet site $p$ on the background
$I^\circ$, for $|y|\ge N$ with $|p|+|y|\le e^J$, we get
\begin{equation}\label{eq:generalpacket}
 \chi_p(I^\circ)-D(p,y;I^\circ)
      =-\frac{B}{p^2}+\frac{B}{p^2+y^2}+o(P^{-2})
      \le -\frac{B}{2p^2}.
\end{equation}
In fact the vacancy error in \eqref{eq:vactrue} is
$O(R^3/P^3)=o(P^{-2})$ and the transverse error has the
same little-oh bound by \eqref{eq:generalD}. The term
$A/p^2$ cancels. Here $B\ge M_U^2/2$ is bounded below
for the given input, and $P/N\to0$. This is the
frequency separation used in the vertical problem of
Section~\ref{sec:outside}. A related comparison for
$|y|$ small relative to $|n|$ is given in
Appendix~\ref{app:shift}.

\paragraph{The quadratic term in the actions.}
The cancellation in \eqref{eq:generalpacket} can also
be seen at the first nonzero action degree. We compute
this coefficient with the positions fixed, allowing the
actions of a finite low list to vary from zero. Take
$|n|$ large enough that all nonzero spatial transfers
using at most four of these low variables, and the
corresponding anomalous transfers, have kinetic difference
larger than $J^{\mathcal D}$ in modulus. For example this
holds for $|n|\ge P^{10}$ on the lists of \eqref{eq:lowsymbol}
for large $J$. Denote the degree-two part of the actual
mean $D$ in the actions by $D^{[2]}$. Then
\begin{equation}\label{eq:twoactions}
\begin{aligned}
 D^{[2]}(n,y)
  &=-\frac12\sum_a\frac{I_a^2}{(n-a)^2+y^2}\\
  &\quad +2\sum_{a<b} I_a I_b
  \left(\frac{1}{(n-a)(n-b)}
              -\frac{1}{(n-a)(n-b)+y^2}\right).
\end{aligned}
\end{equation}
For $y=0$ the same formula gives the axial vacancy shift
at this degree.

Indeed, in the transverse case the excluded terms in
\eqref{eq:pencil} vanish exactly through degree four in
the low variables by the increase of the lowest discarded
degree in Proposition~\ref{prop:knf}. In the axial case
use the vacant column \eqref{eq:vaccol} in the same
equations at $y=0$ with $d=\chi_n$. In both cases the
column has constant term $(1,0)$.
At degree two in these letters the diagonal mean vanishes,
since $\int V\,dx=0$. In fact the full scalar at this
degree vanishes since the only possible spatially constant
upper characters are balanced single pairs, and the
derivative of a constant character vanishes. For two
distinct sites $a,b$ the upper forcing coefficient is
$2z_a\bar z_b$. Its free diagonal in \eqref{eq:pencil} is
\[
 2n(a-b)+(a-b)^2-(a^2-b^2)=2(n-b)(a-b).
\]
Thus the upper response is its negative divided by this
number. Multiplication by the reverse transfer and summation
over both orders gives
\[
         \frac{2I_a I_b}{a-b}\left(\frac{1}{n-a}
                              -\frac{1}{n-b}\right)
                     =\frac{2I_a I_b}{(n-a)(n-b)} .
\]
In the lower equation the coefficient on the unit input is
$-m_{ab}\bar z_a\bar z_b$ for $a\le b$, with
$m_{ab}=2$ for $a<b$ and $m_{aa}=1$. Its free diagonal is
\[
 -2(n^2+y^2)+2n(a+b)-(a+b)^2+a^2+b^2
             =-2((n-a)(n-b)+y^2).
\]
The return through $U^2$ therefore contributes
$-m_{ab}^2 I_a I_b/(2((n-a)(n-b)+y^2))$.
These are all the terms in the mean. The direct potential
has zero spatial mean also at the next order and angular
derivatives give zero after averaging. With the vacant
axial column the same calculation is exact at $y=0$.
In particular the mixed terms cancel identically in that
case. We next use the exact mean at positive actions to
choose the time dependence of all the selected rows.

\subsection{Choosing the nonlinear frequencies}\label{sec:calibration}

We now prescribe the temporal Fourier components of the rows.
The integer positions of all sites will stay fixed during this
procedure. The independent parameters are actions on the
horizontal axis. We carry out the choice twice, first with
the weak and high horizontal coordinates zero, then with
their as yet unknown limits in a prescribed range. This
will allow us to impose the frequency identities at the
terminal motion when solving for that motion.

Fix an integer $m\ge4$ for the initial Sobolev approximation
and $1<s\le2$ for the norm in which to obtain growth. Use
\begin{equation}\label{eq:primaryexponents}
\begin{gathered}
 0<\theta<\min(10^{-4},(s-1)\log(2)/16),\qquad
 0<a<\theta/(100(m+1)),\qquad 0<d\le6a/5,\\
 r=e^{-\theta J},\qquad g=r e^{dJ},\qquad
 N_0=e^{aJ},\qquad N_0\le N\le2N_0 .
\end{gathered}
\end{equation}
Choose $B_f,B_r\ge100+2m$, hence the length $D_*$ of
Proposition~\ref{prop:realpackets} and the exponents $B',q$
of Proposition~\ref{prop:probe}. To distinguish the latter
inverse exponent from counts of variables we also write
$q_r=q$. Take $b,c$ and then $-\log\tau$ small enough that
\begin{equation}\label{eq:tiny}
 (B_f+10)(D_*+10)b\ll d,\qquad
 (q_r+B'+D_*+10)c\ll b,\qquad 0<-\log\tau<c/100 .
\end{equation}
The two ratios denoted by $\ll$ can be taken arbitrarily
small and fixed. In particular \eqref{eq:largescales} holds.
Section~\ref{sec:order} gives explicit choices. The point of
the order of choice is that a fixed number of powers of
$P,R,\tau^{-J}$ can be made small compared with $e^{dJ}$
by prescribing that number before $b,c$ are chosen. The
degrees of the later analytic truncations can then be much
larger, since they affect only polynomial factors in the
estimates for the retained terms.

For each geometric row use the Fourier series in
Remark~\ref{rem:fourier} through $|m'|\le J^{10}$, including
$m'=0$. Assign a disjoint packet to each Fourier component.
We use $e$ also for a row with a specified component and
write $\nu_e$ for its real frequency in physical time,
with the convention $e^{i\nu_e t}$ in the head equation.
Thus $|\nu_e|\le J^C gr\,2^{-j_e}$ by \eqref{eq:levelunits}.
Beside the weak position of positive sign in each packet
distinguish one of its strong positions, called the reserve
site. Its action will adjust the frequency of the component.
For any high class put $\xi_v=N X_v+d_v$.

To see the equation to be solved, pass in
\eqref{eq:rowterm} to frames rotating at $|k_v|^2+d_v^*$
at the high sites and $f^2+\chi_f$ at the packet sites.
Here $d_v^*$ is a frequency shift, distinct from the
horizontal offset $d_v$. The kinetic energies cancel by
\eqref{eq:rowmoments} and \eqref{eq:fitnear}. The exponential
in the equation for the head then has frequency
\[
                      d_h^*-d_{a_1}^*-d_{a_2}^*
                                      +\sum_{f\in e}s_f\chi_f .
\]
The notation $f\in e$ refers to the packet assigned to
this component.

\begin{proposition}[Frequency matching]\label{prop:fit}
At the selected integer sites there are reference actions
$I^+$ on $F_+$, extended by zero elsewhere, with every
strong action comparable to $P^{-2B_f}$. The velocities
of the old sites and probes are those at $I^\circ$.
Define
\begin{equation}\label{eq:defd}
                  \widehat d_v=D(\xi_v,NY_v;I^+).
\end{equation}
Then for every row component $e$ one has
\begin{equation}\label{eq:rowfit}
       \sum_{f\in e}s_f\chi_f(I^+)
                =d_{a_1}^*+d_{a_2}^*-d_h^*+\nu_e
        \qquad\text{with }d_v^*=\widehat d_v .
\end{equation}
A zero action uses the frequency of the corresponding
vacancy.

Set
\begin{equation}\label{eq:weakscale}
                   G=gP^{(B_f+1)(D_*-1)}\tau^{-J}.
\end{equation}
For any fixed polynomial factor $J^C$ one can prescribe
weak actions $I_f^*$ and high horizontal actions $I_v^*$
in the ranges
\begin{equation}\label{eq:allowed}
             0\le I_f^*\le J^C G^2,\qquad
             0\le I_v^*\le J^C r^2 4^{-j_v}.
\end{equation}
There are adjusted reserve, old and probe actions such that
the old and probe velocities are unchanged and the identities
\eqref{eq:rowfit} hold at the resulting $I^*$, with
$\chi_f(I^*)$ on the left and
\[
 d_v^*=\widehat d_v\quad(Y_v\ne0),\qquad
 d_v^*=\chi_{\xi_v}(I^*)\quad(Y_v=0)
\]
on the right. The adjustments from $I^+$ are analytic
functions of the prescribed actions and of size $O(J^C G^2)$.
At a high horizontal site the change of shift satisfies
\begin{equation}\label{eq:horizontalchange}
 |d_v^*-\widehat d_v|\le J^C (r^2+G^2/N^2)4^{-j_v}.
\end{equation}
The same bound holds for the change of an axial vacancy
shift at any position of modulus comparable to $N2^{j_v}$
up to fixed polynomial factors.
\end{proposition}

\begin{proof}
The sign condition on the weak site makes the sum of the
remaining packet signs zero. Thus equal strong actions
cancel in the linear term of the signed shifts. The
derivative with respect to just one strong action, on the
other hand, has modulus close to one. We quantify both
statements with the old and probe velocities held fixed.

\paragraph{The constrained derivative.}
Let $F_c$ consist of the old sites and probes. In a
neighborhood of $I^\circ$ solve
$\chi_{F_c}(I)=\chi_{F_c}(I^\circ)$ for $I_{F_c}$ in
terms of the other actions using \eqref{eq:twistlocal}.
For example varying a packet action at $f$ gives
\[
 \frac{d I_{F_c}}{dI_f}=
      -\big(\partial_{I_{F_c}}\chi_{F_c}\big)^{-1}
                                         \partial_{I_f}\chi_{F_c}.
\]
The inverse has a uniform absolute row bound. Distances
between distinct packet positions and from a packet site
to $F_c$ are at least $P J^{-C}$. For all packet actions
of size $O(P^{-2B_f})$, with the high sites still absent,
we claim that the matrix of derivatives of the packet
shifts in the packet actions with this constraint is
\begin{equation}\label{eq:packetderivative}
                   -\mathrm{Id}+O(J^C P^{-2})
\end{equation}
in absolute row sums.

For distinct sites this follows directly from
\eqref{eq:twistlocal}, with an extra polynomial factor for
the number of packet sites. On the diagonal consider the
nonlinear terms of the Hamiltonian Hessian with the two
marked actions at the same packet site $f$. In the tree
expansion giving \eqref{eq:treehessian}, a remaining action
at any packet site gives a factor bounded in total by
$J^C P^{-2B_f}$. Otherwise every remaining action is on
$F_c$. There is at least one such action in the nonlinear
remainder, and a connected tree must have an edge from
the site $f$ to $F_c$. The inverse differences on this
edge have total exponent at least two, giving $J^C P^{-2}$.
The remaining series converges on the fixed smaller ball.
Finally the effect of adjusting the constrained variables
in the displayed implicit derivative uses two separated
derivative matrices and the bounded inverse between them.
This proves \eqref{eq:packetderivative}. The estimates
hold on slightly larger complex boxes. The constrained
actions change by at most $J^C P^{-2B_f}$ on these boxes,
much less than the smallest probe action $R^{-2B'}$ by
\eqref{eq:tiny}. In particular the real constrained actions
stay positive.

\paragraph{Reference values.}
Set all strong actions initially to $P^{-2B_f}$ and the
weak actions to zero. Integrate \eqref{eq:packetderivative}
on the segment to these values from zero. In the signed
sum on each packet the contribution from $-\mathrm{Id}$
vanishes, since the strong signs sum to zero. The initial
signed sum has size at most $P^{-2B_f-2}$ by \eqref{eq:fitnear}.
Thus at the common strong value the signed sum has size
at most $J^C P^{-2B_f-2}$.

For variable reserves use the exact $D$ of
\eqref{eq:defd} at the current actions. The sum of the
absolute values of its reserve derivatives is bounded by
$J^C P^2/N^2$. For a transverse site this follows from
\eqref{eq:markedd} with $|\xi_v|\gtrsim N2^{j_v}$,
including the implicit derivative at $F_c$. At a horizontal
vacancy use \eqref{eq:twistlocal}. The shifts themselves
are $O(J^C/N^2)$ by \eqref{eq:markedd} and \eqref{eq:vactrue}
at the horizontal vacancies, where the remainder
$O(P^3/|\xi_v|^3)$ is smaller. The bounds
\eqref{eq:primaryexponents} and \eqref{eq:tiny} give
$J^C(N^{-2}+gr)=o(P^{-2B_f-2})$ for the shifts and
the prescribed frequencies.

Write $F(t)$ for the vector of left minus right sides of
\eqref{eq:rowfit} with reserve increments $t$ relative to
the common strong value and with the constrained actions
already adjusted. Each reserve occurs in just one packet.
Let $D_0$ be diagonal with entries $-s_{\rm res}$, the
negative reserve signs. On $\|t\|_\infty\le P^{-2B_f}/4$
the preceding estimates give
\[
 \begin{aligned}
 \|\mathrm{Id}-D_0^{-1}F'(t)\|_{\infty\to\infty}
       &\le J^C(P^{-2}+P^2/N^2)<1/2,\\
 \|D_0^{-1}F(0)\|_\infty&\le J^C P^{-2B_f-2}.
 \end{aligned}
\]
The map $t\mapsto t-D_0^{-1}F(t)$ is therefore a
contraction of this closed box into itself. Its fixed
point gives $I^+$ with each reserve still positive and
with every equality in \eqref{eq:rowfit} exact.

\paragraph{Adjustment to the terminal actions.}
Keep the transverse numbers $\widehat d_v$ fixed and
replace the horizontal numbers by the shifts at the
new actions. They are already the true vacancy shifts
at $I^+$, so this operation introduces no initial error.
The total prescribed change in \eqref{eq:allowed} is at
most $J^C G^2$, since $r<G$. Its effect on the residual
vector, after adjustment at $F_c$, is $O(J^C G^2)$ by
the bounded twist. This is $o(P^{-2B_f})$. The derivatives
of the new horizontal shifts in the reserves are
$O(J^C/N^2)$ by separation. The estimate
\eqref{eq:packetderivative} persists, since the additional
action sum $J^C G^2$ is smaller than $P^{-2B_f}$.
The same contraction now centered at the reference
reserves gives changes $O(J^C G^2)$. It works on slightly
larger complex boxes as well, proving the analytic
dependence by uniform convergence of the iterates.

For \eqref{eq:horizontalchange} test a position $x$ of
size $N2^{j_v}$ up to polynomial factors. In the derivative
bound \eqref{eq:twistlocal}, changes at distance at least
$|x|/2$, in particular those at the low sites, contribute
at most $J^C G^2/(N^2 4^{j_v})$ after summation. Any changed
site at distance less than $|x|/2$ is high horizontal and
has comparable size. Its level index differs from $j_v$
by at most $O(\log J)$, so its change is at most
$J^C r^2 4^{-j_v}$. This includes the diagonal derivative
if the tested site itself acquires a positive action.
Integrating the derivative proves the required estimate.
\end{proof}

\paragraph{Size of the correction.}
For a main row out of level $n$ let $L^2=2^n(u^2+v^2)$
be the squared leading length of either donor. If the
reference radii at $I^+$ are within $\varepsilon$ of
the plane in Proposition~\ref{prop:diagonal}, then
\[
 \widehat d_{a_1}+\widehat d_{a_2}-\widehat d_h
    =\frac1{N^2L^2}
       \left(-\frac{3\sigma^4}{4}+O_{\rm cone}(\varepsilon)+o(1)\right).
\]
Indeed the head has squared leading length $2L^2$ and
all three horizontal components have modulus comparable
to $NL$ by the fixed cone for $u,v$. Use
\eqref{eq:planeD} and
\[
    \sqrt{K^2+2\sigma^2K}-K-\sigma^2
                         =-\frac{\sigma^4}{2K}+O(K^{-2})
\]
with the offsets $O(P)=o(N)$. This gives the formula
uniformly in the level. At level zero the mismatch for
small fixed $\varepsilon$ has magnitude much larger than
$J^C gr$ by \eqref{eq:primaryexponents}. Moreover two
Fourier components on the same geometric row require
different signed shifts. An affine correction
$\beta+v\cdot k$ of the high frequencies would change
the two mismatches by the same $\beta+v_1p_e$.
The independent reserve actions allow both equalities
to hold simultaneously. They are chosen at infinity.
We next identify the other terms that can affect the
path to those terminal values.

\subsection{Averaging in the old angles}\label{sec:oldnf}

Two kinds of terms still compete with the rows. Even a
diagonal term can have a coefficient oscillating with
the old motion. Moreover a term with one factor outside
the selected set can force that coordinate when all
exterior coordinates vanish. We remove both kinds of
terms to a fixed order. The two divisions required for
this purpose explain the different conditions in
\eqref{eq:grid}.

The selected set consists of $F$, the probes, the packet
sites and the high configuration. All other coordinates
are called exterior. Use action and angle variables
\[
          z_p=\sqrt{I_p}\,e^{-i\phi_p}\quad(p\in F),
               \qquad I_o=(I_p)_{p\in F},
               \quad \phi=(\phi_p)_{p\in F},
\]
only on $F$, where the reference actions are strictly
positive. Every other variable is Cartesian. In this
subsection degree means total Cartesian degree unless
we specify transverse degree. The centers of the old
action neighborhoods are the actions chosen on the old
grid in Section~\ref{sec:packets}, before adding any
probes. We take complex neighborhoods with a fixed
positive angle width and with action radii that can be
inverse powers of $J$.

\begin{proposition}[Normal form in the old angles]\label{prop:oldnf}
Fix a degree $K$ and take the length bounds of
Section~\ref{sec:words} sufficiently large depending on
$K$. There is a further canonical transformation with
the following properties through degree $K$. We allow
errors in the coefficients of size
\begin{equation}\label{eq:oldclip}
             O(e^{-c_0J^2}+J^C e^{-2J\log J})
\end{equation}
on a smaller neighborhood, with $c_0>0$. All coefficient
bounds concern the Hamiltonian with its free kinetic
part subtracted.
\begin{enumerate}
\item The restriction to the axis is still $h(I)$.
All remaining terms have at least two transverse
factors. On the selected set the retained terms are
independent of $\phi$, and the list of new sites in
each has zero charge, momentum and kinetic sum. Its
packet counts are whole, the probe counts vanish, and
the high counts after substitution satisfy the charge-zero
conclusions of Section~\ref{sec:words}.
\item No retained term contains exactly one exterior
factor. Along a selected axial state, the quadratic
matrix on the exterior transverse variables agrees
with that in Proposition~\ref{prop:knf}. The quadratic
matrix on the selected transverse variables satisfies
the estimate of \eqref{eq:matrixgain} with a factor
$J^C$, using first moments only on the new axial inputs.
\item The retained terms preserve momentum and charge and
have $|\Delta|\le J^{\mathcal D+2}$. Their coefficients
and any fixed number of old action derivatives are
bounded by $J^C$ in absolute old Fourier sum on a smaller
strip, uniformly in all exterior indices.
\item Formula \eqref{eq:actualrow} still holds uniformly
on the smaller complex neighborhood of the old actions,
provided that $K$ is large enough to evaluate the
coefficient at the low radii with the stated accuracy. On the low axial subspace, the mean over the angles of $F_+$
of the ordinary diagonal at each selected transverse site
is unchanged through the retained degree up to \eqref{eq:oldclip}.
\end{enumerate}
The map and its inverse are analytic on a Cartesian
ball of radius at least $J^{-C}$ over the smaller old
neighborhood. They fix the axial space pointwise and
respect translations, constant phase and height reflection.
The coefficient estimates hold for the vector fields
on reducing the degree by one and working in a smaller
neighborhood.
\end{proposition}

\begin{proof}
We use the kinetic bound to classify the terms to be
removed, then solve the homological equation on just
these terms. In particular the transverse quadratic
matrix on exterior sites need never be inverted here.

\paragraph{The two possible old charges.}
For the harmonic $e^{-i\alpha\cdot\phi}$ write
\[
    p(\alpha)=\sum_{a\in F}a\alpha_a,\qquad
    g(\alpha)=\sum_{a\in F}a^2\alpha_a .
\]
Take $|\alpha|_1\le J^2$. The omitted harmonics give the
first error of \eqref{eq:oldclip} by reducing the angle
width. We will verify below that the kinetic bound in
the statement holds throughout the construction.

For a term supported on the selected set apply
Corollary~\ref{cor:one} with output zero and with
$p_0=p(\alpha)$, $g_0=g(\alpha)-\Delta$. These choices
are polynomially bounded and the resulting kinetic
sum is zero. No new site is at zero. Thus the new
list has all the properties in part 1, and
$p(\alpha)=\sum_{a\in F}\alpha_a=0$, the latter by
charge conservation. For a term with a single exterior
factor, conjugate if necessary to put the unknown site
on the output side. Apply the same corollary with the
same choices of $p_0,g_0$, now using the kinetic
difference of this oriented term. The only possible
exterior output is the axial vacancy $(p,0)$ with
$p=p(\alpha)$, $|p|\le C_F J^2$. The new selected list
again has zero charge, momentum and kinetic sum, but now
$\sum_{a\in F}\alpha_a=1$. In particular, a term with
exactly one exterior factor has no exterior transverse
factor.

\paragraph{The quadratic rotation.}
At Cartesian degree two a non-axial term must contain
two transverse variables. The preceding classification
excludes a term coupling a selected site to an exterior
one, and forces the selected part to be a sum of ordinary
diagonals. Denote it after subtracting the free part by
\[
                  \sum_v f_v(I_o,\phi)|w_{k_v}|^2 .
\]
Let $\Omega_F(I_o)$ be the old vector of axial frequencies
at actions $(I_o,0)$, with every Cartesian variable zero.
For $\alpha\ne0$ occurring in $f_v$ we have at the center
\[
       |\alpha\cdot\Omega_F|\ge 1/Q
\]
by the charge-zero test preceding \eqref{eq:grid}.
Consequently we can solve
\[
  \Omega_F(I_o)\cdot\partial_\phi b_v
                   = f_v-\av{f_v}_\phi ,\qquad
                     \av{b_v}_\phi=0 .
\]
Here and below $\av{\cdot}_\phi$ is normalized angle
average. The divisor stays separated by $1/(2Q)$ on
a sufficiently small inverse-polynomial action ball,
by \eqref{eq:twistlocal}. By \eqref{eq:matrixgain} the
solution and its fixed order derivatives there, on
a smaller strip, are bounded by
$J^C\langle\xi_v\rangle^{-2}$.

Use the time-one flow of $\sum_v b_v |w_{k_v}|^2$.
Our bracket convention gives the negative of the angle
derivative along $\Omega_F$ in the bracket of the axial
Hamiltonian with this generator. All selected diagonals
commute in the transverse variables, and the exterior
matrix involves disjoint transverse coordinates.
Contractions in the old variables between two quadratics
already have degree four. The new quadratic coefficients
are therefore precisely $\av{f_v}_\phi$ up to
\eqref{eq:oldclip}. On the transverse linearization
the change is multiplication by $e^{-i b_v}$. Even on
the complex strip these factors and their inverses
are close to one, since $|\xi_v|\gtrsim N$.

\paragraph{The homological equation at higher degree.}
Write $\omega_j(I_o)$ for the quadratic frequency of
a selected Cartesian coordinate, with its free part
included. It is $j^2+\chi_j(I_o,0)$ at an axial label
$j$ and $|k_v|^2+\av{f_v}_\phi$ at a transverse site $v$.
For a signed selected Cartesian list $\lambda$ let
$\omega(\lambda)$ be the corresponding signed sum.
At each degree from $3$ to $K$ remove the selected
monomials with nonzero old harmonic and the monomials
with exactly one exterior factor. For each type the
degree-preserving bracket with the axial and Cartesian
quadratic part multiplies the generating coefficient
by $i$ times a divisor. In the two cases this divisor is
\begin{equation}\label{eq:olddivisors}
 \begin{aligned}
  &\alpha\cdot\Omega_F+\omega(\lambda)
                        &&(\alpha\ne0,\ \text{old charge }0),\\
  &\alpha\cdot\Omega_F+\omega(\lambda)-p^2-\chi_p(I_o,0)
                        &&(\text{old charge }1).
 \end{aligned}
\end{equation}
Indeed in the second line the sole exterior variable
is $\bar z_p$. Thus only its axial rotation occurs.
The old action and angle bracket with the Cartesian
quadratic coefficients increases the degree by two.
A bracket with a term of degree at least three increases
the degree by at least one.

The kinetic contribution to $\omega(\lambda)$ vanishes
in both lines. At $(I_o,0)$ the new axial frequencies
are vacancy frequencies, with nonlinear shifts
$O(R^{-2})$ by \eqref{eq:vactrue} since their labels
have modulus $\gtrsim R$. The new transverse shifts
are $O(J^C/N^2)$. Thus $\omega(\lambda)$ is smaller than
any fixed inverse power of $J$. At the center the first
line has modulus at least $1/(2Q)$ for large $J$, by
the same test as at degree two. The second line is
$\rho+j/Q-\chi_p+o(J^{-C_0})$ for some $j\in\Z$, so the
vacancy test in \eqref{eq:grid} gives a lower bound
$J^{-C_0}/2$. The bounds on the old derivatives of the
frequencies permit a common smaller action ball on
which both lower bounds hold with another factor $1/2$.
Dividing the negative coefficient to be removed by
$i$ times its divisor defines the generator. Opposite
harmonics with conjugate monomials give conjugate
coefficients. All the selection rules respect the
symmetries. The generators have at least two transverse
factors and only the two types of support just described.

\paragraph{Uniform estimates and the kinetic cutoff.}
We give the analytic details relevant to this elimination.
At each of the finitely many degrees, convolutions of
old harmonics are bounded in absolute Fourier sum.
An old contraction costs an action derivative and
a harmonic factor, bounded on smaller domains by
powers of $J$. In a Cartesian contraction the remaining
letters and one old harmonic determine the contracted
momentum. All the generating functions have only
polynomially many indices, since their sole possible
exterior indices satisfy $|p|\le C_F J^2$. Induction
using \eqref{eq:olddivisors} now gives polynomial
coefficient bounds for the higher-degree flows at any
fixed degree. For the initial quadratic flow, first
solve the linear diagonal rotations. The changes in
the old variables start at degree two. The equations
for the successively higher coefficients of the flow
are triangular, with the same bounded rotations in
the homogeneous equations for the transverse variables.
This gives polynomial bounds also for this first flow.

In this induction the free kinetic part enters each
pullback only through its bracket with a generator,
as in Section~\ref{sec:kinetic}. Apart from the old
harmonic, the signed kinetic sum of a generating term
is zero or $-p^2$ up to conjugation. The bracket thus
costs $O_F(J^4)$ times the generating coefficient.
In particular one never has to use a bound on the
separate kinetic energies at high or exterior sites.
Kinetic differences add under contractions because
the contracted energies have opposite signs. After
any fixed number of steps we may again project onto
$|\alpha|_1\le J^2$ on reducing the strip. In the
quadratic flow any number of repeated diagonal factors
adds no Cartesian kinetic difference, so only the final
old harmonic counts. For higher-degree brackets only
boundedly many factors can occur through degree $K$.
Their total bound is $O_K(J^{\mathcal D}+J^4)$, which
is at most $J^{\mathcal D+2}$ for large $J$. This
justifies using the same classification at every
step. Terms above degree $K$ cannot return to a lower
degree. The kinetic remainder and omitted harmonics
enter the bounded part of the pullback, with no free
differentiation of them, giving \eqref{eq:oldclip}.

The changes can be carried out on the full analytic
Hamiltonian. The finite generators of degrees $\ge3$
have vector fields with Lipschitz bound as small as
desired on a sufficiently small ball of radius $J^{-C}$,
also after shrinking the old domains. For the quadratic
flow one uses the bounded rotations above and the
quadratic size of the old increments. These estimates
give existence through auxiliary times $[-1,1]$ on
smaller balls and the same bounds for the inverse.
Every generating vector field vanishes on the axis.

\paragraph{The transverse matrices.}
At transverse degree two the brackets between two
quadratic matrices are matrix commutators. Multiplication
respects \eqref{eq:matrixgain}. The bracket with the
axial Hamiltonian acts by the axial rotation of each
monomial. Together with the free transverse bracket
it costs a polynomial for the kinetic sum just estimated,
and the nonlinear rotations merely add action pairs.
The divisions \eqref{eq:olddivisors} cost a polynomial
and leave all the new labels in place. At the old
labels one can take the small absolute first moment
on the old complex chart in the initial series, with
a smaller angle width if necessary. This proves the
weighted estimate in part 2. A quadratic generating
matrix with a factor at an exterior axial vacancy
vanishes on every selected axial input. Every other
one is supported on selected transverse sites. Thus
the exterior transverse matrix there is unchanged.

\paragraph{The diagonal mean and the rows.}
Restrict the axial variables to $F_+$. A retained
ordinary transverse entry between distinct selected
sites would have a nonzero horizontal displacement
of size at most $O_K(P)+O_F(J^2)$. Since the horizontal
frequencies have modulus $\gtrsim N$, the transverse
kinetic difference would then have modulus $\gtrsim N$,
too large to be canceled by $O_K(P^2)+O_F(J^2)$ from
the other variables. An anomalous entry has an even
larger sum of transverse energies. At zero displacement
the ordinary entry is diagonal. Hence at the retained
order every generating matrix here is diagonal. Since
the axial point is fixed by the transformation, its
transverse linearization at this point is a diagonal
rotation with a periodic real argument. In fact each
factor is the exponential of the corresponding real
diagonal generator times $-i$. The change of a diagonal
frequency is the derivative of this argument along
the axial flow, up to sign. Its angle mean is zero
because the velocities on the axis depend only on the
actions. Terms of higher axial degree in these matrices
cannot enter a smaller degree. This proves the assertion
about the mean.

For the rows use \eqref{eq:QCflow}. A single free or
axial bracket of a generator supported on selected
sites preserves its nonzero old harmonic. A generator
with an exterior vacancy retains that vacancy under
a transverse contraction. To remove it in an axial
contraction against another non-axial term would give
transverse degree at least four. Thus a change of a
zero-harmonic row coefficient requires a matrix acting
on a large transverse frequency. For a horizontal
head at most one matrix in a product uses the high
axial factor, so at least one matrix uses only low
axial inputs. For three transverse sites all the axial
inputs are low. As in the proof of
Proposition~\ref{prop:rowconstant} the latter matrix
gives $J^C/N$ with a first moment on each low input.
The $D_*$ specified packet occurrences cost at most
$J^C P^{D_*}$, and the remaining low moments have
bounded sum. The possible matrix with the high axial
factor uses its unweighted bound. At fixed Cartesian
degree only the first diagonal rotation requires an
infinite sum, and its argument already has the two-power
gain. The resulting change is bounded by
$J^C P^{D_*+3}/N$ as before. With the degree tail
estimated below, \eqref{eq:largescales} proves part 4.
\end{proof}

The degree $K$ can be chosen after the exponential
accuracy has been prescribed. In particular the powers
in the radius $J^{-C}$ need not be estimated as functions
of $K$. We state the precise observation, including
its version for a spatial moment on a variable of
unrestricted frequency.

\begin{lemma}[Uniform control beyond the chosen degree]\label{rem:tails}
Fix $A_*>0$, $c_1>0$ and a finite number of derivatives.
Suppose all Cartesian inputs have absolute sum at most
$e^{-c_1J}$. After omitting the free kinetic part, the
remainder in the transformed vector field beyond a sufficiently
large fixed degree is $O(e^{-A_*J})$, also with these
derivatives on a smaller old neighborhood. The assertion
allows a fixed polynomial in the old harmonic length.
With a fixed spatial moment on an input, the estimate
includes the corresponding weighted norm of that marked
input as a factor. More explicitly, with $h$ Cartesian
letters in a homogeneous vector field, marking one
letter leaves $h-1$ small factors in the bound on the
other letters, and the marked one can have arbitrary
finite weighted norm. If the estimate is made in
terms of unweighted selected radii, a fixed moment costs
at most $e^{C_m J}$ by the maximum selected frequency.
The degree can be increased in advance to compensate for
this. A discarded transverse Hamiltonian term never gives
purely axial forcing on the axis.
\end{lemma}
\begin{proof}
On a ball
of radius at least $J^{-C}$ the bounded vector field is
analytic with norm at most $J^C$ in the absolute space,
including the finitely many old variables. Indeed
the homological generators have only polynomially
many terms, the commuted free operator has the
polynomial bound proved above and its change is the
integral of the commuted operator along the generating
flow. All uncommuted nonlinear parts are composed on
smaller balls with the analytic maps and their derivatives.
The old complex angle widths can be decreased finitely
often, leaving a fixed positive width. The fixed size of
the old angular velocity enters only in the constants.

In particular the normalized ordered coefficients in
Cartesian degree $h$, after extraction of an old harmonic
$\alpha$, are bounded uniformly in the frequencies by
\begin{equation}\label{eq:carttail}
 J^C (C J^C)^h e^{-w|\alpha|_1}
\end{equation}
for some fixed $w>0$. One may use Cauchy's inequality
in the radial parameter, polarization at cost
$h^h/h!\le e^h$ on unit coordinate vectors, and Fourier
extraction on the angle strip. This procedure also
applies to maps with infinite input lists, since each
test uses just finitely many directions and the bound
is independent of their positions. By momentum the
output of a monomial is fixed by those positions and
the old harmonic. For an old scalar output the sum is
just restricted to the relevant momentum. Thus
\eqref{eq:carttail} permits absolute convolution estimates.
A fixed number $l$ of marked inputs costs at most a
polynomial in $h$ and removes at most $l$ small factors.
Old action derivatives cost further fixed powers of $J$.
To put an order-$m$ moment on the output, use
\[
 1+|k_{\rm out}|\le C_F(1+|\alpha|_1)+\sum_{i=1}^h |k_i|
\]
and mark one input or spend a fraction of the angular
width. A marked factor may be measured in a square sum
by Young's inequality when the output uses a square sum.

For a requested accuracy, first fix an integer $K$ with
$(K-l-2)c_1/2>A_*+C_m+2$. This also allows the loss of
one degree in passing from a Hamiltonian to its vector
field. The powers $C$ in \eqref{eq:carttail} may depend
on $K$. For this fixed $K$ one has $C J^C e^{-c_1J}
\le e^{-c_1J/2}$ for large $J$, which suffices for
the geometric sum with any fixed polynomial losses.
This proves the tail assertion without a bound on the
growth of $C$ with $K$. At degrees up to $K$ the separate
kinetic and angular errors are smaller than every fixed
exponential. The last claim follows from the two
transverse factors in every non-axial term.
\end{proof}

One interaction with two exterior sites will have to
be retained even at leading order. The next lemma identifies
its coefficient. We need an estimate on the whole Fourier
series, because the elimination above applies only to
terms with at most one exterior variable.

\begin{lemma}[Coefficients at exchanged sites]\label{lem:excoeff}
Take a row with nonhorizontal head $h$, and replace its
two donors by the sites with the two heights exchanged
and the same horizontal coordinates. Keep the packet $\beta$ of the row.
In the retained Hamiltonian of this section consider
the coefficient multiplying the two new transverse
letters, the conjugate of the selected transverse head
and $\overline{z^\beta}$. Allow additional Cartesian
factors only in balanced pairs on $F_+\setminus F$.
On $F$ we retain the full dependence on the old actions
and phases, including the nonconstant old harmonics.
The value of the coefficient, as a Fourier series of
the old phases, is
\[
 2P^{-(D_*-1)}
      \big(W_+(\beta)+O(P^{-1/2})\big),
\]
where the error holds in absolute Fourier sum, uniformly
at the actual low radii. Here the retained degree and
the accuracy on omitted terms are taken sufficiently
large for the stated estimate.
\end{lemma}
\begin{proof}
Both exchanged letters are exterior by the last paragraph
of Section~\ref{sec:closed}. The two changes of height
preserve the total height and the sum of squares, so the
term with constant old harmonic has kinetic difference
zero and is retained. The bare cubic coefficient in
\eqref{eq:kham} is the same as for the original row since
the horizontal coordinates and total height are unchanged.
In its expansion at the low axial subspace, the entire leading
coefficient of the unpaired packet is independent of
all the old angles by \eqref{eq:string}, because the
moving charge is one. The remaining old harmonics and
the paired terms have the bounds in the first paragraph
of the proof of Proposition~\ref{prop:rowconstant} in
absolute sum. This follows by inserting the absolute
old radii on a smaller strip before the low-letter
extraction. Restricting to the retained harmonics
preserves the bound and the leading constant.

During the kinetic changes we need only the cubic
calculation of that proposition. All three horizontal
frequencies are still large. In \eqref{eq:QCflow} a
kinetic cubic generator bracketed with just $h$ and the
free transverse energy has large integer difference,
so has zero projection on \emph{every} retained
monomial here. Balanced pairs from the axial frequencies
preserve that difference. The initial spatial generator
has no cubic term. All other cubic changes use a matrix
with the gain of \eqref{eq:matrixgain} at one of these frequencies,
at cost $J^C P^{D_*+3}/N$ in total, exactly as in the
marked estimate there. It did not use a bound on the
individual transverse heights or restrict the old angles
in the matrix products.

Finally on the low axial subspace all quadratic generating matrices
in this section are supported on the selected transverse
sites and are diagonal there to the retained order.
A cubic generator here cannot directly give two exterior
letters by a free or axial bracket. A transverse contraction
against a quadratic term cannot give the desired two
exterior letters from a purely selected cubic generator.
A generator with one exterior vacancy retains that vacancy
under a transverse contraction, and eliminating the vacancy
against a non-axial term would give transverse degree at
least four. Thus changes to our entry at degree three
in the transverse variables come from the selected
diagonal rotation of the head. Its difference from the
identity has the gain of \eqref{eq:matrixgain}, also
for the full quadratic flow. The same bound $J^C P^{D_*+3}/N$ suffices
after extraction with the low inputs, by the marked
argument of Proposition~\ref{prop:oldnf}. This proves
the estimate.
\end{proof}

\subsection{Estimates on the selected coordinates}\label{sec:scores}
We estimate the part of the Hamiltonian supported on
the selected sites, which we call the internal Hamiltonian.
There are two distinct demands on its terms. A perturbation
of a transverse equation is to be integrated for a time
comparable to the duration of the corresponding transfer.
A change of an axial action affects the phase for the rest
of the motion. When the phase is prescribed at infinity,
this requires a first time moment of the action rate.
The size of an individual coefficient alone does not
give either estimate uniformly over the levels.

For a retained internal term containing transverse
variables let $k$ count high occurrences, including
high horizontal ones, and let $q$ count weak packet
occurrences. The transverse occurrences are precisely the
main and diagonal sites of Section~\ref{sec:closed}.
Write $S_0$ for the sum of the indices $j_v$ of the
$k$ high occurrences. All these counts use multiplicities
\emph{before} any cancellation. In particular an ordinary
transverse diagonal $|w_{k_v}|^2$ contributes $2j_v$ to
$S_0$. We continue to keep the axial Hamiltonian $h$
separate.

\begin{lemma}[Distribution of the high indices]\label{lem:index}
Let $i$ be the least transverse index in a retained internal
term. Through any fixed degree the following statements hold,
with constants allowed to depend on that degree.
\begin{enumerate}
\item The number $k+q$ is even. At least two transverse letters
have index $i+O(\log^2 J)$. Each occurrence of a diagonal site $P_i$ or $Q_i$ has
another diagonal occurrence in the same auxiliary group.
\item Always $S_0\ge 2i$. For a high letter of
index $j$ we have
\begin{equation}\label{eq:score}
 S_0\ge i+2j-O(\log^2 J)
\end{equation}
unless that letter belongs to an ordinary transverse
diagonal $|w_{k_v}|^2$ with no other transverse letters
in the term.
\item If $k=2$ the term is always of this ordinary diagonal
form. If $k=3,q=1$ it is a prescribed row or its conjugate,
times balanced pairs at the non-weak low sites.
\end{enumerate}
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:oldnf} we may substitute whole
packets. A packet has charge one and contains just its
own weak site, with sign $+1$. The signed count of weak
letters is therefore the charge of the substituted
packets. Adding the signed high count gives zero.
Reduction modulo two gives the parity of $k+q$. Also,
each auxiliary class has zero net count after substitution,
adding the two heights. A substituted row contributes
zero or two diagonal sites in any one auxiliary group.
Thus the number of actual diagonal occurrences in that
group is even.

Group the \emph{actual} high letters by index, breaking
at gaps larger than $C_1\log^2 J$ for a sufficiently
large fixed $C_1$. In each group the signed sums of
the two leading coordinates, the leading energy and
the linear energy vanish separately. In fact the low
letters contribute to none of these four quantities.
For the first two, divisibility at a break suffices
because the sum on the side with lower indices has magnitude
$O(J^C2^{j_-})$, where $j_-$ is the last index on
that side. All the terms on the upper side are divisible
by $2^{j_+}$, where $j_+$ is the first index on that
side. The lower sum must therefore be zero. For the
leading energy use $4^{j_-}$ and $4^{j_+}$ instead.
For the linear energy first remove the common
translation by the leading horizontal equality to obtain
\[
 0=\sum_v m_v X_v d_v=(P/Z)\sum_v m_v X_v d_v^0 .
\]
Here the net counts $m_v$ are those of the actual list.
The initial offsets are integers of size
$\exp(O(\log^2 J))$, so $C_1$ can be chosen large enough
for the same divisibility argument on the last sum.
The common translation can be restored in each group
by its own horizontal equality. The number of letters is
bounded, so indices in a group differ by $O(\log^2 J)$.

The first group containing a transverse letter has at
least two by the height equality. This gives the first
assertion, and $S_0\ge 2i$ follows directly. For the
other bound write $j_*$ for the largest high index.
The top group contains at least two letters by positivity
of leading energies. If it has three or more, then
$S_0\ge3j_*-O(\log^2 J)$, which suffices. If it has
two, they have opposite signs by the leading energy
and the same leading vector by momentum. The linear
energy forces their offsets to agree since their
horizontal component is nonzero. Thus they form an ordinary
diagonal at the very same site. If a transverse letter
remains outside this pair then $S_0\ge 2j_*+i$.
Otherwise the pair is transverse and every horizontal
letter of index $j$ contributes separately, giving
$S_0\ge 2j_*+j\ge i+2j$. This proves \eqref{eq:score}
with precisely the indicated exception.

In particular, with only two high letters the term
contains an ordinary diagonal. To analyze $k=3,q=1$,
orient the term so that the two positive high sites
supply the negative one, called the head. Charge zero
forces exactly one conjugated whole packet, since its
weak site occurs just once. The three actual high sites
therefore solve \eqref{eq:twosplit} for that packet's row.
Proposition~\ref{prop:twosplit} first forces the head to
be in the indicated class, with no divisibility assumption.
After substitution the contributions of the actual and
the indicated head cancel in the class counts. Thus the
two actual donors have the indicated totals at each
main position and in each auxiliary class. There can
be no cancellation between them since both signs are
positive. Their level indices are consequently the
indicated ones, within one of the head index.
By \eqref{eq:heightval} the divisibility condition of
Proposition~\ref{prop:twosplit} now holds. Interchanging
the two heights gives the reflected row at a horizontal
head and two exterior sites at a nonhorizontal head.
This leaves precisely the prescribed rows on the selected
set, with only balanced low pairs in addition.
\end{proof}

\paragraph{The simplest terms without weak factors.}
Some additional structure of the lowest orders is
visible directly in the offset identities. Suppose $q=0$ and $k\le6$ in a retained
internal term containing transverse variables. The two
lists of actual high classes, with positive and negative
signs respectively, then agree as multisets, \emph{even
before summing over main copies}. Here a class still
identifies the two height signs. On the even subspace
these terms of the real Hamiltonian are functions of
the squared moduli and cannot change any such modulus
on their own. Indeed each nonhorizontal restriction
multiplies its symplectic form by two, which does not
affect this conclusion.

To see the claim, all packets and probes are balanced,
since a whole packet with nonzero multiplicity would
include its weak site. In particular the two lists of
offsets have equal cardinality, equal sum and equal
sum of squares. For up to two offsets on each side
this fixes the entire multiset by the quadratic formula,
and distinct classes have distinct offsets. Thus every
nontrivial rectangle on the high sites consists of two
reflected pairs at two different horizontal coordinates with the
same absolute height. Indeed if neither of the two
matched pairs is identical, both heights reverse and
the signed momentum requires equality of their absolute
values. If one pair is identical, so is the other.

For three on each side, the presence of an auxiliary class
gives an immediate cancellation by Section~\ref{sec:words}.
Suppose all six are main sites. The two triples have the
same totals at each position. If a position occurs once
on each side, use an isolating array $l$ for this position
among those with proportional $X_s$. The coefficient
of $t_l$ in the first moment identity, multiplied by
$X_s$ at $X_s=0$, forces the two signs in this column to
agree and be nonzero. In the second moment identity
multiply the coefficient of $t_l t_b$ by $X_s^2$ and
specialize in the same way. The signs in every other
nonzero column $b$ agree. The identical offsets can
therefore be canceled. These are identities in the
original variables, before the common dilation and
translation, by the grid tests.

It remains that all six belong to the same position.
Retain the columns with nonzero entries there. The first and second
moments give equality of the column sums and of the
pairwise column inner products of the two three-row
sign matrices. A nonconstant column is determined by
its majority sign and the row of its minority sign.
The majority sign is known from the sum. The pairwise
inner products determine for every pair of nonconstant
columns whether their minority rows coincide. Hence
one permutation of three rows identifies the matrices,
also when a row occurs repeatedly. This proves the claim.
At degree eight a different phenomenon occurs.
When there are three independent signs at one position,
the four triples of signs with product $+1$ and the four
with product $-1$ have identical first and second moments.
Indeed all sums of one sign or of a product of two
distinct signs vanish on each of the two lists. Holding
the other signs and the height fixed gives an equality
in the kinetic tests with distinct class multisets.
The estimates below allow such terms without using any
cancellation of their coefficients.

There is also a direct check when $k=q=2$. The high
pair is an ordinary diagonal. Either the two weak
letters balance at one site, or they belong to opposite
whole packets. In the latter case both packet moments
must coincide since the high pair cancels. The uniqueness
after Proposition~\ref{prop:twosplit} gives the same
geometric row, though their temporal frequencies may differ. In particular the
two weak sites have the same row level index $j_e$, even
though the two sites can be distinct.
These terms can change weak actions. We keep them in
the integrated estimates below.

\subsubsection{Time integrals of the internal terms}

Use the amplitude normalization of \eqref{eq:levelunits}
on all high variables and write $Z_v$ for the resulting
coordinates, in the frames rotating at $|k_v|^2+d_v^*$.
The two choices of the shift in Proposition~\ref{prop:fit}
are used for transverse and horizontal sites respectively.
Write $\varpi_v$ here for the weight denoted by $w_i$ in
\eqref{eq:controlnorms}, to distinguish it from the
transverse coordinate. Let
\[
                    T_i'=\frac{2^i}{gr}.
\]
Then $T_n/T_{j_v}'$ is $1$ or $\sqrt2$ for a site at
level $n$. Assume that, with a fixed polynomial allowance,
\begin{equation}\label{eq:hightimes}
 \sup_t\varpi_v(t)|Z_v(t)|\le J^C,\qquad
 \int_0^\infty \varpi_v(t)|Z_v(t)|\,dt\le J^C T_{j_v}'
                                      \quad (Y_v\ne0),
\end{equation}
where the restriction to $Y_v\ne0$ applies just to the
integral. Use the terminal axial frames on the low sites.
These rotations do not affect absolute values.

Use the reference radius scales from
Proposition~\ref{prop:fit} on the strong sites and those
from Proposition~\ref{prop:probe} on the probes. On the
weak site of a row component $e$ use the scale
\begin{equation}\label{eq:weakradius}
 L_e=gP^{(B_f+1)(D_*-1)}\tau^{-n_e},\qquad
 n_e=\max\{n_{a_1},n_{a_2},n_h\}.
\end{equation}
Thus $g\le L_e\le G$ by \eqref{eq:weakscale}. Bound the
strong and probe radii by fixed multiples of their scales,
and the weak radii by $J^C L_e$. The old actions are in
the neighborhood of Proposition~\ref{prop:oldnf}. The
scales in all derivative estimates are fixed even if
the corresponding variable vanishes.

Let $\mathcal H_{\rm tr}$ consist of the retained internal
terms containing transverse variables, with the free part
removed. Write $\mathcal H_{\rm bal}$ for the part with
$k=2,q=0$ and $\mathcal H_{\rm row}$ for that with $k=3,q=1$.
By Lemma~\ref{lem:index} the first is a sum of ordinary
diagonals with coefficients depending only on the actions
on $F_+$, and the second consists precisely of terms of
the form \eqref{eq:rowterm}. At a selected axial site $p$
let $\mathcal T_p$ be its action rate from $\mathcal H_{\rm tr}$.
For example at a Cartesian site
\[
       \mathcal T_p=2\Rea\big(-i\bar z_p
                               \partial_{\bar z_p}\mathcal H_{\rm tr}\big).
\]
Terms balanced at $p$ give zero after pairing conjugates.
At old sites the retained terms are independent of the
old angles and $\mathcal T_p=0$.

\begin{proposition}[Integrated bounds]\label{prop:scores}
By taking the ratios in \eqref{eq:tiny} and $-\log\tau$
sufficiently small, the following estimates hold. Put
$\epsilon_d=e^{-dJ/3}$.
\begin{enumerate}
\item The field of
$\mathcal H_{\rm tr}-\mathcal H_{\rm bal}-\mathcal H_{\rm row}$
on the high coordinates, divided by their amplitude
normalizations, has norm at most $\epsilon_d$ in \eqref{eq:controlnorms} for the forcing.
\item On every low Cartesian coordinate the field of
$\mathcal H_{\rm tr}$ divided by its radius scale has
unweighted time $L^1$ norm at most $\epsilon_d$.
The same estimate holds for the old angle increments per
unit time from these terms.
\item For each selected axial coordinate,
\begin{equation}\label{eq:actionintegrals}
 \int_0^\infty |\mathcal T_p(t)|\,dt\le r^2 e^{dJ/4},\qquad
 \int_0^\infty t|\mathcal T_p(t)|\,dt\le\epsilon_d .
\end{equation}
\end{enumerate}
In parts 2 and 3 the results
also hold after including a multiplier $W_L^{1/2}$ inside
the integrals, where $L\ge\lfloor J/2\rfloor+2$ is an integer bounding
the height valuations of all selected transverse sites. On the horizontal outputs of part 1 one
can insert $W_L^{1/2}$ as well. All estimates are uniform on the
indicated boxes of amplitudes.
\end{proposition}
\begin{proof}
The loss from a long time interval will be paid for by
the amplitudes at large indices. There is one case where
we must also use the decay of the matrix on its diagonal.

\paragraph{The index factors.}
Before using any time weights, an undifferentiated term
is bounded by
\begin{equation}\label{eq:monomial}
                          J^C r^k G^q 2^{-S_0}.
\end{equation}
Indeed each high letter at index $j$ contributes
$O(J^C r2^{-j})$, each weak letter $O(J^C G)$ and
the other radii are bounded. A high derivative in the
normalized equations removes one such factor and divides
by the normalization. Since the latter is at least
$J^{-C}r2^{-j}\tau^J$, an upper bound for this cost
relative to \eqref{eq:monomial} is
$J^C r^{-2}4^j\tau^{-2J}$. Similarly a weak derivative
divided by its radius scale costs at most $J^C g^{-2}$,
and a strong or probe derivative costs at most
$J^C(P^{2B_f}+R^{2B'})$. These are operations on the
majorants. No lower bound on a solution coordinate is
needed. An old action derivative costs only a polynomial.
For an action rate the removed coordinate is restored,
so no radius loss occurs.

For a transverse derivative the remaining transverse
inputs carry the output weight. In fact if the signed
sum of their leading heights is $Y\ne0$, one of those
heights has valuation at most $v_2(Y)$. Its late weight
is at least $W_{v_2(Y)}$ by \eqref{eq:tailweight}.
If an early factor $G_n$ is required, the other diagonal
letter in the same group, given by Lemma~\ref{lem:index},
carries that factor. The two weights may come from the
same letter. There is still a transverse input at index
$i+O(\log^2 J)$, where $i$ is the least transverse index
of the original term. Its weighted integral in
\eqref{eq:hightimes} gives a time factor $e^{o(J)}T_i'$.
For a horizontal derivative both transverse factors
remain, so we can use one for this integration and
the other for the extra $W_L^{1/2}$.

For a low derivative or an action rate we can use
pointwise decay at index $i$ instead. If $i\le l\le i+2$
is the valuation of that input, then for $p=0,1$
\begin{equation}\label{eq:decaymoment}
 \int_0^\infty t^p\,\frac{W_L(t)^{1/2}}{W_l(t)}\,dt
    \le \left(\frac{2^l}{gr}\right)^{p+1}
              \int_0^\infty x^p e^{-J(x-B_0)_+/2}\,dx
    \le C (T_i')^{p+1}.
\end{equation}
Here $W_L\le W_l$ and $B_0$ is fixed. In particular
the first time moment costs just $4^i/(gr)^2$ up to
a constant.

\paragraph{Bounds away from the single transverse diagonal.}
When \eqref{eq:score} applies, $4^j$ from normalization
and $2^i$ from integration are both absorbed by $2^{-S_0}$
up to a factor $e^{o(J)}$. For a low derivative and
both action estimates, $S_0\ge2i$ suffices, also in the
exception of \eqref{eq:score}. Thus the normalized high
derivative, normalized weak derivative and first time
moment of the action rate are bounded respectively by
$e^{o(J)}$ times
\begin{equation}\label{eq:threeratios}
 \tau^{-2J}\frac{r^k G^q}{r^2 gr},\qquad
 \frac{r^k G^q}{g^2 gr},\qquad
 \frac{r^k G^q}{g^2r^2}.
\end{equation}
The integral of the absolute action rate without a time
factor is bounded by $e^{o(J)}r^kG^q/(gr)$. The latter
bound also applies to the strong and probe derivatives
and to the increments of the old angles with the derivative
costs specified above.

At total count four the two cases with $k\ge3$ give
the following factors, suppressing $e^{o(J)}$ and
$\tau^{-2J}$ on the high derivative.
\[
\begin{array}{c|cccc}
 (k,q)&\text{high derivative}&\text{weak derivative}
             &\int|\mathcal T_p|&\int t|\mathcal T_p|\\ \hline
 (4,0)& r/g &0&r^2(r/g)&(r/g)^2\\
 (3,1)&\text{row}&(r/g)^2(G/g)&r^2(G/g)&(r/g)(G/g)
\end{array}
\]
The row itself is excluded in part 1. Here $r/g=e^{-dJ}$
and we can take $G/g\le e^{dJ/100}$ and
$\tau^{-2J}\le e^{dJ/100}$. Also
$P^{2B_f}+R^{2B'}\le e^{dJ/100}$ by \eqref{eq:tiny}.
This gives all required margins in the table.

When $k+q\ge6$, bound $r^kG^q$ above by
$(r e^{1.01dJ})^6$. This works at every higher count
because the base is less than one. Even the larger
denominator loss $1/r^4$ in \eqref{eq:threeratios}
then leaves $r^2 e^{6.06dJ}$ before the $\tau$ factor.
For the integral of the absolute action rate the
bound is $r^4 e^{6.06dJ}$ before derivative losses.
The inequalities \eqref{eq:primaryexponents} give
$d<\theta/100$, so these are sufficient.

\paragraph{The ordinary diagonal.}
The exception in \eqref{eq:score} concerns a single
transverse pair $|w_{k_v}|^2$ of index $i$. First let
$k=2,q=0$. These terms belong to $\mathcal H_{\rm bal}$,
so all action rates vanish and the high derivative
is excluded. The stronger coefficient bound
$J^C N^{-2}4^{-i}$ of \eqref{eq:matrixgain} multiplies
$r^2 4^{-i}$. Integrating for time $O(T_i')$ gives at
most $J^C(r/g)N^{-2}$, enough also with the strong,
probe or old action derivative cost.

For an additional high or weak occurrence, parity gives
$k-2+q\ge2$. Use \eqref{eq:matrixgain} on the single
transverse diagonal with all the other inputs axial.
A high horizontal input contributes a first moment
$O(J^C rN)$ since $2^j$ cancels its amplitude decay,
and a weak one contributes $O(J^C GP)$. The remaining
low moments are bounded. Thus the undifferentiated term
is bounded by
\begin{equation}\label{eq:diagspecial}
             J^C r^2 N^{-2}4^{-2i}(rN)^{k-2}(GP)^q .
\end{equation}
After a transverse derivative, division by the
normalization and integration cost
$J^C r^{-2}4^i\tau^{-2J} T_i'$. This gives at most
\[
           \frac{J^C\tau^{-2J}}{grN^2}
                                (rN)^{k-2}(GP)^q ,
\]
even after dropping a remaining factor $2^{-i}$.
The time moment of an action rate instead costs
$C4^i/(gr)^2$ and the integral without the time
factor costs $C2^i/(gr)$. Thus their bounds are the
same display with $\tau^{-2J}$ replaced respectively
by $r/g$ and $r^2$.

To estimate all these expressions put $H_*=\max(rN,GP)$.
It is less than one. The last product is at most
$H_*^2$, and
\begin{equation}\label{eq:diagmax}
 \frac{H_*^2}{grN^2}
     =\max\left\{\frac r g,
            \frac{P^2}{N^2}\frac g r\left(\frac G g\right)^2\right\}
        \le e^{-3dJ/5}.
\end{equation}
Indeed $d-2a\le-2d/3$ since $d\le6a/5$, and the
contribution of $P^2(G/g)^2$ to the exponent divided
by $J$ can be taken below $d/100$. In particular
the absolute action integral is at most
$J^C r^2 e^{-3dJ/5}$. This is the point where the
diagonal decay matters even for the estimate without
a time factor. For $k=q=2$ the unweighted coefficient
bound would give $r^2G^2/(gr)$, which is too large.

For a weak derivative at $k=q=2$ the second ratio in
\eqref{eq:threeratios} suffices. It gives
$(r/g)(G/g)^2$. A horizontal derivative of a term
containing this diagonal has $k\ge3$ and satisfies
\eqref{eq:score}. The case $k=3,q=1$ is impossible
by the row classification, and the other cases have
already been estimated. Strong and probe derivatives
and old angle rates can use \eqref{eq:diagspecial}
with just one time integral and their indicated losses.
All bounds have room for the polynomial number of
choices at the fixed degree and the factors $e^{o(J)}$.
This proves the proposition.
\end{proof}

\section{The linearized equation outside the selected modes}\label{sec:outside}

The normal form in Proposition~\ref{prop:oldnf} controls
terms which are linear in the exterior variables. To
obtain a bound for the actual evolution we must also
treat the terms quadratic in these variables. An ordinary
Hermitian matrix preserves the square sum in the unweighted
linear equation. A coupling to the conjugate variables
can instead amplify a solution over a long time. The
main issue in this section is to distinguish such couplings
by the geometry of their two exterior frequencies.

There will be two special configurations. In the first,
two donors in a row have exchanged heights. We prove
that these pairs belong to disjoint finite invariant
sets of the retained matrix, and bound the integrated
coupling on each such set separately. In the second,
one of the two frequencies is horizontal and the other
has the height of a selected site. Here we need the
gap of Section~\ref{sec:glance}. The other couplings
will admit estimates using just one division by the
oscillation frequency or direct integration.

\subsection{Transport of a height discrepancy}\label{sec:transport}

Write a lattice site as $(x,Ny)$, so $y\in\Z$. For a
horizontal coordinate $x$ in one of the following sets
define a reference squared height $b(x)$ by
\[
\begin{array}{c|c}
  x & b(x)\\ \hline
  \text{integer in the old polynomial interval} &0\\
  \text{probe or packet position}&0\\
  \xi_v=NX_v+d_v\text{ for a high class }v&Y_v^2 .
\end{array}
\]
The old interval is $|x|\le J^C$ for any fixed exponent
large enough for the old indices under consideration.
It may be enlarged a fixed number of times. The other
sets are disjoint from this interval and the offsets
distinguish high classes. We call these horizontal
coordinates known. For a site $r=(x,Ny)$ at such a
coordinate let
\begin{equation}\label{eq:discrepancy}
                        \mathfrak d(r)=y^2-b(x).
\end{equation}
We refer to a site at that coordinate with squared
height $N^2b(x)$ as a nominal site. Its height sign
will not enter any of the counts using this terminology.

An entry of a transverse or axial matrix on the exterior
variables is described by a transition $r\mapsto s$.
Use sign $\sigma=1$ for an ordinary entry and $\sigma=-1$
for an entry acting on the conjugate input, called
anomalous as in Section~\ref{sec:kinetic}. A signed
list $\mathcal U$ of new selected sites with net counts
$m_a$ contributes to this entry only if
\begin{equation}\label{eq:transition}
 s=\sigma r+\sum_{\mathcal U} m_a k_a+(p_0,0),\qquad
 |s|^2=\sigma |r|^2+\sum_{\mathcal U}m_a |k_a|^2+g_0.
\end{equation}
Here $p_0,g_0$ are polynomially bounded integers and
$g_0$ includes the allowed kinetic error. For fixed
data the locus of $r$ is a line in the ordinary case,
apart from the case of zero displacement, and a circle
in the anomalous case. In a composition the signs
multiply and the first list is multiplied by the
second sign before the lists are joined. Reversing
a transition preserves its sign. Thus any fixed number
of compositions still gives \eqref{eq:transition}.
We will use the counts $k,q$ of high and weak occurrences
in the list of inputs with all multiplicities retained,
even when there is cancellation in the composition.
The exterior endpoints are excluded from these counts.

\begin{lemma}[Propagation of known coordinates]\label{lem:transport}
Suppose the horizontal coordinate of $r$ is known.
For \emph{every} $y\in\Z$ the horizontal coordinate
of $s$ in \eqref{eq:transition} is known as well and
\begin{equation}\label{eq:discrepancyshift}
                         \mathfrak d(s)=\sigma\mathfrak d(r).
\end{equation}
If the input heights divided by $N$ are drawn from
a prescribed polynomial list of integral linear forms
in $u/2,v/2$ with coefficients of size at most $e^{CJ}$,
this equality also holds as an identity of quadratic
forms.

Add $\sigma$ times a nominal site of $r$ to $\mathcal U$
and subtract a nominal site of $s$, including any old
coordinates in the old integers. In the augmented list
the packet counts are whole, the probe vector and the
total old momentum vanish, and the substituted high
counts satisfy the charge-zero conclusions of
Section~\ref{sec:words}. The sums of the leading
horizontal components and of the linear kinetic terms
also vanish.
\end{lemma}
\begin{proof}
Write the horizontal coordinate of each available label in the
form $NX_a+d_a$, putting $X_a=0$ and using the label
itself as $d_a$ at an old, probe or packet position.
Use the same convention at the known input $r$. Define
\[
  X=\sigma X_r+\sum m_a X_a,\qquad
  p=\sigma d_r+\sum m_a d_a+p_0,\qquad
  w=\sum m_a Y_a ,
\]
where $Y_a=0$ at low positions. By momentum the output is $(NX+p,N(\sigma y+w))$.
The kinetic equality has the form
\[
\begin{aligned}
 c_0+Nc_1+N^2 c_2(y)&=0,\\
 c_0&=p^2-\sigma d_r^2-\sum m_a d_a^2-g_0,\\
 c_1&=2\big(Xp-\sigma X_r d_r-\sum m_a X_a d_a\big),\\
 c_2(y)&=X^2+(\sigma y+w)^2-\sigma(X_r^2+y^2)
                                  -\sum m_a(X_a^2+Y_a^2).
\end{aligned}
\]
The first two integer coefficients are independent of
$y$. This is what allows the choice of $N$ to work for
arbitrarily large input heights. Thus $c_0=0$ since its
size is at most $J^C P^2=o(N)$ and it is divisible
by $N$. We also have $N\mid c_1$. At the choice of
$N$ discard every divisor of every \emph{nonzero}
$c_1$ on these lists. There are only polynomially
many integers $c_1$, all of size at most $e^{CJ}$.
The number of their positive divisors in total is
$e^{o(J)}$. Indeed, for any fixed $\epsilon>0$ and
prime $p'\ge 2^{1/\epsilon}$, $l+1\le(p')^{\epsilon l}$
for every $l\ge1$. The finitely many smaller primes
require only fixed multipliers in this inequality.
Multiplying over primes proves the assertion since
$\epsilon$ is arbitrary. This deletion is permitted
on the exponential progression of
Proposition~\ref{prop:twosplit}. All the offsets,
probes and integer packets are already fixed before it.
Thus $c_1=0$ and hence $c_2(y)=0$, with no need to
count the integer heights.

The equation $c_0=0$ is the constant equation of
Lemma~\ref{lem:constant} with the signed nominal input
added. A whole packet substitution adds zero leading
horizontal component and zero signed linear kinetic
term, by \eqref{eq:rowmoments}. At substituted high
charge one, $c_1=0$ therefore gives the middle equation
of \eqref{eq:triplet}. Indeed translation by $P$ adds
$PX$ to both sides, so division by $P/Z$ recovers
the original test. This is an identity by the grid
choice. In the case of an auxiliary group it gives
$XA_i=P_s(3A_i-2A_i^2)$ on the active side, or the
corresponding equation for $Q_s$. As in
Lemma~\ref{lem:polyone} it forces exactly one class.
In the case of a main position the constant equation
alone already determines a main copy. In both cases
the horizontal coordinate is that of the indicated
high class. At substituted high charge zero the counts
of high positions already vanish, so $X=0$ and only
the old momentum, a packet position or a probe can
remain.

Subtracting a nominal site at the resulting coordinate
now gives the counts in the assertion. In particular the
sum of squared \emph{nominal} leading lengths on the
augmented list is zero. Replacing the two nominal heights
by the actual ones shows that
\[
          c_2(y)=\mathfrak d(s)-\sigma\mathfrak d(r),
\]
as claimed. For the identity of quadratic forms, include
in the grid selection of $u,v$ every nonidentity obtained
with a prescribed input height and a possible output
nominal height. The output height divided by $N$ is
already the known linear form $\sigma y+w$. The number
of tests is polynomial, so the same selection works.
\end{proof}

\subsubsection{Two families of invariant sets}
Fix a nonzero leading height $Y$ of a selected site
of index $j$. All nominal sites of absolute leading
height $|Y|$ have index $j+O(1)$ by the cone condition.
The first family consists of pairs of sets
\begin{align}
 \mathcal C_Y&=\{(\xi_v,0):|Y_v|=|Y|\},\nonumber\\
 \mathcal V_Y&=\{(p,\pm NY): b(p)=0\} .                 \label{eq:verticalset}
\end{align}
Restrict both sets to exterior coordinates. Their discrepancies
are $-Y^2,+Y^2$ respectively.

\begin{corollary}[The horizontal and vertical sets]\label{cor:vertical}
Starting at either set, an ordinary transition stays in
the same set and an anomalous transition goes to the other.
This includes the possibility of increasing the old polynomial
interval by the length of the transition.
\end{corollary}
\begin{proof}
By \eqref{eq:discrepancyshift} the squared output height
divided by $N^2$ must be $b(x)\pm Y^2$ as a quadratic
identity at the output coordinate $x$. Every nonzero
nominal height divided by $N$ is a signed power of two times
$u,v,u+v$ or $u-v$. The sum or difference of the squares of
two independent linear forms has rank two. In a proportional
case the ratio is a signed power of two, and neither $1+4^l$
nor $|1-4^l|$ is a rational square for $l\in\Z$ except
the zero difference. For $l>0$ compare with the adjacent
integer squares, for $l<0$ clear the square denominator,
and for $l=0$ use that $2$ is not a square. Thus for the plus sign one must have $b(x)=0$
and the output has height $\pm NY$. For the minus sign
one must have $b(x)=Y^2$ and zero output height. This
gives \eqref{eq:verticalset} with the stated sign rule.
\end{proof}

In $\mathcal V_Y$ an ordinary transition without a
transverse input preserves the actual height. For
such a transition between a low position and a high
horizontal coordinate, the list must contain a high
horizontal input, since the difference has a nonzero
leading horizontal component. Between distinct low
positions with at least one packet endpoint there must
be a packet input. Otherwise the augmented packet counts
would consist of a singleton or a difference of singletons
and could not be whole. In $\mathcal C_Y$ an ordinary
transition without a transverse input is diagonal, since
the restriction of the Hamiltonian to the axis depends
only on the actions. These facts will determine the
matrix used for the first inversion in
Section~\ref{sec:vertical}.

\paragraph{Exchange of heights.}
The second application is to the two sites created by
interchanging just the heights of two designated donors
of a nonhorizontal row. Call these exchanged sites.
Write $A,B$ for the leading horizontal components of
the donors and $j$ for their level index. The discrepancy is one of
$\pm(A^2-B^2)$ with $A,B$ independent linear forms, by
the lists of main and auxiliary rows. In particular it has
rank two. The normalized forms $2^{-j}A,2^{-j}B$ belong
to a fixed finite list.

\begin{lemma}\label{lem:exchange}
For each unordered pair $\{|A|,|B|\}$ as above,
take every site of nominal absolute height $|B|$
and actual absolute height $|A|$ and vice versa,
using heights divided by $N$. Call this the entire
block of the exchanged pair. These are disjoint
finite sets for distinct unordered pairs. Every
retained transition at a site of this block remains
in it and cannot reach either set in
\eqref{eq:verticalset}.
In fact if the new discrepancy is $A^2-B^2$, the output
has nominal height $\pm B$ and actual integer height
$\pm A$. The same statement with $A,B$ interchanged
holds for the reversed discrepancy.
\end{lemma}
\begin{proof}
After a possible interchange of $A,B$ the height-squared
identity in Lemma~\ref{lem:transport} reads
\[
 Y_{\rm out}^2=C^2+A^2-B^2
\]
with $C$ a nominal height. The pair $A,B$ is, up to a
common dyadic factor and signed permutation, either $u,v$
or $u+v,u-v$. This follows from the two parities of
the main rows and the definitions of $P_s,Q_s$ for the
auxiliary rows. Thus $C$ is zero or a scalar multiple
of $A,B,A+B$ or $A-B$. For $C=tA,tB,t(A+B),t(A-B)$
the determinants of the forms on the right in the basis
$A,B$ are respectively
\[
 -(1+t^2),\qquad t^2-1,\qquad -1,\qquad -1 .
\]
The only square is obtained for $C=\pm B$, and is
$A^2$. The output therefore has index $j'=j+O(1)$,
and the rank-two discrepancy also excludes every
site in \eqref{eq:verticalset}. In particular ordinary transitions
preserve the pair of nominal and actual absolute heights,
while anomalous transitions interchange them.

The proof applies to every site of the enlarged set
because it uses only a known horizontal coordinate and the stated
two heights. Its actual and nominal absolute heights determine
the unordered pair uniquely, so the blocks are disjoint. Since both heights have
fixed ratios to $2^j u$ up to the finite cone constants,
only a bounded number of consecutive levels can occur
in one block. All frequencies here are in a polynomial
list, so the identity tests used in the proof of
Lemma~\ref{lem:transport} are available at all of them.
\end{proof}

\subsubsection{An exclusion at small horizontal frequency}

The preceding lemmas require one known horizontal
coordinate. For a general anomalous entry neither
endpoint need be known. The following result supplies
a different restriction when the input list contains
just one high occurrence. For two nonzero heights it
will allow us to use the decay in \eqref{eq:matrixgain}
at both endpoints.

\begin{lemma}\label{lem:oneactual}
Suppose the sign of the transition is $-1$ and its
list contains one high occurrence $h$ and otherwise
only low sites. Then $h$ has positive sign. If both
endpoint heights are nonzero, both horizontal coordinates
have modulus at least $P^{10}$. If one height is zero,
the horizontal coordinates are $\xi_h$ and the total
low momentum $p$, and the signed low kinetic sum is
$p^2$, including the old integer error. In this last
case, for two exterior endpoints and $Y_h\ne0$, the
endpoints belong to the two sets in \eqref{eq:verticalset}
for $Y=Y_h$.
\end{lemma}
\begin{proof}
The sum of the two endpoint energies is nonnegative,
while the low kinetic sum $g_0'$ has size $O(P^2)$ and
$|k_h|^2\gtrsim N^2$. This forces the positive sign.
Put $Y=Y_h$, $X=X_h$ and $d'=d_h$. If an endpoint
$(x,Nm)$ has $|x|\le P^{10}$, the other one is
$(\xi_h+p-x,N(Y-m))$. Substituting in the kinetic
identity gives
\[
 2NX(p-x)+(d'+p-x)^2+x^2-(d')^2-g_0'
                           -2N^2m(Y-m)=0 .
\]
The term independent of $N$ is divisible by $N$
and has size $O(P^{20})=o(N)$, hence vanishes. Thus
$X(p-x)=Nm(Y-m)$. The odd part of $N$ is at least
$e^{aJ/12}$ by \eqref{eq:Nprogress}, and that of $X$
is at most polynomial by \eqref{eq:heightval} and
the list of leading components. It follows that $p-x$
is divisible by an integer at least $e^{aJ/12}J^{-C}$.
This exceeds $O(P^{10})$ by \eqref{eq:largescales}.
Consequently $x=p$ and $m(Y-m)=0$. This proves the
claim when both heights are nonzero.

If one height is zero, use it as the first endpoint.
The same equality now becomes
\[
                  2(x-\xi_h)(x-p)=g_0'-p^2.
\]
One factor on the left has modulus $\gtrsim N$ since
$|\xi_h-p|\gtrsim N$, while the right side is $O(P^2)$.
The other factor is therefore zero by integrality.
Now $g_0'=p^2$ and Corollary~\ref{cor:one} on the low
list gives an old, probe or packet coordinate $p$.
For $Y_h\ne0$ the choice $x=p$ would leave the selected
site $h$ as the other endpoint. Two exterior endpoints
thus have $x=\xi_h$ and second endpoint $(p,NY_h)$,
as claimed.
\end{proof}

\subsection{The vertical equation in the kinetic coordinates}
\label{sec:oldblock}

Proposition~\ref{prop:probe} concerns a compression of
the physical equation to a rectangle of space and time
frequencies, with a finite range of probe indices. We
will apply its inverse estimate to a smaller list of
angle indices \emph{after} the kinetic transformation.
There is no general reason for the inverse bound of a
matrix to pass to a compression. Here the small kinetic
differences make the smaller list almost invariant,
and the change of variables carries its approximate
null vectors into the section on which the physical
estimate holds.

Consider the axial motion at $I^\circ$ on the old sites
and probes. As in Section~\ref{sec:glance} write $n$ for
the vector of probe positions and $\Omega_n$ for their
velocities. Fix $y=NY$ from \eqref{eq:verticalset},
$|Y|\ge1$. In the doubled equation the two components
at horizontal frequency $x$ use $w_{(x,y)}$ and
$\bar w_{(-x,-y)}$. Remove $e^{-iy^2t}$ from \emph{both}
components. After this removal use horizontal Fourier
frequency $p+h\cdot n$ and temporal frequency
\begin{equation}\label{eq:doublefrequency}
            \pm\rho+\ell/Q+h\cdot(\Omega_n-\rho\mathbf1)
\end{equation}
in the exponential $e^{-i\omega t}$. Here $p,\ell\in\Z$,
$h\in\Z^{d+1}$ is the probe angle index, and the
upper sign is for the first component. The labels
are formal Fourier indices on the old time circle
and the torus of probe angles. They are kept distinct
even if two values of \eqref{eq:doublefrequency} coincide.
The phase offsets at old and probe sites are parameters
in the coefficients.

Use the following smaller section of the first component
in kinetic coordinates,
\begin{equation}\label{eq:smalltags}
 \begin{gathered}
  (h=0,\ |p|\le J^D)\quad\text{or}\quad
                     (h=\mathbf e_i,\ p=0),\\
                      |\ell|/Q\le J^{3D}
                               \quad\text{in both cases}.
 \end{gathered}
\end{equation}
Let $\mathcal M_y$ be the compression to this list of
$i\partial_t$ minus the upper ordinary matrix, with
the oscillation removed as above. Its free diagonal is
\[
 \rho+\ell/Q+h\cdot(\Omega_n-\rho\mathbf1)-(p+h\cdot n)^2.
\]
The bounded part is obtained from Proposition~\ref{prop:knf}
at $I^\circ$. The subsequent change of
Proposition~\ref{prop:oldnf} leaves this transverse
matrix unchanged, as all sites in \eqref{eq:smalltags}
at height $y$ are exterior. In the following result
we can use the full bounded part or the retained one
through sufficiently large fixed degree. We write $q_r$
for the exponent $q$ in Proposition~\ref{prop:probe}.

\begin{proposition}[Inverse after the change of variables]\label{prop:reducedprobe}
Use the same probes and actions $I^\circ$ as in
Proposition~\ref{prop:probe} with $H>q_r+10$ and with
$D$ sufficiently large. For each indicated height
and all phase offsets within $R^{-2q_r-20}$ of those
used in choosing the actions,
\begin{equation}\label{eq:reducedbound}
       \|\mathcal M_y^{-1}\|\le R^{q_r+4},\qquad
       \|\partial\mathcal M_y^{-1}\|\le R^{2q_r+10},
\end{equation}
where $\partial$ is any first phase derivative.
The bounds hold also for any prescribed finite list
of fixed positive multiples of the spatial and temporal
bounds in \eqref{eq:smalltags}.

For sources supported in the inner quarter of both
intervals the solution has norm at most
$R^{q_r+4} e^{-c_1J^2}$ times the source norm outside
the inner half of either interval, with $c_1>0$.
The same localization holds for a phase derivative
with the corresponding power in \eqref{eq:reducedbound}.
The solution, extended by zero, then satisfies the full
upper equation with residual $O(e^{-A_*J})$ times the
source norm for any fixed $A_*>0$, taking the degree
bounds sufficiently large. We use Euclidean operator
norms. Absolute row and column sums on these sections
cost at most an extra polynomial factor in $J$.
\end{proposition}
\begin{proof}
We compare the full operators only on vectors supported
well inside the finite sections. First we show that this
suffices for a lower bound on the kinetic matrix.

\paragraph{Localization in the kinetic section.}
In the difference norm \eqref{eq:distweights} with
$b=0$ the bounded part of $\mathcal M_y$ has uniformly
bounded row and column sums. In fact each old input
contributes a bounded amount to $p-p'$ and
$(\ell-\ell')/Q$. Each probe contributes its own angle
index and its large spatial and temporal frequencies
are already included in the corresponding carriers.
The old analytic series therefore permits the exponential
weight with $\lambda>0$ sufficiently small. Since the
first moment on the old sites and probes stays in the
smaller ball, \eqref{eq:matrixgain} also gives a gain
of one inverse power of the larger absolute horizontal
frequency of the two endpoints, using brackets
$\langle\cdot\rangle$ at zero.

For $h=0$ the free diagonal has modulus at least
$J^{-C_0}$ by \eqref{eq:grid}. For $h=\mathbf e_i$
it is $\ell/Q+\chi_{n_i}(I^\circ)$. Outside the inner
eighth of the rectangle, rows at $h=0$ with large
spatial index have the gain $O(J^{-D})$ just proved.
On all remaining outer rows $|\ell|/Q$ is large and
the free diagonal has modulus $\gtrsim J^{3D}$, since
the old spatial energy is at most $J^{2D}$. Upon
division by the diagonal the bounded part on this
outer set has both absolute sums at most
$C(J^{C_0-D}+J^{-3D})$ in the difference norm. The
column bound follows with the same estimate, by first
splitting the rows into the two sets just used. Thus
the outer compression has an inverse in that norm
bounded by $J^C$ by the geometric series. The same
argument works for any fixed smaller inner fraction.

Let $f$ be a unit vector in the kinetic section with
$\|\mathcal M_y f\|\le\epsilon$. For $P_{\rm out}$
the projection onto one of these outer sets, we have
\[
 P_{\rm out}f=(P_{\rm out}\mathcal M_y P_{\rm out})^{-1}
       \left(P_{\rm out}\mathcal M_y f-
                   P_{\rm out}\mathcal M_y(1-P_{\rm out})f\right)
\]
using the inverse on its range. Only the bounded part
crosses this cut. The difference weight between the
inner rectangle and the complement of twice that
rectangle gives exponential decay. In particular
\begin{equation}\label{eq:reducedloc}
  \|f\|_{\text{outside the inner half}}
               \le J^C\epsilon+O(e^{-c_1J^2}).
\end{equation}
For a solution with source in the inner quarter, take
the cut at the inner third. The first term in parentheses
is zero, so outside the inner half we get exponential
decay times the full solution norm. For a phase derivative
use $\partial\mathcal M_y^{-1}=-\mathcal M_y^{-1}(\partial\mathcal M_y)\mathcal M_y^{-1}$, splitting
the margin between the quarter and half into smaller
ones. Indeed $\partial\mathcal M_y$ satisfies the same difference
bound on decreasing $\lambda$, so application of
$\partial\mathcal M_y$ increases the required inner rectangle by
an arbitrarily small fixed fraction up to an exponentially
small tail. The inverse bound proved below absorbs the
remaining losses on reducing $c_1$.

\paragraph{The conjugacy with time transport.}
Let $\mathcal C$ be the transverse derivative on the
axis of the full kinetic coordinate transformation from
new to original variables, on both components. Its inverse
and itself are bounded in absolute row and column sums
on the formal Fourier space. The same holds with the
exponential weight just used and with $R^{2|\Delta h|_1}$
on changes of the angle index since the probe radii stay inside the analytic
ball on multiplying each by $R^2$. The motion on the axis
is unchanged by this transformation. Thus the full physical
and kinetic equations on this space satisfy
\begin{equation}\label{eq:intertwine}
 \mathcal L_{\rm phys}\mathcal C=
                  \mathcal C\mathcal L_{\rm kin}.
\end{equation}
This is the differentiated conjugacy with time transport
included. The identity holds first on the entire axial torus.
One then restricts the old angles to their periodic
motion in the frame of $\rho$, retaining independent
probe angles. For example a multiplier of charge two
adds $2\rho$ plus an old grid frequency and its probe
increments, taking the lower affine set of exponents
in \eqref{eq:doublefrequency} into the upper one.
Multiplication is convolution in the formal indices,
so coincidences in physical time cause no identification
of indices in \eqref{eq:intertwine}. The common removed term $y^2$ commutes with this
change. In the lower equation $i\partial_t$ minus the
doubled generator the same removal adds a second $y^2$
to the free term. The bounded conjugacy and its inverse
act on these full formal spaces. For a finite vector
their images have enough moments for the identity with
differentiation, because the old and probe index differences have
exponential weights and all labels are fixed in this use.

\paragraph{The residual on extension by zero.}
There is negligible leakage from \eqref{eq:smalltags}
in the kinetic equation, apart from the boundaries in
old space and time. As in Section~\ref{sec:oldnf}, we
may discard old harmonics longer than $J^2$ with error
$O(e^{-cJ^2})$ for some $c>0$ by the angle strip bound.
A retained upper step at $I^\circ$ sends an old or probe
position to the same list, as one sees after
canceling the height. Write the input as $p+h\cdot n$, with $h=0$
or $h=\mathbf e_i$ and $p=0$ in the second case. If the new
angle index is $h'$ and $p'$ is the output residual, conservation
of momentum gives $p'-p$ equal to the old transfer.
Since $(p+h\cdot n)^2=p^2+h\cdot n^2$, the kinetic
equation gives
\[
 h'\cdot n^2-(h'\cdot n)^2
      =2p'(h'\cdot n)+(p')^2-p^2+O(J^{\mathcal D}+J^C).
\]
Here the last polynomial includes the old kinetic sum
and $p,p'$ are of polynomial size. The left side at
any angle index other than $0,\mathbf e_i$ has modulus $\gtrsim R^2$
by the probe tests through the retained degree plus
one. Thus $h'=0$ or $h'=\mathbf e_i$. At $h'=\mathbf e_i$
the cross term forces $p'=0$ by integrality since
$|n_i|\asymp R$. The old time index can change only
by the polynomial old grid contribution.
The lower component cannot be reached by a retained term, since its kinetic mismatch
would have magnitude $\gtrsim y^2$. Terms beyond any
chosen fixed degree in the probes have size $O(e^{-A_*J})$ by
the absolute series, increasing that degree as needed.
All old boundaries cost the preceding localization estimate
on $f$ times the bounded part of the operator. The free
part is diagonal and does not leak. Consequently, for the unit vector $f$ of \eqref{eq:reducedloc}
extended by zero to all omitted upper indices and to
the entire lower component,
\[
 \|\mathcal L_{\rm kin} f\|
        \le J^C\epsilon+O(e^{-A_*J}).
\]

\paragraph{Comparison on one physical section.}
The lower component of the physical equation, acting
on the conjugate variable at horizontal Fourier
frequency $p+h\cdot n$, has free multiplier
\[
 2y^2-\rho+\ell/Q+h\cdot(\Omega_n-\rho\mathbf 1)
                  +(p+h\cdot n)^2 .
\]
The upper-to-lower and lower-to-upper entries of the
generator are multiplication by $-\bar U^2$ and $U^2$
respectively before removing the angle carriers, with
the shifts between the two old time frames understood.
In particular neither coupling requires any derivative
in the spatial or temporal frequencies.

We use one physical section from Proposition~\ref{prop:probe}
for the entire finite list of kinetic rectangles. Choose $\eta>0$ smaller than $1/8$ and than
one eighth of all their relative side lengths. The exterior
compression argument above works outside
$|p|\le\eta J^D$, $|\ell|/Q\le\eta J^{3D}$, since the
same polynomial estimates hold with constants depending
on $\eta$. Hence the norm of $f$ outside twice this box
is $O(J^C\epsilon+e^{-c_1J^2})$. Its image there under
$\mathcal C$ costs at most the same bound, while the
remaining input has a fixed relative margin to the
physical section in both old indices. This gives the
comparison below even if one of the kinetic boxes is
larger than the physical section. The physical upper block is exactly \eqref{eq:probeoperator}. The lower block on the
section has diagonal $2y^2+O_H(R^2+J^{3D})$ and a bounded
potential. The two couplings have bounded norm. Since
$R^{q_r+2}\ll N^2$, Schur complementation gives an inverse
of norm at most $2R^{q_r+1}$ for the physical doubled
section. Here the probes are selected at the given initial
phases. Perturbing the phase offsets within $R^{-2q_r-20}$
changes the matrix by at most $J^C R^{-2q_r-20}$ by the
absolute chart estimate, so the same bound holds on this
neighborhood with the stated slack. The vector $\mathcal C f$ has norm bounded
below by a fixed constant. Its mass outside this physical
section is at most
\[
 C R^{-2(H-1)}+O(J^C\epsilon+e^{-c_1J^2}),
\]
by the angle difference bound and the preceding localization
in the old indices. By \eqref{eq:intertwine} its compression has residual
bounded by $C J^C\epsilon+O(e^{-A_*J}+R^{-2(H-1)})$.
Again only the bounded potential can bring an omitted part
back inside the section. Take $H>q_r+10$ and $A_*$ sufficiently
large. If $\epsilon\le R^{-q_r-4}$, the physical inverse would
bound the norm of the compression of $\mathcal C f$ by
\[
 2R^{q_r+1}\big(CJ^C R^{-q_r-4}
                 +O(e^{-A_*J}+R^{-2(H-1)})\big)=o(1).
\]
Together with the bound outside the section this contradicts
the lower bound on $\|\mathcal C f\|$. We have thus
excluded every unit vector with such a small residual,
which gives the claimed inverse bound on the square
matrix $\mathcal M_y$. Since $\|\partial\mathcal M_y\|\le J^C$,
the product of two inverse bounds times this factor is
at most $R^{2q_r+10}$. This gives the derivative bound
used in the localization argument. For an actual source
in the inner quarter that argument gives an exponentially
small boundary contribution with the stated relative
bound, and all other terms outside the section have the
arbitrary fixed accuracy proved above. In passing
to the retained version, choose the discarded norm smaller
than any of the errors required in this proof. Localization
for that version follows directly from the same exterior
argument, since clipping the series preserves the
difference bounds.
\end{proof}

In the application to a pair in \eqref{eq:verticalset}
one frequency will be that of an axial vacancy. The
small difference between its shift and the shift of its
nominal transverse site adds a scalar to the entire
matrix. We record the required uniformity.

\begin{corollary}\label{cor:verticalshift}
For a real scalar $\delta_0$ with
$|\delta_0|\le J^C(N^{-2}+gr)$ use
$\mathcal M_y+\delta_0{\bf1}$ on a section and the
same shifted operator off it. At a fixed $\delta_0$ the
inverse has norm at most $2R^{q_r+4}$, and the first phase
derivatives at most $4R^{2q_r+10}$. The boundary and
zero-extension conclusions of Proposition~\ref{prop:reducedprobe}
continue to hold, with arbitrary fixed exponential
accuracy in the latter.
\end{corollary}
\begin{proof}
The norm bound follows from
$|\delta_0|R^{q_r+4}=o(1)$ and the resolvent identity.
For the phase derivative apply the same identity on
both sides of the unshifted derivative. Localization
requires one further check. Denote by $P$ the projection
to the complement of the inner third of either old box,
meaning the union of the two outer sets. On its range
$P\mathcal M_y P$ has the polynomially bounded inverse
in exponential difference sums constructed at the
beginning of the proof. The perturbation $\delta_0 P$
has exactly norm $|\delta_0|$ in those sums. Thus the
shifted compression has the same polynomial bound there.

If $f$ is the full section solution with input in the
inner quarter, then
\[
 Pf=-\big(P(\mathcal M_y+\delta_0{\bf1})P\big)^{-1}
                 P\mathcal M_y (1-P)f .
\]
Only the bounded part of the matrix crosses this cut.
The difference sum for the displayed composition gains
$e^{-c_1J^2}$ between the inner third and the exterior
of the inner half, with at most polynomial losses.
Shrink $c_1$ to absorb these. The same proof with two
intermediate cuts gives the derivative estimate, since
$\partial\mathcal M_y$ has the fixed exponential
difference bound. Finally the added term is diagonal,
so has zero leakage in extending a solution by zero.
All other leakage estimates in the unshifted proof used
only the localization and the omitted coefficient bounds.
This proves the assertion. In particular the boundary
conclusion uses the inverse on the outer set even though
the full resolvent norm allows a direct perturbation.
\end{proof}

\begin{remark}\label{rem:phaseprobe}
For the temporal use of this proposition the offsets are
frozen when solving the finite equation. If they subsequently
depend on time, differentiating a solution with its Fourier
exponent still attached gives the original transport term
and an extra term bounded by the inverse derivative bound
times their speeds. The number of indices in the sections is
polynomial in $J$. The actions here were
selected at one initial phase vector. The subsequent use
with moving offsets requires them to stay in the specified
neighborhood. This holds for increments $O(e^{-dJ/4})$
by \eqref{eq:tiny}. The terminal linear equation about a
purely axial state has no coefficient containing a single transient
transverse amplitude. The use of this inverse will
therefore be confined to the motion leading to that
state.
\end{remark}

\subsection{The exterior linear problem}\label{sec:exterior}

We can now state the analytical problem for which the
geometric and spectral information is needed. Work in
the coordinates of Proposition~\ref{prop:oldnf}. Evaluate
the Hessian along a given path in the selected variables,
with all exterior variables zero. On the exterior lattice,
including axial vacancies, the forced linear equation is
\begin{equation}\label{eq:extsystem}
             i\dot v=Av+B\bar v+f,\qquad A=A^*,\quad B=B^t .
\end{equation}
The free diagonal $|k|^2$ is part of $A$. The two matrix
symmetries follow by twice differentiating a real Hamiltonian.
The norm to be estimated is a weighted square sum over
\emph{all} exterior sites. We will obtain in
Proposition~\ref{prop:exterior} a bound on the solution
decaying at the prescribed rates as $t\to\infty$. The
loss will be at most $e^{CJ}$ with an exponent independent
of the degree used to truncate the Hamiltonian.

For a bounded matrix $M$ we often use the quantity
\begin{equation}\label{eq:absrows}
 \|M\|_{\rm a}=\max\left\{\sup_i\sum_j|M_{ij}|,
                                   \sup_j\sum_i|M_{ij}|\right\}.
\end{equation}
It controls the operator norm on the square sum by
Cauchy--Schwarz and is submultiplicative. For a fixed
list in \eqref{eq:transition}, including its sign and
the old momentum, there is at most one output for each
input and one input for each output. Thus the supremum
over such entries bounds \eqref{eq:absrows} for this
list. Summing over lists through fixed degree costs
at most a polynomial in $J$, even on an infinite lattice.
We shall single out one place where the leading term
requires a bound independent of this polynomial.

\subsubsection{Weights and hypotheses on the path}
Take $L=\lfloor J/2\rfloor+C_0+3$ with $C_0$ a fixed integer
as in \eqref{eq:oldmesh}. This exceeds the grade of
every nonzero selected height by \eqref{eq:heightval}.
As in Section~\ref{sec:history} put
$l=\ell(k_y)=\min(v_2(k_y/N),L)$ at frequency $k$,
with $v_2(0)=+\infty$. Define
\[
 h_l=Jgr\,2^{-l},\quad
 W_l'=\exp\{J(grt/2^l-B_1)_+\},\quad B_1=B_0+100 .
\]
The prime distinguishes the exterior weight from
$W_l$ in \eqref{eq:tailweight}. The rates are the
same, but the later start of $W_l'$ will give a gain
between different grades. Write $W'$ for the diagonal
operator with these entries. For the fixed integer $m\ge4$
use the spatial weight
\[
 Z_*=e^{10J},\qquad
 D_m(k)=(1+|k|^2/Z_*^2)^{m/2}.
\]
We allow $D_0=1$ in the exterior linear estimates.
We say that a grade $l$ is active at
$t>B_1 2^l/(gr)$, where its logarithmic weight derivative
is $h_l$. In particular
\[
 h_L\ge e^{-J},\qquad \max_l B_1 2^l/(gr)\le e^J
\]
for sufficiently large $J$.

Use locally absolutely continuous paths, in the frames
of Section~\ref{sec:scores}. We impose the following
bounds in addition to the amplitude bounds of that
section. All polynomial constants are fixed before
taking $J$ large.
\begin{itemize}
\item The normalized high coordinates satisfy
\eqref{eq:hightimes} and
$\int_0^\infty \varpi_v|\dot Z_v|\,dt\le J^C$.
On every nonhorizontal site require also
$\sup_t W_l |Z_v|\le2$.
\item The low Cartesian coordinates divided by their
radius scales have supremum and total variation
bounded by $J^C$ in their rotating frames. The strong
radii stay comparable to their reference radii. The
old and probe phase offsets stay within $e^{-dJ/4}$
of the phases used in selecting the probes and have
total variation bounded by $J^C$.
\item The actions on $F_+$ differ from $I^+$ by at
most $J^C G^2$, with the same bound on total variation.
\end{itemize}
Let $\mathcal P_+$ denote restriction to $F_+$. Denote by
$I(t)$ the actual selected axial actions, extended by zero
on exterior sites. In the pure axial contribution to $A$
we permit one modification. The rotation of an exterior
axial vacancy $p$ may use $\chi_p(I^{\rm a}(t))$ for a
second measurable real action list in the analytic ball, possibly
with small negative entries. This is useful since we
will determine a small correction to the actions and
the Cartesian coordinates at the same time. Let $I^*$
be the terminal list given by Proposition~\ref{prop:fit}.
Assume
\begin{equation}\label{eq:axdrift}
 \int_0^\infty\|\mathcal P_+(I(t)-I^*)\|_1\,dt\le e^{-dJ/4},
 \qquad
 \int_0^\infty\|I^{\rm a}(t)-I^*\|_1\,dt\le e^{-dJ/4},
\end{equation}
where $I^*$ is the terminal action list from calibration.
The first estimate freezes ordinary diagonals on the low
face $F_+$. The second freezes the pure axial vacancy
rotation $\chi_p(I^{\rm a}(t))$. No time integral for the
difference of the actual weak or horizontal high actions
from $I^*$ is assumed. Their factors in transverse matrix
entries use the Cartesian bounds and variations. Taking
$I^{\rm a}=I$ gives the original linearization, while
$I^{\rm a}=I^*$ omits the second freezing error. This
distinction is needed before solving the coupled equations.

There is one further bound on the amplitudes for the
exchanged blocks. For a row component $e$ with packet
signs $\beta$ require
\begin{equation}\label{eq:ampreserve}
 2P^{-(D_*-1)}|W_+(\beta)|
       \prod_{f\in e}|z_f(t)|
       \le |\mathfrak k_e^0|+ e^{-bJ/100} K_{n(e)} ,
\end{equation}
where $n(e)$ is the donor level. Here $\mathfrak k_e^0$
is the Fourier coefficient of the unperturbed multiplier
$k$ in \eqref{eq:rowfield}, before normalizing amplitudes
or changing time. For the Fourier expansion take the
period in Remark~\ref{rem:fourier} fixed. For a main row
with donor positions $a,b$ and head position $h$ we have
\[
 \sum_{\rm components}|\mathfrak k_e^0|
 \le C_f K_{n(e)}\pi_e\sqrt{m_a m_b m_h},
 \qquad C_f=1+\sum_{j\in\Z}|\widehat f(j)|.
\]
Here $\pi_e$ is the probability of the geometric row,
the same for each of its Fourier components, and $f$
in $C_f$ is the profile defining the main transfer.
For an auxiliary row into a nonhorizontal site the
sum is exactly $\mu K_{n(e)}\sqrt{m_h}$. Condition
\eqref{eq:ampreserve} allows an error for each component.
It is imposed only on the radii, leaving all phases free.
We verify it on the full set of trial paths in
Section~\ref{sec:fixed}.

Use
\[
 \gamma=d/(100\log2),\qquad \mathcal B=e^{dJ/10000}.
\]
Take the ratios in \eqref{eq:tiny} small enough that
\begin{equation}\label{eq:budget}
 P^{100(B_f+10)(D_*+10)} R^{100(q_r+B'+10)}
                         \tau^{-100J}<\mathcal B ,
 \qquad R^{100(q_r+B'+10)}<P^{1/10}.
\end{equation}
Here $q_r$ denotes the exponent called $q$ in
Proposition~\ref{prop:probe}. Use the inequalities
with strict exponential margins. In particular
$G/g<\mathcal B$ and $P^{10}<\mathcal B$.
At any fixed order polynomial losses are smaller
than $\mathcal B$ for sufficiently large $J$.

For now use the retained Hessian, taking conjugates
and transposes together and choosing the degree for
any prescribed error $e^{-A_*J}$ in the original field.
We can take the degree after the growth bound has
been fixed.
By Lemma~\ref{lem:exchange} it is exactly the direct
sum on the exchanged blocks and their orthogonal
complement. This statement includes every term through
the chosen degree after the angular and kinetic cutoffs.
In particular it is made before any matrix change,
or discarding any smaller terms apart from the indicated
cutoffs. The free diagonal also preserves this splitting.
Terms between distinct blocks will be estimated at
the original precision $e^{-A_*J}$. The other eliminations
can have larger errors because they act entirely within
the complement. We will use one division when both
horizontal coordinates are large and a fixed number of
successive inversions on the vertical sets. Neither the retained degree
nor the length of the resulting word tests is used
to define the losses in \eqref{eq:budget}.

\paragraph{Fast phases and slow coefficients.}
The rotating frames factor each term into a fast
exponential $e^{-i\omega t}$ with constant $\omega$ and
a coefficient $c(t)$ depending on amplitudes and phase
offsets. We call the latter the slow coefficient.
For the multiset $\mathcal T$ of actual transverse
occurrences in its list define
\begin{equation}\label{eq:cvar}
 [c]_{\mathcal T}=\sup_{t\ge0}\mathcal W_{\mathcal T}|c(t)|
       +\int_0^\infty\mathcal W_{\mathcal T}|\dot c(t)|\,dt,
 \qquad
 \mathcal W_{\mathcal T}=\prod_{v\in\mathcal T} W_{\ell((k_v)_y)} .
\end{equation}
Actual repetitions remain in this product even if the
corresponding fast characters cancel. The empty product
is one. For matrix entries indexed by unbounded endpoints
we use the supremum over endpoints \emph{inside} both
bounds, for each fixed input list and endpoint rule.
For instance the derivative of a coefficient analytic
in the finitely many old actions and phases uses their
speeds times the uniform coefficient derivative bound,
so the integral with this supremum has the required
estimate. The bound thus controls both absolute sums in
\eqref{eq:absrows} for each label. One can sum the
bounds over labels afterwards.

The product rule gives
$[cc']_{\mathcal T\sqcup\mathcal T'}\le
 [c]_{\mathcal T}[c']_{\mathcal T'}$. Division by a constant frequency difference costs
only its inverse modulus, also in the variation bound. Taking absolute
values may be done after adding all terms needed for
a coefficient identity, for instance the opposite transfers
in Lemma~\ref{lem:spatial}. One can then work on each
resulting labeled entry. When an integral of the coefficient
itself is needed, mark a transverse input of index $i$
and use its normalized time integral, at cost $J^C2^i/(gr)$
times the amplitude estimate by \eqref{eq:hightimes}.
The full product $\mathcal W_{\mathcal T}$ remains in the
integral. In particular suppose $M(t)$ is a finite matrix
acting on a list with one prescribed transverse input.
Then
\[
 \int_0^\infty W_l(t)\|M(t)c(t)\|_2\,dt
         \le \sup_t\|M(t)\|\int_0^\infty W_l(t)\|c(t)\|_2\,dt.
\]
When $M$ is the inverse on a finite section, this estimate
uses only its supremum bound. Its derivative enters
the separate estimate \eqref{eq:cvar}.

For the optional modification of an axial vacancy we
first replace $\chi_p(I^{\rm a}(t))$ by $\chi_p(I^*)$.
The bound \eqref{eq:twistlocal} and the second integral
of \eqref{eq:axdrift} give a diagonal error with small
time integral, uniformly in $p$. This error requires
no time derivative. Through fixed degree the other
coefficients obey \eqref{eq:cvar} with their stated
amplitude estimates by the assumptions on the paths. For example the slow
variation of a strong radius divided by its prepared scale
costs at most $J^C P^{2B_f}G^2$, and that of a probe
costs at most $J^C R^{2B'}G^2$. Their phases in their
individual frames have polynomial variation. The fast
coefficients of motions at old harmonics can be frozen
with the offsets in $c(t)$, since differentiating
a slow phase then costs only the harmonic length.
These estimates specify the meaning of the slow
derivative bounds below. No derivative of a fast phase
is included in \eqref{eq:cvar}.

\subsubsection{Weighted energy}
We next identify errors which do not affect the backward
estimate. Throughout this section a small factor means $O(e^{-\epsilon J})$ for some fixed
$\epsilon>0$, which may decrease between estimates.
Call an operator error admissible if, after conjugation by
$D_m W'$, it is a sum of operators of the three types below.
\begin{enumerate}
\item an operator with time integral of its norm small,
\item an operator of norm at most $e^{-3J}$,
\item a grade-preserving operator on the active grades
with block norms at most a small factor times $h_l$.
\end{enumerate}
The second type can be enlarged to any fixed constant
times $e^{-2J}$. We use the same three tests without
conjugation when both versions are specified.

The delay $B_1-B_0$ in the definition of $W'$ is useful
precisely when a matrix moves a vector between different
grades. If the rates on the two sides differ, the ratio
of their weights can be unbounded as $t$ grows. But the
transfer of height requires a transverse coefficient. By
the time either exterior weight begins to grow, that
coefficient has already been decaying at least as fast as
the larger of the two rates. The interval of decay already
elapsed gives a small factor in addition to paying for the
ratio.

\paragraph{Passage between grades.} A word with a transverse occurrence
of grade $l_0$ contains its factor of $W_{l_0}^{-1}$
when the remaining envelope is bounded or integrated
with the corresponding weight. If the grades of the
external endpoints differ, some transverse occurrence has
grade at most their minimum, by height conservation.
For two unequal endpoint grades $l,l'$ and
$t\ge B_1 2^{\min(l,l')}/(gr)$ we therefore have the bound
\begin{equation}\label{eq:sepweight}
 \max(W'_l/W'_{l'}, W'_{l'}/W'_l)
                W_{l_0}^{-1}\le e^{-(B_1-B_0)J}.
\end{equation}
Before that time both exterior weights are one. In particular
the change of a matrix under conjugation
by $W'$ on these pairs is exponentially small if the
absolute sums are bounded after inserting the indicated
$W_{l_0}$ on each coefficient. Indeed the same estimate
with the quotient replaced by $1$ bounds the original
coefficient at an active endpoint. The same estimate works for products, by using the
factor at a crossing of minimal grade along the path, or
by multiplying the already weighted matrices. For a
weighted derivative on an envelope the same reasoning
applies in time integral norm. Equal-grade bounds of size
a small factor times $gr2^{-l}$ are admissible.
To check this, before activation integrate over the interval of length
$B_1 2^l/(gr)$ and sum the $O(J)$ grades. An unequal-grade
bound of that size with $l$ the minimum, including the
transverse factor responsible for the grade change, is
admissible by the same integration and \eqref{eq:sepweight}.
The pre-activation interval can always be shortened using
the actual transverse envelopes.

\paragraph{Spatial weights and products.}
Every fixed-length retained transition changes the wave vector
by at most $e^{2J}$, allowing reflection of the input vector
for the conjugate terms. Indeed each selected frequency has modulus
$O(J^C N 2^{J/2})$ and the old momentum is polynomial.
Since $D_m$ is even and
\[
     |\nabla\log D_m(k)|=\frac{m|k|}{Z_*^2+|k|^2}\le m e^{-10J},
\]
the ratio of the two spatial weights differs from
one by $O_m(e^{-8J})$. For unretained
tails the ratio itself is bounded by
$C_m(1+|\text{transfer}|/Z_*)^m$. Thus the corresponding
weighted bounds follow by the moment estimate of
Lemma~\ref{rem:tails}. The free kinetic diagonal commutes
with both weights.

For later use consider matrices made by products, sums, or
convergent matrix power series near the identity from
small matrices with these transfer and crossing bounds.
In absolute row and column sums they and their conjugates
by $D_m W'$ are bounded. Their parts connecting unequal
grades with at least one active endpoint are $O(e^{-50J})$
if the crossing bounds \eqref{eq:sepweight} hold with
unweighted prefactors at most $e^{4J}$ for the generating
matrices. Indeed split the index set into the individual
active grades and the union of inactive grades. Delete
all cross-block entries and compare the resulting products
or power series, marking a deleted entry. The analogous
comparison with spatial conjugation costs $O_m(e^{-8J})$
times the prefactor for a finite shift, and follows for
the series by the same argument. Consequently admissible
errors stay admissible under multiplication on either side
by these bounded near-identity factors. The active-block
part uses that multiplication is within that same grade
up to the exponentially small crossings.

The sign of the logarithmic derivative of the weight is
important. It supplies damping for evolution backwards
from a large final time. The following lemma separates
the one possible loss proportional to $J$ in the exponent
from the errors just defined.

\begin{lemma}[Exterior energy estimate]\label{lem:extenergy}
Suppose \eqref{eq:extsystem} admits bounded invertible changes
of variables in both weighted and unweighted norms. For
the mild equations with free kinetic diagonal, assume
that in the final variables the remaining operators after
the free part is removed are strongly measurable and
locally integrable in operator norm, also after conjugating
by $D_m W'$. Assume that in the final equation the anomalous part and any
additional errors are admissible. Suppose the remaining
ordinary part is Hermitian before weighting, and its change
on conjugating by $D_m W'$ is admissible. Then there is a
unique solution bounded in the weighted norm for each
source with finite right side in
\begin{equation}\label{eq:extinverse}
 \sup_{t\ge0}\|D_m W' v(t)\|_2
       \le C\int_0^\infty \|D_m W' f(t)\|_2\,dt.
\end{equation}
The bound uses a fixed $C$ if the changes have fixed bounds.
More generally one may add to the final equation an
operator whose conjugated norm has time integral at most
$D J$. For an addition made before the changes one
uses its norm after those changes in defining $D$. Then the estimate
holds with an additional factor $e^{D J}$. In either
case the backwards evolution from $s$ to $t\le s$
in the weighted norm is bounded by
\begin{equation}\label{eq:evback}
 C e^{D J}
    \exp\left(-\tfrac14 h_L
       \big((s-t_{\rm last})_+-(t-t_{\rm last})_+\big)\right),
\end{equation}
where $t_{\rm last}=B_1 2^L/(gr)$ and $D=0$ in the
first case.
\end{lemma}
\begin{proof}
Let $u$ be the final variable multiplied by $D_m W'$
and let $u_l$ denote its part of grade $l$. On any
finite interval pass to the interaction representation
for the free diagonal. The remaining bounded operators
are strongly measurable and locally integrable in norm,
so the integral equation has a unique evolution there,
for example by the iterated integral series. The free
group commutes with the weights and projections onto
grades. The Hermitian ordinary part has zero real
pairing after multiplication by $-i$. Differentiation
of the time weight contributes
\[
                   +\sum_{l\ {\rm active}}h_l\|u_l\|_2^2
\]
to the derivative of $\|u\|_2^2/2$. The errors on
individual active grades are absorbed by half this
term. The errors of size $O(e^{-2J})$ have integral
$O(e^{-J})$ up to $t_{\rm last}$, and after that time
they are absorbed since all grades are active and
$h_L\ge e^{-J}$. Thus for a nonnegative function $a$
with $\int_0^\infty a\le DJ+o(1)$ we obtain
\[
 \frac{d}{dt}\|u(t)\|_2\ge
 \left(\tfrac14 h_L \mathbf1_{\{t>t_{\rm last}\}}-a(t)\right)
                   \|u(t)\|_2-\|f_{\rm new}(t)\|_2 .
\]
Here $f_{\rm new}$ includes the changes of variables
and the weights. The integrated inequality at zero
norm follows by applying the calculation first to
$(\|u\|_2^2+\delta^2)^{1/2}$ and letting $\delta$ tend
to zero on the finite interval.

In the homogeneous case integration from $t$ to $s$
and the uniform bounds on the changes give
\eqref{eq:evback}. With a source, solve from zero at
a finite final time and extend the solution by zero
afterwards. The difference of two such solutions is
bounded in weighted supremum by $Ce^{DJ}$ times the
weighted integral of the source after the earlier final
time, by variation of constants. Hence they have a limit
which satisfies the integral equation on each compact
interval and the claimed norm bound. A bounded weighted
solution of the homogeneous equation vanishes by letting
$s\to\infty$ in \eqref{eq:evback}. This proves uniqueness.
\end{proof}

\subsubsection{A symmetric matrix change}
We now describe the change of variables used to eliminate
the large anomalous terms on the complement of the
exchanged blocks. An ordinary change mixing components
could introduce an equally large error in the Hermitian
part. To preserve its symmetry we use a change preserving
the signed Hermitian form. For a small complex symmetric
matrix $S=S^t$ put
\[
 \mathcal U_S=\begin{pmatrix}1&S\\\bar S&1\end{pmatrix}
 \begin{pmatrix}
 (1-S\bar S)^{-1/2}&0\\0&(1-\bar S S)^{-1/2}
 \end{pmatrix}.
\]
The inverse square roots use the convergent power
series at zero. Let $\mathcal Z=\diag(1,-1)$ on the
doubled space. The columns of the first matrix have
signed products $1-S\bar S$, $0$, $-(1-\bar S S)$,
since $S^*=\bar S$. Thus
$\mathcal U_S^*\mathcal Z\mathcal U_S=\mathcal Z$ and
$\mathcal U_S^{-1}=\mathcal Z\mathcal U_S^*\mathcal Z$.
We use $\mathcal U_S$ from the new variables to the
old. The resulting ordinary blocks have the symmetry
of \eqref{eq:extsystem} and the upper-right block is
\begin{equation}\label{eq:riccati}
 (1-S\bar S)^{-1/2}
 \left(B+A S+S\bar A-i\dot S+S\bar B S\right)
 (1-\bar S S)^{-1/2}.
\end{equation}
To see this, before the two normalizing factors, multiply
the column $\binom S1$ by the doubled generator in
\eqref{eq:doubled} below and pair the result with
$(1,-S)$. The result is $AS+B+S\bar B S+S\bar A$.
Differentiating the column gives the further term
$-i\dot S$. Differentiating its normalizing factor
makes no contribution since $(1,-S)\binom S1=0$.
This proves \eqref{eq:riccati} and explains why
$S\bar B S$ has an $S$ at each end. All changes used
below are locally absolutely continuous. We will
estimate the derivative of the slow coefficients in
time integral norm, leaving the fast derivative in
the equation for $S$.

It remains to check that the spatial and time weights
preserve the useful symmetry to the accuracy in
Lemma~\ref{lem:extenergy}. In the next statement
absolute sums mean \eqref{eq:absrows}. The constants
in the cutoff are chosen well above the maximum size
of a selected frequency.

\begin{lemma}[Bounds for the ordinary block]\label{lem:ordinary}
Let $A=K+A_{\rm b}$ in \eqref{eq:extsystem}, with
$K_{kk}=|k|^2$. Let $S$ be symmetric, supported at both
ends in $|k|\le e^J$. Write $\dot S=F+G$ with $F$
the derivative on the fast phases and with both terms
supported in the same cutoff. Suppose the following
bounds hold for a fixed $m$.
\begin{enumerate}
\item The absolute row and column sums of $S$, both before
and after conjugation by $D_m W'$, are $o(1)$. The same
sums for $F$ are $O(e^{2J})$. In each case the sums on
transitions across different grades with an active endpoint
are $O(e^{-60J})$ in both norms. The sums for $G$ are
small in time integral in both norms.
\item Up to admissible errors, $A_{\rm b},B$ have
polynomial absolute sums in both norms, with changes of
wave vector at most $e^{2J}$ allowing the reflection on
the anomalous entries. Their cross-grade sums with an
active endpoint are $O(e^{-60J})$ in both norms.
\end{enumerate}
Admissible errors in this statement are also assumed
admissible when $D_m W'$ is omitted from their bounds.
Then the ordinary part obtained with $\mathcal U_S$ is
Hermitian before weighting and changes by an admissible
error on conjugation by $D_m W'$. Admissibility of the
numerator in \eqref{eq:riccati} implies admissibility of
the anomalous part.
\end{lemma}
\begin{proof}
Use a tilde for conjugation by the identical weights
on both components. In the original equation the doubled
generator and its free part are
\begin{equation}\label{eq:doubled}
 \mathscr H=
 \begin{pmatrix}A&B\\-\bar B&-\bar A\end{pmatrix},
 \qquad \mathscr K=\diag(K,-K).
\end{equation}
The transformed generator is
$\mathcal U_S^{-1}(\mathscr H\mathcal U_S-i\dot{\mathcal U}_S)$.
The identity $\mathcal U_S^*\mathcal Z\mathcal U_S=\mathcal Z$
and its derivative show that multiplication of this
new generator on the left by $\mathcal Z$ gives a
Hermitian operator, just as for $\mathscr H$. Indeed
$\mathcal U_S^*\mathcal Z\dot{\mathcal U}_S$ is
skew-Hermitian. In particular the ordinary block of
the transformed generator is Hermitian. In estimating the change
on conjugation we keep the logarithmic derivative of
the weights separate, as in Lemma~\ref{lem:extenergy}.

Put $C=\mathcal U_S-1$ and $C'=\mathcal U_S^{-1}-1$.
In the convergent power series for these two matrices
mark one factor at which conjugation makes a difference.
On this factor the change is $O_m(e^{-8J})$ in absolute
sums. Indeed for unequal grades with either endpoint
active this uses both small cross-grade bounds, and
otherwise the time weight has no effect and one uses
the spatial gradient bound. All other factors have
small norm. Thus
\[
 \|\widetilde C-C\|+\|\widetilde {C'}-C'\|=O_m(e^{-8J})
\]
in these sums. The part of $\dot{\mathcal U}_S$ with $F$
marked has size $O(e^{2J})$ and change $O_m(e^{-6J})$,
by the same argument with at most two marked factors.
The part with $G$ has small integral. All the matrices
with the identity removed are supported inside the given
frequency cutoff at both ends. In particular
\[
 \mathcal U_S^{-1}\mathscr K\mathcal U_S-\mathscr K
       =C'\mathscr K+\mathscr K C+C'\mathscr K C
\]
only uses $\mathscr K$ restricted to norm $e^{2J}$.
Its change costs $O_m(e^{-6J})$. For the bounded original
blocks use the same difference estimate with the
polynomial sizes in the hypothesis. For the errors
use the multiplication test of Section~\ref{sec:exterior}
and the two assumed versions of admissibility. This
gives the ordinary conclusion. The normalizing factors
in \eqref{eq:riccati} are power series with the same
multiplication bounds, proving the last assertion.
The absolute row and column estimates imply the
corresponding Hilbert estimates by Cauchy--Schwarz.
\end{proof}

\subsection{Exterior pairs at two nonzero heights}\label{sec:partial}

We first estimate terms which have enough small factors
to use Lemma~\ref{lem:extenergy} directly. The largest
remaining terms have just one high input and at most one
weak input. When both exterior heights are nonzero, such a
term can either be divided by its oscillation frequency or
recognized as a particular geometric interaction. These
two alternatives lead to different estimates. Throughout
this subsection the matrix is the retained Hessian. We
return to the full equation in Section~\ref{sec:exteriorend}.

\subsubsection{Bounds from the number of inputs}

Set aside the integrable diagonal error described
after \eqref{eq:cvar}. For an entry with $k$ high and $q$ weak inputs and
sum $S$ of the $k$ high indices, its slow coefficient
in \eqref{eq:cvar} is bounded by
\begin{equation}\label{eq:extcount}
                  J^C r^k G^q 2^{-S}.
\end{equation}
This is the unweighted coefficient estimate in
Proposition~\ref{prop:oldnf} with the given amplitudes.
Derivatives in old actions cost only polynomial
factors. A term with two transverse inputs at indices
$i,j$ is admissible by time integration. We use the
weighted integral of the factor with the shorter
time scale and the weighted supremum of the other,
which gives
\[
 J^C r^2 2^{-i-j}
       \frac{\min(2^i,2^j)}{gr}\le J^C r/g
\]
for their joint contribution. This handles all anomalous
couplings of two axial vacancies since any non-axial
term has transverse degree at least two.

Every retained anomalous term contains a high input. With a horizontal vacancy
this follows from the purely axial action Hamiltonian
and transverse degree at least two. With two nonzero
heights and no high occurrence, the sum of the two
exterior energies would be at most $J^C P^2$, whereas
both absolute heights are at least $N$.

For an anomalous word with at least one nonzero output
height and largest actual high index $j$, the energy
equation of \eqref{eq:transition} gives
\[
 |r_y|+|s_y|\le J^C N 2^j,\qquad
             l\le j+C\log J
\]
where $r,s$ here denote the two exterior sites and $l$
is the smaller of their grades. Indeed the sum of the
endpoint energies is bounded by $J^C N^2 4^j$, and
a nonzero height of grade at least $l$ has modulus
at least $N2^l$. Since $S\ge j$, division of
\eqref{eq:extcount} by $gr2^{-l}$ costs a factor
at most $J^C/(gr)$ after canceling the index factors.
For $k\ge2$ or $k=1,q\ge2$ the resulting bound is
\begin{equation}\label{eq:fastsmall}
 J^C\left(\frac r g+\frac{G^2}g\right)=o(1)
\end{equation}
with exponential decay. Both terms still decay exponentially
with an additional factor $P^8$, by \eqref{eq:budget}. By the tests after
\eqref{eq:sepweight} these entries are admissible.
They are small \emph{pointwise} compared with $gr2^{-l}$
on equal grades. These arguments also apply to products
with the indicated extra costs whenever their lists
are joined as in \eqref{eq:transition}. In particular
the cancellation of $2^l$ uses only high indices. A weak
amplitude does not have to decay with the level of its
row.

\subsubsection{A bound on an entire exchanged block}
On the exchanged blocks the remaining anomalous entries
include terms as large as the prescribed transfers.
Here we estimate a matrix norm before integrating. Summing
entrywise bounds over all copies could introduce a power
of $J$ in the exponent of the evolution bound.

\begin{proposition}\label{prop:block}
For some fixed $C_X\ge1$ the weighted backward
evolution on each exchanged block satisfies
\eqref{eq:evback} with $D=C_X$. This constant can be
chosen before the retained matrix degree, the number
of copies and the powers in polynomial estimates.
In the absence of transient inputs the large anomalous
terms below are zero.
\end{proposition}
\begin{proof}
Use the original retained equation on the block with
the identity change of variables. The ordinary part is Hermitian
and its change under weighting is admissible by
Section~\ref{sec:exterior}. Indeed the bounded part has
polynomial absolute sums, each transfer has size
$\le e^{2J}$, and a change of grade has a transverse
input giving \eqref{eq:sepweight}. By \eqref{eq:fastsmall}
the anomalous part remains to be estimated only for
$k=1,q\le1$.

\paragraph{Identification of the contributing row.}

Both endpoints here have known high horizontal coordinates.
The high input $h$ has positive sign by
Lemma~\ref{lem:oneactual} and is of comparable scale by
the sum of the two energies. Add the two nominal
endpoints with signs $-1$ to the list of inputs. By
Lemma~\ref{lem:transport} the packet counts are whole,
the probe vector is zero, and the high charge after
substitution is zero. The three high signs so far sum
to $-1$. Each whole packet uses its own weak site and
$q\le1$, so there is precisely one positive whole packet.
Write $e$ for its row component. The actual endpoints
$r,s$ satisfy
\[
 r+s=k_h+(p_e+p_0,0),\qquad
 |r|^2+|s|^2=|k_h|^2+g_e+g_0.
\]
If $\alpha$ is the old harmonic then $p_0=\sum_{k\in F}k\alpha_k$
and $g_0=\sum_{k\in F} k^2\alpha_k-\Delta$, with the
kinetic difference taken as inputs minus outputs.
Move the nominal site of $r$ to the right with sign
minus in the constant equation. The resulting output
has the high horizontal coordinate of $s$. The first
case of Lemma~\ref{lem:constant} forces $p_0=g_0=0$,
including the correction by $\Delta$ in $g_0$.
These equalities allow nonzero $\alpha$, so we keep
the entire old Fourier sum in estimating the coefficient.
Both endpoint heights
have valuations equal to the head index up to a bounded
constant, by the finite cone list and congruence.
Proposition~\ref{prop:twosplit} forces the indicated
head and, since the donors are exterior, precisely the
exchanged pair. In particular the head is nonhorizontal
because a horizontal row has opposite donor heights and their
exchange is already selected.

\paragraph{The operator norm at a fixed pair of positions.}
Apply Lemma~\ref{lem:excoeff} and \eqref{eq:ampreserve}.
For a single Fourier component and either reflection
the modulus of the entry is at most
\[
 \big((1+o(1))|\mathfrak k_e^0|
               +2e^{-bJ/100} K_{n(e)}\big)|u_h(t)|,
\]
where $u_h$ denotes the transverse amplitude before
normalization.
This uses the lower bound on $|W_+(\beta)|$ of
Proposition~\ref{prop:realpackets}. Even with the
polynomial number of components, rows and sites, the
additive error has small integral. Indeed by
\eqref{eq:hightimes} and \eqref{eq:levelunits}, writing
$n=n(e)$ and $n_h=n$ or $n+1$, we have
\[
 \int_0^\infty K_n W_{\ell_h}|u_h|\,dt
 \le J^C K_n A_{n_h} T_{n_h}
 =J^C\tau^{n_h-n}\le J^C,
\]
where $\ell_h$ is the grade at the head. One can do the estimate on the unweighted
matrix since on conjugation the change on unequal grades
with an active endpoint is $O(e^{-60J})$ by
\eqref{eq:sepweight}, an admissible error. Otherwise
the temporal ratio equals one, and the spatial ratio
is $1+O_m(e^{-8J})$.

For main rows with fixed incident positions at donor
level $n$, sum the absolute values over the heads.
Since $A_{n+1}/A_n=\tau/\sqrt2$, the bound for the
principal matrix is entrywise at most
\[
 \frac{4C_f}{T_n} W_{\ell_h}(t)^{-1}
          \sqrt{m_a m_b}\sum_h\pi_{abh} .
\]
Here the grade of the head is independent of the copy,
and $m_a,m_b$ are the numbers of copies at the two
donor positions. Indeed the bound $W_{\ell_h}|Z_h|\le2$
gives $|u_h|\le2 A_{n+1}/(\sqrt{m_h} W_{\ell_h})$,
which cancels the factor $\sqrt{m_h}$ in the sum of
the row coefficients. Also $K_n A_n=1/T_n$. At a
fixed sign assignment the exchanged sites at each
position are in bijection with its copies.
The nonnegative matrix after the scalar factor has
row sums $\sqrt{m_b/m_a}$ and column sums
$\sqrt{m_a/m_b}$ by the two marginals. Its square-sum
operator norm is at most one by Cauchy--Schwarz.
This estimate does not require any equality of the
time phases. Reflection, transposition and restriction
to a submatrix cost at most a fixed factor.

For the auxiliary row $P_i+Q_i$ into its main copy
at level $n$, the multiplier before inserting the head
has size $\mu K_n\sqrt{m_h}$. The normalization of
the head cancels $\sqrt{m_h}$. Thus the absolute
matrix for a fixed position, side ordering and sign
is at most $4\mu W_{\ell_h}^{-1}/T_n$ times a partial
permutation matrix. Indeed each such horizontal coordinate
belongs to just one auxiliary group and one such pair. One can
also sum the three index choices at cost three.
There is no sum of operator norms over the main copies.

\paragraph{Integration over the block.}
In both bounds the remaining integral is
\[
 \frac1{T_n}\int_0^\infty W_{\ell_h}(t)^{-1}\,dt
   =(B_0+1/J)2^{\ell_h-n/2}\le C
\]
by \eqref{eq:heightval}, also when the head is at
level $n+1$. At a fixed level the number
of position and reflection choices is absolute. The
number of levels in the given block is bounded in
terms of the fixed cone alone by Lemma~\ref{lem:exchange}.
Thus the time integral per block is bounded by
$C(1+C_f+\Lambda J)$ for a constant depending only on
the cone and $B_0$. All polynomial losses occurred
on exponentially small errors. Choose $C_X$ larger
than $2C(1+C_f+\Lambda)$ and use Lemma~\ref{lem:extenergy}.
The bound is for a single block, and we will take
the supremum of the backward evolution bounds over
the blocks, without adding their exponents.
\end{proof}

It remains to estimate the complement of these blocks.
There a large anomalous entry must be removed using
its oscillation. The frequency of this oscillation
involves the shifted ordinary diagonals of both endpoints.

\subsubsection{A preliminary scalar rotation}

At a transverse exterior site with horizontal coordinate
$|x|\ge P^{10}$, ordinary entries using only inputs from
$F_+$ are diagonal through retained degree. In fact
the height is unchanged and a nonzero integer displacement
$\delta$ has $|\delta|\le J^CP$ by momentum. The kinetic
difference then includes $2x\delta$ of modulus at least
$2|x|$, while $\delta^2$ and the remaining kinetic terms
cost at most $J^C P^2$. At zero displacement the new
counts vanish individually by the linear assertion of
Lemma~\ref{lem:constant}, since a nonzero whole packet
would include a weak site. Only old harmonics of charge
and momentum zero can remain. At a transverse site with
$x$ a packet position, the same proof works for inputs
from the old sites and probes, since $P\gg J^C R^2$.
In this case the vanishing of the probe counts at
zero displacement follows from \eqref{eq:proberatios}.

At $|x|\ge P^{10}$ evaluate the diagonal just described
at the terminal actions on $F_+$, keeping the actual
old angles. The error has small time integral by the
first estimate of \eqref{eq:axdrift}. A low action
derivative costs at most $J^C(P^{2B_f}+R^{2B'})$, which
is harmless in view of \eqref{eq:budget}. At packet
positions use instead the part with old and probe inputs
alone at $I^\circ$. We retain its difference from the
actual coefficient in the vertical calculation below.

Let $f_x(\phi)$ denote either of these frozen diagonal
corrections at the given height. Each nonconstant
harmonic is separated from zero in the fast old motion
by at least $1/Q$ by Section~\ref{sec:packets}. Write
$\Omega_F^*$ for the terminal old velocities, which
are those of the grid. Solve
\[
  \Omega_F^*\cdot\partial_\phi b_x=f_x-\av{f_x}_\phi,\qquad
                         \av{b_x}_\phi=0 .
\]
The primitive is bounded by $J^C/\langle x\rangle^2$
in absolute Fourier sum by \eqref{eq:matrixgain}.
Replacing the coordinate by $e^{-ib_x}$ times a new
one removes the oscillatory part of the diagonal. The
derivative of $b_x$ through the slow angle offsets is
admissible by the variation bound. The multiplication
is unitary and commutes with all the weights.

In the other entries expand these phases to accuracy
$e^{-30J}$ by retaining a sufficiently large fixed
number of powers. This is possible since $|x|\gtrsim P$
and $P=e^{bJ+o(J)}$. Each added old harmonic has charge
and momentum zero. Its kinetic sum is polynomial, and
the estimates \eqref{eq:transition} and \eqref{eq:extcount}
still hold, including the variations of the slow
coefficients. The omitted terms are admissible also
after weighting, since the scalar rotations preserve
both endpoints.

Write $A=D+A_1$ up to admissible errors. The real diagonal
matrix $D$ contains the free energies with the following
corrections,
\begin{equation}\label{eq:extdiag}
 D_{(x,y)}-x^2-y^2=
 \begin{cases}
   \chi_x(I^*) & y=0,\\
   D(x,y;\mathcal P_+ I^*) & y\ne0,\ |x|\ge P^{10},\\
   D(x,y;I^\circ)& y\ne0,\ x\text{ a packet position},\\
   0&\text{otherwise}.
 \end{cases}
\end{equation}
On the right $D(x,y;\cdot)$ is the scalar mean of
Section~\ref{sec:symbol}, with actions extended by
zero outside the indicated set. The full angle means
can be used by the degree estimates and
Proposition~\ref{prop:oldnf}. At $y=0$ we used the
second estimate of \eqref{eq:axdrift} and the bounded
twist. The following observation explains why we
need just one division at the large coordinates.

\begin{lemma}\label{lem:incident}
Every retained entry of $A_1$ with a transverse endpoint
at $|x|\ge P^{10}$ uses a high input or at least two
weak inputs.
\end{lemma}
\begin{proof}
If there is no high input there can be no change of
height. Even including weak letters, the preceding
kinetic comparison excludes nonzero displacement.
At zero displacement, include the kinetic error in
the old integer. The list of new inputs has zero momentum
and zero kinetic sum by Corollary~\ref{cor:one}.
In particular the packet counts are whole with total
charge zero, the probe net vanishes and the number
of weak occurrences is even. With no weak input the
entry has already been removed or put in $D$.
\end{proof}

\subsubsection{One division on two nonzero heights}
An anomalous entry with one high input $h$, $q\le1$
and two nonzero endpoint heights has both horizontal coordinates
of modulus at least $P^{10}$ by Lemma~\ref{lem:oneactual}.
Let $e^{-i\omega t}$ be the product of its fast
input phases, including the old harmonics. Let $\Delta$
be the full signed integer kinetic difference and
$\alpha$ the old harmonic.
Write $h_{\rm probe}$ for the vector of probe counts.
Call a term resonant in this calculation if
\begin{equation}\label{eq:smalltype}
 \Delta=0,\qquad \alpha=0,\qquad h_{\rm probe}=0,\qquad
              \text{the packet counts are whole}.
\end{equation}
Use this as a classification only, without requiring
the exact frequency difference to be zero. For sites
$a,b$ of the exterior pair the divisor used below is
$\omega-D_a-D_b$.

\begin{lemma}\label{lem:largegap}
Outside \eqref{eq:smalltype} the divisor has modulus at least
$J^{-C}P^{-2}$, if both horizontal coordinates have modulus
at least $P^{10}$ and both heights are nonzero.
\end{lemma}
\begin{proof}
By \eqref{eq:extdiag} the divisor is the sum of
$\Delta$, the old shifts with counts $\alpha$, the
signed probe and packet shifts, the one high shift,
and the two subtracted diagonal corrections. Consider
first
\[
 \Delta+\alpha\cdot\chi_F
     =\Delta+\alpha\cdot b/Q+\rho\sum_{k\in F}\alpha_k .
\]
The finite expansion of the rotations adds only
$O(J^2)$ to the harmonic length, so $|\alpha|_1\le J^3$.
For nonzero old charge use \eqref{eq:grid}, and at zero
charge with $\alpha\ne0$ use the nonintegrality of
$\alpha\cdot b/Q$. Thus either this expression has a
polynomial lower bound or $\Delta=\alpha=0$. All the
remaining shifts are exponentially small.

Next, the probe shifts are fixed at their values at
$I^\circ$. For nonzero probe vector the corresponding
sum is
\[
 \kappa_{\rm old}R^{-2}\sum_i (h_{\rm probe})_i x_i^{-2}
                                  +O(J^C R^{-3}).
\]
Indeed $\kappa_{\rm old}$ is the coefficient of
\eqref{eq:vackappa} at the old actions before the probes
are added. Inserting the probes and adjusting the old
actions costs $O(J^C R^{-2B_r})$ by the twist. This
coefficient is bounded away from zero, and
\eqref{eq:proberatios} gives a lower bound at order
$R^{-2}$, larger than the remaining terms.

Finally at a packet site
\[
        \chi_f(I^*)=\kappa/f^2+
                 O\big(J^C(R^3/P^3+P^{-2B_f}+G^2)\big)
\]
by \eqref{eq:vactrue} at $I^\circ$ and the changes
of actions in Proposition~\ref{prop:fit}. If the
packet counts fail to be whole, item 2 of
Proposition~\ref{prop:realpackets} gives a lower bound
$J^{-C}P^{-2}$ for the leading signed sum. The remainder
is smaller by \eqref{eq:largescales} and \eqref{eq:tiny}.
The high shift is $O(J^C/N^2)$ by
\eqref{eq:markedd} and \eqref{eq:horizontalchange},
and the two exterior corrections cost
$O(J^C P^{-20})$. These comparisons give the assertion
in every case outside \eqref{eq:smalltype}.
\end{proof}

\paragraph{The resonant terms.}
The anomalous input list has charge two. A resonant
term with one positive high input and $q\le1$ therefore
uses one positive whole packet. Since $\Delta=\alpha=0$,
the two endpoints solve \eqref{eq:twosplit} with
exactly the packet moments. Hence $h$ is the designated
head by Proposition~\ref{prop:twosplit}.
Put $j=j_h$. If the smaller output grade $l$ satisfies
$l<j-\lfloor\gamma J\rfloor$, the coefficient divided
by $gr2^{-l}$ is at most
\[
 J^C(G/g)2^{-\lfloor\gamma J\rfloor},
\]
exponentially small by \eqref{eq:budget}. This is
admissible, with the pointwise estimate on equal grades.
Otherwise the same proposition gives either the two
selected donors or the exchanged pair. Neither belongs
to the exterior complement under consideration.

\paragraph{The nonresonant terms.}
For each remaining term define a contribution to the
symmetric matrix $S$ in \eqref{eq:riccati} by
\[
 (S_0)_{ab}(t)=
      \frac{B_{ab}(t)}{\omega-D_a-D_b}
\]
where $B_{ab}(t)$ on the right denotes only this term
including $e^{-i\omega t}$. Sum these contributions,
taking zero elsewhere, to obtain $S_0$. The divisor
is symmetric in $a,b$, hence $S_0^t=S_0$. The bound
for the entry in \eqref{eq:cvar} is at most
$J^C P^2 r2^{-j}G^q$ with $j=j_h$. In particular
$S_0$ is small, and the derivative on the slow
coefficients is small in time integral. If $h$ itself
is horizontal then the two outputs have opposite heights,
so the temporal weights on the two sides agree. Otherwise
a change of grade is paid for by the transverse factor at
$h$ even in the integral of the slow derivative. Since $-i\partial_t e^{-i\omega t}=-\omega e^{-i\omega t}$,
the derivative of the fast phase gives exactly
\[
 B_{\rm nonres}+D S_0+S_0D-i\partial_{\rm fast}S_0=0 .
\]
Using Lemma~\ref{lem:incident} every term of
$A_1 S_0+S_0\bar A_1$ has either at least two high
occurrences or one high and at least two weak ones.
Every term of $S_0\bar B S_0$ has at least three
high occurrences. In each product use the joined list in \eqref{eq:transition},
with the signs dictated by conjugation.
The sum of indices and the number of letters are
counted before cancellation. The additional losses are
at most $J^C P^4$ in \eqref{eq:extcount}.
Hence \eqref{eq:fastsmall} makes these products
admissible at nonzero output height. At two horizontal
outputs a product with $S_0$ at an outer endpoint is
zero. Terms already admissible multiply the small
bounded graph by the multiplication test in
Section~\ref{sec:exterior}.
Thus the single division suffices at these endpoints.

The only remaining possible leading anomalous entries
in the complement have $k=1,q\le1$ and a horizontal
output. By Lemma~\ref{lem:oneactual} they have one
nonhorizontal input $h$ and the two
outputs are
\[
         (\xi_h,0),\qquad(p,NY_h),
\]
where $p$ is in the old interval or at a probe or
packet position. In particular the displayed pair
belongs to the two sets in \eqref{eq:verticalset}.
By Corollary~\ref{cor:vertical} no entry of $S_0$
is incident on the required part of either set, since
a partner in such a pair would have to be horizontal.
The polynomial bound on old coordinates here
includes the enlarged sections used below. This also excludes a mixed path through a
retained $B$ between $S_0$ and the matrix on vertical pairs constructed next.

\subsection{Pairs with one horizontal endpoint}\label{sec:vertical}

The large anomalous entries still to be removed couple
an axial vacancy to a site with a large height and a
small horizontal frequency. Near such a frequency the
ordinary matrix can mix many modes of the same height.
Consequently division by a single scalar is no longer
appropriate. We solve a column equation for the symmetric
matrix in \eqref{eq:riccati}.

Fix an absolute height $N|Y|$ as in \eqref{eq:verticalset}
and a site $(\xi_c,0)\in\mathcal C_Y$. We use $c$ for
this site and also for its nominal transverse class.
Its level index is $j=j_c$. The frequency of the actual
vacancy is $\xi_c^2+\chi_c^*$, where
$\chi_c^*=\chi_{\xi_c}(I^*)$. The reference shift of
its nominal class is $\widehat d_c$. The two possible
vertical frequencies at the other endpoint are $y=\pm NY$.
We will construct a symmetric matrix $S_V$ with entries
$(S_V)_{pc}=(S_V)_{cp}$, using $p$ here as a short
notation for the site $(p,y)\in\mathcal V_Y$ when $y$
is fixed. Each anomalous entry under consideration has
one transverse input of height $y$. In particular it
vanishes when the selected motion is purely axial.

\subsubsection{The time frequencies in a column}

In the column at $c$ we use the part of $\mathcal V_Y$
with $p$ in the old interval or at a probe or packet
position. Write $O$ for the old and probe positions
together and $F_1$ for all packet positions. High
horizontal coordinates in $\mathcal V_Y$ will be
treated by direct estimates. Put
\[
 \lambda(p)=
   \begin{cases}
    \rho &\text{in the old interval},\\
    \Omega_p^*=p^2+\chi_p(I^*) &\text{at a probe or packet position}.
   \end{cases}
\]
The fast frequency of an anomalous entry at $pc$ can
be written
\begin{equation}\label{eq:vertphase}
 \begin{gathered}
       y^2+\xi_c^2+\widehat d_c+\lambda(p)+\ell/Q+\zeta,\\
              \zeta=\sum_v m_v d_v^*+\sum_e\beta_e\nu_e .
 \end{gathered}
\end{equation}
Here $\ell$ is an integer of polynomial size. The
$\beta_e$ are signed whole-packet multiplicities. The
integer vector $m$ on the high sites has zero counts
on auxiliary classes and zero totals at main positions,
summing over reflections. The absolute sums of $m$ and
$\beta$ are bounded by a fixed constant.

To verify this representation subtract a nominal site
of $c$ and one of $(p,y)$ from the input list. At an
old endpoint use the old momentum convention. By
Lemma~\ref{lem:transport}, after accounting for a
possible probe or packet endpoint the probe counts
vanish and the packet counts are whole. If $m^{\rm in}$
is the original high count, then
\[
             m=m^{\rm in}+\sum_e\beta_e[e]-[c],
\]
where $[c]$ denotes one occurrence of the nominal
class and $[e]$ is the signed high list of the row.
Thus $m$ has the stated zero totals. At the level of
shifts \eqref{eq:rowfit} replaces a signed packet sum
exactly by the shifts of $[e]$ plus $\nu_e$. This
leaves $\widehat d_c+\zeta$ together with the shift
at $p$ if $p$ is a probe or packet position.

For the other terms of the frequency, write $\alpha$
for the old harmonic and $\Delta$ for the signed
kinetic difference, inputs minus endpoints. The sum
of the input kinetic energies is $y^2+\xi_c^2+p^2+\Delta$.
The old charge $\sum\alpha_a$ is one at an old endpoint
and zero otherwise by the counts and total charge
two. Thus, with the grid integers $b_a$ of
Section~\ref{sec:packets}, we may take
\[
       \ell=\alpha\cdot b+
           Q\big(\Delta+\mathbf1_{\{p\ {\rm old}\}}p^2\big).
\]
This gives \eqref{eq:vertphase}. The same argument
with signed endpoints for an ordinary step from $p$
to $p'$ at height $y$, with no transverse input, gives
frequency
\begin{equation}\label{eq:vertstep}
                  \lambda(p')-\lambda(p)+\ell'/Q+\zeta'
\end{equation}
with another vector of zero totals in $\zeta'$. The
subtraction includes the actual signed packet endpoint
even if it is a weak site. It follows that multiplying a
column by this ordinary matrix preserves \eqref{eq:vertphase}
with a fixed increase in length of the lists. In every case
\begin{equation}\label{eq:zetabound}
                   |\zeta|\le J^C(N^{-2}+gr).
\end{equation}
Indeed the actual horizontal shifts cancel by the
zero class counts, the transverse shifts are $O(J^C/N^2)$,
and $|\nu_e|\le J^Cgr$.

\subsubsection{The two reference inverses}

Denote by $B_{\cdot c}$ the terms still to be removed
in this column. For each value of $\zeta$ in
\eqref{eq:vertphase}, collect the coefficients at the
indices $(p,\ell)$. Equal physical frequencies with
different labels can be treated separately, since the
equation for this column is linear. Its solutions will
be added after evaluating the exponentials in time. Let $A_{\mathcal V_Y}$ be the ordinary
matrix at the same height $y$ on the low coordinates in
$\mathcal V_Y$, including the free diagonal and retaining
only terms with no high input. At $c$ only the diagonal
vacancy rotation is needed from the axial Hamiltonian.
The linear part of the numerator in \eqref{eq:riccati}
therefore leads to
\begin{equation}\label{eq:columnsolve}
 \big(i\partial_{\rm fast}-(\xi_c^2+\chi_c^*)-
                         A_{\mathcal V_Y}\big)S_{\cdot c}
                              = B_{\cdot c},
\end{equation}
where $i\partial_{\rm fast}$ multiplies an exponential
by its frequency. We will solve this equation to sufficient
accuracy by first taking a direct sum of two reference
matrices.

\paragraph{The old and probe positions.}
In $O$ keep the ordinary matrix evaluated at $I^\circ$,
with the phase offsets frozen at their current values.
At each fixed $\zeta$ the old positions correspond to
$h=0$ in \eqref{eq:smalltags} and $p=n_i$ to
$h=\mathbf e_i$ with zero residual spatial frequency.
Subtracting the two free energies in \eqref{eq:columnsolve}
from \eqref{eq:vertphase} gives exactly the upper
frequency in \eqref{eq:doublefrequency} minus $p^2$,
with common additional scalar
\[
                    \delta_0=\widehat d_c-\chi_c^*+\zeta .
\]
The symbol $p$ in this last subtraction is the actual
horizontal frequency, including the carrier at a probe.
It follows that the reference operator is
$\mathcal M_y+\delta_0{\bf1}$. By \eqref{eq:zetabound}
and \eqref{eq:markedd}, $\widehat d_c$ and $\zeta$
satisfy the bounds needed in Corollary~\ref{cor:verticalshift}.
For $\chi_c^*$ the vacancy estimate at the low actions
and \eqref{eq:horizontalchange} give the same bound,
so $|\delta_0|\le J^C(N^{-2}+gr)$. The phase offsets
are in the neighborhood of \eqref{eq:reducedbound}
by \eqref{eq:budget}. The inverse can mix temporal
indices, old positions and probe indices. It acts at
one value of $\zeta$, which is independent of the
slow offsets. Thus there is no increase in the lengths
of the high or packet lists from this inversion, regardless
of the dimension of $\mathcal M_y$.

\paragraph{The packet positions.}
In $F_1$ take the diagonal of \eqref{eq:extdiag}. After
the same subtraction the divisor is
\[
       \ell/Q+\chi_p(I^*)-D(p,y;I^\circ)+\delta_0 .
\]
At $\ell=0$ this is
\[
 \chi_p(I^\circ)-D(p,y;I^\circ)
                  +O\big(J^C(P^{-2B_f}+N^{-2}+gr)\big).
\]
In fact the change in $\chi_p$ between $I^\circ$ and
$I^*$ costs at most $J^C(P^{-2B_f}+G^2)$ by the twist.
We have $|p|\asymp P$, $|y|\ge N$ and
$|p|+|y|\le e^J$ by the frequency ranges.
The difference at $I^\circ$ is at most $-B/(2p^2)$
by \eqref{eq:generalpacket}, with $B$ the positive
average in \eqref{eq:ABbackground}. All the error
terms are $o(P^{-2})$. At $\ell\ne0$, $1/Q$ dominates
the entire correction. The inverse on these positions
costs at most $J^C P^2$.

\subsubsection{Successive corrections to the column}

Let $\mathcal L_0$ be the direct sum of the two reference
operators just inverted and let $E$ be the remaining
ordinary matrix in $A_{\mathcal V_Y}$. Thus the left
side of \eqref{eq:columnsolve} is $(\mathcal L_0-E)S_{\cdot c}$
up to the previously separated errors. In the bound
\eqref{eq:cvar} on the slow coefficients we have
\begin{equation}\label{eq:vertE}
                             |E|\le J^C P^{-B_f/2}.
\end{equation}
Here and in this calculation we can sum over all the
indices on the finite sections at polynomial cost.

Indeed, on $O$ a difference from the reference matrix
requires either a packet input or a change of the old
or probe radii. Their changes from $I^\circ$ in radius
variables, including total variation, cost at most
$J^C R^{B'}(P^{-2B_f}+G^2)$, since the probe radii
are bounded below by $R^{-B'}$ up to a fixed factor.
The reference already includes the current phase offsets.
On $F_1$ the part with just old and probe inputs is
diagonal before the scalar rotation of
Section~\ref{sec:partial}. After that rotation the
mean at $I^\circ$ is included in $\mathcal L_0$.
The difference has the same bound from the radius
changes. Between distinct low positions with a packet
endpoint an input at a packet position is necessary by
Corollary~\ref{cor:vertical} and its consequence. Each
packet input has size at most $J^C P^{-B_f}$, with
the same bound on its slow variation, since $G\ll P^{-B_f}$.
The scalar phase expansions preserve these bounds.
This proves \eqref{eq:vertE} by \eqref{eq:budget}.

\paragraph{Size of each correction.}
Put $a_j=r2^{-j}$. The original column source has
bound $J^C a_j$ in \eqref{eq:cvar} by \eqref{eq:extcount},
with one transverse weight corresponding to its height
$y$. The integral of the coefficient itself with this
weight is bounded by $J^C a_j 2^j/(gr)=J^C/g$.
For either bound the cost of the inverse of $\mathcal L_0$
is at most $P^3$. On $O$ use the inverse and first phase
derivative estimates of Corollary~\ref{cor:verticalshift}.
The matrix size and the variations of the phase offsets
cost polynomial factors, and $J^C R^{2q_r+10}\ll P^3$
by \eqref{eq:budget}. In the integral of the coefficient
itself only the supremum of the inverse is needed.
All inputs on the column have the same height, so its
time weight commutes with these finite matrices.
On $F_1$ the scalar inverse is independent of the slow
phases and $J^C P^2<P^3$.

For clarity let $b_0=B_{\cdot c}$, and write $s_i$ for
the solution on the current section with source $b_i$.
The successive sources and the column are
\[
   s_i=\mathcal L_0^{-1} b_i,\qquad b_{i+1}=E s_i,\qquad
   (S_V)_{\cdot c}=\sum_{i=0}^{M-1}s_i .
\]
The residual in \eqref{eq:columnsolve} is $-b_M$ apart
from errors at the boundaries of the sections. Each
new source improves both bounds by a factor at most
$J^C P^{3-B_f/2}\le P^{-40}$. In particular
$M=\lceil4/b\rceil+2$ suffices to make the final
source smaller than $e^{-40J}$ in weighted supremum.
Transposition of the column supplies the opposite
entries, since $A=A^*$ and $B=B^t$ give the transposed
equation there. This yields a symmetric $S_V$ with
\begin{equation}\label{eq:vertS}
 [(S_V)_{\cdot c}]_{\mathcal T}\le J^C P^3 a_j,
 \qquad
 \int_0^\infty \mathcal W_{\mathcal T}
                  |(S_V)_{\cdot c}(t)|\,dt\le J^C P^3/g .
\end{equation}
The bounds are summed over labels, with $\mathcal T$
the single transverse occurrence for each label.
In the first inequality the fast exponential is kept
outside the bracket.

\paragraph{Location of the sources.}
Use successively larger old rectangles so that each
source lies in the inner quarter of the next one.
Fixed multiples of $J^D,J^{3D}$ suffice. To see this,
the initial source uses just one high input and an
old harmonic of length $O(J^2)$. At an old position the residual spatial
frequency is the momentum of the old harmonic by the
augmented counts of Lemma~\ref{lem:transport}. Its size
is thus at most $C_F J^2$ up to a fixed factor from
the scalar rotation. An ordinary step with no
high input changes this residual by at most the old
momentum of another such harmonic. A probe or packet
endpoint has zero residual spatial frequency. In the
temporal index, subtracting the kinetic terms included
in $\lambda(p)$ leaves at most the old grid contribution,
the kinetic error and a constant times the square of
the spatial bound. This follows also from the formula
for $\ell$ after \eqref{eq:vertphase} and its signed
version for \eqref{eq:vertstep}. Thus $D>4C_0+\mathcal D+30$
suffices for the initial rectangle and for enlargement
by fixed factors. The number of enlargements is fixed
before $J$ is taken large. The scalar inverses at packet
positions do not enlarge any index.

Extend each section solution by zero. The resulting
boundary errors have arbitrary fixed exponential accuracy
by Corollary~\ref{cor:verticalshift}, with the same
physical section for all the rectangles. In particular
one can take the accuracy high enough to absorb the
finite number of inverse bounds. The matrix $E$ includes
the transfers to each enlarged section. Only the
solution of a reference equation with source in the
inner quarter has been extended by zero, which is why
a localization estimate for that solution suffices.

\subsubsection{Estimates for the remaining products}
Every ordinary entry incident to these columns and
omitted from the calculation, apart from admissible
errors, uses a high input. For a change of height this
follows from momentum. For a transition from a low position to a high
horizontal coordinate in $\mathcal V_Y$ use the leading
horizontal components as in Section~\ref{sec:transport}. The
remaining same-height low entries were all included
in the calculation. There are no ordinary entries
at the horizontal vacancy itself from the pure
axial Hamiltonian except its own rotation.
Consequently these omitted ordinary coefficients
cost at most $J^C r$ with the transverse weights
of their input lists included. The entire retained
anomalous matrix $B$ obeys the same bound, since
each of its terms uses at least one high letter.

Multiplying by $S_V$ on either side now gives a
weighted time integral at most $J^C P^3 r/g$, small
by \eqref{eq:budget}. The remaining factor $S_V$ in
$S_V\bar B S_V$ is bounded. In using the displayed
integral of \eqref{eq:vertS}, the exterior weight
ratio across grades can be paid by the single
transverse input of the column, whose height is
exactly the vertical height in absolute value.
The other matrices have their own crossing bounds. Explicitly
for a term at the column with transverse input of grade $l$,
\[
 \max(W'_L/W'_l,W'_l/W'_L)\le W_l .
\]
Thus the full integral in \eqref{eq:vertS} can be used
without a supremum times the length of the last level.
The derivative falling on the slow coefficients of
$S_V$ also has small weighted integral by its first
estimate. No term of $S_0$ has a vertex on the
vertical lists in use here, even allowing the
enlarged old ranges. There is also a direct bound
for the mixed terms in the numerator of \eqref{eq:riccati}. Denote
the norm after conjugation by $D_m W'$ by $\|\cdot\|_w$.
With the admissible errors already separated, one has
\[
 \int_0^\infty
   \big(\|S_0\bar B S_V\|_w+\|S_V\bar B S_0\|_w\big)\,dt
 \le 2\sup_t\|S_0\|_w\, J^C r\, J^C P^3/g=o(1).
\]
Here the weight is real and is the same on the two
components. This gives the required time integral
bound for every mixed product as well.

\subsubsection{Conclusion of the exterior argument}\label{sec:exteriorend}
The two matrices $S_0$ and $S_V$ together remove the
large anomalous entries off the exchanged blocks. We
combine their estimates with the bounds on those blocks
before restoring the omitted coefficients of the
Hamiltonian. Taking the direct sum first is essential
for the dependence on $J$.

\begin{proposition}\label{prop:exterior}
Under the path assumptions of Section~\ref{sec:exterior},
put $C_*=C_X+10$ for this proposition. For sufficiently
large $J$ the full exterior equation \eqref{eq:extsystem}
has a unique solution bounded in the weighted norm for
every integrable weighted source, and
\begin{equation}\label{eq:extfull}
 \sup_{t\ge0}\|D_m W'v(t)\|_2+
 e^{-2J}\int_0^\infty\|D_m W'v(t)\|_2\,dt
 \le e^{C_*J}\int_0^\infty\|D_m W'f(t)\|_2\,dt .
\end{equation}
The estimate holds on all exterior coordinates of the
lattice $\Z\times N\Z$. For even selected paths it
restricts to the even subspace.
\end{proposition}
\begin{proof}
On the complement of the exchanged blocks use the
preliminary diagonal rotations and $S=S_0+S_V$.
The preceding estimates give admissibility of the
numerator of \eqref{eq:riccati}. We check the ordinary
part by Lemma~\ref{lem:ordinary}. The untransformed
bounded blocks have polynomial absolute sums and each
retained transfer has size at most $e^{2J}$. Every
entry of $S$ has both endpoints in $|k|\le e^J$,
by the sum of energies for $S_0$ and the explicit
section and height lists for $S_V$. The fast derivative
costs at most $e^{2J}$ on the indicated entries by their
frequency formulas. All cross-grade sums with at least
one active endpoint gain $e^{-100J}$, leaving the
required $e^{-60J}$ even after differentiation of the
fast phases. The estimates hold without conjugating
as well, since an actual transverse factor has decayed
by at least the stated amount when grades differ
and one endpoint is active. Slow derivatives have
small integral in either norm. Thus the commutator
of the ordinary part with the weights is admissible
in the sense of that lemma. This also controls the
normalizing factors of $\mathcal U_S$.
Lemma~\ref{lem:extenergy} gives \eqref{eq:evback}
on this complement with $D=0$.

Now take the direct sum with the evolutions of
Proposition~\ref{prop:block}. All are defined on
orthogonal coordinate subspaces in both weighted
and unweighted norms. In particular for the retained
equation the norm of the backward propagator is
bounded by the supremum of their bounds
\[
 M_J e^{-(H(s)-H(t))},\qquad
 H(t)=\tfrac14 h_L(t-t_{\rm last})_+,\qquad
 M_J=C e^{C_X J}.
\]
There is no sum of the growth exponents over blocks.
The original matrix omissions have conjugated norm
at most $e^{-A_*J}$, for any fixed $A_*>C_X+10$
by the choices of the analytic orders with room to
spare. To verify the weights at this particular
accuracy, in the tails use the marked moment bound
of Lemma~\ref{rem:tails} on the input list and old
harmonic. If the endpoints have different grades,
a transverse occurrence has grade no greater than
their minimum. Assign it the needed temporal ratio
and use the weighted supremum of the normalized
transverse input. Its choice costs at most a degree
factor. This does not lose its amplitude scale.
At the bounded degrees the original discarded
kinetic and old Fourier terms are smaller than
any fixed exponential. These arguments give the
required norm by the same absolute sums and include
the entries crossing from one exchanged block to
another. None of the less accurate errors used
\emph{within} a block is included here.

\paragraph{Restoration of the omitted entries.}
Let $K(t,s)$ be the norm of the exact backward propagator
from $s$ to $t$, with the weights taken at their respective
times. Variation of constants gives
\[
 \begin{aligned}
 e^{H(s)-H(t)}K(t,s)
 &\le M_J+ M_J e^{-A_*J}\int_t^s e^{H(s)-H(v)}K(v,s)\,dv .
 \end{aligned}
\]
This follows from $H(s)-H(v)+H(v)-H(t)=H(s)-H(t)$.
The estimate is on arbitrary finite intervals in the
free interaction representation, with bounded perturbations.
By Gronwall's inequality the exact
backward propagator is bounded by
\[
 M_J\exp\big(-(H(s)-H(t))
                     +M_J e^{-A_*J}(s-t)\big)
 \le 2M_J e^{-(H(s)-H(t))/2}
\]
for large $J$, since $t_{\rm last}\le e^J$ and
$h_L\ge e^{-J}$. The correction to the
exponent before the last activation is at most
$M_J e^{-A_*J}t_{\rm last}=o(1)$, and afterwards
$M_J e^{-A_*J}\le h_L/8$. Integrating from zero at finite final times and taking
the limit therefore gives the solution as in
Lemma~\ref{lem:extenergy}. The
exponential bound gives both uniqueness of the bounded
weighted solution and \eqref{eq:extfull}, using
$t_{\rm last}+8/h_L\le9e^J$ for the time integral
of the kernel at fixed $s$. Evenness follows from
the uniqueness and reflection of the original equation.
\end{proof}

\section{Construction of exact solutions}\label{sec:construction}

We return to the two requirements of the extension
hypothesis in Section~\ref{sec:iter} that concern the
end of a transfer. The selected and exterior equations
must have a common solution on the whole positive
half-line. Its limiting axial motion must also have a
linear inverse at every choice of its phases, to allow
a later transfer to be attached. The linear inverse
can be analyzed before the exact solution is known.
Only the moduli at the end of the transfer will enter
that analysis.

\subsection{The terminal torus and its linear equation}\label{sec:terminal}

\paragraph{The weak coordinates.}
Write $\mathfrak k_e=\mathfrak k_e(\mathbf a)$ for the
Fourier coefficient of the desired head multiplier $k$
in \eqref{eq:rowfield} on a specified row component,
including its normalization factors and the variations
of the controls $\mathbf a$ of
Proposition~\ref{prop:control}. Thus
$\mathfrak k_e(0)=\mathfrak k_e^0$ in \eqref{eq:ampreserve}.
In the rotating frames the contribution of
\eqref{eq:rowterm} to the head multiplier is
\begin{equation}\label{eq:headcoefficient}
 -i C_\beta(I_+) \overline{\widetilde z^\beta}\,e^{i\nu_e t},
\end{equation}
where a tilde denotes a Cartesian coordinate with its
rotation removed. Indeed Hamilton's equation gives the
factor $-i$. The frequency in the exponential is the
head frequency minus the donor frequencies plus the
signed packet frequency. Its kinetic terms cancel by
\eqref{eq:fitnear} and \eqref{eq:rowmoments}, and the
remaining sum is $\nu_e$ by \eqref{eq:rowfit}.

Use the reference radii $\sqrt{I_f^+}$ and initial
phase zero at the strong sites. If $f_w$ is the weak
site of this component, define its initial value
$b_e=b_e(\mathbf a)$ by
\begin{equation}\label{eq:weakchoice}
 \overline{b_e}=
     \frac{i\,\mathfrak k_e(\mathbf a)}
          {2P^{-(D_*-1)}W_+(\beta)
                         \prod_{f\in e,\ f\ne f_w}\sqrt{I_f^+}} .
\end{equation}
This solves the leading equation obtained from
\eqref{eq:headcoefficient} by \eqref{eq:actualrow},
since the weak sign in $\beta$ is positive. It also
gives $b_e=0$ at a zero coefficient without choosing
an angle. By Proposition~\ref{prop:realpackets} the
denominator has modulus at least a fixed multiple of
$P^{-(B_f+1)(D_*-1)}$. Each $\mathfrak k_e$ is affine
over the reals in the controls and, with its first
derivatives, has size at most $J^C K_{n(e)}$ on the
unit control ball. Since $n(e)\le n_e$ we obtain
\[
                 |b_e|+\|\partial_{\mathbf a}b_e\|\le J^C L_e
\]
with \eqref{eq:weakradius}. This calculation is the
reason for the scale on the weak inputs.

The signs in \eqref{eq:headcoefficient} also determine
the exchange of actions with the axis. Let $M_e$ be the monomial preceding the complex
conjugate in \eqref{eq:rowterm}, including its coefficient.
If $\Phi=2\Rea(-i M_e)$, the rates from this term and
its conjugate are
\[
    (\dot I_{a_1},\dot I_{a_2},\dot I_h)=(-\Phi,-\Phi,\Phi),
          \qquad \dot I_f=s_f\Phi\quad(f\in e).
\]
In fact a conjugated occurrence gives $\Phi$ in
$2\Rea(-i\bar z\,\partial_{\bar z}\HH)$ and an
unconjugated one gives $-\Phi$. All balanced pairs
cancel, including those in the coefficient.
Thus charge one and the two identities of \eqref{eq:fitnear}
give zero total rate for mass, momentum and free kinetic
energy on this row in these coordinates. The actual axial rates of these rows will therefore
be included when we solve the system with prescribed
limits of the actions.

\paragraph{Terminal radii.}
Suppose the following estimates hold for some fixed
$\epsilon_0>0$.
On each horizontal class the modulus in the normalized
variables is within $e^{-\epsilon_0J}$ of $d_n$. On the
weak letters the difference from $|b_e|$ is at most
$e^{-\epsilon_0J}L_e$. The controls in \eqref{eq:weakchoice} have size at most
$e^{-\epsilon_0J}$. The actions are fitted as in
Proposition~\ref{prop:fit}. Write $\mathscr T_*$ for
the full phase torus of these axial actions, viewed
in the physical equation. Coordinates of radius zero
may be omitted when describing the torus.

\begin{proposition}[The linear inverse at arbitrary phases]\label{prop:terminal}
For sufficiently large $J$, the linear hypothesis in
Section~\ref{sec:tube} holds on $\mathscr T_*$, with
\[
 \lambda_l=\frac{J}{10}gr2^{-l}.
\]
The observation ranks are finite and the representing
vectors are uniformly smooth for fixed $J$. This is a
statement on all blocks of $\Z\times N\Z$, with no
reflection condition on variations. No inverse on heights
outside $N\Z$ is asserted or used.
\end{proposition}
\begin{proof}
We treat the axial block directly and analyze the
remaining blocks in the coordinates of the normal
form. All estimates are uniform in the starting time
$b$ of \eqref{eq:cut} and in the phases.

\paragraph{The axial block.}
Use the axial chart. Its
linearization and inverse are bounded on Fourier square
sums on this torus, by the ordered absolute series with
one varied input. The axial flow is a list of rotations
whose speeds depend only on actions. Its differential
has norm at most $C_J(1+|t-t'|)$ in both directions.
Indeed the action variations are constant and the
derivative of each phase over the interval is its length
times a bounded twist applied to those variations. The
ungauged common frequency has the same property. If $V(t,s)$ is the linear evolution, the solution is
\[
             w(t)=-\int_t^\infty V(t,s) f(s)\,ds.
\]
After insertion of the weight in \eqref{eq:linhyp} the
kernel has norm at most $C_J(1+s-t)e^{-\lambda_L(s-t)}$
for $s\ge t$. This is integrable and tends to zero
as $s\to\infty$. The same formula and bound apply on
the whole line, and give uniqueness by sending the
final time to infinity. We use no observation at height
zero.

\paragraph{Exterior sites at nonzero height.}
At a nonzero absolute height work first in the gauged
variables, since a transverse variation does not vary
the mass to first order. Use the derivatives of both
canonical reductions along the axial motion. They preserve
each absolute height block and are uniformly bounded and
invertible in square sums for fixed $J$ by the ordered
coefficient estimates. Apart from arbitrarily small
truncation errors the selected and exterior blocks
separate by Proposition~\ref{prop:oldnf}. Indeed a
quadratic term between the two blocks at this axial
state would contain a single exterior factor.

On the exterior block there are no transient inputs.
Every ordinary entry preserves the signed height and
every anomalous pair has opposite heights. Thus the
preceding exterior analysis now has a stronger conclusion
with uniform bounds on the \emph{entire} time line.
Here are the precise reductions used in making the
comparison.
\begin{enumerate}
\item The terms of Section~\ref{sec:vertical} vanish. On an exchanged
block every exceptional entry in the proof of
Proposition~\ref{prop:block} requires a nonhorizontal
head. Thus all the anomalous entries satisfy the
pointwise bound \eqref{eq:fastsmall} times $gr2^{-l}$.
There is no exponential growth factor from that proof.
\item On the complement use the preliminary rotations
and $S_0$ of Section~\ref{sec:partial}. Every input product is
a constant times a single exponential and the phase
offsets are constant. There are no slow derivative
errors. The estimates of Section~\ref{sec:partial} for the
terms not removed at equal grades were pointwise,
with a factor $gr2^{-l}$ times an exponentially small
quantity. They therefore hold at every real time.
This includes the whole-packet terms with
$l<j-\lfloor\gamma J\rfloor$ and all the remaining
products in \eqref{eq:riccati}.
\end{enumerate}
These statements on the terminal torus follow directly
from the estimates just listed. They require neither the
local phase condition in Proposition~\ref{prop:reducedprobe}
nor the bound \eqref{eq:ampreserve}, since only the polynomial
bounds on low and horizontal normalized radii enter when
the transient inputs vanish. All preliminary changes have
bounded norm and inverse uniformly in these phases and
large $J$. The discarded errors are much smaller than
the least rate and can be included after taking the
orthogonal sum. On one absolute height the time weight is a scalar.
The Hermitian part therefore contributes zero to the
derivative of the square sum after weighting. As in
Lemma~\ref{lem:extenergy}, now with a positive rate
$\lambda_l$ throughout, the weighted backward kernel
is bounded by $Ce^{-\lambda_l(s-t)/2}$ for $s\ge t$.
Its integral is at most $2C/\lambda_l$, giving the
source bound on both time domains with no observation.

\paragraph{The leading terms on the selected sites.}
For the selected transverse block use the rotations with
shifts $\widehat d_v$. We verify the size of the discarded
couplings relative to $gr2^{-l}$. A surviving quadratic
entry uses exactly two transverse letters and otherwise
horizontal and low letters. The two transverse letters have equal
absolute heights, hence both indices are $l+O(1)$.
Away from the single ordinary diagonal \eqref{eq:score}
gives $S_0\ge3l-O(\log^2 J)$. Removing the two
transverse inputs from the majorant in \eqref{eq:monomial}
leaves the coefficient bound
\[
 e^{o(J)} r^{k-2}G^q 2^{-l}.
\]
At $k=4,q=0$ the ratio to $gr2^{-l}$ is
$e^{o(J)}r/g$, and for $k+q\ge6$ it is bounded by
$e^{o(J)}G^4/(gr)$. Both are exponentially small. Indeed
$G/g\le e^{dJ/100}$ gives
$G^4/(gr)\le\exp\{(-2\theta+3.04d)J\}$.
There is no further case with two transverse letters,
$k=2$ and $q=2$, off the ordinary diagonal, by
Lemma~\ref{lem:index}. These estimates use bounded
normalized terminal amplitudes up to polynomial
factors.
For a single diagonal pair with extra high or weak
letters use \eqref{eq:diagspecial} after deleting the
two transverse inputs. The bound is then
$J^C N^{-2}4^{-l}(rN)^{k-2}(GP)^q$, with $k-2+q\ge2$,
again smaller by an exponential factor by \eqref{eq:diagmax}.
For the balanced low diagonal alone use the angle-mean
assertion in Proposition~\ref{prop:oldnf} and
Proposition~\ref{prop:diagonal}. Its difference from
$\widehat d_v$ has size at most $J^C P^2 G^2/(N^2 4^l)$
plus the truncation errors. Indeed the coefficient is
the scalar mean at $\mathcal P_+ I^*$ and
$\widehat d_v$ is its value at $I^+$. The action
difference is at most $J^C G^2$ and the derivative
in \eqref{eq:markedd} costs at most
$C P^2/\langle\xi_v\rangle^2$. The bounds have room
for summation over the polynomial number of selected
coordinates.

Thus the only principal entries are $k=3,q=1$ rows with
a horizontal head. Each such row has a constant component
$\nu_e=0$ of normalized strength $\mu$ in \eqref{eq:private}.
After rotation this gives a constant with arbitrary
phase. The amplitude differs from the reference by an
exponentially small relative error, using
Proposition~\ref{prop:rowconstant}, the weak-radius
assumption and the calibration bound on the strong
radii. In detail the product of strong radii has relative
change $O(J^C P^{2B_f}G^2)$ from the one in
\eqref{eq:weakchoice}. An error $e^{-\epsilon_0J}L_e$
in the weak modulus contributes at most
$J^C e^{-\epsilon_0J}K_{n(e)}$ to the multiplier, and
the coefficient error is relatively $O(P^{-1/2})$.
Every nonconstant component is linear in the controls
at the reference prescription. There are polynomially
many such components, so their total normalized
strength is exponentially small. The errors in physical time are therefore
$O(e^{-\epsilon'J} gr2^{-l})$ for some $\epsilon'>0$. The same bounds apply in
the original amplitudes. In fact on the principal
rows both transverse sites have normalization
$A_n/\sqrt{3m_s}$, and the other matrix errors
were estimated directly after removing the two
transverse letters.

\paragraph{The two height signs.}
Using phase rotations on the three diagonal components
of each triangle, remove all three constant phases.
This is possible because the three sums
$\theta_1+\theta_2,\theta_1+\theta_3,\theta_2+\theta_3$
are independent. The same rotations work for both
height signs. In fact, for an edge with prescribed
angle $\alpha_{ij}$ the real lifts can be chosen by
$\theta_i=(\alpha_{ij}+\alpha_{ik}-\alpha_{jk})/2$
for distinct $i,j,k$. The two height assignments of a
horizontal edge use the same scalar, by reflection of
the Hamiltonian at this axial state. Different triangles
do not share diagonal sites. No choice of continuous
phase lifts over the full torus is required.

The main modes have zero reference generator in this
frame. On one triangle of either side the leading
equation for the two signs is
\[
 \dot P^+=-\frac{\mu d_n}{T_n}C\,\overline{P^-},
 \qquad
 \dot P^-=-\frac{\mu d_n}{T_n}C\,\overline{P^+},
\]
with $C$ the symmetric matrix of off-diagonals $1/2$
and zero diagonal. In these equations $P^\pm$ denote the three
variations at the two height signs, also for a triangle
of $Q$ sites. All members have the same normalization.
The even combination $P^++P^-$ has the real linear
generator $z\mapsto-(\mu d_n/T_n)C\bar z$ and the odd
combination $P^+-P^-$ has its negative. On real and
imaginary parts these are opposite multiples of $C$,
whose eigenvalues are $1,-1/2,-1/2$. The changes of scale
in \eqref{eq:private} are constant on each of these
triples and hence give the same matrix in the unscaled
square sum. Thus all the absolute eigenvalues on the
triples are at least $\mu d_n/(2T_n)\ge10\lambda_l$. This holds uniformly
in $n$ since $2^{l-n/2}\ge 1/\sqrt2$ and
$\mu d_n\ge \Lambda d_* J\ge100J$.

\paragraph{Observations and inversion.}
Multiplying the unknown by $e^{\lambda_l(t-b)}$
adds $\lambda_l$ to the real generator. On the
triangles write $H$ for the resulting constant matrix
and $P_-,P_+$ for its negative and positive spectral
projections. Include the main modes in $P_+$, since
their original generator is zero. The projections are
orthogonal in the real square sum after the unitary
rotations and the normalized even and odd decomposition.
In particular, increasing the number of copies does not
decrease the distance of the spectrum from zero or
increase the norms of the projections.
In specifying an observation for the weighted variable
$u$ at $b$ we prescribe $P_-u(b)=e$, in an orthonormal
basis of its range. For the weighted source $f_1$
the inverse for this leading matrix is
\begin{equation}\label{eq:stableformula}
\begin{aligned}
 P_-u(t)&=e^{(t-b)H}e+
                  \int_b^t e^{(t-v)H} P_- f_1(v)\,dv,\\
 P_+u(t)&=-\int_t^\infty e^{(t-v)H} P_+ f_1(v)\,dv .
\end{aligned}
\end{equation}
On the whole line omit the initial term and take
the lower limit $-\infty$ in the first integral.
The kernels on their respective subspaces have
norm at most $e^{-\lambda_l|t-v|}$. This proves
the uniform bound $C/\lambda_l$ on the source, a
bounded observation cost, and uniqueness in weighted
supremum norm.

All the errors in the selected block have operator
norm exponentially small relative to $\lambda_l$.
The remaining coupling to the exterior block and
the other truncation errors can be taken much
smaller than $\min_l\lambda_l$, since the analytic
degrees are free. Apply the direct sum of the two
inverses to the error terms, with zero observation
for each correction. This operator has norm less
than $1/2$ for large $J$, so its Neumann series
gives the exact inverse with the same observations.
It works for any $b$ and on either time domain.

Pull the observations back to the physical variables
by the inverse coordinate derivatives at time $b$.
Only the finitely many absolute heights of the diagonal
classes are observed. At a fixed output of one of
these derivatives, momentum bounds any power of the
input frequency by moments of the other, axial inputs
and the fixed output. The ordered series and the old
angle strip permit all these moments, uniformly over
the smooth finite torus for fixed $J$. In particular
the row representing each observation is smooth, as
can also be seen by taking two extra moments and
summing its squared coefficients. The scalar mass gauge
at nonzero height is unitary. This gives all assertions
of \eqref{eq:cut}--\eqref{eq:linhyp}.
\end{proof}

\subsection{A coupled half-line problem}\label{sec:fixed}

We now construct the trajectory approaching a torus
of the preceding kind. There are two reasons to determine
the whole trajectory at once. First, the frequency identity
of each horizontal row uses the \emph{limiting} action of
its head. Second, while the frequencies vary continuously
with the actions, the corresponding exponentials can be
far apart over an infinite time interval. We will use a
fixed point on a compact set of trial paths. Its topology
sees convergence on compact time intervals, and its
bounds control the limits at infinity. The exterior
solution will first be determined uniquely from each
trial path. Thus the compactness argument will involve
only finitely many functions of time at a given $J$.

\subsubsection{The set of trial paths}

Fix $m\ge4$ and take $M_0=20(m+10)$ and $B_0=30$ in
Section~\ref{sec:controlled}.
Use a common period greater than
$20(B_0+1)$ for the trigonometric approximations in their
respective local times. Put
\[
 E_*=1000(m+C_X+10),\qquad
 \epsilon_1=e^{-bJ/20},\qquad
 \epsilon_2=e^{-dJ/4}.
\]
The constant $C_X$ is given by Proposition~\ref{prop:block}.
Choose the degree in Lemma~\ref{rem:tails} for accuracy
$e^{-4E_*J}$ on the original nonlinear remainders at
the selected amplitudes, including the moments and fixed
number of derivatives used below. This accuracy applies
in particular to the entries coupling exchanged blocks
to their complement. Within each block we use the
accuracy proved for that block in Section~\ref{sec:outside}.

We work in the even variables of Section~\ref{sec:controlled}.
Integrals without limits in this subsection run from
zero to infinity. The unknowns of the fixed point are
the corrections and parameters specified below.
\begin{enumerate}
\item The high path is $Z^0+v$ with
$\|v\|_{\rm sol}\le\epsilon_1$. The vector of controls
$\mathbf a$ has maximum modulus at most $\epsilon_1$
in the real subspace used in Proposition~\ref{prop:control}.
The main and horizontal corrections start at zero.
Impose also
$\int W_L^{1/4}|\dot v_H|\le1$ on each horizontal correction.
\item For the weak Cartesian envelopes take
$b_e(\mathbf a)+L_e \eta_e(t)$ with $\eta_e(0)=0$ and
\[
 \sup |\eta_e|+\int W_L^{1/4}|\dot \eta_e|\le\epsilon_2 .
\]
Here $b_e$ is given by \eqref{eq:weakchoice}. In
particular its dependence on $\mathbf a$ is affine
over the reals.
\item Use real phase offsets $\varphi_p(0)=0$ from
the initial phases in the frames of the terminal velocities,
for all old, probe and strong sites. The old and probe
initial phases are those used in selecting the probes.
The strong initial phases vanish. Require
$\sup|\varphi_p|+\int W_L^{1/4}|\dot\varphi_p|
\le\epsilon_2$.
\item Use auxiliary real action differences $J_p(t)$ for
every selected axial coordinate, including the horizontal
and weak sites. The subscript in $J_p$ distinguishes these
variables from the integer depth $J$. Require, with
$\|\cdot\|_1$ the sum on this finite set,
\begin{equation}\label{eq:jpbox}
 \sup_t\|J_\cdot(t)\|_1+\int\|\dot J_\cdot(t)\|_1\,dt
        \le r^2 e^{dJ/4},\qquad
 \int W_L^{1/4}\|J_\cdot(t)\|_1\,dt\le\epsilon_2 .
\end{equation}
\end{enumerate}
We impose a common finite Lipschitz bound, depending on
$J$, on all time-dependent corrections. The estimates
below will determine how large to take it. The conditions
are convex and include the zero corrections and zero
controls. Use the topology of uniform convergence on
compact intervals and the ordinary topology on the
parameters. The set is compact. Indeed the uniform bounds
and equicontinuity on every compact interval give a
subsequence converging there by Arzel\`a--Ascoli, and
a diagonal choice works on all compact intervals.
The limit satisfies the same Lipschitz bound. To see
that weighted variation bounds also pass to the limit,
on a compact interval write the integral of a continuous
positive weight times $|\dot v|$ as the supremum of
\[
       \sum_i \big(\inf_{[t_{i-1},t_i]} w\big)
                                  |v(t_i)-v(t_{i-1})|
\]
over partitions, where $w$ is that weight. This follows
from the formula for variation on subintervals and
uniform continuity of $w$ by refinement. Each sum is
continuous in the chosen topology, proving lower
semicontinuity. The supremum and integral bounds are
also lower semicontinuous, by first restricting to
finite intervals. These arguments prove compactness
including all the constraints in \eqref{eq:controlnorms}.

At fixed $J$ the limiting weak and horizontal values
are continuous functions on the trial set. In fact
\[
 \begin{aligned}
  |\eta_e(\infty)-\eta_e(T)|&\le\epsilon_2 W_L(T)^{-1/4},\\
  |v_H(\infty)-v_H(T)|&\le W_L(T)^{-1/4}.
 \end{aligned}
\]
The reference horizontal components are constant after
a fixed time for this $J$, and $W_L(T)$ tends to infinity.
The terminal values are thus uniform limits of continuous
evaluations on this set.

\paragraph{Reconstruction and the auxiliary actions.}
From the limits of the high horizontal and weak coordinates
compute their actual terminal actions by the normalization
and squared modulus. Use Proposition~\ref{prop:fit} to obtain
the other terminal actions $I^*$ and the velocities.
Indeed the limits just estimated satisfy
\eqref{eq:allowed} by the high normalizations and
\eqref{eq:weakchoice}. Undo the rotations on the scaled
high coordinates and on the weak coordinates using
the resulting frequencies. On the other selected axial
sites $p\in F_+$ use
\begin{equation}\label{eq:positivereconstruct}
      z_p(t)=\sqrt{I_p^*+J_p(t)}
            \exp\big(-i(\phi_{p,0}+\Omega_p^*t+\varphi_p(t))\big),
              \qquad\Omega_p^*=p^2+\chi_p(I^*).
\end{equation}
The phases $\phi_{p,0}$ were specified above. The
actions under the square roots stay positive, since
$r^2 e^{dJ/4}$ is much smaller than the reference
probe and strong actions and the old support is fixed.
Denote the actual reconstructed selected coordinates by
$z_{\rm sel}$, using also this notation for their transverse
part. In evaluating the rotation from the purely axial
Hamiltonian we will use
\begin{equation}\label{eq:auxactions}
 I^{\rm a}(t)=I^*+J_\cdot(t).
\end{equation}
This differs from the reconstructed actions possibly only
on the weak and high horizontal sites. The analytic action
series allows small signed values on those sites during the
iteration. In every term of the transverse Hamiltonian
use the actual reconstructed coordinates. The purpose
of the auxiliary list is to have a small
integral of the frequency error while keeping the
trial conditions convex. It will agree with the
reconstructed actions at a fixed point.

\subsubsection{The exterior solution for a trial path}

Write $v_{\rm out}$ for all the exterior coordinates,
including those on the axis. We solve their equation
by applying Proposition~\ref{prop:exterior} with the norm
\[
        \mathcal X(v_{\rm out})=\sup_t\|D_m W'v_{\rm out}(t)\|_2.
\]
Use the exact exterior linearization at $z_{\rm sel}$
and zero exterior input, with just the substitution
$\chi_x(I^{\rm a})$ for the pure axial vacancy shift.
Denote the actual selected axial actions by $I(t)$.
By \eqref{eq:positivereconstruct} and \eqref{eq:auxactions},
\[
       \mathcal P_+(I-I^*)=\mathcal P_+J_\cdot,\qquad
                       I^{\rm a}-I^*=J_\cdot .
\]
Thus \eqref{eq:jpbox} supplies both integrals in
\eqref{eq:axdrift}. On $F_+$ the action variations
are at most $r^2 e^{dJ/4}$, and the changes from $I^+$
are at most $J^C G^2$ including the adjustments from
Proposition~\ref{prop:fit}. Dividing their variations
by the positive action scales gives the required bounds
for the normalized radii as well. The high components
of $Z^0$ have the weighted bounds of \eqref{eq:hightimes}
and the weighted variations by \eqref{eq:mainpulse},
\eqref{eq:pulse} and the two cutoffs. In particular
their diagonal components vanish wherever $G_n>1$,
and their nonhorizontal components vanish before
the late weights increase. Adding $v$ leaves
$\sup_t W_l|Z_v|\le2$ at each transverse site and
gives all the other path bounds of Section~\ref{sec:exterior}.

To check \eqref{eq:ampreserve}, multiply the modulus
in \eqref{eq:weakchoice} by the strong reference radii
and the leading coefficient. The result is the desired
$|\mathfrak k_e(\mathbf a)|$. Its difference from
$|\mathfrak k_e^0|$ is at most
$J^C\epsilon_1 K_{n(e)}$. The product of the strong
radii changes by a relative $O(J^C P^{2B_f}G^2)$,
and the change $L_e\eta_e$ of the weak variable
contributes at most $J^C\epsilon_2 K_{n(e)}$ to the
multiplier. Here we used $0\le n_e-n(e)\le1$.
Since
\[
          J^C(\epsilon_1+P^{2B_f}G^2+\epsilon_2)
                                         =o(e^{-bJ/100}),
\]
the bound holds for every trial path.

The exterior equation has the form \eqref{eq:extsystem}
with a source $f_0$ at zero exterior input and an additional
source $\mathcal R_{\rm out}(v_{\rm out})$ vanishing to
second order there. In this remainder we use the original
nonlinearities at the reconstructed variables. In particular
the pure axial equation at an exterior site $x$ includes
the nonlinear contribution
\[
 \big(\chi_x(I+I_{\rm out})-\chi_x(I)\big)(v_{\rm out})_x
\]
on the right of the equation for $i\partial_t$, where
$I_{\rm out}$ denotes the list of exterior axial actions.
Only the linear term uses $\chi_x(I^{\rm a})$. This
specifies the equation for every trial path even before
the two action lists agree.

\begin{lemma}\label{lem:extnonlinear}
For each path in the set there is a solution of the exterior
equation with $\mathcal X\le e^{-E_*J}$, unique in this
ball. It depends continuously on the paths locally in
time in the $D_m$ norm, for fixed $J$. It obeys
\begin{equation}\label{eq:extone}
 \int_0^\infty\|D_m W' v_{\rm out}\|_2\,dt
                  \le e^{2J}e^{-E_*J}.
\end{equation}
It is even under height reflection.
\end{lemma}
\begin{proof}
The two sources are small for different reasons.
The source $f_0$ comes from Hamiltonian terms with
exactly one exterior factor, removed through the
retained degree in Proposition~\ref{prop:oldnf}.
Every such forcing term has at least one selected
transverse input, since the purely axial terms are
action rotations. Choose a transverse input of least
grade $l$. It carries the output time weight, because
$W'_l\le W_l$ and the output grade is at least $l$.
In normalized coordinates that input has weighted
time integral at most $J^C e^J$ by \eqref{eq:hightimes}.
This choice costs at most a degree factor in the
absolute series of Lemma~\ref{rem:tails} and retains
its small amplitude. With the accuracy $e^{-4E_*J}$
including the spatial moment we therefore get
\begin{equation}\label{eq:extsource}
                \int_0^\infty\|D_m W'f_0(t)\|_2\,dt\le e^{-3E_*J}.
\end{equation}

\paragraph{The terms with at least two exterior inputs.}
Cauchy--Schwarz gives
\begin{equation}\label{eq:squareabsolute}
        \|f\|_{\ell^1}\le
         \left(\sum_{k\in\Z^2}(1+|k|^2/Z_*^2)^{-m}\right)^{1/2}
                    \|D_m f\|_2\le C_m Z_*\|D_m f\|_2,
\end{equation}
by summing in annuli of radii $2^j Z_*$ outside $Z_*$.
We have enlarged the spatial sum to the full lattice,
so the constant is independent of $N$. In a momentum convolution the output spatial
weight costs at most a polynomial in the degree times
the sum of input weights, since
$|k|\le\sum |k_a|$ when all input frequencies are
listed. An old harmonic $\alpha$ in place of the old
inputs adds at most $C_F|\alpha|_1$ to this bound.
In the absolute series assign
the square sum to a weighted exterior input and absolute
sums to the others. If the largest spatial weight falls
on the selected or old inputs, use their weighted
absolute sums, which are bounded on the
selected frequencies. The old harmonic loss is
polynomial on a smaller width. This is Young's inequality,
and the same proof applies to the absolute coefficient
series of the analytic maps. For time weights the output
uses only a single factor of the fastest weight by the
valuation inequality. Since there are at least two exterior
inputs we save a factor $(W'_L)^{-1}$ from another one.
The derivative with respect to an exterior input uses the
same estimate with the difference measured in $\mathcal X$.
Consequently for $\mathcal X(v),\mathcal X(w)\le u\le e^{-E_*J}$
and large $J$,
\begin{equation}\label{eq:extremainder}
\begin{aligned}
 \int_0^\infty\|D_mW'\mathcal R_{\rm out}(v)\|_2\,dt
                    &\le e^{40J}u^2,\\
 \int_0^\infty\|D_mW'(\mathcal R_{\rm out}(v)-\mathcal R_{\rm out}(w))\|_2\,dt
                    &\le e^{40J}u\,\mathcal X(v-w).
\end{aligned}
\end{equation}
Indeed two factors of $C_m Z_*$ suffice outside the
convergent geometric series. In time we use
\[
          \int_0^\infty(W'_L)^{-1}\,dt
             =(B_1+1/J)\frac{2^L}{gr}\le e^{2J}.
\]
For instance in a homogeneous term with $h$ new letters,
choose two exterior inputs, and give one of the factors
an $\ell^2$ norm in the spatial convolution. The remaining
$h-2$ factors contribute at most $(C_m e^{-cJ})^{h-2}$
after summing in the new letters, since also
$C_m Z_* u\le e^{-cJ}$. The $h$ choices of a spatial
moment and the choices of exterior inputs cost polynomial
factors in $h$. Thus the polynomial radius in
\eqref{eq:carttail} is harmless. The same estimates apply to the axial
action remainder by its analytic series.

\paragraph{Contraction and dependence on the path.}
Apply the inverse in \eqref{eq:extfull} to
$f_0+\mathcal R_{\rm out}(v)$ with $u=e^{-E_*J}$.
By \eqref{eq:extsource} and \eqref{eq:extremainder}
the resulting norm is at most
\[
       e^{(C_X+10)J}(e^{-3E_*J}+e^{40J}u^2)<u/2 .
\]
The Lipschitz constant is at most
$e^{(C_X+50)J}u<1/2$. This gives a unique fixed point
in the closed ball of continuous paths with finite
$\mathcal X$ norm. Using \eqref{eq:extfull} also on
the time integral gives \eqref{eq:extone}. Reflection
symmetry follows by uniqueness.

For continuity, with $J$ fixed the coefficients of the
bounded linear part and the source depend continuously
on the path on every compact time interval in their
weighted operator and vector norms. This follows from
the absolute series, the angle convergence and continuity
of the computed terminal values. To compare linear
solutions, work backwards from a common late time $T$.
The bounded weighted terminal discrepancies contribute
at most $C_J e^{-h_L(T-t)/8}$ for $t$ on a fixed compact
interval and large $T$, by the propagator estimate in Proposition~\ref{prop:exterior}.
On $[0,T]$ the free interaction representation and
continuous dependence of bounded equations give convergence
of the zero-terminal solutions. More explicitly, for an observation
interval $[0,T_0']$ we first choose $T>T_0'$ to make
the contribution from the terminal values uniformly small,
and only then take the limit of the paths on $[0,T]$.
This proves local continuity of the inverse applied
to locally convergent sources with the uniform integral
bound. Apply this argument to
successive contraction iterates. Their uniform geometric
convergence implies the same conclusion for the solution.
\end{proof}

\subsubsection{The axial actions and the low coordinates}

For any trial path insert the exterior solution in the
selected equations. Let $\mathcal G$ denote the vector
field on the selected sites in the convention for
$\partial_t$, with the following rotations subtracted.
At a transverse site subtract its free rotation, and
at a selected axial site subtract its pure axial
rotation \emph{at zero exterior input}. Thus the change
of shift caused by the exterior axial actions is still
in $\mathcal G$. All contributions in $\mathcal G$ are
evaluated at the actual reconstructed coordinates.
For old sites use the Cartesian variable associated
with $(I_p,\phi_p)$. Let
\[
                  \mathcal T_p^{\rm full}
                                  =2\Rea(\bar z_p\mathcal G_p)
\]
at every selected axial site $p$. This is the entire
action rate because the removed rotations have purely
imaginary coefficients. More explicitly, the equation
to be recovered at an axial site $p$ is
\[
 \dot z_p=-i\big(p^2+\chi_p(I)\big)z_p+\mathcal G_p .
\]
In this formula $I$ consists of the actual selected
axial actions, with zeros at all other indices. In
particular $\mathcal G_p$ includes
$-i(\chi_p(I+I_{\rm out})-\chi_p(I))z_p$.
This convention keeps the effect of the exterior axial
actions in one place in both the phase and the Cartesian
equations.

\paragraph{Errors on substituting the exterior solution.}
At zero exterior input the retained terms have the bounds
of Proposition~\ref{prop:scores}. We claim that the
contribution of exterior inputs and of the original
truncation errors to each of those estimates, including
the time moment, is at most $e^{-E_*J/2}$. The same
bound holds for their contribution to the high forcing
including its horizontal weight.

In fact each occurrence of an exterior input can be
summed absolutely by \eqref{eq:squareabsolute}, losing
$C_m e^{10J}$. At a transverse output choose an input
of least grade. If exterior, its weight $W'_{l'}$
satisfies $W_l\le e^{100J} W'_{l'}$ by $l'\le l$
and $B_1-B_0=100$. If selected, its weight $W_{l'}$
already dominates $W_l$. Use \eqref{eq:extone} or
\eqref{eq:hightimes} on that input, keeping the
exterior smallness in the supremum on another input
in the second case. The early weight is at most
$e^{M_0 J}$, and an inverse high normalization or low
radius scale is at most $e^{2J}$. For axial outputs
use the exterior supremum and
\[
 \int_0^\infty(1+t)\frac{W_L^{1/2}}{W'_L}\,dt
       \le e^{100J}\int_0^\infty (1+t)W_L^{-1/2}\,dt
       \le e^{110J}
\]
by the calculation in \eqref{eq:decaymoment} and
$2^L/(gr)\le e^J$. Thus the losses on the first
exterior factor are bounded by $e^{(M_0+130)J}$ for
large $J$. Further exterior factors give a convergent
series as in \eqref{eq:extremainder}. For omitted terms
on the selected sites alone use the original accuracy
$e^{-4E_*J}$ and mark a transverse input as in the proof
of \eqref{eq:extsource}. In a purely axial output of
such a term there are at least two transverse inputs.
All these bounds give the claim since
$M_0+130<E_*/2$.

\paragraph{The action integral.}
We need the differences from the terminal actions,
so we integrate the action rates backwards. Define
\begin{equation}\label{eq:updateI}
 J_p^{\rm new}(t)=-\int_t^\infty\mathcal T_p^{\rm full}(u)\,du .
\end{equation}
By \eqref{eq:actionintegrals} and its proof the new
functions satisfy \eqref{eq:jpbox}, even after summing
over all selected axial coordinates. More explicitly,
for each coordinate the bound without a time factor
can be taken to be $r^2 e^{dJ/10}$. At count four
this follows from the table in the proof and
\eqref{eq:diagmax} since $G/g\le e^{dJ/100}$.
At higher counts the factors $r^4 e^{6.06dJ}$ suffice.
The sum of twice these bounds controls the supremum
and total variation together. For the other bound
use Fubini and monotonicity,
\begin{equation}\label{eq:actionfubini}
 \begin{aligned}
 \int_0^\infty W_L(t)^{1/4}\sum_p|J_p^{\rm new}(t)|\,dt
 &\le \int_0^\infty u W_L(u)^{1/4}
                       \sum_p |\mathcal T_p^{\rm full}(u)|\,du\\
 &\le J^C e^{-dJ/3}<\epsilon_2 .
 \end{aligned}
\end{equation}
The last inequality uses the weighted first time moment
in Proposition~\ref{prop:scores} and the errors just
estimated.

\paragraph{Weak coordinates and positive radii.}
Use the action differences just computed in the frequency
correction
\begin{equation}\label{eq:updateDelta}
        \Delta_p(t)=\chi_p(I^*+J^{\rm new}_\cdot(t))-\chi_p(I^*).
\end{equation}
The twist bound and \eqref{eq:actionfubini} give
$\int W_L^{1/4}\max_p|\Delta_p|\,dt\le J^C e^{-dJ/3}$.
At the weak site $p$ of component $e$, recall that
$\widetilde z_p=b_e(\mathbf a)+L_e\eta_e$ in its
rotating frame. For $p\in F_+$ use the convention
\eqref{eq:positivereconstruct}. The updates, both with
initial value zero, are
\begin{equation}\label{eq:lowupdates}
\begin{aligned}
 \dot\eta_e^{\rm new}
      &= L_e^{-1}\big(-i\Delta_p\widetilde z_p+
                             e^{i\Omega_p^*t}\mathcal G_p\big)
                                     &&(p\text{ weak}),\\
 \dot\varphi_p^{\rm new}
      &= \Delta_p-\Ima(\mathcal G_p/z_p)
                                     &&(p\in F_+).
\end{aligned}
\end{equation}
In the second line the sign follows from
$\Ima(\dot z_p/z_p)=-\Omega_p^*-\dot\varphi_p$.
There the denominator is bounded below by a fixed
multiple of the reference scale. In the first line
we divide only by the prescribed scale, so a zero
of $z_p$ causes no singularity. The weighted variations
are at most $J^C e^{-dJ/3}$ by part 2 of
Proposition~\ref{prop:scores} and the preceding errors.
Since the supremum is bounded by the variation, this
gives the two constraints with $\epsilon_2$.

\subsubsection{The equations at the high sites}

It remains to choose the corrections to the high path and
the controls. Let $\mathcal P_{\rm ctrl}(Z,\mathbf a)$
be the field of Section~\ref{sec:controlled} in physical
time, with the compactly supported pulses and the constant
coefficients $\mu$ in the auxiliary equations. Denote its
differential at $(Z^0,0)$ by
$\mathcal L_Z v+\mathcal L_a\mathbf a$. All these fields
depend also on $t$.

For clarity let $a_i^{\rm sc}$ be the amplitude used
to normalize high site $i$ in Section~\ref{sec:controlled}
and $\omega_i=|k_i|^2+d_i^*$. Thus its reconstructed
coordinate is $a_i^{\rm sc}e^{-i\omega_i t} Z_i$.
The high field in these variables is
\begin{equation}\label{eq:highfield}
 (\mathcal F_{\rm high})_i=
    \frac{e^{i\omega_i t}}{a_i^{\rm sc}}\,\mathcal G_i+
 \begin{cases}
             i\widehat d_i Z_i &Y_i\ne0,\\
             -i\Delta_{\xi_i} Z_i &Y_i=0 .
 \end{cases}
\end{equation}
At horizontal sites we have used \eqref{eq:updateDelta}
as in the low equations. At transverse sites the second
term subtracts the reference shift from the nonlinear
frequency. Suppressing the dependence on the other
trial variables, put
\begin{equation}\label{eq:updatehigh}
 f_{\rm high}=\mathcal F_{\rm high}(Z^0+v,\mathbf a)
       -\dot Z^0-\mathcal L_Z v-\mathcal L_a\mathbf a .
\end{equation}
Define $v^{\rm new},\mathbf a^{\rm new}$ by the
linear response of Proposition~\ref{prop:control} to
this forcing. Thus they satisfy
\[
 \dot v^{\rm new}=\mathcal L_Z v^{\rm new}
                        +\mathcal L_a\mathbf a^{\rm new}+f_{\rm high}.
\]
The subtraction in \eqref{eq:updatehigh} will recover
the high equations exactly at a fixed point.

\begin{lemma}\label{lem:highmap}
For all sufficiently large $J$ the update obeys
\[
 \|v^{\rm new}\|_{\rm sol}+\max|\mathbf a^{\rm new}|
 \le \epsilon_1,\qquad
 \int W_L^{1/4}|\dot v_H^{\rm new}|\,dt\le1
\]
for every horizontal coordinate.
\end{lemma}
\begin{proof}
The relevant comparison is between the full field
and the non-periodic controlled field, including their
different time dependences. We separate the terms by
their origin.

\paragraph{Terms outside the prescribed rows.}
The contributions of exterior inputs and of omitted
terms have already been estimated. After subtraction
of the balanced diagonal the other internal terms
outside the rows cost at most $e^{-dJ/3}$ by
Proposition~\ref{prop:scores}.
The remaining diagonal minus $\widehat d_v$ has size at most
\[
 J^C P^2 G^2 N^{-2}4^{-j_v}+e^{-2E_*J}
\]
by the equality of the balanced means and the estimate
\eqref{eq:markedd}. Indeed the action difference on
$F_+$ from $I^+$ has size at most $J^C G^2$, and
the first moments on the two marked axial occurrences
cost at most $C P^2$.
Multiplying by the integral of the weighted normalized
transverse coordinate costs $J^C2^{j_v}/(gr)$. The result
is exponentially smaller than $\epsilon_1$ by the choice
of $a,d$. The horizontal rotation error costs at most
$J^C e^{-dJ/3}$ by the low update, since the normalized
horizontal coordinates are
bounded by a polynomial.

\paragraph{The coefficients of the rows.}
For a row in the normalized equations the coefficient
of the desired trigonometric polynomial and the actual
coefficient differ, in the local time of that row, by
at most
\begin{equation}\label{eq:pulseerror}
 J^C(P^{-1/2}+\epsilon_2).
\end{equation}
Indeed insert the actual weak input
$b_e(\mathbf a)+L_e \eta_e$ into \eqref{eq:headcoefficient}.
The weak error is measured in its own predetermined
scale. The product of the strong radii changes by a
relative $O(J^C P^{2B_f}G^2)$ and their slow phases
change by $O(J^C\epsilon_2)$. By \eqref{eq:weakchoice} the other factors give
the exact Fourier coefficient if $C_\beta$ is replaced
by its leading value. The replacement has relative
error $O(P^{-1/2})$ by \eqref{eq:actualrow}, and
the bound just used for the other factors applies
also when the leading coefficient is zero. Summing
the polynomial number of components gives
\eqref{eq:pulseerror}. The same bound holds on the donor equations,
which use the negative conjugates. Ratios of the
normalizing factors at adjacent levels are polynomial
after the common clock and amplitude are taken out.
For horizontal outputs use both height assignments
as in \eqref{eq:private}.

For a product $Y_a Y_b$ in an equation at site $i$
the late weight is bounded by the product of the late
input weights by the height relation. If $i$ is a
diagonal site, a diagonal input from its group gives
the early factor $G_n$ as well. Choose a transverse
input $a$ at the same or an adjacent level. For the
donor time $T_n$ we then have
\[
 \int_0^\infty \varpi_i |Y_aY_b|\,\frac{dt}{T_n}
  \le \frac{T_{n(a)}}{T_n}
       \left(\int_0^\infty \varpi_a |Y_a|\frac{dt}{T_{n(a)}}\right)
                  \sup_{t\ge0}\varpi_b|Y_b|.
\]
This applies to the reference and to either or both
inputs taken from the correction. For a horizontal
output both inputs are transverse, so the left side
can include $W_L^{1/4}$ since $W_L^{1/4}\le\varpi_b$.
These estimates justify the use of \eqref{eq:pulseerror}
in the forcing norm with at most a polynomial loss.

\paragraph{Repetitions of the profiles.}
The trigonometric approximations themselves differ by at
most $e^{-J^2}$ per base or control profile on the first
period by Remark~\ref{rem:fourier}. A subsequent
copy of a main profile acts when $s_n>20(B_0+1)$.
Both $s_n$ and $s_{n+1}=s_n/\sqrt2$ then exceed
$3.4$. All reference transverse states of this row
are identically zero, so its repetitions contribute
only products of two corrections. In the auxiliary
equations the constant part $\mu$ does not change
under periodization. The repeated bumps there occur
only with a control parameter and each product has
a transverse input with zero reference value at those
times. They too are of second order in the corrections
and controls. The supremum of all repeated coefficients
is polynomially bounded, and the preceding integral
estimate applies on the entire half-line. There is no
factor from counting the periods.

On the original profiles the terms left after removing
the differential of $\mathcal P_{\rm ctrl}$ contain two
corrections or one correction and a control. This follows
by expanding the quadratic products with coefficients
affine in the controls. Their contribution is bounded
by $J^C\epsilon_1^2$ by the same product estimate. Finally the cutoffs of the reference path
cost $O(e^{-\Lambda d_*J/5})$. Altogether
\[
 \|f_{\rm high}\|_{\rm in}
 \le J^C
        (P^{-1/2}+\epsilon_2+\epsilon_1^2+e^{-J^2}+e^{-\Lambda d_*J/5})
      +O(e^{-E_*J/2}).
\]
The polynomial inverse bound in Proposition~\ref{prop:control}
gives the first claim. In a horizontal response equation
the linear coefficients occur only where the diagonal
reference coordinates are nonzero. There $W_L=1$ and
the polynomial bound on the linear field suffices.
For the forcing, the rows have the extra weight just
proved, the other retained terms use the horizontal
version of Proposition~\ref{prop:scores}, and the terms
with exterior inputs and truncation errors use the earlier
weighted estimates for axial outputs. Together with the
weighted integral for the horizontal rotation these give
the remaining variation constraint.
\end{proof}

\subsubsection{The fixed point and the original equation}

The estimates give a map on the trial paths. Its low
components are \eqref{eq:updateI} and \eqref{eq:lowupdates},
and its remaining components are the responses to
\eqref{eq:updatehigh}. We still have to establish
continuity in the chosen topology and show why the
frequencies computed with auxiliary actions give the
actual Hamiltonian equations.
\begin{proposition}[An exact solution on the positive half-line]\label{prop:coupled}
For all sufficiently large $J$ the updates have a fixed point.
At the fixed point the reconstructed path and exterior solution
together are an exact solution in the canonical coordinates.
The transverse part decays in its grade weights, and the solution
approaches a terminal axial trajectory with the actions and
bounds required in Proposition~\ref{prop:terminal}.
\end{proposition}
\begin{proof}
We keep $J$ fixed throughout the compactness argument.
First, all updated path components have a common finite
Lipschitz bound independent of the one imposed on the
input paths. For the low updates use the
pointwise bounded exact vector fields, the positive
denominator bounds and \eqref{eq:updateI}. For the high
update use its linear differential equation, the bounds
on the response and the pointwise bounded right side
of \eqref{eq:updatehigh}. In particular no derivative
of an input path appears in the actual update formulas.
The variation norms of those paths, already bounded
independently of their Lipschitz constants, suffice for
the exterior inverse. Choose the imposed Lipschitz bound
larger than the resulting finite bounds.

\paragraph{Continuity.}
Let a sequence of inputs converge on compact intervals
with all control parameters converging. We proved above
that the terminal weak and horizontal values converge
as well. The terminal actions and frequencies therefore
converge by Proposition~\ref{prop:fit}, so all reconstructed
variables converge on compact intervals. The exterior
solution has the same property by Lemma~\ref{lem:extnonlinear}.
In \eqref{eq:updateI} a uniform tail estimate follows
from the time moment of the action rates,
\[
  \int_T^\infty\sum_p|\mathcal T_p^{\rm full}(u)|\,du
    \le T^{-1}\int_0^\infty u\sum_p|\mathcal T_p^{\rm full}(u)|\,du.
\]
Thus the updated actions, and hence the corrections
\eqref{eq:updateDelta}, converge locally uniformly.
The integrals in \eqref{eq:lowupdates} have finite upper
limits and give local uniform convergence as well.

The high forcing in \eqref{eq:updatehigh} now converges
locally uniformly. Its unweighted $L^1$ tails are uniform
over the set. Indeed each transverse component has
integral after time $T$ at most $C_J/W_l(T)$ by its
input norm, and the corresponding horizontal bound
is $C_J/W_L(T)^{1/4}$ by the proof of
Lemma~\ref{lem:highmap}. Thus the forcings converge in
unweighted $L^1$. To see the continuity of the linear
response used here, consider the time after all
reference transfers and cutoffs have ended. On this
interval the response equations are constant. The
components integrated backwards are the main components
with kernel one and the positive spectral components
with exponentially decaying kernel. Their traces at
the start of the interval are bounded linear functionals
of the unweighted $L^1$ forcing there. All earlier
matching operations in Proposition~\ref{prop:control}
are over finite intervals for fixed $J$, using linear
evolutions and finite-dimensional inverses with fixed
coefficients. The response and parameters thus converge
in the stated topology. This proves continuity of the
entire map.

\paragraph{Existence on the compact set.}
Here is a direct compactness argument for this topology.
Let $\mathcal K$ be the convex compact trial set and
$T:\mathcal K\to\mathcal K$ the continuous map. For
a positive integer $n$ let $p_n$ measure the maximum
of the absolute values of the path components on
$[0,n]$ and the moduli of the parameters. Choose
$x_1,\ldots,x_d$ in $\mathcal K$ so the sets
$p_n(x-x_i)<1/n$ cover $\mathcal K$. Form continuous
weights
\[
     \lambda_i(x)=\frac{(1/n-p_n(x-x_i))_+}
                       {\sum_j(1/n-p_n(x-x_j))_+}.
\]
On the simplex $\{t_i\ge0,\ \sum_i t_i=1\}$ consider
the map
\[
              t\longmapsto
       \left(\lambda_i\left(T\Big(\sum_j t_j x_j\Big)\right)\right)_i .
\]
At a fixed point of this map, $x^{(n)}=\sum_j t_j x_j$
satisfies $p_n(x^{(n)}-T x^{(n)})\le1/n$ by convexity.

We recall the elementary simplex argument for the
fixed point just used. For a continuous self-map $F$
of the simplex, subdivide it by successive barycentric
subdivisions. Unless a vertex $t$ is fixed, label it
by an index $i$ with $t_i>F_i(t)$. Such an index
exists by the sum condition and belongs to the face
containing $t$. In every subdivision an odd number of
simplices of full dimension have all labels. Indeed
this holds for a point. In dimension $d-1$ count
incidences of top-dimensional simplices with facets
carrying labels $1,\ldots,d-1$. Interior facets count
twice. The only boundary contributions are on $t_d=0$,
where their number is odd by induction. A top-dimensional
simplex contributes once if it has all labels, twice
if it has just the first $d-1$ labels, and otherwise
zero. This proves the parity assertion. The diameters
tend to zero, since barycenters of two nested faces
of a simplex with $d$ vertices differ by at most
$(1-1/d)$ times its diameter. Passing to a common limit
of vertices of fully labeled simplices along a subsequence
gives $t_i\ge F_i(t)$ for every $i$, hence equality.

Finally take a convergent subsequence of $x^{(n)}$
in $\mathcal K$. For every fixed $j$, $p_j\le p_n$
when $n\ge j$, so continuity makes the limit a fixed
point of $T$.

\paragraph{Equality of the two action lists.}
At a fixed point, \eqref{eq:updatehigh} and the response
equation give exactly \eqref{eq:highfield} as the
derivative of the normalized high path. The weak
and phase equations are \eqref{eq:lowupdates}.
For each weak or high horizontal site $p$, the real
correction $\Delta_p$ multiplies the coordinate by
a purely imaginary scalar in its differential equation.
Consequently the actual modulus satisfies
\[
         \frac{d}{dt}|z_p(t)|^2=\mathcal T_p^{\rm full}(t),
              \qquad \lim_{t\to\infty}|z_p(t)|^2=I_p^*.
\]
The limit is precisely how those entries of $I^*$ were
defined. Integration from infinity and \eqref{eq:updateI}
give $|z_p(t)|^2=I_p^*+J_p(t)$. For the remaining
selected axial sites this equality was built into
\eqref{eq:positivereconstruct}. Differentiation of
\eqref{eq:updateI} gives their radial equations, which
together with the phase equations recover their full
complex equations. Hence $I^{\rm a}=I$ at every time.

In particular the exterior vacancy rotation and its
nonlinear remainder now combine into the shift at
$I+I_{\rm out}$. The same holds on the selected sites,
since the effect of $I_{\rm out}$ was included in
$\mathcal G$. Thus the selected path and exterior
solution satisfy the same Hamiltonian system, with
all terms of the analytic remainders included.

\paragraph{Return to physical coordinates.}
All these equations are mild in the Fourier space with
the fixed $m$ derivatives since the Cartesian selected part
is finite, and the exterior part is continuous there by
the integral equation. The canonical maps and their
inverses preserve this regularity for fixed $J$ by their
absolute coefficient bounds with one varied moment and
Young's inequality. For a direct justification of the conjugacy, the
nonlinear parts are locally Lipschitz in $H^m$ on
these smaller absolute balls by the same bounds.
On a short interval approximate the initial values
by truncating their Fourier lists. For these smooth
approximations the identity of the equations follows
by differentiation, with persistence of each higher
moment as in Section~\ref{sec:kinetic}. The $H^m$
integral equations and continuity of the coordinate
maps allow passage to the limit. Repeating on a finite
cover of any compact interval gives an exact mass-gauged
NLS solution after undoing the changes. The normalized horizontal moduli and weak
terminal differences and the controls have the bounds
before Proposition~\ref{prop:terminal}, for example with
any sufficiently small fixed $\epsilon_0<b/20$.

Take the limiting axial envelopes in their rotating
frames and let the corresponding axial list rotate at
its terminal velocities. Denote by $A'$ the resulting
trajectory after returning to physical variables. The
phase and Cartesian variation bounds give convergence
of these envelopes at rate at least $h_L/4$ for fixed
$J$, since $W_L(t)^{-1/4}\le C_J e^{-h_L t/4}$. For
the positive radii use \eqref{eq:updateI} and the
weighted bound on the action rates. The selected
transverse components decay at rate $h_l$ in each
grade, as do the exterior components by their bound.

We explain why the changes of variables preserve
at least the rates $h_l/4$. For the output of grade
$l$ a monomial containing a nonhorizontal input must
use one of grade at most $l$ by momentum. It thus has
a factor decaying at least at rate $h_l$. Monomials
with only axial inputs have axial output and one
difference of such inputs suffices for rate $h_L/4$.
These comparisons can be summed absolutely. For example
on a late interval take the supremum of the weighted
difference with weight $e^{(h_l/4)(t-t_0)}$ in each
grade. These suprema can be made arbitrarily small
by increasing $t_0$ since the unshifted weighted
bounds are finite at fixed $J$. The series estimates
with one spatial moment of order $m$ then apply there,
including the old harmonic weights. Both canonical reductions
fix the axis pointwise, leaving only the original
chart on the axial list. We obtain
for the physical solution $U$ the estimates
\begin{equation}\label{eq:stepdecay}
    \|P_l(U(t)-A'(t))\|_{H^m}\le C_J e^{-h_l t/4},
                       \qquad 0\le l\le L,\quad t\ge0 ,
\end{equation}
after enlarging $C_J$ on the initial compact interval.
The masses of the two gauged solutions agree by
convergence and conservation. Thus \eqref{eq:stepdecay}
is unchanged on undoing the same mass gauge on both
trajectories. Finally $H^m\subset X$ by Cauchy--Schwarz
in the height for $m\ge4$, and $h_l/4>\lambda_l=h_l/10$.
This gives the strict rate margin needed in the extension
hypothesis.
\end{proof}

\subsection{Compatibility of the choices}\label{sec:order}

Several parameters have been left free in the preceding
estimates. The point that needs care is the relation
between the degree of the normal form and the required
length of the arithmetic tests. The degree is determined
by the exponential rates. The arithmetic tests must
then be imposed through still greater lengths, which
can increase the number of copies of each site. We
show that this increase affects only polynomial factors
and does not require readjusting any exponential rate.
Throughout this subsection the axial input, its phases,
the lattice divisor, the desired initial regularity $m$
and the target exponent $s$ are fixed. The original
smallness bound and the cone in the choice of $u,v$
can be fixed independently of these data.

\paragraph{An explicit choice of rates.}
For $m\ge4$ and $1<s\le2$ take
\begin{equation}\label{eq:explicita}
 \theta=\min\{10^{-5},(s-1)\log(2)/64\},\qquad
 a=\frac{\theta}{200(m+1)},\quad d=\frac65 a,
 \quad B_f=B_r=100+2m.
\end{equation}
Proposition~\ref{prop:realpackets} fixes $D_*$ from
$B_f$, and Proposition~\ref{prop:probe} fixes the
number of probes and the exponents $B',q_r$ from
$B_r$. In particular the interpolation leading to
\eqref{eq:probefunctional} uses only probe degrees
through six and orders in $1/R$ through $4B_r+6$.
With $E=10^{-20}$ take
\begin{equation}\label{eq:explicitb}
 b=\frac{Ed}{(B_f+10)(D_*+10)},\qquad
 c=\frac{Eb}{q_r+B'+D_*+10},\qquad
 -\log\tau=c/10^4 .
\end{equation}
For example the logarithm of the left side of
\eqref{eq:budget} divided by $J$ is bounded by
$300 Ed+o(1)$, below $d/10^4$.
Also $R^{100(q_r+B'+10)}<P^{1/10}$ and the tolerance
$e^{-dJ/4}$ on the phases is $o(R^{-2q_r-20})$.
The weak radius bound \eqref{eq:weakscale} gives
\[
 \frac{\log(G/r)}{J}
        =d+(B_f+1)(D_*-1)b-\log\tau+o(1)\le(1+10^{-4})d .
\]
In particular the logarithm of $P^2G^2/(grN^2)$ divided
by $J$ is
\[
 2b+d+2(B_f+1)(D_*-1)b-2\log\tau-2a+o(1)<-3d/5 .
\]
This last comparison controls the diagonal error at
\emph{every} transferred level since the correction gains
$4^{-j}$ and the integration time grows as $2^j$. The exponent
of the final $H^s$ lower bound will be at least
$(s-1)\log(2)/2-\theta+\log\tau>0$. For the extension and divergence one may in
fact use any fixed $0<d\le6a/5$ after $a$ is fixed.
The displayed choice gives $Nr/g\le2e^{-aJ/5}$,
used for the additional time integral in
Section~\ref{sec:integral}. None of these rates involves the final degree
of the nonlinear cutoff.

\paragraph{Checking the margins.}
For this paragraph write
\[
 \mathfrak r(X)=\limsup_{J\to\infty}J^{-1}\log X,\qquad
 U=\tau^{-2J}.
\]
The table gives the margins in the estimates most
sensitive to the choice of rates. They follow from
$\mathfrak r(G/g)\le d/20000$,
$\mathfrak r(U)\le b/1000$,
$b\le d/10^{20}$, $a\ge5d/6$, $ma<\theta/200$,
$\gamma\log 2=d/100$.
Here $H_*=\max(rN,GP)$ as in \eqref{eq:diagmax}.
For example
$\mathfrak r(U G^6/(gr^3))\le
-2\theta+5d+6d/20000+b/1000<-\theta$.
A factor $e^{o(J)}$ leaves $\mathfrak r$ unchanged.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Estimate & Size $X$ & Upper bound for $\mathfrak r(X)$\\ \midrule
Entrance & $rN^m$ & $-99\theta/100$\\
Four high letters in \eqref{eq:threeratios} & $U r/g$ & $-d/2$\\
Weak derivative at $k=q=2$ & $(r/g)(G/g)^2$ & $-d/2$\\
Time moment at $k=3,q=1$ & $(r/g)(G/g)$ & $-d/2$\\
Extra pair in \eqref{eq:diagspecial}
 & $UH_*^2/(grN^2)$ & $-d/2$\\
Six or more, high derivative & $U G^6/(gr^3)$ & $-\theta$\\
Six or more, time moment & $G^6/(gr)^2$ & $-\theta$\\
Balanced rotation & $P^2 G^2/(N^2gr)$ & $-3d/5$\\
Two high occurrences in \eqref{eq:fastsmall} & $P^8r/g$ & $-d/2$\\
One high and two weak & $P^8 G^2/g$ & $-\theta/2$\\
One high, one weak, small valuation & $(G/g)2^{-\gamma J}$ & $-d/200$\\
Vertical inverse with one high input & $P^3r/g$ & $-d/2$\\
One vertical iteration & $P^{3-B_f/2}$ & $-51b$\\
\bottomrule
\end{tabular}
\end{center}
For \eqref{eq:fastsmall} each occurrence of $S_0$
costs at most $J^C P^2$ and the numerator in
\eqref{eq:riccati} contains at most two. In the vertical
equation the factor $P^{-40}$ includes the cost of the
new inverse in each correction. For the high components
the rates $-b/2$ and $-b/10$ from $P^{-1/2}$ and
$\epsilon_1^2$ are both strictly below $-b/20$. These
comparisons use the actual integration time of each
input. For instance, the factor $2^j$ canceled in the
proof of Proposition~\ref{prop:block} comes from the
time scale of its own head.

\paragraph{The exponent in the exterior bound.}
The choice $\gamma=d/(100\log2)$ satisfies
$\gamma<a/(3\log2)$ and \eqref{eq:twoscalecondition},
since $d\le6a/5$ and $b\ll a$. We also have
$\mathcal B\,2^{-\gamma J}\to0$. With the profiles
of Section~\ref{sec:controlled}, take $M_0=20(m+10)$,
$B_0=30$, the period in Section~\ref{sec:fixed}, and
$\Lambda$ satisfying \eqref{eq:Lambdactrl}. This fixes
the factor in $\mu=\Lambda J$. The sum of the absolute
Fourier coefficients of the unperturbed main profile
is bounded independently of $J$, and the number of
levels in one exchanged block is bounded in terms of
the fixed cone alone. Consequently the proof of
Proposition~\ref{prop:block} fixes $C_X$ before the
number of copies is known. This determines
$E_*=1000(m+C_X+10)$.

\paragraph{The analytic degrees and the lengths of lists.}
We can use $A_*=100E_*$ for the original analytic
truncations, increasing this fixed exponent if needed
for a fixed number of derivatives or moments. Take
$\mathcal D=12$ in Proposition~\ref{prop:knf}. On
the relevant sets of paths the sum of the Cartesian
radii outside $F$ is at most $e^{-cJ}$ for all
sufficiently large $J$. This includes the exterior
ball by \eqref{eq:squareabsolute}. Thus the degree
in Lemma~\ref{rem:tails} can be taken large compared
to $A_*/c$, and the resulting powers in the radius
$J^{-C}$ are allowed to depend on that degree. Clipping
the old harmonics at $J^2$ costs less than any fixed
exponential on a smaller angle strip.

The exponent $C_0$ of the old grid depends on the
fixed support. For the old rectangles we may take
$D>4C_0+\mathcal D+30$ and the physical angle bound
$H>q_r+10$. The algebraic exclusions
\eqref{eq:proberatios} can include every fixed length
needed in addition to those used in the physical section.

To determine a common length for all arithmetic tests,
consider the degree just fixed for the original matrices.
In the products away from the vertical sets there is
one division for $S_0$ and at most three joined lists
in the numerator of \eqref{eq:riccati}. In the vertical
equation there are $\lceil4/b\rceil+2$ successive
inversions, each adding at most a fixed number of new
inputs from $E$. The old matrix inverse changes only
the old indices and the choice of a probe endpoint.
The quantity $\zeta$ in \eqref{eq:vertphase} stays
fixed within that inversion. Thus an expansion of
paths through the individual entries of the inverse
is unnecessary. The rectangle multipliers in
Section~\ref{sec:vertical} are a finite list of fixed
numbers. For the exchanged blocks invariance follows
from the tests on the individual entries, so the
length of a path in their evolution never enters a
test. The required length bounds, including all packet
substitutions and the tests of Lemma~\ref{lem:transport},
are therefore finite before the separating arrays
are chosen.

\paragraph{The integer sites and the fitted actions.}
At sufficiently large $J$ take $P$ a power of two with
$\log P=bJ+O(1)$. Take the polynomial power of two
$\mathfrak M$ larger than all old momentum and kinetic
cutoffs and round $R$ on this mesh with $\log R=cJ+o(1)$.
The ratios in the probe interpolation are imposed at
the rounded sites. Use the old grid and the probe
actions to obtain $I^\circ$ and choose the high
geometry using the initial offsets before translation
and dilation. With the translated offsets fixed, the
packet choices of Proposition~\ref{prop:realpackets}
use just $I^\circ$. The number of tests is polynomial,
even with one packet for each Fourier component of
each row, since the number of arrays is $O(\log J)$
and all length bounds are fixed. Old integers in a
test can range over their entire polynomial intervals.

The progression \eqref{eq:Nprogress} includes the
prescribed divisor of the lattice step. The simultaneous
deletions of Sections~\ref{sec:closed}, \ref{sec:words}
and~\ref{sec:transport} remove a vanishing fraction of
this progression, including the $e^{o(J)}$ divisors
for the height test without an upper bound on the height.
Choose a remaining $N$. The temporal frequencies were
already determined by $r,g$ and the local time scales.
Both choices of actions in Proposition~\ref{prop:fit}
and the fixed point now use the same lattice. No
integer site depends on the limiting weak or horizontal
amplitudes.

In particular increasing a length bound in this order
can enlarge fixed polynomial losses and constants in
$\exp(O(\log^2 J))$. A fixed product of such losses is
$e^{o(J)}$. The factors $P^2$ and $P^3$ in the exterior
inversions have already been counted, and their number
is independent of the analytic degree. This completes
the verification of the choices.

\subsection{The size and regularity of one extension}\label{sec:finish}

To use the construction in Section~\ref{sec:iter} we
must compare three different trajectories. The input
is a finite axial solution $A$. The solution just
constructed will be denoted by $U_J$, and its terminal
motion by $A'_J$. The first comparison is between
$U_J(0)$ and $A(0)$ in a prescribed high norm. The
second is between $U_J(t)$ and $A'_J(t)$ uniformly
for all positive times in a lower norm. Finally we
need a lower bound for the high norms throughout the
torus of $A'_J$.

\paragraph{The family of axial inputs.}
Choose $\delta_0>0$ small enough for all the absolute
series, the twist estimate and \eqref{eq:vackappa}.
Use the family of all finitely supported axial lists
$z$ with
\begin{equation}\label{eq:seedfamily}
                      0<\|z\|_{\A^1}<\delta_0 ,
\end{equation}
with arbitrary phases. The old support of a given input
consists of its positive radii. Since the input is fixed
when a transfer is made, all the spectral constants
can depend on it. In particular $M>0$, $B\ge M^2/2$
and $\kappa=A-B<0$ in the notation of
\eqref{eq:ABbackground}, where $A$ in that formula is
the variance of $|U|^2$. The bounds away from zero for
$M,B$ and $|\kappa|$ persist in a neighborhood of the
list and at the actions $I^\circ$ used to extend it.
Thus we have \eqref{eq:nodrop} for the argument giving
\eqref{eq:observemass} and the separation
\eqref{eq:generalpacket} at the packet positions.

For example one can start with just the coordinate at
zero of modulus $\sigma>0$. Momentum makes the physical
state constant in space, and charge and mass preservation
give a constant multiple of the input of modulus one.
This multiple is real by the real Taylor coefficients
and positive by tangency at the origin, hence one.
Here the two averages are $0$ and $\sigma^4/2$.
In a sufficiently small $\A^1$ neighborhood of this
list of radii, $|U|\ge\sigma/2$ at every choice of
phases. For all transfers staying in that neighborhood
the direct comparison \eqref{eq:packetgap} already
gives the required separation.

\paragraph{Estimates at the entrance and throughout a step.}
Fix any input in \eqref{eq:seedfamily}, $s\in(1,2]$,
a prescribed divisor of $N$, and $m\ge4$. For the solution
in Proposition~\ref{prop:coupled} the changes of the old
radii at the entrance and throughout the step tend to
zero on the fixed support. This uses the grid perturbation,
the frequency adjustments and \eqref{eq:jpbox}. The old phases start at
the given values. At the entrance all main coordinates
except level zero and all horizontal high coordinates
vanish. The level-zero main contribution in $\mathcal A^m$
is at most $J^C r N^m$, which tends to zero. All diagonal
coordinates initially cost at most
\[
 J^C r e^{-M_0J}(J^C N 2^{J/2})^m=o(1)
\]
by $G_n(0)=e^{M_0J}$ and the response conditions.
The probes and strong sites cost at most
$J^C(R^{m-B_r}+P^{m-B_f})$, and the weak sites at most
$J^C P^m G$. These contributions tend to zero.

Uniformly on the half-line the entire high contribution
is at most $J^C r N$ in $\mathcal A^1$, since the factors
$2^{-n/2}$ in amplitudes and $2^{n/2}$ in frequencies
cancel. This tends to zero. The same calculation on the
terminal axial radius list, together with the low estimates,
gives the radius change required in item 2 of the
extension hypothesis of Section~\ref{sec:iter}. Since
the inequalities in \eqref{eq:seedfamily} are strict,
the full new terminal torus is in the same family for
large $J$.
For the exterior part we use $H^m\subset\A^1$ by
Cauchy--Schwarz. At time zero only the $H^m$ norm of
this part is needed. In fact at all times
\[
   \|v_{\rm out}\|_{H^m}\le Z_*^m\|D_m v_{\rm out}\|_2
                         \le e^{(10m-E_*)J}.
\]
To pass through the canonical maps, consider the
difference of their values on a list and on its
axial restriction. Every monomial of the difference
contains a transverse factor. In the series of the
kinetic maps a moment of order $p$ can be assigned
to one input at a cost polynomial in the degree.
For the $H^m$ estimate place the square sum on
the input carrying $m$ derivatives. At time zero
the transverse factors are exponentially small
both in the absolute norm and in $H^m$, and all
other inputs have bounded $H^m$ norms. In the transformation on the old angles
the radius and coefficient losses for the new variables
are polynomial in $J$, and every change contains at
least one transverse input, with the old harmonics on a fixed
analytic width. At the entrance the small new components
beat all these polynomial losses for fixed $m$. The
same holds for the first moments throughout the step.
The original axial chart has the absolute derivative
bounds on the fixed small ball. Thus the physical solution
$U_J$ satisfies
\begin{equation}\label{eq:through}
 \|U_J(0)-A(0)\|_{H^m}\longrightarrow0,\qquad
 \sup_{t\ge0}\dist_X(U_J(t),\mathscr T_A)\longrightarrow0.
\end{equation}
For the distance use the old phases at the time in
question, including the common gauge. Both estimates
concern a fixed $m$ with the rates chosen for it.

\paragraph{The comparison uniform in time.}
To compare with $A'_J$ we can use the same angular
velocities on the entire half-line. The old coordinates in
the extension and in its outgoing motion rotate at the
same terminal speeds, up to their phase offsets
$\varphi_p(t)$ in the former and $\varphi_p(\infty)$ in
the latter. The difference of these offsets is at most
$2\epsilon_2$ and the radii differ by at most
$C r^2 e^{dJ/4}$ on this fixed positive support. The new
coordinates of both paths have absolute first moment
$o(1)$ uniformly in time, by the previous bounds,
and the exterior part does as well. In passing to the
original variables, the two reductions fix the axis and
their changes at the extension are $o(1)$ in $\mathcal A^1$.
For the kinetic reduction this uses small transverse first
moment and a fixed analytic radius. For the old reduction
the same bound allows polynomial losses as the old support
is fixed. The axial chart is uniformly Lipschitz in
$\mathcal A^1$ on these bounded small sets by marking a
difference factor and one input moment. The two physical
mass gauges agree by convergence and conservation at
this fixed extension. Thus \eqref{eq:oneorbit} holds.
The phases used for the distance in \eqref{eq:through}
could be chosen separately at each time. Here the
comparison is with one actual trajectory.

For a fixed target $s$ we obtain a little more regularity
in this comparison. Set
$\sigma_1=\theta/(2\log 2)$. The new high components
cost at most
\[
 J^C r N^{1+\sigma_1}2^{\sigma_1 J/2}
   \ \le\ J^C\exp\{(-3\theta/4+(1+\sigma_1)a)J\}=o(1)
\]
in $\mathcal A^{1+\sigma_1}$ uniformly in time.
All the other estimates just used allow this moment
by $m\ge4$ and the absolute convolution bounds.
Here $H^m\subset\A^{1+\sigma_1}$ since $m>2+\sigma_1$.
The old support is fixed, so the same argument gives
\begin{equation}\label{eq:onestepstrong}
 \big\|\,|z'_J|-|z|\,\big\|_{\A^{1+\sigma_1}}
       +\sup_{t\ge0}\|U_J(t)-A'_J(t)\|_{\A^{1+\sigma_1}}
                        \longrightarrow0 ,
\end{equation}
where $z'_J$ is the list of $A'_J(0)$. With
\eqref{eq:explicita}, $\sigma_1$ depends on $s$ but is
independent of $m$. We use this fact in
Section~\ref{sec:relative}.

\paragraph{Smoothness on each step.}
At this point $U_J$ was obtained in $H^m$. To see why
its data are actually smooth, fix $J$ and take the
constant sequence of backgrounds $B_i=A'_J$ in
Proposition~\ref{prop:recovery}. It lies on a compact
smooth axial torus and is supported on the finer lattice
of that proposition. By Proposition~\ref{prop:terminal}
and Lemma~\ref{lem:tube}, the required linear problems
are uniformly invertible with common observations for
any late cut. The given difference $U_J-A'_J$ is
continuous in $X$, and \eqref{eq:stepdecay} gives
\[
 \sup_{t\ge b} e^{\lambda_l(t-b)}
               \|P_l(U_J(t)-A'_J(t))\|_X
 \le C_J e^{-h_l b/4}\longrightarrow0.
\]
Thus the regularity conclusion \eqref{eq:recoverconvergence}
applies to the given difference itself. In particular
all spatial derivatives decay exponentially on a late
half-line with rates strictly larger than $\lambda_l$.
Continuation back to zero gives smoothness by
Section~\ref{sec:cauchy} and uniqueness in $X$. This
argument is why a single finite choice of $m$ in the
exterior problem suffices for smoothness at every order.

\paragraph{Growth on the terminal torus.}
On the terminal torus the last level of horizontal sites
alone has squared $H^s$ norm in the axial coordinates at
least
\begin{equation}\label{eq:highobs}
 c (N 2^{J/2})^{2s}\,r^2 2^{-J}\tau^{2J}.
\end{equation}
Indeed all the normalized horizontal moduli there are
at least $1/2$, each class has the normalization
$A_J/\sqrt{3m_s}$, and one sums over $m_s$ copies of
a single position. Their horizontal frequencies have modulus at least a fixed
multiple of $N2^{J/2}$ by the cone and the offset bounds.
On the small absolute ball the axial chart satisfies
\[
 \|\Psi(z)-\mathcal F^{-1}z\|_{H^s}
              \le C\|z\|_{\ell^1}^2\|z\|_{H^s},\qquad 1<s\le2,
\]
where $\mathcal F^{-1}$ denotes the Fourier series map.
This follows from the cubic order, momentum and the
ordered estimates, assigning the square sum and $s$
derivatives to one largest input. The constant can be
uniform for $s$ in the indicated interval. With the
initial ball sufficiently small, the physical norm is
at least half the coordinate norm. The square root of
\eqref{eq:highobs} grows at least as
\[
 c\exp\{((s-1)\log(2)/2-\theta+\log\tau)J\},
\]
which tends to infinity by the rates. The convergence
in smooth norms makes half of this bound available at
every sufficiently late time along the constructed
trajectory.

The norm comparison already suffices for a lower bound
uniform over the terminal phases. We next strengthen
it to a statement about individual Fourier coefficients
of the physical solution during the transfer. This
will give a sharper description of the times and
frequencies in Theorem~\ref{thm:rates}.

\subsection{Observations at individual physical frequencies}
\label{sec:single}
To compare with the bands in \eqref{eq:bands}, write $u_{\rm g},v_{\rm g}$ for the
two base integers $u,v$ of Section~\ref{sec:closed}, and put
\[
 L_{\rm g}=(u_{\rm g}^2+v_{\rm g}^2)^{1/2},\quad
 \mathfrak L_n=N L_{\rm g}2^{n/2},\qquad
 {\cal E}_n=\mathfrak L_n A_n=N L_{\rm g}\,r\,\tau^n .
\]
All high sites at level $n$ have both length and
absolute horizontal component between $c_0\mathfrak L_n$ and
$2\mathfrak L_n$, with a fixed $0<c_0<1/4$.
Indeed their leading horizontal components use $X_s$,
$X_s\pm Y_s$ or $(X_s\pm Y_s)/2$. The normalized
absolute values stay away from zero in the fixed
cone at both parities, and all the offsets are
$o(\mathfrak L_0)$. Use
$\rho=c_0\mathfrak L_J$ as the band radius and
$C_*=2/c_0$ in \eqref{eq:bands}. Here $\rho$ is
independent of the notation for the common old shift
in Section~\ref{sec:packets}.

Let $b_k^0(t)$ be the moduli of the high entries of
the reference path before normalization, with both
signs of the nonzero heights included. Thus for a main
site $v$ at position $s$ and one of its horizontal
sites $h$ they are respectively
$A_n|X_v^0|/\sqrt{m_s}$ and
$A_n|H_h^0|/\sqrt{3m_s}$, with factor $A_n/\sqrt{3m_s}$
also for the auxiliary diagonal sites. Put $b_k^0(t)=0$ elsewhere.
The array is constant after $3.4T_J$ and we use this
last value for $b^0(\infty)$.

\begin{lemma}\label{lem:single}
The physical moduli at every high site satisfy
\begin{equation}\label{eq:single}
 \left||\widehat U_J(t,k_v)|-b_{k_v}^0(t)\right|
       =o(A_n/\sqrt{m_s})
\end{equation}
uniformly in the sites and all $t\ge0$. More precisely,
with $c$ the exponent in $R=e^{cJ+o(J)}$, one has
\begin{equation}\label{eq:template}
 \sup_{t\ge0}\sum_{|k|\ge c_0\mathfrak L_0}
       (1+|k|)\left||\widehat U_J(t,k)|-b_k^0(t)\right|
             \le e^{-cJ/4}{\cal E}_J .
\end{equation}
The same bounds hold with $U_J(t)$ replaced by any
member of the entire torus of $A'_J$ and $b^0(t)$
replaced by $b^0(\infty)$. All the step parameters
are fixed before taking $J$ large. For each $v$ in \eqref{eq:single}, $s$ is the main
position of $v$ or of its auxiliary group and $n$ is
its level.
\end{lemma}
\begin{proof}
In the last canonical coordinates the normalized
high entries have the prescribed moduli up to
$O(\epsilon_1)$, $\epsilon_1=e^{-bJ/20}$.
Their total contribution to the error in the first
absolute moment is $O(J^C rN\epsilon_1)$. The transverse
list has absolute sum at most $J^C r$ and first moment
at most $J^C rN$. The entire Cartesian list excluding
the old support has first moment at most $e^{-cJ}$,
using for the added low entries the bound
$J^C(R^{1-B_r}+P^{1-B_f}+PG)$. Throughout this proof
the exterior solution can be set to zero at cost
$O(e^{-E_*J/2})$ in that moment, by its $H^m$ bound
and the polynomial Lipschitz estimates for the changes
on these sets. For the latter estimates put one moment
on the old harmonic or on any input in the ordered
series, marking a varied input as well. For the map
on the polynomial radius all Cartesian inputs are
exponentially small in the first moment, so
\eqref{eq:carttail} suffices for the sum.

Undo first the change of Section~\ref{sec:oldnf}.
At Cartesian degree one the transverse action is a
diagonal phase multiplication, by the quadratic flow
in the proof of Proposition~\ref{prop:oldnf}. Every
higher monomial in the transverse output has a transverse
input and at least one other Cartesian input. Their sum
in first absolute moment is at most $J^C rN e^{-cJ}$
by \eqref{eq:carttail}. Also the change of the axial list
has at least two transverse inputs, since the axis
is fixed and the height is conserved. Its first moment
cost is at most $J^C r^2 N$, including the conversion
back to Cartesian entries on the fixed old support.
Thus, up to the indicated errors, only diagonal phases
on the chosen transverse sites need to be kept from
this map.

Next undo the kinetic change. Its nonlinear part
in the transverse inputs, in either output, has
first absolute moment bounded by $J^C r^2 N$ by
the same two-input estimate. The deviation of its
transverse linear part from the identity costs at
most $J^C r$ in first absolute moment. Indeed for an
input at a selected transverse site $k$ and output $k'$
we have $|k'_y|=|k_y|\le C\langle k_x\rangle$.
Hence $1+|k'|$ is bounded by a fixed multiple of
$\max(\langle k_x\rangle,\langle k'_x\rangle)$.
Use the estimate \eqref{eq:matrixgain} in Proposition~\ref{prop:knf}
and sum over the axial inputs with one absolute
moment on each. At fixed inputs the output is
determined by momentum. The axial chart leaves the
transverse part unchanged, and the scalar gauge has
no effect on the moduli. This proves the transverse
comparison.

It remains to consider the axial chart itself. The
previous errors still cost at most a fixed multiple
of their first moments by its Lipschitz estimate.
Evaluate it on a list $z_o+z_b+z_H$, consisting of
the old support, the added low sites and the high
horizontal entries. The latter two have first
moments bounded by $e^{-cJ}$ and $J^C rN$, respectively.
Terms with at least one $z_H$ and a further $z_b$ or
$z_H$ have first moment at most $J^C rN e^{-cJ}$ by
marking those two inputs. With no $z_H$ present
no degree through $J^2$ can reach $c_0\mathfrak L_0$
by momentum, since the old and added low sites have
size $O(P)$. The higher-degree tail has first moment
$O(e^{-c_1J^2})$ by the fixed radius margin.

The sum with just one high input and otherwise only
old inputs is $\Psi'(z_o)z_H$. For a high horizontal
frequency $\xi_h$, the two envelopes of the column
in \eqref{eq:vactrue} obey
\[
 \|f_{\xi_h}-1\|_{\mathcal A^1}
       +\|h_{\xi_h}\|_{\mathcal A^1}
                  \le C_F/|\xi_h|.
\]
In this estimate the unit and the norms are taken
after removing the carrier. To see the extra envelope
moment explicitly, each old input has frequency in a
fixed finite set, and the residual momentum after
removing the one marked input is bounded by the
degree times $\max_{p\in F}(1+|p|)$. This polynomial
degree cost is absorbed on the smaller fixed radius in
Proposition~\ref{prop:labels}. Alternatively insert a
small fixed exponential weight on the old frequencies
before using the same Cauchy estimate in the reciprocal
label. The constant is uniform in the phases. Restoring
the carriers costs at most $1+|\xi_h|$ on their first
moments. By reality, the negative input at the high
label uses the conjugate lower column. Thus replacing
$\Psi'(z_o)z_H$ by the Fourier series of $z_H$ costs
at most $C_F\|z_H\|_{\ell^1}\le J^C r$ in first
absolute moment.

The sum of all these errors is bounded by
\[
 J^C rN(\epsilon_1+e^{-cJ}+r+N^{-1})
                +O(e^{-c_1J^2}+e^{-E_*J/2}).
\]
Taking moduli does not increase the error at a site.
Since $-\log\tau=c/10^4$ in the explicit choices
and $c\ll b\ll a\ll\theta$, this proves
\eqref{eq:template}. It gives \eqref{eq:single} using
$|k_v|\ge c_0\mathfrak L_n$, $\mathcal E_J\le\mathcal E_n$
and the polynomial copy counts. The same proof on the
terminal torus just omits the transverse errors and
uses its uniform normalized horizontal moduli.
\end{proof}

\paragraph{A pair of coefficients at each level.}
For the reference entries, the incoming transfer
is completed by $s_n=2.3/\sqrt2<7/4$ if $n>0$.
The outgoing main transfer, if present, leaves $d_n$.
The cutoffs on the auxiliary transfer preserve the sum
$X^0_v+H^0_h=d_n$ there by using the same cutoff in
both entries. In particular
\[
 |X^0_v|+|H^0_h|\ge d_n\quad(t\ge7T_n/4),
 \qquad |H^0_h|=d_n\quad(t\ge 7T_n/2).
\]
For each $n$ fix one such pair and write
\[
 Q_k(f)=|k|\,|\widehat f(k)|,\qquad
 M_n(f)=\max\{Q_{k_v}(f),Q_{k_h}(f)\}.
\]
The frequency $k_v$ or $k_h$ in these expressions
depends on $n$ and the step. By \eqref{eq:single},
\begin{equation}\label{eq:pairtest}
 \min\left\{
 \inf_{t\ge7T_n/4} M_n(U_J(t)),\
 \inf_{t\ge7T_n/2} Q_{k_h}(U_J(t)),\
 \inf_{B\in\mathscr T_{A'_J}} Q_{k_h}(B)
 \right\}\ge J^{-C}{\cal E}_n .
\end{equation}
A polynomial loss suffices since $d_n\ge d_*>0$
with $d_*$ fixed in each choice of parameters.
In particular, for any fixed $1<s\le2$ used in making
the extension, the right side at $n=J$ exceeds
$4\rho^{-(s-1)/2}$. Indeed
\[
   \log\rho=(a+\tfrac12\log2)J+O(\log J),\qquad
   \log\mathcal E_J=(-\theta+a+\log\tau)J+O(\log J)
\]
and $\theta-\log\tau<(s-1)\log(2)/8$. During
$7T_J/4\le t\le19T_J/10$ the main component itself
has normalized reference value one. Thus the same
lower bound holds on that interval at a specified
transverse site alone. This observation and the
eventual estimate at its horizontal partner will be
used separately.

\subsection{One smooth datum}\label{sec:finitecombine}

We collect the estimates for a single transfer before
applying the extension principle. There are two orders
of limits. At a fixed depth we obtain a smooth solution
with exponential convergence to its terminal motion.
Along a sequence of increasing depths we control the
initial and terminal comparisons, allowing the rates
of this exponential convergence to change.

\begin{proposition}[Finite extension]\label{prop:finite}
Take a finite axial input $A$ whose list satisfies
\eqref{eq:seedfamily}, with its phases specified. Fix a positive
integer $M_{\rm div}$, an integer $m\ge4$ and $1<s\le2$.
There is a sequence of depths tending to infinity with
the following properties at each sufficiently large depth.
Use the rates in Section~\ref{sec:order}, in particular
$\sigma_1=\theta/(2\log2)>0$. There are $N$ divisible
by $M_{\rm div}$, a smooth solution $U_J$ of
\eqref{eq:fullnls} on the lattice $\Z\times N\Z$,
and a smooth axial solution $A'_J$ on an enlarged
finite torus satisfying \eqref{eq:seedfamily}. Write $z,z'_J$ for the
axial coordinate lists of $A,A'_J$ at zero.
\begin{enumerate}
\item Along the sequence
\[
\begin{split}
 \|U_J(0)-A(0)\|_{H^m}
 &+\big\|\, |z'_J|-|z|\,\big\|_{\mathcal A^{1+\sigma_1}}\\
 &+\sup_{t\ge0}\|U_J(t)-A'_J(t)\|_{\mathcal A^{1+\sigma_1}}
          \longrightarrow0 .
\end{split}
\]
\item The linear hypothesis of Section~\ref{sec:tube}
holds on the full torus of $A'_J$, with rates
$\lambda_l=Jgr2^{-l}/10$ and the cap of
Section~\ref{sec:exterior}. At this fixed depth, for
each integer $p\ge0$ and every grade $l$ one has
\[
 \sup_{t\ge0} e^{\lambda_l t}
       \|P_l(U_J(t)-A'_J(t))\|_{H^p}<\infty .
\]
\item For $\rho=c_0\mathfrak L_J$ as in this
section, the terminal torus and one nonhorizontal site
$k_v$ with $|k_v|\asymp\rho$ satisfy
\[
 \min\left\{
   \inf_{B\in\mathscr T_{A'_J}}D_\rho(B),\
   \inf_{7T_J/4\le t\le 19T_J/10}
             |k_v|\,|\widehat U_J(t,k_v)|
 \right\}>4\rho^{-(s-1)/2}.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
With the choices of Section~\ref{sec:order} the same
$N$ and actions are used in Propositions~\ref{prop:coupled}
and~\ref{prop:terminal}. The construction works at all
sufficiently large depths, so we can also restrict to
odd $J$. The first assertion follows from
\eqref{eq:through} and \eqref{eq:onestepstrong}. The
regularity argument of Section~\ref{sec:finish} gives
the exponential estimates in part 2 for each fixed
$J$, with smooth global continuation. The inverse is
uniform over the terminal phases by
Proposition~\ref{prop:terminal}. For part 3 the
horizontal site at the last level lies in the band
$[\rho,C_*\rho]$ by the definition of $\rho,C_*$.
The lower bound follows from \eqref{eq:pairtest}.
The transverse estimate is the one just proved
on the interval before the last auxiliary transfer.
\end{proof}

The lattice condition now allows us to use a succession
of these solutions in the nonlinear recovery argument.
We first prove the simultaneous divergence, keeping track
of where the limiting datum can be placed.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $A$ in the family \eqref{eq:seedfamily},
$1<s\le2$ and a divisor $M_{\rm div}$. For $m$
increasing to infinity choose $J=J(m)$ in
Proposition~\ref{prop:finite} so large that the three
errors in part 1 are smaller than $1/m$ and $\rho$
tends to infinity. Matching the phases on the old
sites and using the one-moment bound for $\Psi$
then gives
\[
       U_{J(m)}(0)\longrightarrow A(0)\quad\text{smoothly},
 \qquad
  \sup_{t\ge0}\dist_X(U_{J(m)}(t),\mathscr T_A)\longrightarrow0 .
\]
Here we used $\A^1\subset X$. The convergence of the
terminal radii required in item 2 of the extension
hypothesis is included in the choice. For item 3 use
part 2 of the proposition. On a fixed lattice each
weighted bound there gives a factor $e^{-\lambda_l b}$
in the norm \eqref{eq:weightedX} on $[b,\infty)$,
using $H^m\subset X$. The sum over grades is finite
for that extension and $\lambda_L>0$.

For the last condition and the extra hypothesis of
Proposition~\ref{prop:permanent}, part 3 gives
\[
 \inf_{B\in\mathscr T_{A'_J}}\|B\|_{H^s}
     \ge \rho^{s-1}\inf_{B\in\mathscr T_{A'_J}}D_\rho(B)
     >4\rho^{(s-1)/2}\longrightarrow\infty .
\]
Convergence to $A'_J(t)$ in $H^s$ gives at least half
this bound for all sufficiently late times on $U_J$.
This proves the extension hypothesis with uniform
growth on the terminal torus for every fixed input and
tested order. Proposition~\ref{prop:permanent}, applied
with orders $s_q=1+1/q$, gives a single smooth datum
satisfying \eqref{eq:diverge} for all real $s>1$.

We may also impose the choices of
Proposition~\ref{prop:asymptotic}. Indeed
\eqref{eq:onestepstrong} gives \eqref{eq:oneorbit}
and \eqref{eq:highobs} gives the required growth of
the coordinate lists. At each extension only finitely
many additional inequalities are involved, all satisfied
on a tail of the same sequence. Thus the solution can
be chosen to satisfy part \textup{(i)} of
Theorem~\ref{thm:rates} as well.

It remains to locate the initial datum. For a finite
list as in \eqref{eq:seedfamily}, a basic smooth
neighborhood of $A(0)$ imposes finitely many positive
tolerances on finite Sobolev norms. At step $q$ impose
in addition that the change of the first initial
value of the history in each of these norms be less
than $2^{-q-1}$ times its tolerance. This is possible
by Lemma~\ref{lem:append}, and summing over $q$ keeps
the limiting datum in the neighborhood.

For a general smooth axial state $v$, \eqref{eq:axmoment}
for the inverse gives $\|\Psi^{-1}(v)\|_{\A^1}<\delta_0$
as soon as $\|v\|_{\A^1}<\delta$ for a sufficiently small
absolute $\delta>0$. Its list is smooth as well.
Finite truncations of the list converge in every
smooth norm, and so do their images by the convergent
series of $\Psi$ with one marked difference. A zero
list can instead be approximated by nonzero lists
supported at zero. We have therefore found a finite
axial state of our family in the given neighborhood.
The preceding choice starting at that state completes
the proof.
\end{proof}

\paragraph{A transverse coefficient during each transfer.}
The lower bound on the axial torus controls what
happens after a transfer. We can observe each transfer
itself on the same solution. At step $q$ take the
transverse site $k^{(q)}$ of Proposition~\ref{prop:finite}
and put $L_q=|k^{(q)}|$. On the interval
\[
               \mathcal I_q=[7T_J/4,19T_J/10]
\]
of that step we have $Q_{k^{(q)}}(U_J)>4L_q^{-1/(2q)}$,
since $L_q\ge\rho$. The change on passing to the first
trajectory of the restored history is at most
$C L_q e^{-\lambda 7T_J/4}$ by Lemma~\ref{lem:append}.
The constants $C,\lambda>0$ can depend on the earlier
history and are uniform along the tail of the sequence
used at this step. Since $L_q\le e^J$ and $T_J\ge2^{J/2}$,
this change is less than $L_q^{-1/(2q)}$ for large $J$.
Choose the intervals disjoint and increasing and require
$L_q>e^{q^2}$. Every later change at step $p>q$ can be
made smaller than $2^{-p}L_q^{-1/(2q)}$ in this test
uniformly on $\mathcal I_q$ by compact-time convergence.
Passing to the limit gives
\begin{equation}\label{eq:fixedwitness}
        |k^{(q)}|\,|\widehat u(t,k^{(q)})|\ge
                        |k^{(q)}|^{-1/(2q)}
                            \qquad(t\in\mathcal I_q).
\end{equation}
This estimate alone gives simultaneous unboundedness
since the frequencies and intervals were chosen before
any particular $s>1$ is tested.

\paragraph{The set of limiting states.}
We give a further consequence of the freedom in the
old actions. One can arrange that the set of limits
of $u(t)$ in $\A^1$ as $t\to+\infty$ is the entire
image under $\Psi$ of the phase torus of $z^\infty$
in \eqref{eq:limitmotion}.

At each extension the old gauged velocities stay
fixed during the frequency adjustments. The difference
between the total terminal mass $M_*$ and the old mass
$M$ at the grid of Section~\ref{sec:packets} is at most
$J^C R^{-2B_r}$, by the new radii and the bounded
inverse twist. For each old site the new \emph{physical}
frequency is $\omega_a=\Omega_a+2M_*$. We claim that
\[
 \dist\left(\sum_{a\in F}l_a\omega_a,\Z\right)
                        \ge \tfrac12 J^{-C_0}
 \qquad (l\in\Z^F,\ 0<|l|_1\le J^3).
\]
At zero charge use the nonintegrality test on $l\cdot b/Q$
and $Q\le J^{C_0}$. At nonzero charge put
$t=|\sum_a l_a|$. The estimate is the second one in
\eqref{eq:massgrid}, since the change from $2M$ to
$2M_*$ costs at most $2J^3|M_*-M|=o(J^{-C_0})$.

Keep half of each of these finitely many gaps in the
limit by summable requirements on the later changes.
Keep also half of each positive radius as soon as
it occurs. These are continuous finite tests in the
absolute norm on lists by the mass formula and
\eqref{eq:twistlocal}. The supports are then nested.
Every finite subset of the limiting support belongs
to the old support of all sufficiently late steps,
and their depths tend to infinity. Hence every nonzero
finite integer combination of the limiting physical
frequencies is nonintegral.

On any fixed finite set of coordinates the averages
of every nonconstant character of the motion at the
times $2\pi j$, $1\le j\le n$, tend to zero by the formula
for a geometric progression. Thus averages of continuous
functions converge to their torus means, by uniform
approximation by trigonometric polynomials. For instance
the product of the one-dimensional Fej\'er kernels gives
this approximation by uniform continuity. Applying it
to a nonnegative bump of positive integral in any open
set gives density even after deletion of a finite
initial segment. The uniform $\A^1$ tails of the
limiting list give density on the infinite phase torus.
The continuous chart and \eqref{eq:asympintro} identify
its image with the full set of limiting states of $u$.
No sequence of positive times tending to infinity can
return $u$ to its initial state in $\A^1$, since this
compact set contains no smooth states.

We next use the times at the separate levels of a
transfer to determine the growth exponents in
Theorem~\ref{thm:rates}.

\section{Growth rates and the distribution of kinetic energy}\label{sec:growth}

\subsection{Comparison of time and frequency}\label{sec:speed}

There are two time scales in the proof of
Theorem~\ref{thm:main}. The first is the time scale $T_J$
on which the transfer reaches its last level. The second
is the time beyond which the solution is very close in
a high norm to the terminal motion. The first is explicit.
To prove Theorem~\ref{thm:rates} we use only estimates
that are already valid on this scale.

At step $q$ we use the exponent $s_q=1+1/q$ in the
extension, and let the prescribed regularity $m$ tend to
infinity as in Section~\ref{sec:finitecombine}. Write
$J_q$ for the selected depth. In expressions involving
one step we suppress $q$ on $J,\theta,a,d,\tau$ and
on the various times and frequencies, except where
there is a risk of confusion. Recall that $\theta=\theta_q$
is independent of $m$ and tends to zero. Put
\[
 b_q=\tfrac74 T_J,\qquad \rho_q=c_0\mathfrak L_J .
\]
These will be the times and bands in \eqref{eq:keepband}.

\begin{proposition}\label{prop:speed}
In the proof of Theorem~\ref{thm:main} one can choose
$b_1>1$, $b_{q+1}>b_q^q+1$ so that
\begin{equation}\label{eq:clock}
            \frac{\log b_q}{\log\rho_q}\longrightarrow1
\end{equation}
and the following bounds hold on the limiting solution.
At every level $0\le n\le J$ of step $q$ the pair
$k_v,k_h$ of \eqref{eq:pairtest} satisfies
\begin{equation}\label{eq:alllevels}
 \begin{aligned}
 M_n(u(t))&\ge\tfrac12 J^{-C}\mathcal E_n
                         &&(t\ge7T_n/4),\\
 Q_{k_h}(u(t))&\ge\tfrac12 J^{-C}\mathcal E_n
                         &&(t\ge7T_n/2).
 \end{aligned}
\end{equation}
Here $J^{-C}$ is the factor in \eqref{eq:pairtest}
for the selected step. In addition, for the integers
$2\le p\le q+1$,
\begin{equation}\label{eq:timeupper}
                \sup_{0\le t\le b_q^q}\|u(t)\|_{H^p}
                             \le 1+b_q^{p-1+1/q}.
\end{equation}
\end{proposition}

\begin{proof}
We first show that \eqref{eq:pairtest} remains effective
at the indicated times when the earlier differences
are restored. For the fixed history of length $q-1$
the sum of these differences is bounded in $X$ by
$C_q e^{-\lambda_q't}$ on a fixed late half-line,
with $C_q<\infty$ and $\lambda_q'>0$ uniform along
the tail of the approximating sequence. This is the
uniform part of Lemma~\ref{lem:append}. At each fixed
$m$ we can require $T_0=e^{(2\theta-d)J}\ge J^2$.
The frequencies under consideration have length at most
$e^J$, so the loss in any of the tests in \eqref{eq:pairtest}
is at most
\[
       e^J C_q e^{-\lambda_q' J^2}=o(e^{-40J})
                  \qquad(t\ge T_0)
\]
along the sequence. This is less than a quarter of
each bound in that formula, taking $J$ large enough
after $m$ to absorb the polynomial factors. The same
estimate thus applies at once to all levels, starting
at the first one.

For each of the finitely many tests at this step we can
now apply \eqref{eq:keepobs}. The minimum of $M_n$ on the
terminal torus is at least the minimum of $Q_{k_h}$ there.
Thus both tests have the requisite bounds on the whole
torus. At later steps we allow summable losses with sum
less than a quarter of each original bound. This proves
\eqref{eq:alllevels} on passing to the limiting initial
datum. In particular, since $J^{-C}\mathcal E_J$ exceeds
$4\rho_q^{-1/(2q)}$, the first estimate at $n=J$ gives
\eqref{eq:keepband} with the stated $b_q$.

The times and radii obey
\begin{equation}\label{eq:clocklogs}
 \log b_q=(\tfrac12\log 2+2\theta-d)J+\log(7/4),\qquad
 \log\rho_q=(\tfrac12\log 2+a)J+O(\log J).
\end{equation}
Here $N$ can be taken between $e^{aJ}$ and $2e^{aJ}$,
and $L_{\rm g}$ is polynomial in $J$. We require all
the polynomial losses in these estimates and in
\eqref{eq:alllevels} to satisfy $C\log J\le\theta J/q$.
Each such condition can be met for every fixed $m$ before
taking the sequence in $m$. Since $0<d=6a/5$ and
$a<\theta/100$, this proves \eqref{eq:clock}.

\paragraph{An upper bound up to the next observation.}
We record a moment estimate valid also for the larger
values of $p$ used in Section~\ref{sec:profile}. For
integers $p\ge2$ and $m\ge p+4$ the physical extension satisfies
\begin{equation}\label{eq:pmoment}
       \sup_{t\ge0}\|U_J(t)\|_{H^p}
                 \le J^C\big(1+r N^p 2^{(p-1)J/2}\big).
\end{equation}
Indeed at level $n$ an absolute moment of order $p$
of the high list costs at most
\[
 J^C\mathfrak L_n^p A_n
          \le J^C rN^p 2^{(p-1)n/2}\tau^n .
\]
Summing over $n$ gives the second term of
\eqref{eq:pmoment}. The other added axial modes have
$o(1)$ norm in $\A^p$ by the choices of $B_r,B_f,G$,
and the exterior has $o(1)$ norm in $\A^p$ by its $H^m$
bound. The old support is fixed. To carry the estimate
through a coordinate change, observe that a product
of $h$ inputs of momenta $k_i$, multiplied by an old
harmonic of momentum $k_0$, has output satisfying
\[
 (1+|k|)^p\le (h+1)^{p-1}
                   \sum_{i=0}^h(1+|k_i|)^p .
\]
We put the whole moment on the indicated factor and sum
the others in $\A$. In the change on the old angles,
the old harmonic costs a moment on an analytic strip,
and marking one Cartesian input in \eqref{eq:carttail}
costs at most a polynomial in $J$. For the kinetic
change and the axial chart the fixed small ball absorbs
the degree factors. This proves \eqref{eq:pmoment} by
$\A^p\subset H^p$.

Take $m\ge q+5$. At fixed $q$ the sum of the restored
differences has a uniform bound in each $H^p$, $p\le q+1$,
by Proposition~\ref{prop:recovery}. We can absorb this
bound and all the polynomial costs into $b_q^{1/q}$,
since $r N^p\to0$ and $b_q\ge2^{J/2}$. Thus the first
trajectory $V_q$ of the completed history obeys
\[
              \sup_{t\ge0}\|V_q(t)\|_{H^p}
                               \le b_q^{p-1+1/q}.
\]
Upon choosing each later step $l>q$, require the change
in $H^{q+1}$ on $[0,b_q^q]$ to be less than $2^{-l}$.
Smooth convergence on compact intervals allows these
finitely many extra conditions at step $l$. They imply
\eqref{eq:timeupper} and are compatible with any prescribed
lower bound for $b_l$.
\end{proof}

The distinction between the two bounds is important. A
lower bound uses just two coefficients at a time and
persists on a half-line. An upper bound for the whole
norm is retained on a long but fixed interval when later
steps are chosen. Their common range determines the
logarithmic rates.

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
Part \textup{(i)} and the neighborhood assertion were
proved in Section~\ref{sec:finitecombine}. We make the
additional choices of Proposition~\ref{prop:speed} on the
same trajectory. Its positive orbit has compact closure
in $\A^1$ by \eqref{eq:asympintro} and the compactness
of the limiting torus. Thus \eqref{eq:compactupper}
gives the little-oh bound and an upper logarithmic
exponent at most $s-1$.

For any fixed $s>1$ and all large $q$, take an integer
$p$ with $s\le p\le q+1$. Interpolation of
\eqref{eq:timeupper} with the energy bound gives
\[
 \|u(t)\|_{H^s}\le C b_q^{s-1+1/q}
                               \qquad(0\le t\le b_q^q),
\]
since the interpolation parameter is $(s-1)/(p-1)\le1$.
The lower bound follows from \eqref{eq:keepband}, which gives
\[
 \|u(t)\|_{H^s}\ge\rho_q^{s-1-1/(2q)}
                               \qquad(t\ge b_q).
\]
On $[b_q,b_q^q]$ take logarithms and divide by $\log b_q$.
Equation~\eqref{eq:clock} proves \eqref{eq:introspeed}
uniformly on this interval. Using the two endpoints
and the time-independent positive lower bound from mass
conservation proves \eqref{eq:introexps}. The construction
of the times was independent of $s$.

Finally take $k_q=k_h$ of the last level of step $q$.
The second estimate of \eqref{eq:alllevels} holds from
$2b_q$ on and is larger than $\rho_q^{-1/(2q)}$.
Since $|k_q|\ge\rho_q$, we get \eqref{eq:lasting}
with $\varepsilon_q=1/(2q)$.
\end{proof}

\paragraph{Growth before $b_q$.}
There is also a long interval on which we can use the
current time as the scale in the logarithm. For every
fixed $s>1$,
\begin{equation}\label{eq:rise}
 \sup_{b_q^{\sqrt{\theta_q}}\le t\le b_q}
 \left|\frac{\log\|u(t)\|_{H^s}}{\log t}-(s-1)\right|
           \longrightarrow 0 .
\end{equation}
In fact the lower endpoints tend to infinity and exceed
$7T_0/4$ for large $q$, by \eqref{eq:clocklogs} and
$\log T_0=(2\theta_q-d)J$. Take the largest $n$ with
$7T_n/4\le t$. Either $n=J$ and $t=b_q$, or
$t<7\sqrt2 T_n/4$. The two frequencies in the first
estimate of \eqref{eq:alllevels} have logarithms
$\log t+O(\theta_q J)$. Indeed $\mathfrak L_n/T_n=N L_{\rm g}gr$,
and we imposed $C\log J\le\theta_q J/q$.
The logarithm of the lower bound for $M_n$ there is
at least $-C\theta_q J$ since $n\le J$ and
$-\log\tau<\theta_q$. Dividing by $\log t\gtrsim
\sqrt{\theta_q}J$ gives a lower exponent at least
$s-1-O_s(\sqrt{\theta_q})$. The upper estimate again
follows from \eqref{eq:compactupper}.

\subsection{The change of kinetic energy above a threshold}
\label{sec:flux}

A lower bound for a single mode gives no information
about the sign of the change of energy above a given
frequency. There may be a compensating change elsewhere
in the spectrum. For our solution it is possible to
compute the net change, including every term of the
original equation. We use the fixed receiving profile
$F_0$ of \eqref{eq:commonprofile} and write
\[
 K_\rho(f)=\sum_{|k|\ge\rho}|k|^2|\widehat f(k)|^2,
 \qquad
 \rho_n'=\tfrac9{10}\mathfrak L_n,\qquad
 \rho_n''=\tfrac{11}{10}\mathfrak L_n .
\]
The first threshold $\rho_1'$ is larger than the length
of any level-zero main site. We will retain the physical
moduli of Lemma~\ref{lem:single} above this threshold,
with an error small compared with the square root of
the energy at the \emph{last} level.

\begin{lemma}\label{lem:localizedmodulus}
The solution of Proposition~\ref{prop:speed} can be chosen
so that, for the reference array $b^0$ of step $q$,
\begin{equation}\label{eq:fullmoduli}
 \sup_{t\ge0}\sum_{|k|\ge\rho_1'}(1+|k|)
       \left||\widehat u(t,k)|-b_k^0(t)\right|
                           \le\mathcal E_J/(2q).
\end{equation}
\end{lemma}
\begin{proof}
There are two effects to control. At the current step
we have to restore the earlier differences. A uniform
bound for these differences in $H^4$ would give an
$\A^1$ tail of size $O(\rho^{-2})$ by Cauchy--Schwarz.
This suffices for $\rho\gtrsim 2^{J/4}$ but can be much
larger than $\mathcal E_J$ for $\rho=\rho_1'$. We
use the equation for the differences to gain a small
factor each time we lower the threshold by a fixed
ratio. Once this is done the effect of all \emph{later}
extensions can be estimated by a continuity argument.

\paragraph{Separation during the initial interval.}
Fix the old history of length $p$. Write $U$ for the new
extension and $v_i$, $1\le i\le p$, for the restored old
differences, suppressing the sequence index. Use the
diagonal choice $m\to\infty$ of Section~\ref{sec:finitecombine}.
For the argument with successively lower thresholds put
\[
 L_0'=\mathfrak L_0,\quad
 M'=\lceil4\theta/a\rceil+10,\qquad
 \alpha_j=\tfrac{11}{10}\,8^{-j}\quad (0\le j\le M').
\]
The number $M'$ depends on $m$. For fixed $m$
we can take $J$ so large that $aJ,cJ\ge m$, $T_0\ge J^2$ and
\[
 \frac{P^2}{\alpha_{M'}L_0'}\le e^{-3aJ/4}.
\]
For each of the finitely many old observation families
$\Pi$ in \eqref{eq:cut} we also require
\[
 \|\Pi\,{\bf1}_{|k|\ge\alpha_{M'}L_0'}\|_{\A^1\to\R^{\dim\ran\Pi}}
                                      \le e^{-2\theta J}.
\]
Here and below a characteristic function of frequencies
denotes the Fourier projection onto that set. The representing
vectors have smooth bounds of every order uniform over
the cuts and phases of each fixed old torus. Their
heights range over finite sets. We use order $M'$ in
these bounds and then increase $J$ for this fixed $m$.
Indeed the resulting factor $(\alpha_{M'}L_0')^{-M'}$
has exponential rate at most $-4\theta$ as $J\to\infty$
for fixed $m$. This use of many derivatives precedes
the recovery of the differences. On the recovered
differences themselves we will only need bounds of
fixed orders.

On $0\le t\le T_0$ the new extension has
\begin{equation}\label{eq:firstwindow}
 \|{\bf1}_{|k|\ge 1.1L_0'}U(t)\|_{\mathcal A^1}
   \le\delta,\qquad
 \|{\bf1}_{|k|>P^2}U(t)\|_{\mathcal A^1}\le J^C rN,
 \qquad \delta=e^{-cJ/4}\mathcal E_J .
\end{equation}
The first follows from \eqref{eq:template}, since the
reference has only level-zero main entries there, at
length $(1+o(1))L_0'$. For the second, in the proof of
Lemma~\ref{lem:single} all changes involving a high
entry together cost at most $J^C rN$ in first absolute
moment. With just the low axial list, through degree
$J^2$ no output reaches $P^2$, and the remaining
terms cost $O(e^{-c_1J^2})$. In particular, if $U_{\rm lo}$
keeps $|k|<1.1L_0'$, then
$\|U_{\rm lo}\|_{\mathcal A^2}\le C P^2$ on this
interval. Indeed the contribution beyond $P^2$ costs
at most $J^C L_0' rN=o(1)$. This estimate is not used
on the subsequent transfers.

\paragraph{A localized estimate for the differences.}
On the old lattice at step $i$ denote by $D_i(w)$ the
norm $\|w\|_{1,\mathfrak b_i}$ with $\mathcal A^1$ as space,
plus the $\mathcal A^1$ supremum on $[0,\mathfrak b_i]$, at a
fixed sufficiently late cut $\mathfrak b_i$. All restored
differences are uniformly bounded even with $\mathcal A^2$
and a strictly larger rate factor in this norm by
Proposition~\ref{prop:recovery}. Let
\[
 B_i=U+\sum_{k>i}v_k .
\]
For a suitable observation at $\mathfrak b_i$ we have
\begin{equation}\label{eq:Diinverse}
 D_i(w)\le C\big(D_i((\partial_t-\mathcal L_{B_i+v_i})w)
                                +|\Pi_{\mathfrak b_i}w(\mathfrak b_i)|\big).
\end{equation}
In fact, we may impose the margins \eqref{eq:tubemargin}
in $\A^1$ as well, using item 1 of
Proposition~\ref{prop:finite} and phase matching on
the tori. The background $B_i$ is on the finer lattice
and the $v_k$ for $k>i$ decay uniformly in $\A^1$.
Lemma~\ref{lem:tube} therefore gives the estimate
on $[\mathfrak b_i,\infty)$ at $B_i$. A sufficiently late fixed
cut makes the weighted norm of $v_i$ uniformly small
by the stronger rate in \eqref{eq:recoverconvergence}.
The change to the potential at $B_i+v_i$ is small as
an operator in the weighted norm, by the product argument
of \eqref{eq:excess}. Absorbing this change proves the
late estimate. On $[0,\mathfrak b_i]$ Duhamel's formula backwards
from $\mathfrak b_i$ and Gronwall's inequality give the rest
of \eqref{eq:Diinverse}. The constants can depend on
the fixed history and the sequence but are bounded
along its tail. In particular the cuts need not vary
with $m$.

For $0\le j\le M'$ let $P_j'$ have real Fourier symbol
$\varpi_j(k)$, obtained by scaling one smooth radial
function between zero and one. It vanishes at
$|k|\le\alpha_jL_0'$ and equals one at
$|k|\ge(12/11)\alpha_j L_0'$, with Lipschitz constant
$C/(\alpha_jL_0')$. Define
\[
 D_j'=\sum_{i=1}^p D_i(P_j'v_i),\qquad
 E_j'=\sup_{0\le t\le T_0}\|P_j'U(t)\|_{\mathcal A^1}.
\]
In particular $D_{M'}'\le C$, $E_0'\le\delta$ and
$E_j'\le J^C rN$ for all $j$.
For $j<M'$ we claim, with $C$ independent of $j,m$,
\begin{equation}\label{eq:restorecut}
 D_j'\le C\left(e^{-2\theta J}+\delta+E_j'
       +\frac{P^2}{\alpha_j L_0'}(D_{j+1}'+E_{j+1}')\right).
\end{equation}

To see the gain in \eqref{eq:restorecut}, apply
$P_j'$ to the original equation for $v_i$. The nonlinear
term is $F(B_i+v_i)-F(B_i)$, with $F(w)=-i|w|^2w$.
Subtract from the projected cubic terms the sum
obtained by putting the multiplier on each input
separately. Since the symbol is real and even this
sum is
\[
 DF(B_i+v_i)P_j'v_i+
       \big(DF(B_i+v_i)-DF(B_i)\big)P_j' B_i.
\]
The first term is precisely the potential on the left
of the equation in \eqref{eq:Diinverse}. This explains why
we used the inverse at $B_i+v_i$. With the potential
at $B_i$ there would still be a term containing
$P_j'v_i$ with no gain in the frequency threshold. The second
is bounded in the source norm by
$C(E_j'+\sum_{k>i}D_k(P_j' v_k))$ up to $T_0$,
since the potential difference has a $v_i$ factor.
In the remaining cubic terms each product still
contains $v_i$ and the multiplier is
\[
 \varpi_j(\pm k_1\pm k_2\pm k_3)-\sum_{a=1}^3\varpi_j(k_a).
\]
If all three lengths are $\le\alpha_j L_0'/3$, this
is zero. Otherwise, writing $k_1$ for a largest,
its absolute value is bounded by
$C(|k_2|+|k_3|)/(\alpha_j L_0')$ by evenness and
the Lipschitz bound. In estimating these terms on
$[0,T_0]$, terms containing $U-U_{\rm lo}$ are $O(\delta)$
using the trivial multiplier bound four. For the other terms put $P_{j+1}'$ on
the largest input, where its symbol equals one.
The extra moment on either remaining input costs at most
$C P^2$ by the preceding bounds in $\mathcal A^2$.
The result is bounded by
$C P^2(D_{j+1}'+E_{j+1}')/(\alpha_j L_0')$.
For the time weights, every product has a $v_i$ factor
and the inputs $v_k$ with $k>i$ and $U$ lie on the
finer lattice. Thus we can put the output weight on a
copy of $v_i$ of least grade. This remains true when the
spatial multiplier or the extra derivative is on a
different input. Indeed the bound for $v_i$ with two
absolute moments is available with the time weight,
and so is $D_i(P'_{j+1}v_i)$ when that copy is the
largest input. On $t>T_0$ use
the trivial multiplier bound throughout and the stronger
rate on $v_i$. This gives $O(e^{-\kappa T_0})$ in the
weighted source norm for some fixed $\kappa>0$,
absorbed in $O(e^{-2\theta J})$.
The observation of $P_j' v_i$ is bounded by
$C e^{-2\theta J}$ by the choice of depth. It follows
from \eqref{eq:Diinverse} that
\[
\begin{split}
 D_i(P_j'v_i)\le C\bigg(& e^{-2\theta J}+\delta+E_j'
          +\sum_{k>i}D_k(P_j'v_k)\\
         &+\frac{P^2}{\alpha_jL_0'}(D_{j+1}'+E_{j+1}')\bigg).
\end{split}
\]
The sum on the right involves only previously restored
differences. Successive substitution from $i=p$ down
to $i=1$ proves \eqref{eq:restorecut}.

For every sufficiently late member the coefficient of
$D_{j+1}'+E_{j+1}'$ in \eqref{eq:restorecut} is at most
$\xi=e^{-aJ/2}$. In iterating this inequality there is a
distinction between $E_0'$ and the later $E_j'$. The
former has no small prefactor, but it is at most $\delta$
by \eqref{eq:firstwindow}. The latter are bounded by
$J^C rN$ and acquire at least one factor $\xi$. Summing
the geometric progression and using the uniform bound
for $D_{M'}'$ gives
\[
 D_0'\le C'\big(\delta+e^{-2\theta J}
                     +\xi J^C rN+\xi^{M'}\big)
                 =o(\mathcal E_J).
\]
Indeed $\xi^{M'}\le e^{-2\theta J}$ and
$-\log\tau\ll a$. For the polynomial prefactor in
\eqref{eq:firstwindow} require $J^C\le e^{aJ/8}$ in
choosing each depth after $m$. The constant $C'$ of
the geometric sum is uniform along the sequence.
Since $1.2<0.9\sqrt2$, this proves
\begin{equation}\label{eq:firsttail}
 \sup_{t\ge0}\left\|{\bf1}_{|k|\ge\rho_1'}
                      \sum_{i=1}^p v_i(t)\right\|_{\mathcal A^1}
                         =o(\mathcal E_J).
\end{equation}

\paragraph{Passing to all subsequent extensions.}
For the array of the present step put
\[
 \mathcal D(f,t)=
 \sum_{|k|\ge\rho_1'}
       (1+|k|)\left||\widehat f(k)|-b_k^0(t)\right|.
\]
This function is $1$-Lipschitz in $f$ for the $\mathcal A^1$ norm
and independent of $t$ after $3.4T_J$. For a first
trajectory $V$ and its terminal torus $\mathscr T$ put
\[
 e(V,\mathscr T)=\max\left\{
    \sup_{t\ge0}\mathcal D(V(t),t),\
    \sup_{B\in\mathscr T}\mathcal D(B,\infty)\right\}.
\]
At the step where this test is introduced the extension
and its torus satisfy the estimate of
Lemma~\ref{lem:single}. By \eqref{eq:firsttail}
we can take a sufficiently late member of the
approximating sequence for this fixed history to
have $e(V,\mathscr T)\le\mathcal E_J/(4q)$.

At any later enlargement $V_j,\mathscr T_j$ of a fixed
history retain the \emph{same} test. We have
\[
 \limsup_{j\to\infty} e(V_j,\mathscr T_j)\le e(V,\mathscr T).
\]
For bounded test times use smooth convergence on compact
intervals. At times tending to infinity the sum of the
previously restored differences tends to zero in
$\mathcal A^1$ by their uniform decay in $H^4$. The
new extension is uniformly close in $\mathcal A^1$ to
its own terminal motion by Proposition~\ref{prop:finite},
and the entire new torus approaches $\mathscr T$ in the
one-sided distance for that norm by the first-moment
radius estimate. This also handles terminal test points.
Taking approximate maximizers gives the displayed assertion.
Give all subsequent enlargements a summable allowance with
sum at most $\mathcal E_J/(4q)$ for this test. As with
\eqref{eq:keepobs} this imposes finitely many conditions
at each choice. Passing to the limit at each fixed
time gives \eqref{eq:fullmoduli}. The same argument
allows any prescribed positive sequence tending to zero in
place of $1/q$.
\end{proof}

The error in \eqref{eq:fullmoduli} is uniform on all
subsets of the range $|k|\ge\rho_1^{\prime}$. We can
therefore vary the frequency threshold while keeping
the trajectory fixed. For a particularly simple formula
at the last level, take odd $J$ and
\begin{equation}\label{eq:narrowcone}
                   |v_{\rm g}/u_{\rm g}-6/7|<1/J
\end{equation}
at each step. In the polynomial grids of
Section~\ref{sec:closed} we can enlarge the distance of
the box from the origin by a further polynomial factor
to fit the required side in this cone. All bounds on
the normalized directions are uniform in the original
cone, in particular those in Proposition~\ref{prop:block}.
The arithmetic exclusions work for all sufficiently
large odd $J$.

\begin{proposition}\label{prop:flux}
On the solution just chosen, as $q\to\infty$,
\begin{align}
 \sup_{0\le t\le1.8T_n}
 \left(\left|\frac{K_{\rho_n'}(u(t))}{8\mathcal E_n^2}
             -F_0(\sqrt2 t/T_n)^2\right|
             +\frac{K_{\rho_n''}(u(t))}{8\mathcal E_n^2}\right)
    &\longrightarrow 0
               &&(1\le n\le J),\label{eq:kinfirst}\\
 \sup_{t\ge0}
 \left|\frac{K_{\rho_n'}(u(t))}{8\mathcal E_n^2}
             -F_0(\sqrt2 t/T_n)^2\right|
    &\longrightarrow 0
               &&(1\le n<J).\label{eq:kinall}
\end{align}
The convergence is uniform over the indicated levels.
At the last level we have, uniformly for $t\ge0$,
\begin{equation}\label{eq:reversal}
 \begin{split}
 \frac{K_{\rho_J'}(u(t))}{8\mathcal E_J^2}
  &= F_0(\sqrt2 t/T_J)^2
       \left(1-\tfrac12\operatorname{sech}^2
                          \big(\mu(t/T_J-3)\big)\right)+o(1),\\
 \frac{K_{\rho_J''}(u(t))}{8\mathcal E_J^2}&=o(1).
 \end{split}
\end{equation}
Here $\mu=\Lambda J$ at the current step.
\end{proposition}

\begin{proof}
By \eqref{eq:fullmoduli} and the triangle inequality in
$\ell^2$, the square root of the kinetic energy on any
subset of $|k|\ge\rho_1'$ differs from the corresponding
quantity for $b^0(t)$ by at most $\mathcal E_J/(2q)$.
We have $\mathcal E_J\le\mathcal E_n$.
In computing the energy of the reference one can replace each length on the included sites
by its leading length with a uniform relative error
$o(1)$, since all offsets are $O(P)=o(N)$.
Membership in a tested set still uses the actual length.

Every leading length at level $j$ is at most
$\sqrt2\,\mathfrak L_j$, by the definitions of
$P_s,Q_s$ and the horizontal sites. A main site's
leading length is exactly $\mathfrak L_j$.
For $t\le1.8T_n$ there is no reference contribution
above level $n$, and level $n-1$ has no auxiliary entries
yet since $1.8\sqrt2<2.6$. Its main entries and all
earlier levels have leading lengths at most
$\mathfrak L_n/\sqrt2$. The only entries above $\rho_n'$
are therefore the level $n$ main entries when present.
They lie below $\rho_n''$. Their common normalized
amplitude is $F_0(\sqrt2 t/T_n)$, by
\eqref{eq:commonprofile} and $T_{n-1}=T_n/\sqrt2$.
The weighted square sum at leading lengths is exactly
$8\mathcal E_n^2 F_0(\sqrt2 t/T_n)^2$, since there
are four positions, both height signs and a factor
$1/m_s$ per copy. This proves \eqref{eq:kinfirst}.

\paragraph{Accounting for the energy after reception.}
Write $X_j,p_j,H_j$ for the common normalized main,
diagonal and horizontal amplitudes of the reference at
level $j$. A coordinate which has not yet become active
has value zero. For $t\ge1.75 T_n$ we have
\begin{equation}\label{eq:telescope}
 \sum_{j=n}^J\tau^{2(j-n)}(X_j+H_j)^2=1 .
\end{equation}
Indeed at $1.75T_n$ level $n$ has received its full
amplitude and all higher levels are zero. In a subsequent
main transfer the two changing terms preserve their sum,
since \eqref{eq:mainpulse} gives $D^2+\tau^2 H^2=1$
and no auxiliary transfer is active at either incident
level during this time. An auxiliary transfer preserves
$X_j+H_j=d_j$ exactly, even through the cutoffs in
\eqref{eq:pulse}, since they are the same on the two
entries. These facts prove \eqref{eq:telescope} also
when transfers at unrelated levels overlap.

By the computation of Section~\ref{sec:controlled},
the total leading kinetic energy of level $j$ is
$8\mathcal E_j^2(X_j^2+p_j^2+H_j^2)$. Since $p_j^2=2X_j H_j$
except for the two cutoff intervals, we have
\[
 X_j^2+p_j^2+H_j^2=(X_j+H_j)^2+
                            O(e^{-\Lambda d_*J/5})
\]
by \eqref{eq:cutpulseerror}. Summing the errors over
$j\ge n$ costs $o(\mathcal E_n^2)$ in energy uniformly
in $n$, since $\Lambda d_*\ge100$.
Also $\mathcal E_j/\mathcal E_n=\tau^{j-n}$, so
\eqref{eq:telescope} gives $8\mathcal E_n^2+o(\mathcal E_n^2)$
for the whole contribution of levels $j\ge n$.

\paragraph{Which sites are counted.}
At a position $s=(j,k)$ define
\begin{equation}\label{eq:lengthpairs}
 \{\alpha_j,\beta_j\}=
 \left\{\frac{|X_s+Y_s|}{\sqrt{2(X_s^2+Y_s^2)}},
        \frac{|X_s-Y_s|}{\sqrt{2(X_s^2+Y_s^2)}}\right\}.
\end{equation}
Here $X_s,Y_s$ are the geometric coordinates of
\eqref{eq:geometry}. This unordered pair is independent
of the quarter-turn. Its squares sum to one. In units
of $\mathfrak L_j$ the two diagonal lengths at leading
order are $\alpha_j,\beta_j$, and the horizontal ones
are $\sqrt2\alpha_j,\sqrt2\beta_j$. At $j=J$, odd
parity makes the first pair
$\{u_{\rm g}/L_{\rm g},v_{\rm g}/L_{\rm g}\}$, which
tends to $\{6/\sqrt{85},7/\sqrt{85}\}$ by
\eqref{eq:narrowcone}. In particular
\[
 0.9/\sqrt2<\min(\alpha_J,\beta_J)
       \le\max(\alpha_J,\beta_J)<1.1/\sqrt2<0.9 .
\]
All these strict tests persist at the actual frequencies.
Thus every site at level $J$ is above $\rho_{J-1}'$.

Consider first $n<J$. Fix an integer $l_*$ with
$c_0 2^{l_*/2}>1$. The levels $j\ge n+l_*$ and the
last level are wholly above $\rho_n'$. For
$n\le j<\min(n+l_*,J)$ the main sites count. Any missing
auxiliary contribution costs at most $C d_*^2\mathcal E_j^2$
since $d_j=d_*$ for $j<J$. At level $n-1$ only auxiliary
sites could be above the cut, and these contribute
at most $C d_*^2\tau^{-2}\mathcal E_n^2$. All earlier
levels are excluded. Since $\tau\to1$ and
$d_*^2=1-\tau^2\to0$ by \eqref{eq:explicitb}, the
discrepancy between the energy above the threshold
and that on levels $j\ge n$ is $o(\mathcal E_n^2)$.
For $t\ge1.75T_n$ this proves \eqref{eq:kinall},
as $F_0(\sqrt2 t/T_n)=1$ there. The earlier times
were covered by \eqref{eq:kinfirst}.

At $\rho_J'$ the main and horizontal sites of level $J$
are included and both diagonal groups are excluded.
At $\rho_J''$ none of the last sites are included.
The bound on the preceding levels is the same as
before. Up to the auxiliary transfer the relevant
contribution at $\rho_J'$ is the squared incoming value.
During this transfer $d_J=1$ and the main and horizontal
parts together give
\[
 X_J^2+H_J^2=1-p_J^2+o(1)
       =1-\tfrac12\operatorname{sech}^2\big(\mu(t/T_J-3)\big)+o(1)
\]
by \eqref{eq:pulse}. Outside its central interval the
exponential tails make the cutoff error uniform.
The incoming transfer and the auxiliary transfer are
separated by a fixed positive interval in $t/T_J$,
so the product in \eqref{eq:reversal} accounts for
both, with uniform error. In all these comparisons
the normalized reference energies were bounded. We
can therefore square after using the estimate at the
beginning of the proof.
\end{proof}

\paragraph{The sign of the integrated flux.}
Differentiation of $K_{\rho_n'}$ using \eqref{eq:fullnls}
gives a formula for the full signed change of kinetic
energy. The kinetic rotation contributes zero, and
smoothness justifies summation on each finite interval.
Subtracting the estimates at two endpoints gives
\begin{equation}\label{eq:signedflux}
\begin{split}
 &\frac{1}{8\mathcal E_n^2}
  \int_a^b 2\sum_{|k|\ge\rho_n'}|k|^2
       \Ima\!\left(\overline{\widehat u(t,k)}
                     \widehat{|u|^2u}(t,k)\right)\,dt\\
 &\hspace{45mm}=F_0(\sqrt2 b/T_n)^2-F_0(\sqrt2 a/T_n)^2+o(1).
\end{split}
\end{equation}
For $1\le n<J$ this holds for all finite $0\le a\le b$,
and for $n=J$ it holds up to $b=1.8T_J$. The errors are
uniform in the endpoints. From $T_n$ to $1.75T_n$ the
normalized change is $1+o(1)$.

At the last threshold $\rho_J'$ there is then a reversal.
From $1.8T_J$ to $3T_J$ the normalized signed integral
is $-1/2+o(1)$ by \eqref{eq:reversal}, and from $3T_J$
to $3.5T_J$ it is $1/2+o(1)$. Thus a substantial fraction
of the energy that has just crossed this threshold
crosses it twice more, in opposite directions. The
calculation involves all Fourier modes of the solution.

\subsection{A normalized profile of the full Sobolev norms}
\label{sec:profile}
The logarithms in \eqref{eq:introspeed} conceal changes
of order one in the normalized norm. We now compute these
changes, including the effect of the last auxiliary transfer.
Two scalar functions occur. The fraction of the incoming
kinetic energy already received is $F(v)=F_0(v)^2$.
The effect of resolving the last main position into
two diagonals and then two horizontal positions is
described by
\[
 H(x)=\tfrac12(1+\tanh x),\qquad c_s=(36/85)^s+(49/85)^s,
\]
\[
 \mathcal P_s(x)=(1-H(x))^2+
           c_s\big(2H(x)(1-H(x))+2^{s-1}H(x)^2\big).
\]
Here $c_s$ is the sum of the limiting $2s$-th powers
of the two ratios in \eqref{eq:lengthpairs} at $j=J$.
For $v\ge0$ define
\begin{equation}\label{eq:stair}
\begin{split}
 G_{s,\mu}(v)={}& F(\sqrt2 v) \mathcal P_s\big(\mu(v-3)\big)\\
 &+\sum_{l=1}^\infty 2^{-(s-1)l}
   \left[F(2^{(l+1)/2}v)-F(2^{l/2}v)\right].
\end{split}
\end{equation}
A summand in the second line records the main motion
$l$ levels before the last. Each is nonnegative and
the series converges uniformly in $v$ and for $s$ in
compact subsets of $(1,\infty)$.

\begin{corollary}\label{cor:profile}
With the choices of Proposition~\ref{prop:flux} one can
also require that for each compact interval
$I\subset(1,\infty)$,
\[
 \lim_{q\to\infty}
 \sup_{\substack{s\in I\\ 0\le t\le b_q^q}}
 \left|
 \frac{\|u(t)\|_{H^s}^2}{8\mathcal E_J^2
                             \mathfrak L_J^{2s-2}}
             -G_{s,\mu}(t/T_J)
 \right|=0 .
\]
The parameters $J,T_J,\mu,\mathcal E_J,\mathfrak L_J$
are those of step $q$. In particular at
$t=(3+x/\mu)T_J$ the normalized squared norm
tends to $\mathcal P_s(x)$ for any fixed $x\in\R$.
\end{corollary}
\begin{proof}
We compare first the full solution and the reference
array, and then compute the norm of the array. The
scale for an error in the norm is
$B_s'=\mathcal E_J\mathfrak L_J^{s-1}$. It is important
here that $B_s'$ is log-linear in $s$, so interpolation
does not change the scale.

\paragraph{Accuracy at nonintegral orders.}
Fix $p=2q+4$ at step $q$ and take $m\ge p+4$. For
the physical extension $U_J$ let
\[
 e(t,k)=\left||\widehat U_J(t,k)|-b_k^0(t)\right|
                           {\bf1}_{|k|\ge c_0\mathfrak L_0}.
\]
We use $H^s$ for the corresponding weighted square
norm of a list. Uniformly in $t\ge0$,
\[
 \|e(t)\|_{H^1}\le e^{-cJ/4}B_1',\qquad
 \|e(t)\|_{H^p}\le J^C\tau^{-J} B_p'.
\]
The first estimate follows from \eqref{eq:template}.
For the second, \eqref{eq:pmoment} applies to both
the extension and the reference list, and
\[
 rN^p 2^{(p-1)J/2}=\tau^{-J}L_{\rm g}^{-p} B_p'.
\]
The constant term in that estimate is absorbed
since $B_p'\to\infty$.
These bounds are imposed on each approximating
sequence before recovery, taking $J$ large after
$m$. Require $J^C\le e^{cJ/100}$ for the fixed
constants of the estimate and $cJ\ge q$. On
$1+1/q\le s\le q+1$ the interpolation parameter
$(s-1)/(p-1)$ is below $1/2$. Since $\log(1/\tau)=c/10^4$,
interpolation with $\gamma=(s-1)/(p-1)$ yields
\[
 \frac{\|e(t)\|_{H^s}}{B_s'}\le
 \exp\!\left[-(1-\gamma)cJ/4+
              \gamma(cJ/100+cJ/10^4)\right]\le e^{-cJ/10}.
\]

On $|k|<c_0\mathfrak L_0$ the reference vanishes,
and the physical norm there is bounded by
$C_q\mathfrak L_0^{s-1}$ by the energy bound.
This is $o(B_s')$ uniformly on that exponent interval
since the ratio costs at most
\[
 C_q\mathcal E_J^{-1}2^{-J/(2q)}
 \le C_q\exp\{(\theta-\log\tau-(\log2)/(2q))J\}.
\]
Here $\theta\le(\log2)/(64q)$ and $-\log\tau<\theta$,
so the constants can be absorbed in the choice of depth.
The restored differences have a bounded sum in $H^p$
along the tail of this sequence, by
Proposition~\ref{prop:recovery}. Take the index of the selected
extension large enough that the ratio of this bound to
$B_{1+1/q}'$ is less than $1/q$. At every future step
also require the changes on $[0,b_q^q]$ in this $H^p$
norm to be summably small, with total less than one.
All these conditions concern just finitely many
earlier intervals at each choice. It follows by the
triangle inequality on moduli that in the limiting
solution one can replace the norm by that of $b^0$
with error $o(B_s')$ in the asserted region.

\paragraph{The contribution of a level.}
We may use leading lengths in the latter norm because
the relative change of each weight is $o(1)$ uniformly
on a fixed compact exponent interval, by $P/N\to0$
and $\mathfrak L_0\to\infty$. At level $j$ the result
in units of $8\mathcal E_j^2\mathfrak L_j^{2s-2}$
is
\[
 X_j^2+(\alpha_j^{2s}+\beta_j^{2s})
                         (p_j^2+2^{s-1}H_j^2).
\]
Indeed the main term has the two signs of height and
$m_s$ copies at each of the four positions (here the
subscript of $m_s$ denotes the position). On either
diagonal the three classes per copy have two signs
of height and a further normalization by $\sqrt3$.
On the corresponding horizontal line we have three
singletons and a length larger by $\sqrt2$. The relative
factor in their contribution is therefore $2^s/2$.
The amplitudes are those used in the proof of
Proposition~\ref{prop:flux}. At $j=J$ the expression equals
$F(\sqrt2 v)\mathcal P_s(\mu(v-3))+o(1)$ for $v=t/T_J$,
uniformly in $v$. In fact during the central part of
\eqref{eq:pulse} the last three normalized amplitudes
are $1-H(x),\sqrt{2H(x)(1-H(x))},H(x)$ with
$x=\mu(v-3)$. The exponentially small tails of this
formula and the separation of the incoming transfer
give the uniform estimate through both transitions.

For $1\le j<J$ the auxiliary entries contribute
$O_I(d_*^2)$. The main squared value is
\[
 X_j^2=F(\sqrt2\,t/T_j)-F(t/T_j)+O(d_*^2).
\]
Indeed the incoming value is given by the first term,
and while sending to the next level it is
$1-\tau^2 F(t/T_j)$. During and after the auxiliary
transfer it is at most $d_*^2$. These three assertions
cover the waiting intervals as well. The unit conversion
from level $j=J-l$ to the last level gives
\[
 \frac{\mathcal E_{J-l}^2\mathfrak L_{J-l}^{2s-2}}
      {\mathcal E_J^2\mathfrak L_J^{2s-2}}
       =2^{-(s-1)l}\tau^{-2l}.
\]
For large $q$ these factors
are bounded by a summable geometric sequence uniformly
for $s\in I$, and at each fixed $l$ we have
$\tau^{-2l}\to1$. This also makes the contribution
from $j=0$ negligible since the normalized expression
at this level is bounded. Summation gives
\eqref{eq:stair} with uniform $o(1)$ error, since
$d_*^2\to0$. In particular the normalized reference
norms are bounded on $I$ and the error estimate
before squaring suffices. The last assertion follows
since all terms of the series vanish near $v=3$.
\end{proof}

For example at $s=2$ one has $c_s=3697/7225$.
At the three times $1.8T_J,3T_J,3.5T_J$ respectively
the limits of the normalized squared $H^2$ norms are
\[
                 1,\qquad \tfrac14+3697/7225,\qquad
                           7394/7225.
\]
The middle value is strictly smaller than the first,
and the last is larger. For the energy tail at the
same three times the corresponding limits in
\eqref{eq:reversal} are $1,1/2,1$.
Figure~\ref{fig:last} compares the two profiles on the
shorter time scale $T_J/\mu$ of the last transfer.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.32cm,y=6.3cm,font=\small,
    declare function={hs(\x)=1/(1+exp(-2*\x));}]
  \foreach \y/\lab in {.5/{\tfrac12},.75/{\tfrac34},1/{1}}{
    \draw[black!15] (-4,\y)--(4,\y);
    \draw (-4.045,\y)--(-4,\y) node[left=2pt] {$\lab$};
  }
  \draw[black!20] (0,.43)--(0,1.06);
  \draw[black!70,-{Latex[length=1.6mm]}] (-4,.43)--(4.28,.43) node[right] {$x$};
  \draw[black!70] (-4,.43)--(-4,1.06);
  \foreach \x in {-4,-2,0,2,4}{
    \draw (\x,.43)--(\x,.42) node[below] {$\x$};
  }
  \draw[inkblue,line width=.95pt]
    plot[domain=-4:4,samples=121] (\x,{(1-hs(\x))^2+2*(3697/7225)*hs(\x)});
  \draw[black!75,dashed,line width=.85pt]
    plot[domain=-4:4,samples=121] (\x,{1-2*hs(\x)*(1-hs(\x))});
  \node[inkblue,fill=white,inner sep=1pt] at (0,.93) {$\mathcal P_2(x)$};
  \node[black!80,inner sep=1pt] at (2.42,.615)
    {$1-\tfrac12\operatorname{sech}^2x$};
\end{tikzpicture}
\caption{Limiting profiles at $t=(3+x/\mu)T_J$. The solid
curve is the normalized squared $H^2$ norm in
Corollary~\ref{cor:profile}. The dashed curve is the
normalized kinetic energy above $\rho_J'$ in
\eqref{eq:reversal}. The two limits on the right differ
because the horizontal frequencies have different lengths.}
\label{fig:last}
\end{figure}

\subsection{Time integrability of the transverse part}\label{sec:integral}

The transfer to the horizontal axis suggests a second
way of measuring the growth. For $0\le\eta\le1$ put
\[
 Y_\eta(t)=\sum_{k_2\ne0}(1+|k|)^\eta|\widehat u(t,k)|,
                  \qquad Y=Y_0 .
\]
By \eqref{eq:asympintro} all these functions tend to zero
on the orbit we constructed. Their integrability in time
is more delicate. We first give two estimates for general
small solutions. The key point is that the axial flow
alone preserves every action. In a suitable modification
of the Sobolev norm, every term in the derivative must
therefore contain transverse factors.

\begin{proposition}\label{prop:obstruct}
There are absolute constants $c,C>0$ with the following
property. Let a smooth solution of \eqref{eq:fullnls}
satisfy $\sup_{[0,T]}\|u(t)\|_{\mathcal A^0}\le \epsilon<c$.
For $1<s\le2$ one has
\begin{equation}\label{eq:obstruction}
 \|u(T)\|_{H^s}\le C\|u(0)\|_{H^s}
                   \exp\left(C\epsilon\int_0^T Y(t)\,dt\right).
\end{equation}
Thus in this small ball a solution with unbounded $H^s$
for any such $s$ must have $\int_0^\infty Y(t)\,dt=\infty$.
\end{proposition}
\begin{proof}
Use the mass gauge and apply the axial chart,
leaving the transverse modes unchanged. For the resulting
variables $a=(z,w)$ of \eqref{eq:kham} we have
$\|w\|_{\ell^1}=Y$ and $\|a\|_{\ell^1}\le C\epsilon$.
Write the Hamiltonian as $\HH_0+A+P$ where $A=h-h_0$
is an action series on the axis and
$P=\HH_2+\HH_3+\HH_4$. Both start in degree four and have
geometric ordered coefficient bounds. Every monomial of
$P$ contains at least two transverse letters. Put
\[
 E_s=\sum_k(1+|k|^2)^s |a_k|^2.
\]
For a monomial of degree $d$ let $R_i=(1+|k_i|^2)^{1/2}$
be ordered from largest to smallest. First take any one
ordering of tied slots. Write $\sigma_i$ for the corresponding
signs and put $\Delta_s=\sum_i\sigma_iR_i^{2s}$.
Charge zero gives $\Delta_1=\sum_i\sigma_i|k_i|^2$.
For this ordering use the multiplier
\[
 L=\frac{\sigma_1 R_1^{2s}+\sigma_2 R_2^{2s}}
           {\sigma_1 R_1^2+\sigma_2 R_2^2}
\]
with the value at zero denominator given by the divided
difference $sR_1^{2s-2}$.
For either sign relation,
\[
 |L|\le 2 R_1^{2s-2},\qquad
 |\Delta_s-L\Delta_1|\le 3d R_1^{2s-2}R_3^2
                      \le 3d R_1^s R_3^s .
\]
The first two terms cancel identically in the difference.
The last inequality uses $s\le2$. Now average $L$ over
all orderings of tied brackets, as in the proof of
Proposition~\ref{prop:compactupper}. Both bounds survive
averaging, and the multiplier is unchanged on conjugating
the entire monomial. Multiplying the coefficients of
$P$ by these multipliers gives a real Hamiltonian $F_s$.

Let $\mathcal E_s=E_s+F_s$. For sums of absolute
monomials of zero momentum we can put two specified
letters in $\ell^2$ and the rest in $\ell^1$, by fixing
the latter and using Cauchy--Schwarz. Thus
$|F_s|\le C\epsilon^2 E_s$, since $2s-2\le s$.
Indeed we assign $s$ derivatives to the largest
input, put one other input in the square sum, and bound
the remaining $d-2\ge2$ absolute sums by $C\epsilon$
each. The number of choices of the marked inputs is
polynomial in $d$, absorbed on the small absolute ball.

Since $\{E_s,A\}=0$, the derivative of $\mathcal E_s$ is
\[
 \{\mathcal E_s,\HH\}
   =\{E_s,P\}+\{F_s,\HH_0\}+\{F_s,A+P\}.
\]
The first two terms together have multiplier
$i(\Delta_s-L\Delta_1)$ on $P$, as in the proof of
Proposition~\ref{prop:compactupper}. Choose a transverse
factor other than the largest and sum it in $\ell^1$,
using $Y$. At least one of the second and third largest
factors is still available. Its bracket is at least
$R_3$, so we can estimate that factor and the largest
in $H^s$. At degree $d$ we thus obtain the bound
$C^d Y\epsilon^{d-3} E_s$. This is where the second
transverse factor is needed.

In $\{F_s,A+P\}$ each term still contains at least two
transverse factors. An axial contraction removes none,
and a transverse contraction can occur only between
two monomials each containing at least two. Apart from
a geometric coefficient bound, the multiplier is at
most $C d^C R_1^{2s-2}$ where $d$ is now the output
degree. Indeed the contracted momentum is determined
by the other inputs in the differentiated monomial
and its bracket is at most $dR_1$. As in
Section~\ref{sec:kinetic}, symmetrization averages over
assignments of these inputs. Using $2s-2\le s$ we can
reserve a transverse factor and use the same two square
sums. This proves the preceding degree bound for the
bracket as well.

On compact time intervals smoothness allows a fixed
extra moment for the free derivative, justifying the
calculation by absolute convergence. For sufficiently
small $\epsilon$ summing over $d\ge4$ gives
\[
       |\dot{\mathcal E}_s|\le C\epsilon Y E_s
                              \le 2C\epsilon Y\mathcal E_s .
\]
Both directions of \eqref{eq:axmoment} compare $E_s$
with $\|u\|_{H^s}^2$, uniformly on $1<s\le2$, since the
moment costs at most a fixed power of the degree on
this interval. Integration proves \eqref{eq:obstruction}.
\end{proof}

When we control an absolute first moment we can put
a positive fraction of a derivative on the transverse
factor in this argument. Interpolating the two remaining
square sums then gives an estimate for a power of the
norm itself.

\begin{proposition}\label{prop:necessity}
Assume the smallness in Proposition~\ref{prop:obstruct}
and $\sup_{[0,T]}\|u\|_{\mathcal A^1}\le M_1$. For
$0<\eta\le1$,
\begin{equation}\label{eq:necessary}
 \|u(T)\|_{H^2}^\eta
     \le C_{M_1}\left(\|u(0)\|_{H^2}^\eta+
                          \eta\int_0^T Y_\eta(t)\,dt\right).
\end{equation}
If the bounds hold on the half-line with fixed constants,
and the upper logarithmic growth exponent in $H^2$ is
one, then for $1\le p<\infty$
\begin{equation}\label{eq:necessarylog}
 \limsup_{T\to+\infty}
 \frac{\log\big(1+\int_0^T Y_\eta(t)^p\,dt\big)}{\log T}
                  \ge 1-p(1-\eta).
\end{equation}
In particular $Y_\eta\in L^p$ would require $\eta\le1-1/p$.
\end{proposition}
\begin{proof}
In the preceding proof set $s=2$ and $b=2-\eta/2$.
For the derivative of $\mathcal E_2$ we have absolute
sums, each with multiplier bounded by $C^d R_1^2R_3^2$
and with at least two transverse factors. The order of
the transverse frequencies determines how to distribute
the derivatives. In both cases we use $R_1\le(d-1)R_2$
from momentum.

Suppose a transverse factor is in position three or
later. We estimate the first two in $H^b$ since
\[
 R_1^2 R_3^2\le R_1^{4-\eta} R_3^\eta
              \le d^2 R_1^bR_2^b R_3^\eta .
\]
If the third is transverse we sum it using $Y_\eta$.
If it is axial we use its absolute first moment, at
most $C M_1$ by the inverse chart, and a remaining
transverse factor in $Y_0\le Y_\eta$.

When only the first two factors are transverse, we
need the second one for $Y_\eta$. This is possible
because
\[
  R_1^2R_3^2=R_1^bR_3^b(R_1R_3)^{\eta/2}
      \le d R_1^b R_3^b R_2^\eta .
\]
The two square sums are now on the first and third
factors. In both cases we estimate all remaining factors
by the small absolute sum, and the number of choices of
marked factors is polynomial in $d$. The two square sums are estimated by
fixing the other inputs as before. Consequently
\[
 |\dot{\mathcal E}_2|
     \le C_{M_1} Y_\eta\|a\|_{H^b}^2
     \le C_{M_1}Y_\eta\,\mathcal E_2^{1-\eta/2}.
\]
Here we interpolated with the uniform $H^1$ bound
on the coordinates. For nonzero mass $\mathcal E_2$ is bounded away from
zero. The chain rule gives
$|\partial_t\mathcal E_2^{\eta/2}|\le
 C_{M_1}\eta Y_\eta$. Integrating and using the two
directions of the chart proves \eqref{eq:necessary}.
The zero solution satisfies it as well.
Along any sequence with $\|u(T)\|_{H^2}=T^{1+o(1)}$,
H\"older's inequality gives
\[
  T^{\eta+o(1)}\le
        C_{M_1,\eta}\, T^{1-1/p}
            \left(\int_0^T Y_\eta(t)^p\,dt\right)^{1/p}
\]
for all sufficiently large terms. This gives
\eqref{eq:necessarylog}.
\end{proof}

For the orbit constructed above there are two sources
of lower bounds on these integrals. The last level
governs the contribution with a large moment. With a
small moment the time spent near the \emph{first} level
also matters. The estimates at these two levels fit
together exactly.

\begin{proposition}\label{prop:Y}
The solution in Theorem~\ref{thm:rates} can be chosen
in an arbitrarily small $\mathcal A^1$ ball about zero
for all positive times, with
\begin{equation}\label{eq:Y}
 Y_{1/2}\in L^2(0,\infty),\qquad
 Y_{1/2}(t)=o(t^{-1/2}),\qquad
 Y_0\notin L^p(0,\infty)\quad(1\le p<2).
\end{equation}
More precisely, on the same orbit, for $1\le p<\infty$
and $0\le\eta\le1$, one has
\begin{equation}\label{eq:region}
 Y_\eta\in L^p(0,\infty)
       \quad\Longleftrightarrow\quad
       p\ge2\ \text{ and }\ \eta\le1-1/p .
\end{equation}
The logarithmic growth of the integrals is given by
\begin{equation}\label{eq:regionlim}
 \limsup_{T\to+\infty}
 \frac{\log\big(1+\int_0^T Y_\eta(t)^p\,dt\big)}{\log T}
                 =\max\{0,1-p/2,1-p(1-\eta)\}.
\end{equation}
\end{proposition}
\begin{proof}
Choose the initial axial list small in $\A^1$ and keep
the sum of changes of its radii small in that norm.
The proof of Proposition~\ref{prop:asymptotic} also
allows the sum of the uniform $\A^1$ changes of
$V_q-A_q$, including the first difference, to be as
small as desired. The chart estimate \eqref{eq:axmoment}
gives the asserted smallness of the solution.

\paragraph{The half derivative.}
At a fixed extension take $d=6a/5$ and use first the
coordinates of Section~\ref{sec:fixed}. Each selected
transverse entry at level $n$ satisfies
\[
 |w_v(t)|\le J^C r\,2^{-n/2}W_l(t)^{-1},\quad
 2^l\le C2^{n/2},\qquad 1+|k_v|\le J^C N2^{n/2}.
\]
Write $D_l=2^l/(gr)$. The weight $W_l^{-2}$ is one up
to $B_0 D_l$ and then decreases at exponential rate
$2J/D_l$. Hence both its integral and the supremum of
$(1+t)W_l^{-2}$ are at most $C D_l$. It follows that
both the time integral of
$(1+|k_v|)|w_v|^2$ and the supremum of
$(1+t)(1+|k_v|)|w_v(t)|^2$ are bounded by
\[
 J^C N2^{n/2}r^2 2^{-n}\frac{2^{n/2}}{gr}
       =J^C Nr/g\le 2J^C e^{-aJ/5}.
\]
The bound tends to zero, even after taking its square
root and summing over the polynomially many entries.
This controls the $L^2$ norm in time of the sum with a
half moment, and its supremum with weight $(1+t)^{1/2}$.
The exterior contribution satisfies the same bounds
by its $\mathcal X$ estimate, the inclusion
$H^m\subset\mathcal A^{1/2}$, and the bounds
\[
 \int_0^\infty (W'_L)^{-2}\,dt
        +\sup_{t\ge0}(1+t)(W'_L)^{-2}\le e^{2J}
\]
for large $J$. In this step the cost $e^{10mJ}$ of
converting the spatial weight is absorbed by $e^{-E_*J}$.

This estimate survives the return to the original
equation. The physical transverse norm with a half
moment is bounded by $J^C$ times the one at this stage. The
coordinate changes preserve the axis. On the segment
setting the transverse part to zero their derivatives
in $\mathcal A^{1/2}$ cost at most $J^C$. Indeed put
the output moment on one input or on the old harmonic,
as in Section~\ref{sec:single}. A moment on a different
factor from the variation uses the uniform bound of
the inputs in $\mathcal A^1$, with the new Cartesian
inputs exponentially small there for the map with
polynomial radius. The scalar gauge leaves the norms
unchanged.

It follows that at fixed input and fixed parameters the
new transverse path tends to zero in
$L^2_t\mathcal A^{1/2}$ and in the $\mathcal A^{1/2}$
supremum with multiplier $(1+t)^{1/2}$. Use the
diagonal choice of $J$ after $m$ as before. The
previously restored differences converge with a common
exponential time weight in every smooth norm at each
restoration. Their changes are therefore small in these
two norms as well. Impose summable bounds on the two
norms of the transverse part of $V_q-V_{q-1}$.
Each fixed $V_q$ has an exponentially decaying transverse
part. In particular its product with $(1+t)^{1/2}$ tends
to zero in $\A^{1/2}$. Uniform convergence with this weight
preserves the latter property. Convergence on compact
intervals identifies both limits with the transverse
part of $u$, proving the first two assertions in
\eqref{eq:Y}.

\paragraph{The integrable range.}
For $p\ge2$ H\"older's inequality for the sum gives
\[
 Y_{1-1/p}\le Y_{1/2}^{\,2/p}Y_1^{\,1-2/p}
\]
with $Y_1$ uniformly bounded. Raising to the $p$-th
power leaves exactly $Y_{1/2}^2$, times a bounded
factor. The monotonicity of $Y_\eta$ in $\eta$ proves
sufficiency including equality in \eqref{eq:region}. The same
interpolation gives $Y_\eta=O((1+t)^{-\min(1/2,1-\eta)})$
on the whole interval $0\le\eta\le1$. Integration gives
the upper bound in \eqref{eq:regionlim}, also when one
of the exponents on the right vanishes.

\paragraph{The two lower bounds.}
For the first lower bound take a main site of level
zero on $T_0\le t\le 3T_0/2$ at each new extension,
where $T_0=1/(gr)$. The normalized reference entry
is one. Lemma~\ref{lem:single} gives the
relative estimate for this physical coefficient there,
with ideal amplitude $r/\sqrt{m_s}$. In the choice of depth
after $m$ we can ensure $T_0\ge e^{\theta J}$,
$\theta J\to\infty$, and the previously restored
differences, uniformly exponentially decaying at this
fixed history, are negligible even on this interval.
Keep half the bound on each such compact interval in
the induction, as in the proof of \eqref{eq:fixedwitness}.
Thus $Y_\eta(t)\ge Y_0(t)\ge J^{-C}r$ there.
At step $q$ require $C\log J\le\theta J/q$,
taking the depth after the other constants. Now
\[
  \frac{-\log r}{\log T_0}=\frac{\theta}{2\theta-d}
        \longrightarrow \frac12
\]
because $d/\theta\to0$ when $m\to\infty$ by the
choices of Section~\ref{sec:order}. The lower bound
is therefore $T_0^{-1/2-o(1)}$ on intervals of length
$T_0/2$, giving the term $1-p/2$.

For the other lower bound use the last main site
retained in \eqref{eq:fixedwitness}. Since
$\log|k^{(q)}|/\log T_{J_q}\to1$ by the clock
calculation in Section~\ref{sec:speed}, on the entire
interval there we have
\[
 Y_\eta(t)\ge |k^{(q)}|^{-(1-\eta)-1/(2q)}
                  =T_{J_q}^{-(1-\eta)+o(1)} .
\]
Its length is $3T_{J_q}/20$. This gives the term
$1-p(1-\eta)$ in \eqref{eq:regionlim}. Whenever the
conditions on the right of \eqref{eq:region} fail,
one of the two lower exponents is strictly positive.
This proves necessity and finishes the proof.
\end{proof}

For $\eta\ge1/2$ the last formula attains the lower
bound \eqref{eq:necessarylog} whenever that bound is
positive. At $\eta=1/2$, $p=2$ the power in the logarithmic
bound is zero. The finiteness at this endpoint comes
from the exponentially small factor $Nr/g$ in the
upper estimate, which uses the strict choice $d>a$.

\subsection{Growth on a closed set of smooth data}
\label{sec:relative}

Two different choices in the construction produce the
lower and upper logarithmic exponents. We can make the
choice of a large observation at a finite time by
adding a transfer to a finite history. For a small
observation relative to the time scale we can simply
wait at the end of a finite history. This gives a
density statement in the smooth topology. We describe
the underlying space of data, keeping simultaneous
control of slightly more than one absolute moment.

Fix any $\delta>0$ and a nondecreasing finite function
$w:[1,\infty)\to[1,\infty)$ with
\[
 w(x)\longrightarrow\infty,\qquad
           \log w(x)=o(\log x).
\]
Define the norm
\[
 \|u\|_{\mathcal A^1_w}
     =\sum_k (1+|k|) w(1+|k|)|\widehat u(k)|.
\]
The condition on $\log w$ implies $w(x)\le C_\epsilon
x^\epsilon$ for every $\epsilon>0$. Consequently
$\A^{1+\epsilon}\subset\A^1_w$ continuously, and
$H^4\subset\A^1_w$ by Cauchy--Schwarz.

Use the finite histories of Section~\ref{sec:iter}
with terminal lists in \eqref{eq:seedfamily}. Allow a
history of length zero consisting of just one such
axial motion, using its own torus as the last torus. Impose on a history
with first motion $V$ and last torus $\mathscr T$ the
additional strict condition
\begin{equation}\label{eq:strictfamily}
 \max\left\{\sup_{t\ge0}\|V(t)\|_{\mathcal A^1_w},\
            \sup_{B\in\mathscr T}\|B\|_{\mathcal A^1_w}\right\}
                      <\delta .
\end{equation}
Let $\mathscr D$ be the set of time-zero values $V(0)$
from these histories. A sufficiently small nonzero
constant solution gives an element of $\mathscr D$. Put
$\mathscr Z=\overline{\mathscr D}^{\,C^\infty}$,
using the Fr\'echet topology defined by the $H^m$
norms. In particular $\mathscr Z$ is a complete metric
space for the distance
$\sum_{m\ge0}2^{-m}\min(1,\|f-g\|_{H^m})$. Indeed a
Cauchy sequence converges in every $H^m$ and all limits
agree in $L^2$. Their common value is smooth and lies
in the closed set.

\begin{corollary}\label{cor:relative}
Every datum in $\mathscr Z$ has forward orbit bounded
by $\delta$ in $\mathcal A^1_w$. A dense $G_\delta$
relative to $\mathscr Z$ consists of data for which
the solution satisfies, simultaneously for all $s>1$,
\[
 \limsup_{t\to+\infty}\frac{\log\|u(t)\|_{H^s}}{\log t}=s-1,
 \qquad
 \liminf_{t\to+\infty}\frac{\log\|u(t)\|_{H^s}}{\log t}=0 .
\]
The times realizing each of the two limits along
subsequences can be taken independent of $s$.
\end{corollary}
\begin{proof}
At each fixed time use smooth Cauchy continuity to pass
the weak inequality from \eqref{eq:strictfamily} to
the closure. This gives a uniform tail bound
$\delta/w(K)$ in $\mathcal A^1$ above frequency $K$.
Each such orbit is relatively compact in $\mathcal A^1$
by finite Fourier truncation. Thus the upper growth
estimate of Proposition~\ref{prop:compactupper} applies.

\paragraph{Preserving the strict inequality.}
Fix any history giving a point of $\mathscr D$.
For any fixed observation exponent $s_q=1+1/q$,
take the approximating sequence of extensions from
Proposition~\ref{prop:finite} with $m\to\infty$.
Here the additional regularity $\sigma_1$ in that proposition
can be taken fixed as $m$ increases, by
Section~\ref{sec:order}. Make the errors in its first
item tend to zero in that diagonal sequence.
The entire new torus is at one-sided distance $o(1)$
from $\mathscr T$ in $\mathcal A^1_w$. Indeed match
the old phases and apply the chart estimate with
$1+\sigma_1$ moments, marking a difference and a moment,
and then the continuous embedding. The new extension
is also within $o(1)$ of this torus throughout time.
After recovery, the new first trajectories converge
smoothly to $V$ on compact intervals and their sums
of old differences tend to zero uniformly at late
times in $H^4$ by Proposition~\ref{prop:recovery}.
Since $H^4$ embeds into $\mathcal A^1_w$, the limsup
of the left side of \eqref{eq:strictfamily} is at
most its value at the starting history. For the time
supremum, pass to bounded or diverging subsequences
of approximate maximizing times. Thus all sufficiently
late new histories again satisfy the strict condition.
In particular we can approximate the \emph{first datum
of this particular history} in any given smooth
neighborhood by points of $\mathscr D$ with a further
extension.

\paragraph{Two dense open sets.}
For every integer $q\ge1$ let $\mathcal U_q$ consist of
those data in $\mathscr Z$ for which there is a frequency
$k$ with $k_y\ne0$, $|k|>e^{q^2}$, and a time $b>q$ such
that
\[
 \left|\frac{\log b}{\log |k|}-1\right|<\frac1q,\qquad
 \min_{b\le t\le21b/20}|k|\,|\widehat u(t,k)|
                              > |k|^{-1/(2q)}.
\]
For fixed $k,b$ the minimum is continuous in the
initial datum by smooth dependence on compact time
intervals. This proves relative openness. The extensions
just constructed give points of $\mathcal U_q$ by taking
$b=7T_J/4$ and a last main site $k$. In fact the entire
interval lies in $[7T_J/4,19T_J/10]$ since $21\cdot7/80<1.9$,
and
\[
 \log|k|=(\tfrac12\log2+a)J+O(\log J),\qquad
 \log b=(\tfrac12\log2+2\theta-d)J+O(1).
\]
Since $\theta\le\log(2)/(64q)$ and $d=6a/5\ll\theta$,
the ratio of the two leading coefficients differs
from one by less than $1/(2q)$. We can take $J$ large
enough to absorb the logarithmic error. Item 3 of
Proposition~\ref{prop:finite} gives more than four
times the required lower bound for the coefficient
because $|k|\ge\rho$. Restoring the earlier differences
changes the test by at most $C e^J e^{-\lambda b}$ with
$\lambda>0$ fixed for the previous history, since
$|k|\le e^J$. This proves that every neighborhood of
each point of $\mathscr D$ meets $\mathcal U_q\cap\mathscr D$,
and hence $\mathcal U_q$ is dense in $\mathscr Z$.

Let $\mathcal V_q$ consist of the data in $\mathscr Z$
satisfying $\|u(t)\|_{H^{q+1}}<t^{1/q}$ for some $t>q+1$.
This set is relatively open by the same continuity.
Every finite history has a bounded forward trajectory
in this norm, since its first solution converges in
smooth norms to the terminal motion. Thus $\mathscr D$
is contained in $\mathcal V_q$, proving density.

It follows that $\bigcap_q(\mathcal U_q\cap\mathcal V_q)$
is dense. Indeed inside any nonempty relatively open set
we can choose a closed ball of positive radius less than
$1/2$ contained in that set and in
$\mathcal U_1\cap\mathcal V_1$. Successively take closed
balls of radii less than $2^{-q}$ in the interiors of
the preceding balls and in $\mathcal U_q\cap\mathcal V_q$.
Completeness gives a point in all of them.

For any datum in the intersection choose a time $b$ and
a mode $k$ for $\mathcal U_q$. Then
$\|u(b)\|_{H^s}>|k|^{s-1-1/(2q)}$. The condition on
$\log b/\log|k|$ gives an upper logarithmic exponent
at least $s-1$ along the resulting sequence of times,
and the global estimate at the start of the proof gives
the reverse inequality. The times in $\mathcal V_q$
give the lower logarithmic exponent at most zero,
since $q+1\ge s$ eventually. The mass is positive by
membership in $\mathcal U_1$, so the lower exponent
is at least zero. Both sequences work for every $s>1$.
\end{proof}

In fact $\mathscr Z$ has no isolated points. Each
isolated point would have to belong both to $\mathscr D$
and to the dense intersection just obtained, whereas
all the norms on a finite history are bounded in time.
Consequently the intersection is uncountable. Otherwise
we could include the complements of all of its singletons
among the dense open sets in the nested ball argument
and obtain a contradiction.

\paragraph{A prescribed improvement in the upper bound.}
We may also impose the additional bound in $\A^1_w$
in the construction giving divergence for all late
times. Start with a strict margin in \eqref{eq:strictfamily}
and allow summable increases smaller in total than
half this margin. The first part of the proof of
Corollary~\ref{cor:relative} allows these requirements
at every step, together with those of
Proposition~\ref{prop:speed}. For example, given any nondecreasing
$L(t)\ge1$ tending to infinity with
$\log L(t)=o(\log t)$, use $w(x)=L(x^4)$. Then the
diverging norms can simultaneously satisfy
\[
             \|u(t)\|_{H^s}=O_s\big((t/L(t))^{s-1}\big)
                   \qquad (t\to+\infty).
\]
For $s\ge2$ in the proof of Proposition~\ref{prop:compactupper}
use the fixed $K=t^{1/4}$ on the entire interval $[0,t]$.
Writing $Z=G^\beta$, one has
$|\dot Z|\le C_s(\delta/L(t)+(1+t^{1/2})/Z)$
on that interval. Above $Z=t^{3/4}$ the second term
is $O(t^{-1/4})$. Integrating from the last crossing
of this threshold, or from zero if necessary, gives
\[
 Z(t)\le Z(0)+C_s t^{3/4}+C_s\delta\,t/L(t)
                              =O_s(t/L(t)).
\]
Here $L(t)=o(t^{1/4})$. Since
$Z\asymp(1+\|u\|_{H^s})^{1/(s-1)}$, this proves the
claim for $s\ge2$. Interpolation with the energy bound
gives the remaining range $1<s<2$. The function $L$
is fixed before selecting the data.

\appendix
\section{Comparison of axial and transverse shifts near the axis}
\label{app:shift}
In \eqref{eq:generalpacket} the vertical frequency
dominates the horizontal one. For a nearly horizontal
vector the leading terms of the two expansions in
\eqref{eq:vactrue} and \eqref{eq:generalD} can agree
to within the error of each. We show that the gap
retains its sign down to the smallest allowed nonzero
height. The reason is that the coefficients through
order four for both shifts can be found from the same
recursion. Their differences contain a factor which
measures the angle with the horizontal axis.

Assume the hypotheses of Proposition~\ref{prop:generalD}
and in addition $L_o^{10}=o(|n|)$ and $M=\int |U|^2$
bounded away from zero. Thus $|n|+|y|\le e^J$ and the
axial support in the nonlinear coordinates is contained
in $[-L_o,L_o]$. In particular $I_n=0$. We use $x$ for
the horizontal spatial variable. Besides the averages
$A,B$ of \eqref{eq:vactrue} we need
\[
 u_1=|U|^2,\qquad j_1=\Ima(\bar U\partial_x U),\qquad
 P_1=\int j_1\,dx,\qquad C_1=\av{u_1 j_1}.
\]
Here $P_1$ is independent of the angles by momentum
preservation of the chart. The brackets denote the
full spatial and angular average. The parameter common
to the two calculations will be
$\lambda=n^2/(n^2+y^2)$.

\begin{proposition}\label{prop:nearaxis}
Uniformly for the indicated inputs and nonzero heights,
\begin{equation}\label{eq:appangle}
 \chi_n(I)-D(n,y;I)
  =-\frac{B y^2}{n^2(n^2+y^2)}(1+o(1)).
\end{equation}
In particular $\chi_n<D(n,y;I)$ for all sufficiently
large depths and every nonzero allowed height.
\end{proposition}
\begin{proof}
Use the two equations \eqref{eq:pencil} for the
column with its carrier removed. With $D_x=-i\partial_x$
and $T$ the axial transport, write
\[
 a=D_x\log f,\qquad b=h/f,\qquad t_1=1/n,\qquad
 \mathcal T=iT,\qquad \Pi=1-P_x ,
\]
where $P_x$ takes the spatial mean. In the recursion
we abbreviate $D_x$ to $D$ and let $D^{-1}$ annihilate
constants. We suppress errors $O(e^{-A_*J})$ for an
arbitrarily large fixed $A_*$.

\paragraph{Eliminating the unknown diagonal.}
Divide the first equation by $f$ and use the logarithmic
derivative to get
\[
                 \mathcal T\log f=2na+Da+a^2+V+U^2 b-d .
\]
The diagonal $d$ before angle averaging is independent
of $x$, and $\Pi\log f=D^{-1}a$. Projection therefore
gives an equation for $a$. In the second equation use
$h=bf$ and
\[
 \frac{Dh}{f}=Db+ab,\qquad
 \frac{D^2h}{f}=D^2 b+2aDb+(Da+a^2)b,\qquad
 \frac{\mathcal Th}{f}=\mathcal T b+b\,\mathcal T\log f .
\]
Substituting the formula for $\mathcal T\log f$ cancels
the term in $d$ and leaves two copies of $2nab$. Since
$1/(2K)=\lambda t_1^2/2$, we obtain
\begin{equation}\label{eq:abrec}
\begin{aligned}
 a={}&-\tfrac{t_1}{2}\Pi(V+Da+a^2-\mathcal T D^{-1}a+U^2 b),\\
 b={}&-\lambda t_1(Db+2ab)\\
 &-\tfrac{\lambda t_1^2}{2}
   \big(\bar U^2+(D^2+\mathcal T)b+2aDb
                     +2(Da+a^2+V)b+U^2 b^2\big).
\end{aligned}
\end{equation}
By the first equation before projection the full
average we seek is $\av{a^2+U^2 b}$. For $y=0$ use
instead the vacant axial column \eqref{eq:vaccol}.
It satisfies the same equations with $\lambda=1$
and no errors, and the average is $\chi_n$. In particular
there is no extra term from the derivative of the mass,
which vanishes at a vacant label.

\paragraph{Accuracy of the recursion.}
The elimination of $d$ has left us with just a spatial
primitive and derivatives. We can estimate the errors
without inverting the angular transport.

For each fixed $r\ge0$ use absolute Fourier sums
of envelopes with the additional factor
\[
       (1+|p|/L_o+|\omega|/L_o^2)^r ,
\]
where $p$ is the residual spatial frequency and
$\omega$ is the angular frequency evaluated on the
axial velocities, retaining all the individual
angle indices. Denote this norm by $\|\cdot\|_{[r]}$.
The factors are submultiplicative, $\|D^{-1}\|\le1$,
and going from $[r+2]$ to $[r]$ each of
$D,D^2,\mathcal T$ costs at most $L_o^2$.
The absolute series on the axial ball give
$\|U\|_{[r]}\le C_r$ because at degree $j$ the
extra factor is at most $(1+Cj)^r$.
Likewise $\|f-1\|_{[r]}+\|h\|_{[r]}\le C_r/|n|$
for $y\ne0$ by the proof of \eqref{eq:columnbounds},
and at most
$C_r L_o/|n|$ by Proposition~\ref{prop:labels} for
$y=0$. The bounds for the small column errors persist
in every such fixed norm by the same degree estimates.
Thus $\|a\|_{[r]}+\|b\|_{[r]}\le C_r L_o^2/|n|$.
These estimates are uniform even as the number of
axial sites varies.

Let $S$ be the right hand side of \eqref{eq:abrec} with
the errors omitted and use the sum norm on pairs.
On bounded inputs we have
\[
 \|S(v)-S(\widetilde v)\|_{[r]}
       \le C_r L_o^2|n|^{-1}\|v-\widetilde v\|_{[r+2]} .
\]
Start at zero in $[8]$ and iterate four times, losing
two indices at each iteration. The iterates remain
bounded in the corresponding norms since the constant
terms are $O(1/|n|)$. The true column initially differs
from zero by $O(L_o^2/|n|)$ in $[8]$. Thus
\[
 \|(a,b)-S^4(0)\|_{[0]}
               =O(L_o^{10}|n|^{-5})+O(e^{-A_*J}).
\]
The iterates are polynomials in $t_1$ and $\lambda$.
Each power $t_1^k$ has coefficients of size at most
$C L_o^{2k}$ since each term involving differentiation
carries at least one power of $t_1$.
This can also be seen by induction, measuring the
coefficients of the four successive iterates in
$[6],[4],[2],[0]$ respectively. The number of terms
is bounded independently of the input. Thus discarding
orders above four has the same error bound, also for
the polynomial yielding the averaged diagonal.

\paragraph{The common coefficients.}
Write $a_j,b_j$ for the coefficients of $t_1^j$ in
the iterates after stabilization through degree four.
Thus $b_1=0$, and the terms needed in the average are
\[
\begin{aligned}
 a_1&=-V/2,\quad
 a_2=\tfrac12(-D+\mathcal T D^{-1})a_1
                      =DV/4-(j_1-P_1),\\
 a_3&=\tfrac12(-D+\mathcal T D^{-1})a_2
                         -\tfrac12\Pi(a_1^2+U^2b_2),\\
 b_2&=-\lambda\bar U^2/2,\qquad
 b_3=-\lambda Db_2,\qquad
 b_4=\tfrac{\lambda^2}4\big((1-2\lambda)D^2+\mathcal T\big)\bar U^2 .
\end{aligned}
\]
For $a_2$ we used $T u_1=-2\partial_x j_1$ from the
gauged equation, hence $\mathcal T V=4D j_1$. In the
last coefficient the terms with no derivative of $b_2$
combine to $-\lambda(2a_1+V)b_2=0$, leaving
$-\lambda D b_3-(\lambda/2)(D^2+\mathcal T)b_2$.
Consequently the average is
\[
 \sum_{j=2}^4 n^{-j} R_j(\lambda)
                    +O(L_o^{10}|n|^{-5}+e^{-A_*J}),
\]
where
\begin{equation}\label{eq:abcd}
\begin{aligned}
 R_2(\lambda)&=A-\lambda B,\\
 R_3(\lambda)&=2(C_1-MP_1)-\lambda^2 C_1,\\
 R_4(\lambda)&=\av{a_2^2+2a_1 a_3+U^2 b_4}.
\end{aligned}
\end{equation}
For the second-order coefficient use
$\av{V^2}/4=A$, $\av{u_1^2}/2=B$. For the third,
$\av{2a_1a_2}=2(C_1-MP_1)$ since $\av{V D V}=0$.
Also $U^2 D\bar U^2=-iu_1\partial_xu_1-2u_1 j_1$,
giving $\av{U^2 b_3}=-\lambda^2 C_1$.
In the last line $R_4$ is a polynomial of degree at
most three whose coefficients are $O(L_o^8)$.

\paragraph{Taking the difference.}
We can now subtract at the level of the coefficients.
In particular $|R_4(1)-R_4(\lambda)|\le C L_o^8(1-\lambda)$.
We get
\[
 \chi_n-D(n,y;I)=-(1-\lambda)
 \left(\frac{B}{n^2}+\frac{(1+\lambda) C_1}{n^3}
                       +O\left(\frac{L_o^8}{|n|^4}\right)\right)
       +O(L_o^{10}|n|^{-5}+e^{-A_*J}).
\]
Since $|y|\ge1$, we have $1-\lambda\ge 1/(1+n^2)$.
Now $B\ge M^2/2$, $|C_1|\le C L_o$ and $A_*$ can
be taken larger than five. The error outside the
parentheses is $o(|n|^{-4})$, while $(1-\lambda)B/n^2$
is bounded below by a constant times $|n|^{-4}$.
This proves \eqref{eq:appangle}.
\end{proof}

\paragraph{The fourth coefficient in physical variables.}
There is a useful real formula for the last line of
\eqref{eq:abcd}. In terms of the mass and current densities
it reads
\[
\begin{split}
 R_4(\lambda)
 =\Big\langle&
 \tfrac{1-\lambda^2}{4}(\partial_x u_1)^2
   +3(j_1-P_1)^2+(u_1-M)^3
                    -\tfrac{\lambda}{2}(u_1-M)u_1^2\\
 &+\lambda^2(\tfrac12-2\lambda)u_1|\partial_x U|^2
              -\tfrac{\lambda^2}{2}(u_1-2M)u_1^2\Big\rangle .
\end{split}
\]
To derive this formula put $L=\mathcal T D^{-1}$. The
operator $D$ is skew under the bilinear pairing given by
full averaging and $L$ is symmetric, since the two skew
operators commute. Using $P_xa_1=0$ and the formula for
$a_3$ gives
\[
 \av{a_2^2+2a_1a_3}
 =\av{a_2^2+((D+L)a_1)a_2-a_1^3-a_1U^2 b_2}.
\]
Here $a_2=(-D+L)a_1/2$ and
$\av{(Da_1)La_1}=-\av{a_1\mathcal T a_1}=0$ by angle
integration. Thus the first two terms on the right give
the average of $-(Da_1)^2/4+3(j_1-P_1)^2$.
The other two terms give the cubic terms in $u_1-M$ and
$u_1$ on the first line of the formula.

For the contribution from $b_4$ one has
\[
 \begin{aligned}
 \av{U^2 D^2\bar U^2}&=4\av{u_1|\partial_x U|^2},\\
 \av{U^2\mathcal T\bar U^2}
 &=-2\av{u_1|\partial_x U|^2+(\partial_x u_1)^2/2
                                      +(u_1-2M)u_1^2}.
 \end{aligned}
\]
The first is spatial integration by parts. For the
second use $\mathcal T\bar U=\partial_x^2\bar U-
(u_1-2M)\bar U$ to reduce the derivative term to
\[
 2\av{u_1 U\partial_x^2\bar U}
     =-2\av{u_1|\partial_x U|^2+
           (\partial_xu_1)(\partial_xu_1/2-i j_1)}.
\]
The imaginary part vanishes since
$4\av{(\partial_xu_1)j_1}=\av{T(u_1^2)}=0$.
Combining the displayed expressions proves the real
formula.

For a single plane wave of horizontal frequency $p$ one
has $u_1=M$, $j_1=pM$, $|\partial_x U|^2=p^2M$. This
gives $R_4(1)=-3p^2M^2/2+M^3/2$, the coefficient of
$n^{-4}$ in the expansion of
$\sqrt{(n-p)^4+2M(n-p)^2}-(n-p)^2-M$.

\section{The upper bound for general smooth solutions}
\label{app:upper}

We prove Theorem~\ref{thm:upper}. For $s\ge2$ the
constant in \eqref{eq:univupper} will depend only on
$s$ and upper bounds for the initial $H^1,H^s$ norms.
The argument starts with the same modified energy as
Proposition~\ref{prop:compactupper}. Without a bound on
the absolute Fourier sum with one derivative, the
quartic term in \eqref{eq:energyderivative} requires
a different estimate. We will average it on intervals
of fixed length. At a fixed kinetic difference, the
momentum constraint and the geometry of the square lattice
allow us to put the two smaller frequencies in $H^1$.
The dependence on the kinetic difference will be weak
enough to sum after averaging.

\subsection{A lattice inequality at fixed kinetic difference}

Use the brackets $R_i$ in decreasing order as in
Proposition~\ref{prop:compactupper}. Write a momentum
quadruple as
\[
 \alpha+\beta=c+d,\qquad
 (\alpha-d)\cdot(\beta-d)=m .
\]
Here $d$ is one of the frequencies of smallest bracket,
and $c$ is the other frequency on the same side as $d$. Thus with
$R(k)=\langle k\rangle$ we have $R(d)=R_4$, and
$|c|^2+|d|^2-|\alpha|^2-|\beta|^2=2m$.

\begin{lemma}\label{lem:cross}
For nonnegative sequences $A,B,C,D$ on $\Z^2$, an
integer $m$ and a dyadic $K\ge1$, one has
\begin{equation}\label{eq:crossestimate}
 \sum_{\substack{\alpha+\beta=c+d,\ (\alpha-d)\cdot(\beta-d)=m\\
                 K\le R(d)=R_4<2K}}
 \frac{R_3}{R_1} A_\alpha B_\beta C_c D_d
 \ \lesssim\
  (1+|m|)^{1/16} K^{7/8}
  \|A\|_2\|B\|_2\|C\|_2\|D\|_2 .
\end{equation}
\end{lemma}

\begin{proof}
By monotone convergence we may suppose that all sequences
are finitely supported. Summing first with $d$ fixed
will give the estimate with $K$ in place of $K^{7/8}$ and
no dependence on $m$. The extra saving in $K$ matters
only if $|m|$ is small and the three larger frequencies
are nearly comparable. For those terms we must keep
track of the possible values of $d$ in a second moment.

\paragraph{Three frequencies with $d$ fixed.}
We show that the sum over $\alpha,\beta,c$, with the
ratio omitted and $D_d$ removed, is bounded by
$C\|A\|_2\|B\|_2\|C\|_2$ uniformly in $d,m$. Translate
by $d$ to $a=\alpha-d$, $b=\beta-d$, $a+b=c-d$, and
use the same letters for the translated sequences.
Terms with $a=0$ or $b=0$ satisfy the bound by
Cauchy--Schwarz, for example the former contribute
at most $A_0\sum_b B_b C_b$. For the remaining terms
Cauchy--Schwarz in $a+b$ bounds the square of the sum by
\[
 \|C\|_2^2
 \sum_{\substack{a+b=a'+b'\\a\cdot b=a'\cdot b'=m}}
           A_a B_b A_{a'}B_{b'}
\]
with all four inputs nonzero. For a tuple in the sum put
$z=b-b'=a'-a$. Taking dot products gives
\begin{equation}\label{eq:crosspair}
              a\cdot z=b'\cdot z=m-a\cdot b'.
\end{equation}
When both cross pairs $(a,b'),(a',b)$ are linearly
independent, each cross pair determines the whole tuple.
Indeed \eqref{eq:crosspair} is an invertible linear
system for $z$ given $a,b'$, and interchanging the
two copies gives the other determination. Thus
Cauchy--Schwarz on $A_a B_{b'}$ against $A_{a'}B_b$ gives
at most $\|A\|_2^2\|B\|_2^2$ for this part of the sum.

For a parallel pair we may take it to be $a,b'$ by
symmetry. If $a=b'$ then $(a',b')=(b,a)$ and we can
bound the sum by $(\sum_a A_a B_a)^2$. If $a,b'$
are parallel and unequal, \eqref{eq:crosspair} forces
$a\cdot z=b'\cdot z=0$. Thus $m=a\cdot b'\ne0$ and
$b'=ma/|a|^2$. This last map is injective since applying
it twice recovers $a$. With $b'$ so determined the sum
is bounded by
\[
 \sum_a A_a B_{b'}\sum_z A_{a+z}B_{b'+z}
  \le \|A\|_2\|B\|_2\sum_a A_a B_{b'}
  \le \|A\|_2^2\|B\|_2^2 ,
\]
where $a$ runs over those indices with $b'\in\Z^2$.
This proves the assertion for fixed $d$.

\paragraph{Reduction to widely separated lengths.}
There are $O(K^2)$ choices of $d$, so the sum of $D_d$
over the annulus is at most $C K\|D\|_2$. This proves
\eqref{eq:crossestimate} for $|m|\ge K^2$, since then
$K^{1/8}\le |m|^{1/16}$. It also proves the estimate
on the part where $R_3/R_1\le K^{-1/8}$, and for
bounded $K$ throughout.

If $R_1\le K^8$, fix $c,d$. Then $\alpha+\beta$ is
prescribed and
\[
                   |\alpha-\beta|^2=|c-d|^2-4m.
\]
This gives $O(K^{1/4})$ possibilities for $\alpha,\beta$.
Indeed the squared length is $O(K^{16})$ when a solution
exists, and a positive integer $n$ has $O_\varepsilon(n^\varepsilon)$
representations as a sum of two squares. We can take
$\varepsilon=1/64$. At zero there is just one possibility.
Conversely for fixed $\alpha,\beta$ the same reasoning
applies to $c,d$, using $|c-d|^2=|\alpha-\beta|^2+4m$.
Cauchy--Schwarz on $A_\alpha B_\beta$ against $C_c D_d$
now gives a bound by $C K^{1/4}$ times the four norms.

For completeness, the count follows by factoring
$n=z\bar z$ in $\Z[i]$. Rounding both parts of a quotient
to the nearest integers gives a remainder of norm at most
half the divisor norm, so the Euclidean algorithm gives
unique factorization. A rational prime either stays prime
or factors into two conjugate factors of norm equal to the
prime, possibly associates. Thus for $p^e$ exactly dividing
$n$, a split pair allows $e+1$ allocations between the two
factors of $z$, and otherwise the multiplicity is forced.
Including the four units gives an upper bound
$4\prod_{p^e\Vert n}(e+1)$. For large primes
$e+1\le2^e\le p^{e\varepsilon}$, and for each of the
finitely many smaller primes $(e+1)p^{-e\varepsilon}$
is bounded. This proves the asserted estimate.

\paragraph{Counting the smallest frequency.}
It remains to consider
\begin{equation}\label{eq:farrectangle}
 |m|<K^2,\qquad R_1>K^8,\qquad R_3>K^{-1/8}R_1 .
\end{equation}
We may now omit the ratio. In the argument with fixed
$d$, a pair of nonparallel vectors determined a term in
the expanded square uniquely. Here $d$ can move. We shall prove
that two frequencies from different copies of the sum
still leave only $O(K)$ choices, by counting integral
points on the graph of a function of $d$. This is enough
since we are estimating a square.

Cauchy--Schwarz against
$C_cD_d$ bounds the square of the sum by
$\|C\|_2^2\|D\|_2^2$ times
\[
 \sum_{c,d}\left(\sum_{\alpha,\beta} A_\alpha B_\beta\right)^2
   =\sum_{c,d,\alpha,\beta,\alpha',\beta'}
                    A_\alpha B_\beta A_{\alpha'}B_{\beta'},
\]
where both pairs in the expanded sum are restricted
to the original conditions at $c,d$ and to
\eqref{eq:farrectangle}. With
$a=\alpha-d$, $b=\beta-d$ and primed letters likewise,
we again have \eqref{eq:crosspair}. Put $N=|c-d|$. Since
$N^2=|a|^2+|b|^2+2m$, $N$ is comparable to the largest
bracket of each copy, $N\gtrsim K^8$, and
\[
   K^{-1/8} N\lesssim |a|,|b|,|a'|,|b'|\lesssim N .
\]
For the interchange $\alpha=\beta'$ we can fix
$\alpha,\beta$. Then $d$ lies on a circle by
$(\alpha-d)\cdot(\beta-d)=m$, giving $O(K)$ choices
by scanning horizontal rows. Each $d$ determines
$c,\alpha',\beta'$. These terms cost at most
$C K(\sum_\alpha A_\alpha B_\alpha)^2\le
 C K\|A\|_2^2\|B\|_2^2$ in the expanded square.

For $\alpha\ne\beta'$ fix the two \emph{untranslated}
letters $\alpha,\beta'$. We show that at most $O(K)$
tuples occur. By \eqref{eq:crosspair},
$(\alpha-\beta')\cdot z=0$. If $q$ is a primitive
integer vector perpendicular to $\alpha-\beta'$, then
$z=lq$ with $l\in\Z$. In orthonormal coordinates with
axes $(\alpha-\beta')/|\alpha-\beta'|$ and $q/|q|$ write
\[
 a=(x,y),\quad b'=(x-L,y),\quad
 a'=(x,y+l|q|),\quad b=(x-L,y+l|q|),
 \qquad L=|\alpha-\beta'| .
\]
One has
\[
 m=x(x-L)+y(y+l|q|),\qquad |y|\gtrsim NK^{-1/4}.
\]
Indeed if $|y|$ is smaller than half the lower
bound for $|a|,|b'|$, then
$|x(x-L)|\gtrsim N^2 K^{-1/4}$ and
$\big|y+l\,|q|\big|\lesssim N$, giving the claim. In particular
the second coordinate cannot vanish. Thus
\[
 l=F(d)=
 \frac{m-(\alpha-d)\cdot(\beta'-d)}
      {(\alpha-d)\cdot q}.
\]
If there is any admissible tuple, use its $N$ in the
next estimate. On the whole real square $[-2K,2K]^2$
the denominator stays at least a constant times
$|q|NK^{-1/4}$ in modulus, since it changes by
$O(K|q|)$. The numerator and its first two derivatives
are bounded there by constants times $N^2,N,1$
respectively. Differentiating the quotient twice thus gives
\[
 \sup_{[-2K,2K]^2}|\partial_{d_1}^2 F|
       \lesssim \frac{K^{1/4}+K^{1/2}+K^{3/4}}{|q|N}
       \lesssim K^{3/4}/N=o(K^{-3}) .
\]
Here $d_1$ is the first coordinate in the original
lattice axes.
On a horizontal line three integer points on the graph
of this function would have to be collinear. The doubled
area of their triangle is an integer bounded by
$O(K^3)\sup|\partial_{d_1}^2 F|$, by subtracting the
tangent line at the first point. It is therefore
less than one. For three collinear points, let $L_1(d_1)$
be their affine interpolant on this row. Subtracting
$L_1$ times the denominator from the numerator gives
a quadratic polynomial with three distinct zeros.
Thus $F$ must be affine on the row. This is impossible
if $q_1=0$. Otherwise the polynomial numerator must
vanish at the zero of the denominator on the extended
row. This point is on the line through
$\alpha,\beta'$ and satisfies
$(\alpha-d)\cdot(\beta'-d)=m$. There are at most two
such points on the line, hence at most two exceptional
rows. There are at most two choices on each ordinary
row and at most $4K+1$ on each exceptional row, giving
$O(K)$ choices for $d$. Each determines $l$, hence $z$,
$\beta=\beta'+z$, $\alpha'=\alpha+z$ and $c=\alpha+\beta-d$.
Since $\alpha'-\beta=\alpha-\beta'\ne0$, the same
count holds with the other cross pair fixed.
Cauchy--Schwarz on $A_\alpha B_{\beta'}$ and
$A_{\alpha'}B_\beta$ proves an $O(K)$ bound times
$\|A\|_2^2\|B\|_2^2$ in the square. Taking square roots
gives a factor $K^{1/2}$ in this range, which is more
than sufficient for \eqref{eq:crossestimate}.
\end{proof}

To apply the lemma to the multiplier from the modified
energy, let $s\ge2$. We use
\[
 R_1^{2s-2}R_3^2\lesssim_s
 R_1^{s-1/2}R_2^{s-1/2} R_3\frac{R_3}{R_1},
 \qquad R_1\le3R_2 ,
\]
and give the last frequency the weight $R_4$ as well.
Since $K^{7/8}/R_4\le K^{-1/8}$ on its dyadic band,
the sum over $K$ converges. Sorting the four inputs
$f_i$ by bracket specifies which input carries each
weight. We obtain at fixed momentum zero and kinetic
difference $2m$ the inequality
\begin{equation}\label{eq:fourfixed}
 \sum R_1^{2s-2}R_3^2\prod_{i=1}^4|\widehat f_i(k_i)|
 \lesssim_s (1+|m|)^{1/16}
 \sum_{\pi\in S_4}
 \|f_{\pi_1}\|_{H^{s-1/2}}\|f_{\pi_2}\|_{H^{s-1/2}}
 \|f_{\pi_3}\|_{H^1}\|f_{\pi_4}\|_{H^1}.
\end{equation}
Here $S_4$ is the permutation group and the sum on
the left has two signs of each kind in the constraints.
The dot product in Lemma~\ref{lem:cross} is $m$ or
$-m$ according to the sign of the smallest frequency.
We can impose further restrictions in the sum by
nonnegativity.

\subsection{Averaging the modified energy in time}

We now apply \eqref{eq:fourfixed} to time-dependent
functions. The temporal Fourier series will be taken
after removing the free evolution. The derivative of
the resulting function costs the cubic nonlinearity,
which we can estimate on intervals of uniform length.

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
It suffices to prove both claims for $s\ge2$. For
$1<s<2$ the estimate
$\|u\|_{H^s}\le\|u\|_{H^1}^{2-s}\|u\|_{H^2}^{s-1}$
preserves the claimed power and the improvement under
compactness. Let $H_*\ge1$ bound the
$H^1$ norm on the whole time axis. It can be taken to
depend only on $\|u(0)\|_{H^1}$ by the conservation laws
and the embedding $H^1\subset L^4$. For example
$\|f\|_4^2=\|f^2\|_2\le\|\widehat f\|_{\ell^{4/3}}^2$
by convolution, and
$\|\widehat f\|_{\ell^{4/3}}\le
 \|f\|_{H^1}\|R^{-1}\|_{\ell^4}$.

\paragraph{A short-time bound depending only on the energy norm.}
For a frequency band $N\le\langle k\rangle<2N$,
$N=1,2,4,\ldots$, let $f_N$ be the corresponding part
of $f$. Then
\[
 \|e^{i\tau\Delta}f_N\|_{L^4_{\tau,x}([-\pi,\pi]\times\T^2)}
       \lesssim N^{1/4}\|f_N\|_2 .
\]
Here $x$ denotes both spatial coordinates. Indeed take
the square of the free solution and use Parseval in
space and time. Each coefficient is a sum of products
$\widehat f_N(k)\widehat f_N(k')$ with fixed
$k+k'$ and $|k|^2+|k'|^2$. The possible $k$ lie on
a circle in a box of size $O(N)$, hence there are
$O(N)$ choices by scanning horizontal rows. After
Cauchy--Schwarz on this sum, each pair contributes
$|\widehat f_N(k)|^2|\widehat f_N(k')|^2$ to just one
coefficient, giving the bound on taking fourth roots.

For a function $g$ supported in the band in Fourier
space, $\|g\|_\infty^2\le\|\widehat{g^2}\|_{\ell^1}
\le C N\|g\|_4^2$ since $g^2$ has at most $C N^2$
modes. Thus
\[
 \|e^{i\tau\Delta} f\|_{L^4_\tau L^\infty_x}
    \le C\sum_N N^{3/4}\|f_N\|_2\le C'\|f\|_{H^1}.
\]
In the last step $\sum_N N^{-1/2}$ is a dyadic sum.

Fix any center $t$. On $[-\delta,\delta]$ with
$\delta\le1$ put
$Z=\|u(t+\cdot)\|_{L^4_\tau L^\infty_x}$.
By Duhamel's formula from $t$ and Minkowski's inequality
the nonlinear contribution to $Z$ is bounded by
\[
 C\int_{-\delta}^{\delta}\||u|^2u(t+\tau)\|_{H^1}\,d\tau
 \le C H_* \int_{-\delta}^{\delta}\|u(t+\tau)\|_\infty^2\,d\tau
 \le C' H_* \delta^{1/2}Z^2.
\]
Indeed for each integration time the free estimate
can be restricted to the subinterval of times at
which that input occurs. Hence $Z\le C H_*+
C H_*\delta^{1/2}Z^2$ after increasing $C$. Choose
$\delta>0$ with $4C^2H_*^2\delta^{1/2}<1$. By continuity
from intervals of radius zero, $Z$ cannot reach $2C H_*$.
This choice is independent of $t$.

\paragraph{The Fourier series in time.}
For each $r>0$ we use
\begin{equation}\label{eq:tameslab}
              \||u|^2u\|_{H^r}\le C_r\|u\|_\infty^2\|u\|_{H^r}.
\end{equation}
To see this, take a smooth cutoff $\chi$ on $\R^2$ equal
to one on the unit ball and zero outside the ball of
radius two. Let $S_N$ have symbol $\chi(k/N)$. Its
convolution kernel has uniformly bounded $L^1$ norm since
it is the periodization of a dilate of the rapidly
decreasing inverse Fourier transform of $\chi$, as one
sees by computing its Fourier coefficients. Telescope
the products $|S_Nu|^2 S_Nu$ over dyadic $N$, using
zero before the first cutoff. Each difference is a
sum of three terms with one band factor
$(S_N-S_{N/2})u$, two factors bounded in $L^\infty$
by $C\|u\|_\infty$ and output of frequency at most
$6N$. We set $S_{1/2}=0$. The $L^2$ norm at an output
band $L$, multiplied by $L^r$, is therefore bounded by
\[
 C\|u\|_\infty^2\sum_{N\gtrsim L}
      (L/N)^r N^r\|(S_N-S_{N/2})u\|_2 .
\]
On dyadic indices the kernel $(L/N)^r{\bf1}_{L\lesssim N}$
is summable, and the input bands have bounded overlap.
The square sum in $L$ proves \eqref{eq:tameslab}.

Duhamel's formula and Gronwall's inequality now give
\begin{equation}\label{eq:compareslab}
 \|u(t+\tau)\|_{H^r}\asymp_{r,H_*}\|u(t)\|_{H^r}
                     \quad(|\tau|\le\delta).
\end{equation}
In fact the integral of the coefficient
$C_r\|u\|_\infty^2$ is bounded on this interval by the
bound for $Z$, and either endpoint of the comparison
can be used as the initial time.

Fix a smooth real cutoff $\eta$ supported in
$(-\delta,\delta)$, equal to one on the middle half.
On $[-\pi,\pi]$ write
\[
 v(\tau)=\eta(\tau)e^{-i\tau\Delta}u(t+\tau)
                    =\sum_{j\in\Z} v_j e^{ij\tau}.
\]
For $0\le\gamma<1/2$,
\begin{equation}\label{eq:timeprofiles}
 \sum_{j\in\Z}\av{j}^{\gamma}\|v_j\|_{H^r}
 \lesssim_{\gamma,r,H_*} \|u(t)\|_{H^r},
 \qquad \av{j}=(1+j^2)^{1/2}.
\end{equation}
Indeed the two terms of
\[
 \partial_\tau v=\eta'e^{-i\tau\Delta}u(t+\tau)
              -i\eta e^{-i\tau\Delta}(|u|^2u)(t+\tau)
\]
have $L^2_\tau H^r_x$ norms bounded by
$C_{r,H_*}(1+Z^2)\|u(t)\|_{H^r}$ by \eqref{eq:tameslab}
and \eqref{eq:compareslab}. Parseval bounds
$\sum_j\langle j\rangle^2\|v_j\|_{H^r}^2$ by a constant
times $\|u(t)\|_{H^r}^2$. Cauchy--Schwarz with
$\sum_j\langle j\rangle^{2\gamma-2}<\infty$ proves
\eqref{eq:timeprofiles}.

\paragraph{The averaged derivative.}
Return to $E_s,F_s,P$ of Proposition~\ref{prop:compactupper}.
At each time the absolute Fourier sum is at most
$C_{H_*}\sqrt{\log(2+E_s)}$ by splitting at
$2+\lceil E_s\rceil$ as in Section~\ref{sec:cauchy}.
In \eqref{eq:sexticbound} the two largest frequencies
are estimated in $H^{s-1}$ and there are at most four
absolute sums. Consequently, with $\beta=1/(2(s-1))$,
\[
 |F_s|+|\{F_s,P\}|\lesssim_{s,H_*}
               (1+E_s)^{1-2\beta}\log^2(2+E_s).
\]
Here interpolation of $H^{s-1}$ with $H^1,H^s$ gives
the exponent $1-2\beta$, also when $s=2$. In particular
we may choose a constant $C_0=C_0(s,H_*)$ such that
$G=E_s+F_s+C_0\asymp 1+E_s$ and $G\ge1$.
For a nonnegative smooth $\zeta$ of integral
one supported in $(-\delta/2,\delta/2)$ put
\[
 \mathcal G(t)=\int\zeta(\tau)G(t+\tau)\,d\tau .
\]
This is comparable to $1+E_s(t)$ by
\eqref{eq:compareslab}. The averaged sextic contribution
to its derivative is $o(\mathcal G^{1-\beta})$ as
$\mathcal G\to\infty$, since
$\mathcal G^{-\beta}\log^2(2+\mathcal G)\to0$.

The quartic part of $\dot G$ has multiplier bounded by
$C_s R_1^{2s-2}R_3^2$. On the support of $\zeta$ we have
$u(t+\tau)=e^{i\tau\Delta}v(\tau)$. Inserting the Fourier
series gives the oscillatory factor
$e^{i(\sum_i\sigma_i j_i-2m)\tau}$ for temporal indices
$j_i$ and signed kinetic difference $2m$. Thus integration
against $\zeta$ gives a factor at most
$C_\zeta\langle2m-\sum_i\sigma_i j_i\rangle^{-3}$ by
integration by parts. We take absolute values after
this integration. Smoothness permits these operations.

For fixed $j_i$ sum \eqref{eq:fourfixed} in $m$ with
this weight. Writing $j_*=\sum_i\sigma_i j_i$, we use
\[
 \sum_{m\in\Z}\frac{(1+|m|)^{1/16}}{\langle2m-j_*\rangle^3}
 \le C\langle j_*\rangle^{1/16}
             \sum_m\langle2m-j_*\rangle^{-3+1/16}
 \le C'\prod_i\langle j_i\rangle^{1/16}.
\]
The remaining sums in $j_i$ are independent for each
permutation in \eqref{eq:fourfixed}. Applying
\eqref{eq:timeprofiles} with $\gamma=1/16$ gives for
the averaged quartic term the bound
\[
 C_{s,H_*}\|u(t)\|_{H^{s-1/2}}^2\|u(t)\|_{H^1}^2
 \lesssim_{s,H_*} \mathcal G(t)^{1-\beta},
\]
where the last inequality is interpolation with the
energy norm. Combining the two parts proves
\[
           |(\mathcal G^\beta)'|\le C_{s,H_*}.
\]
We can integrate in either time direction. Since
$\mathcal G^\beta\asymp (1+\|u\|_{H^s})^{1/(s-1)}$,
we obtain \eqref{eq:univupper} and the dependence of
the constant asserted at the beginning of this appendix.

\paragraph{Compact orbits in the energy space.}
For the final claim suppose the forward orbit is
relatively compact in $H^1$. In \eqref{eq:timeprofiles}
with $r=1$, $\gamma=1/16$, the left hand side restricted
to spatial brackets at least $L$ tends to zero uniformly
for $t\ge\delta$. Indeed the large $|j|$ tail is
uniformly small by \eqref{eq:timeprofiles} with
$\gamma=1/4$. For each bounded $j$ let $P_{\ge L}$ project onto
spatial brackets at least $L$. The integral formula
for $v_j$ gives
\[
      \|P_{\ge L}v_j\|_{H^1}
           \le C_\eta\sup_{t'\ge0}\|P_{\ge L}u(t')\|_{H^1}
                      \longrightarrow0
\]
by compactness, since the free group preserves the
tail norm. In the quartic sum with $R_3\ge L$ we may
apply this estimate to the third frequency, which
carries an $H^1$ norm in \eqref{eq:fourfixed}. Sorting
first and then inserting $P_{\ge L}$ on this factor
therefore bounds the sum by
$o_{L\to\infty}(1)\mathcal G^{1-\beta}$.

For $R_3<L$, use $R_3^2\le L^2$ in the instantaneous
estimate with the two largest frequencies in $H^{s-1}$.
The remaining two absolute sums and \eqref{eq:compareslab}
give at most
$C_{L,s,H_*}\mathcal G^{1-2\beta}\log(2+\mathcal G)$.
This is $o(\mathcal G^{1-\beta})$ for fixed $L$, as
is the averaged sextic term. Given $\varepsilon>0$,
choose $L$ first and then a threshold $B$ so that
$|(\mathcal G^\beta)'|\le\varepsilon$ wherever $t\ge\delta$
and $\mathcal G^\beta\ge B$. Integrating from the last
crossing of $B$, or from $\delta$, gives
\[
       \mathcal G^\beta(t)\le
       \max\{\mathcal G^\beta(\delta),B\}+\varepsilon t .
\]
Thus $\mathcal G^\beta(t)=o(t)$, giving the asserted
improvement for $s\ge2$. The same interpolation as at
the start of the proof gives it for $1<s<2$.
\end{proof}

\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
The author acknowledges the use of ChatGPT 6.2 Astra and Codex
for exploring proof strategies, carrying out symbolic checks,
and drafting and revising the manuscript.

\clearpage
\phantomsection
\end{document}